\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage[margin=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\definecolor{ink}{HTML}{15374D}
\definecolor{teal}{HTML}{116863}
\newcommand{\authorid}{b604812530b3535b23d6dbb0f5abe32d1ed1a9de35fb4f7d04d62cff08ea19c8}
\newcommand{\authorname}{Antoine-Auguste Le Blanc}
\title{Cyclotomic divisors and a global trace formula}
\author{\authorname}
\date{December 21, 2026}
\newcommand{\paperkeywords}{global trace formula, global shtukas, cyclotomic divisors, Poisson--Newton formula, semilocal traces, Sonin spaces, eñe product}
\usepackage[unicode,hyperfootnotes=false,bookmarksdepth=2,linktoc=all,colorlinks=true,
 linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdftitle={SHTUKA V — Cyclotomic divisors and a global trace formula},
 pdfauthor={\authorname},
 pdfkeywords={SHTUKA V, \paperkeywords, MSC 2020, 11M26, 14G40, 30H10, 47B35, 14F30, Author Id \authorid},
 pdfsubject={Second edition. A trace formula on the cyclotomic model, its local terms and the recovery of prime returns}]{hyperref}
\ifdefined
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}

\newcommand{\ind}{\mathbf 1}
\newcommand{\g}[1]{\operatorname{gh}_{#1}}
\newcommand{\OO}{\mathcal O}
\newcommand{\Sp}{\operatorname{Spec}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\smallhead}[1]{\par\medskip\noindent\textbf{\color{ink}#1.}\enspace}

\allowdisplaybreaks[2]
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\im}{\operatorname{im}}

\newtheorem{example}[theorem]{Example}

\newcommand{\secmark}[2]{\section{#1}\markboth{\thesection\quad #2}{}}

\newcommand{\vgroup}[1]{\phantomsection\addcontentsline{toc}{part}{#1}}
\renewenvironment{abstract}{%
  \begin{center}\small\bfseries\abstractname\end{center}%
  \begin{quote}\normalsize\linespread{1.06}\selectfont
  \setlength{\parindent}{0pt}\setlength{\parskip}{5pt}\ignorespaces
}{\end{quote}}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[1]{SHTUKA V — Title and summary}{title}
\vspace*{6mm}
\begin{center}
 {\small\color{teal}\href{https://hexagonmath.org/2612.04656v1}{\textbf{SHTUKA~V}}%
  \enspace\textperiodcentered\enspace\textsc{Global shtukas over $\operatorname{Spec}\mathbb Z$}\par}
 \vspace{18pt}
 {\LARGE\bfseries\color{ink}Cyclotomic divisors and\\[4pt]
 a global trace formula\par}
 \vspace{14pt}
 {\large\textsc{\authorname}\par}
 \vspace{4pt}
 {\small Second edition\enspace\textperiodcentered\enspace December 21, 2026\par}
 \vspace{11pt}
 {\itshape To Alain Connes\par}
\end{center}
\makeatletter
\begingroup
\renewcommand{\thefootnote}{}
\renewcommand{\@makefntext}[1]{\noindent#1}
\footnotetext{\raggedright
  \textit{MSC 2020.}\enspace Primary 11M26, 14G40. Secondary 30H10, 47B35, 14F30.\par
  \textit{Keywords.}\enspace \paperkeywords.\par
  \textit{Author's email.}\enspace
  \href{mailto:leblanc.antoine.auguste@gmail.com}{\texttt{leblanc.antoine.auguste@gmail.com}}\par
  \textit{Cryptographic Author ID}\quad\texttt{\authorid}\par
  \textit{Author's note.} This paper was prepared with ChatGPT under the guidance of the author.}
\endgroup
\makeatother
\vspace{3mm}
\begin{abstract}
We realize the Weil explicit formula by ordinary traces on a Hilbert quotient and two one-dimensional spaces. The degrees on the two branches of a cyclotomic intersection give the forward and backward weights. A boundary calculation on a strip determines the trace at time zero before the spectrum is identified. Conversely, three values of a continuous resolvent trace recover any prescribed prime-power weight.

The quotient and its graded space have the same averaged traces. On the graded space we identify the trace-norm defect of the inverse Laplacians in SHTUKA III with a squared Hilbert--Schmidt norm. Equality of two Fredholm determinants at one positive argument detects its vanishing. On the original quotient the trace on the radical of the Weil form counts the copies beyond the first at each zero.

We complete the partial sums of Selberg's second von Mangoldt function with the contribution at the real place. For the resulting kernel $R$ we prove that $E(T)=\int_0^T |R(t)|^2\,dt$ satisfies $E(T)=O(T^3)$ if and only if the Riemann hypothesis holds. The condition $E(T)=o(T^3)$ is equivalent to the Riemann hypothesis together with simplicity of all nontrivial zeros. We determine the limit of $E(T)/T^3$ and recover the spectral growth exponent on short intervals.

For a fixed nonzero test the two signed semilocal traces have a common phase error of order $(\log L)^2$ at cutoff radius $L$. For the full Weil form we prove $\mathcal W(f)\ge \|f\|_2^2/10000$ on every interval of length $0.69345>\log 2$, without moment conditions.
\end{abstract}

\clearpage
\pdfbookmark[1]{Contents}{contents}
\begingroup
\makeatletter
\renewcommand*\l@section[2]{\addvspace{2.8pt}\@dottedtocline{1}{0pt}{2em}{#1}{#2}}
\renewcommand*\l@part[2]{\addvspace{8pt}\begingroup\bfseries\color{ink}#1\par\endgroup\addvspace{4pt}}
\makeatother
\small\renewcommand{\contentsname}{\textcolor{ink}{Contents}}
\tableofcontents
\endgroup
\par\vfill
\begingroup
\footnotesize
\pdfbookmark[1]{The SHTUKA series}{shtuka-series}
\noindent\begin{minipage}{\linewidth}
{\color{teal}\hrule height .35pt}
\vspace{5pt}
{\sffamily\bfseries\color{teal}The five papers\hfill\mdseries First public editions on Hexagon\par}
\vspace{3pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\linewidth}{@{}l@{\hspace{1.25em}}l@{\extracolsep{\fill}}r@{}}
\textcolor{ink}{SHTUKA~I} & Arakelov geometry and global shtukas over $\operatorname{Spec}\mathbb Z$ & \href{https://hexagonmath.org/2612.03516v1}{Hexagon~2612.03516v1}\\
\textcolor{ink}{SHTUKA~II} & Arithmetic differentials and global shtukas over $\operatorname{Spec}\mathbb Z$ & \href{https://hexagonmath.org/2612.03639v1}{Hexagon~2612.03639v1}\\
\textcolor{ink}{SHTUKA~III} & Arithmetic differentials and Weil positivity & \href{https://hexagonmath.org/2612.03712v1}{Hexagon~2612.03712v1}\\
\textcolor{ink}{SHTUKA~IV} & \textcolor{ink}{Absolute arithmetic geometry and the Frobenius flow} & \href{https://hexagonmath.org/2612.03822v1}{Hexagon~2612.03822v1}\\
\textcolor{ink}{\bfseries SHTUKA~V} & \textcolor{ink}{\bfseries Cyclotomic divisors and a global trace formula} & \href{https://hexagonmath.org/2612.04656v1}{Hexagon~2612.04656v1}
\end{tabular*}
\end{minipage}\par
\endgroup
\clearpage

\secmark{Introduction}{Introduction}\label{v:intro}

Consider a prime $p$ and a positive integer $j$. On the
two branches of the cyclotomic intersection indexed by
$p^j$ and $1$, the normalized degrees are $\log p$ and
$p^{-j}\log p$, respectively. The logarithm of their ratio
is the return time $j\log p$. The degrees themselves
are the weights of the forward and backward returns. The
prime-power terms of the Weil formula can therefore be read
off the two closed immersions of each overlap on the central
leg (Corollary~\ref{vleg:both}). We construct a global operator
whose trace records these terms together with the contribution
of the real place.

The same scalar trace can be carried by spaces with very
different dynamics. In SHTUKA~IV the inverse Laplacians of
SHTUKA~III give a polarized flow. The identification of its
trace in \cite[Proposition~27.7 and Corollary~27.17]{IV} uses
the arithmetic exclusion of \cite[Proposition~8.1]{WP}.
Here we obtain the trace directly from summation over effective
divisors for the unit coefficient. The argument includes the
contribution at time zero and requires no hypothesis on the
location of the zeros. We then pass in the other direction,
from three values of one continuous trace to the weight of
a prescribed return.

The scalar identity is the classical Weil explicit formula.
Our construction gives ordinary traces in the three degrees
and an estimate for the trace norm on the middle space.
We compare this space with the polarized realization by
separating the successive layers at a multiple zero.
Throughout, references to SHTUKA~I--IV use the second editions.

\subsection{The global trace formula}

In the cyclotomic model of SHTUKA~IV \cite[Theorem~7.6]{IV}, the prime $p$
gives a circle of length $\log p$. Its positive returns
contribute $(\log p)\sum_{j\ge1}\delta_{j\log p}$. Only finitely
many returns meet a compact time interval. Yet the average of
translation against a probability density fixes the constant
function on every circle, so the direct sum of these averages
fails to be compact. We relate the places by summation over
effective divisors. We begin with the Gaussian, which
generates the entire closed image of centered summation.

For each effective divisor $D'=\sum n_p[p]$ put
$N(D')=\prod p^{n_p}$. In logarithmic time set
\[
  k(u)=e^{u/2}\sum_{D'}\exp(-\pi N(D')^2 e^{2u}),
       \qquad k_0(u)=(\partial_u^2-\tfrac14)k(u).
\]
The reduced overlaps determine the primitive orbits and the
intersection degrees fix their lengths. We take the free
commutative monoid on these orbits. At infinity we supply
the self-dual metric and choose a weighted Hilbert completion. Theorem~\ref{vcomp:closure} gives a construction using all
even Schwartz tests with two vanishing moments. A single
differentiated sum suffices exactly when the Mellin factor
in Theorem~\ref{v:single} has no extra zero in the open strip,
for tests retaining both pole terms. Formula~\eqref{v:cost}
measures the change in trace for a finite extra divisor.
For an infinite extra divisor the necessary and sufficient
condition for trace class of all compact smooth averages
is polynomial growth of its counting function
(Theorem~\ref{e2:extra}).
For $a>1/2$ take the quotient
\begin{equation}\label{v:mainQ}
 Q_a=L^2(\R,2\cosh(2au)\,du)
       \big/\overline{\operatorname{span}\{k_0(\cdot-t):t\in\R\}} .
\end{equation}
Let $U_t$ be translation by $t$ on this quotient, with
$u\mapsto u-t$ on the argument. The full graph of convolution
by $k$ recovers also two characters, on which the centered
translations act by $e^{-t/2}$ and $e^{t/2}$
(Theorem~\ref{v:relation}). Put
$\Phi_t^0=1$, $\Phi_t^1=e^{t/2}U_t$, $\Phi_t^2=e^t$.

\smallhead{Theorem~\ref{v:lefs} (Global trace formula)}
For every $f\in C_c^\infty(\R)$, including tests with $f(0)\ne0$,
the operators $\Phi^j(f)=\int_\R f(t)\Phi_t^j\,dt$ are trace
class in all three degrees. Write $h(t)=f(t)+e^{-t}f(-t)$ for $t\ge0$.
Then
\begin{align}
 \sum_{j=0}^2(-1)^j\operatorname{Tr}\Phi^j(f)
 &=\sum_{p,m\ge1}(\log p)h(m\log p)
                    +\frac{\gamma+\log\pi}{2}h(0)\notag\\
 &\quad+\int_0^\infty
           \frac{h(t)-h(0)e^{-2t}}{1-e^{-2t}}\,dt .
                                           \label{v:introtrace}
\end{align}
Here and below the first index $p$ in such sums runs over
primes, and $\gamma$ in the constant term is Euler's constant.

For $F(z)=\int_\R f(t)e^{zt}\,dt$, Theorem~\ref{vco:trace}
identifies the left side of \eqref{v:introtrace} with
\[
        F(0)-\sum_{\rho\ {\rm distinct}}m_\rho F(\rho)+F(1),
\]
where $\rho$ runs over the nontrivial zeros of $\zeta$ and
$m_\rho$ is the order of $\rho$. In this form we recognize
the explicit formula. Each of its three spectral terms is
an ordinary operator trace.

The proof computes the middle trace using a boundary
projection on the strip $|\Re z|<a$. The Mellin transform of
the relation is the centered completed zeta function with its
poles removed. On the two boundaries its modulus is calculated
by an absolutely convergent Euler product and the real factor.
Harmonic extension of this modulus in logarithmic scale
gives the trace density. The holomorphic correction cancels
between the two boundaries. Thus one can prove
\eqref{v:introtrace} before identifying the spectrum of the
generator. The same calculation gives a regularized Fredholm
determinant (Theorem~\ref{v:det}).

The Poisson--Newton formula of Muñoz and Pérez-Marco
\cite{MP1,MP2} gives a second route to the scalar identity.
Its one-sided Newton--Cramer distribution sums exponentials
of the divisor with a subtraction at zero. We realize this
subtraction by a resolvent on the middle space
(Theorem~\ref{pn:one}). The two time directions then fit
together at the operator level. Locally, a positive return
has weight equal to the primitive length times a Witt ghost
(Proposition~\ref{pn:returns}). The terms at zero of the
local distributions cannot be summed at the central point.
Section~\ref{pn:completion} computes the correction and
tracks it through completion.

\smallhead{Recovering the returns}
Let $D$ generate $U_t$ and put $R_c=(c-D)^{-1}$. The
difference $A_{1/2}=R_{1/2}-R_{-1/2}$ is trace class.
Theorem~\ref{pn:jump} shows that the continuous even trace
$C_*(t)=\operatorname{Tr}(U_t A_{1/2})$ satisfies
\[
 \sqrt n\big(C_*'(\log n+)-C_*'(\log n-)\big)=\Lambda(n)
                    \qquad(n\ge2).
\]
For example, the jumps at $\log 2$ and $\log 4$ have sizes
$(\log 2)/\sqrt2$ and $(\log 2)/2$. There is no jump at
$\log 6$. At the origin one has
\[
 C_*(t)-C_*(0)=\tfrac12|t|
       \big(\log(2\pi|t|)+\gamma_{\rm E}-1\big)+O(t^2).
\]
Thus the same function determines the subtraction in
\eqref{v:introtrace}. Formula~\eqref{pn:cheb} recovers the
Chebyshev function, including its values at the jumps.
This is von Mangoldt's explicit formula with the right-hand
convention at a discontinuity. Here the weights are read from
an ordinary trace without differentiating a conditionally
convergent sum over zeros. M\"obius inversion of these weights
recovers the measure of the primitive orbits
in \eqref{pn:back}.

There is also a finite recovery formula. For $0<h<\log(1+1/n)$
the values at $\log n-h,\log n,\log n+h$, together with an
explicit integral of the real and pole terms, give
$\Lambda(n)/\sqrt n$ exactly. If each trace value is known
within $\epsilon$, the error in this normalized weight is at
most $\epsilon\coth(h/4)$
(Proposition~\ref{e2:sample}).

\smallhead{The operator realization}
The spectral interpretation of zeta zeros by a quotient of
test functions has a substantial history. Connes
\cite{Connes} developed the adelic trace formula.
Meyer \cite{vco:Meyer} constructed a nuclear Fréchet space
realizing all nontrivial zeros with multiplicity and obtained
the explicit formula as a character formula. We identify the
smooth vectors of \eqref{v:mainQ} with this last quotient,
including a continuous lifting of smooth vectors to entire
transforms (Theorem~\ref{vco:meyer}). The Hilbert realization puts the ordinary trace,
the norm of the flow and a perfect alternating pairing on
the same space.

There is a second comparison with the adelic trace formula.
Proposition~\ref{vck:split} identifies the middle trace on a
convolution square with the two pole characters, the cutoff
correction and two semilocal traces. One is positive, from
the common kernel of the projections. The other has both
signs in the two-dimensional Fourier blocks. The comparison
is an equality of scalar distributions for a fixed time
window. Theorem~\ref{vcomp:closure} also identifies the closed
image of centered summation in our weight, using the identity
$k_0(u)=4\Psi(e^u)$ with the theta function of
Connes and Khalkhali \cite[Chapter~13]{SF}.

When the cutoff radius is $L$ and the finite places are
the primes $p<L^2$, the positive and negative parts of the
complementary operator each give a trace asymptotic to $c_fL$ for a fixed
nonzero test $f$, with the same explicit constant $c_f$.
The Sonin trace then decreases faster than any power of $L^{-1}$
(Theorem~\ref{sem:signs} and Corollary~\ref{sem:rapid}).
For this test the global trace is already constant once the
window contains its support. The difference of the two traces is
$-2\|f\|_2^2\log L+O_f(1)$. For the total correction,
including the Sonin projection, Lemma~\ref{sem:abs}
expresses each signed trace as the integral of the
corresponding part of the phase derivative against
$|\widehat f|^2\,dy/(2\pi)$ plus a common nonnegative
error $O_f((\log L)^2)$. For every fixed nonzero test this
order is sharp. The lower bound comes from the sign changes
of the phase derivative (Theorem~\ref{e2:phase}).
Corollary~\ref{sem:quant}
then gives the error in passage to the linear main term.

\subsection{Cyclotomic divisors and the local terms}

The power maps of SHTUKA~I \cite[Theorem~19.1]{AG} put all the translates
of the cyclotomic quotient on a single chart. At finite levels
one has a ring $D_F$ of tuples of cyclotomic integers obtained
by simultaneous evaluation of a group-ring polynomial, with
labels in a finite subset $F$ of $\Q_{>0}^\times$. Put
$D=\varprojlim_F D_F$ and let $J_s$ be the kernel at the
label $s$. On this ring, replacing $J_s$ by a line with the
same equations on the completed charts leaves a square-zero
contribution on the divisor. Such a line cannot be equivariant
for the full cyclotomic Galois group.

\smallhead{The change of base}
Keep $J_s$ and blow it up. The blow-up is affine, with ring
$\operatorname{End}_D(J_s)$. Its effect on the branch is to
replace $B=\Z[\mu_\infty]$ by $\widehat B=\prod_p\widehat B_p$,
where the subscript denotes $p$-adic completion.
Do this on any finite set of labels and take the filtered
union $R$ of the resulting rings. Theorem~\ref{vleg:blowup}
proves the universal property of $\Sp R$. Its map to $\Sp D$
is non-flat although it is an isomorphism modulo each positive
integer. Theorems~\ref{vleg:jets} and \ref{vleg:patch} give
the corresponding statements for jets and modifications of
a fixed bundle. The distinction between a uniform pole bound
and a bound varying with $p$ matters here.

The overlap of two distinct marked divisors is nonempty
exactly when the ratio of their labels is a nontrivial
power of one prime $p$. In this case the ring is $B/pB$,
using the larger label. The image of the invariant constants
has order $p$. Its logarithmic size agrees with the least
period of the suspension of the reduced overlap, after
passing to Galois orbits (Theorem~\ref{vleg:period}).
Conversely, requiring the positive generator of each
stabilizer to take this measured time determines the
suspension up to translation on the fibres
(Theorem~\ref{vleg:rigid}).
This recovers the period proposed by Deninger \cite{Den}
and present in the rescaling construction discussed by
Scholze \cite[Lecture~IX]{SchG}. Theorem~\ref{vleg:symmetry} determines the automorphisms
of the ring preserving the family of marked ideals.
We retain the disjoint union topology on the labelled
overlaps.

\smallhead{Local operators}
On each prime circle we alternate over absorbing cuts. Only
paths which visit every cut survive. With bounded gaps the
resulting operators for compact smooth tests are trace class
even on the direct sum. Subdivision gives a canonical
Hilbert--Schmidt limit. Its trace has a first-return correction
which depends on the side from which it is taken
(Theorems~\ref{vtr:main} and \ref{vtr:dense}).
The same construction works for the Frobenius permutation
of geometric points over a finite field. For the relative
resolvent on the line $\Re s=1/2$ the limiting frequency
distribution is a Cauchy law (Theorem~\ref{e2:frequencies}).

At infinity the unit coefficient has the even jets of a real
line. The geometric series of their weights is singular at
time zero. We compute the subtraction by a smooth cut on
the logarithmic radius. A second calculation replaces it
by the trace of a projection onto radial functions which
vanish, together with their Fourier transforms, inside
the unit ball. As the dimension increases by four, the
comparison between two such Sonin spaces has a
one-dimensional quotient. We determine its relation with
the finite defect of duality in \cite[Theorem~26.4]{IV}, the sharp
trace norm rate for replacing the projection by an interval,
and a convergent expansion of the archimedean correction
(Theorems~\ref{varch:sonin}, \ref{varch:asymp} and
\ref{varch:series}). The quotient for the tensor product realizes the correction of
\cite[Proposition~26.9]{IV} (Theorem~\ref{e2:tensor}).

\subsection{The spectrum and the traces of the layers}

Write $X(z)=\xi(1/2+z)$ for the transform of $k_0$, where
$\xi$ denotes the completed zeta function with its poles
removed. Put $\lambda=\rho-1/2$ for a nontrivial zero $\rho$
and $m_\lambda=\ord_\lambda X$. The generator $D$ of the
centered translations acts on the primary space at $\lambda$
by multiplication by $z$ on
\[
             \C[z-\lambda]/((z-\lambda)^{m_\lambda})
                 \qquad\text{(Proposition~\ref{vco:roots}).}
\]
The alternating cup pairs this space perfectly with the one
at $-\lambda$. Differentiating the inner factor of the theta
relation gives a Hermitian form whose restriction to tests
is the Weil form (Theorem~\ref{vtr:weilderivative}). It sees
only the constant coefficient of each jet. For instance, at
a double zero a jet has the form $c_0+c_1(z-\lambda)$. Its
value $c_0$ enters the form with weight two, and the line
$c_0=0$ belongs to the radical.

Let $\mathcal R$ be the common radical on $Q_a$ of the
Gaussian regularizations of this form. Its smooth part is
the radical of the original form on smooth vectors. For
$F(z)=\int_\R f(t)e^{tz}\,dt$ write $U(f)=\int_\R f(t)U_t\,dt$.
Theorem~\ref{v:simplicity} gives
\begin{equation}\label{v:introdefect}
 \operatorname{Tr}\bigl(U(f)|_{\mathcal R}\bigr)
   =\sum_{\lambda\ {\rm distinct}} (m_\lambda-1)F(\lambda).
\end{equation}
The difference between the two traces counts each
distinct zero once. More generally the $j$th layer counts
one copy of every zero of order at least $j$. Their traces
add absolutely to the middle trace
(Proposition~\ref{v:layers}). For any $k\ge1$ a single
resolvent trace on a higher annihilator tests whether all
orders are at most $k$ (Theorem~\ref{e2:higher}).

\smallhead{One prime sum and two growth conditions}
The two terms in
\[
  \Lambda_2(n)=\Lambda(n)\log n+
                \sum_{uv=n}\Lambda(u)\Lambda(v)
\]
come from weighting a return by time and composing two
returns. Completing their sum with the real factor gives a
locally square integrable function $R$ on positive time.
Its definition in Section~\ref{v:primeproducts} uses only
arithmetic and real-place data. It satisfies
\[
 \int_0^\infty e^{-zt}R(t)\,dt
     =\frac{X''(z)}{(1/2+z)X(z)}\qquad(\Re z>1/2).
\]
Set $E(T)=\int_0^T|R(t)|^2\,dt$.

\smallhead{Theorem~\ref{e2:cubic} (Quadratic prime sums)}
The Riemann hypothesis is equivalent to $E(T)=O(T^3)$.
Under this condition
\[
 \lim_{T\to\infty}\frac{3E(T)}{T^3}
       =\sum_{\rho\ {\rm distinct}}
               \frac{m_\rho^2(m_\rho-1)^2}{|\rho|^2}.
\]
Thus $E(T)=o(T^3)$ is equivalent to the Riemann hypothesis
together with simplicity of all nontrivial zeros.

A zero of order $m$ contributes $m(m-1)$ to the double
coefficient of $X''/X$. At a simple zero even the residue
could vanish. The converse therefore requires a
non-cancellation argument. We sum the real parts of the
putative cancellation identities over a half-strip and
pair each point with its reflection in the imaginary axis.
A density estimate controls the error at the ends. This also
gives the exact growth exponent of the mean square on
short intervals (Theorem~\ref{e2:localenergy}).
The criteria separate the arithmetic estimates needed for
location and for simplicity.

\smallhead{The arithmetic sums and their hypotheses}
Section~\ref{lgr:sec} studies the error in summing the
normalized Jordan totients $\prod_{p\mid n}(1-p^{-\delta})$.
The displacement $\delta$ tends to zero as the range grows.
In the Laguerre expansion of this error a zero of order $m$
attaining the supremum of the real parts contributes to exactly the first $m$
coefficients. Theorems~\ref{lgr:profile} and \ref{lgr:extreme}
identify this line and recover the growth exponent of the
flow from the sums. These results, the global trace formula
and its inversion are independent of any hypothesis on zero
locations.

Under the critical-line statement \eqref{lgr:line} of
SHTUKA~III \cite[Theorem~1.1]{WP}, the rightmost line
contains the whole divisor. The covariance then converges
in trace norm and gives all the layer traces
(Corollary~\ref{v:totienttrace}). Two displacements recover
the radical by the integral \eqref{lgr:beta}. Conversely,
even square integrability for a sequence of positive
displacements tending to zero forces \eqref{lgr:line}
(Proposition~\ref{lgr:critical}). Comparing the two averages
at equal displacements gives a single scalar test for the
vanishing of the radical under the critical-line condition
(Corollary~\ref{e2:excess}).

\smallhead{Duality and growth}
The cup realizes the covariance sought by Deninger
\cite[Conjecture~2]{DenHP},
\[
           \omega(\Phi^1_t x,\Phi^1_t y)=e^t\omega(x,y).
\]
The residual matrices of SHTUKA~II \cite[Corollary~49.7]{AD} give the
negative index of the Weil form on an increasing family of
windows (Corollary~\ref{vtr:inertia}). On the same space the
radical trace \eqref{v:introdefect} measures the dimensions
lost on passing from jets to values. There is a direct
estimate for the full Weil form on short intervals. Without
imposing either pole condition we obtain
$\mathcal W(f)\ge \|f\|_2^2/2000$ on every interval of
length $\log 2$ and $\mathcal W(f)\ge\|f\|_2^2/10000$ up
to length $0.69345$ (Theorem~\ref{e2:window}).

The choice of space matters for polarization. On $Q_a$ the
essential spectrum of $U_t$ for $t\ne0$ is the closed annulus
with radii $e^{-a|t|}$ and $e^{a|t|}$
(Theorem~\ref{vco:annulus}). On smooth vectors a compatible
polarization exists precisely when all centered zeros are
imaginary and simple and $1/|\zeta'|$ at the zeros is bounded
polynomially in height (Theorem~\ref{v:smoothpolar}).
The finite rank multipliers of the successive quotients give
a second Hilbert space. Its primitive idempotents separate
the copies of a multiple zero. The passage to this space
preserves the averaged traces. In the resulting diagonal
model unitarity is exactly the critical-line condition
(Theorem~\ref{v:graded}).

Let $G$ generate the graded flow. The limiting defect of
SHTUKA~III is $\|\Re(G^{-1})\|_{\rm HS}^2$
(Proposition~\ref{e2:defect}). If $K$ is the positive
limit of the singular values of the inverse Laplacians,
then for any one $w>0$ the identity
\[
                 \det(1+w^2K)=X(w)/X(0)
\]
is equivalent to vanishing of this defect. On the original
strip the operator $-D^{-2}$ has the corresponding determinant
on each parity, yet its trace norm is strictly greater than
$2\operatorname{Tr}K$ for every $a>1/2$
(Theorem~\ref{e2:dettest}).

Write $\beta=\sup_{X(\lambda)=0}\Re\lambda$.
For $c>a$ Theorem~\ref{vtr:reggrowth} gives in operator norm
\[
  \lim_{t\to+\infty}\frac1t\log\|U_t(c-D)^{-M}\|
               =\max\{\beta,a-2M\}\qquad(M\ge0).
\]
At $a=2$ one resolvent suffices to recover $\beta$.
For $M>0$ and $|t|=o(\log n)$ the singular values satisfy
\[
 s_n\bigl(U_t(c-D)^{-M}\bigr)\sim
 \left(\frac{\cosh(at/M)}{\pi}\frac{\log n}{n}\right)^M
                  \qquad(n\to\infty)
\]
by Theorem~\ref{vtr:weyl}. The two boundary lines contribute
the two exponentials in the hyperbolic cosine. The uniform
law \eqref{vtr:uniformweyl} also allows $t$ to depend arbitrarily
on $n$. After normalization, the leading term contains the
factor $(1-2|t|/\log n)_+$. It measures the overlap of two
frequency intervals on either boundary. The error in this
normalized formula is additive, including at the transition.
The threshold for uniform boundedness of the regularized
group is given by the growth of reciprocal derivatives at
the zeros when these are simple and on the critical line
(Theorem~\ref{e2:threshold}).

\smallhead{Reading the paper}
Sections~\ref{vleg:sec}--\ref{vleg:circles} construct the
marked divisors. Sections~\ref{vtr:section}--\ref{varch:subtraction}
compute the local traces. For a direct route to the global
formula one can begin with the effective divisors in
Section~\ref{v:theta} and follow the boundary calculation in
Section~\ref{vco:strip}. Section~\ref{v:semi} compares the
cutoffs. Sections~\ref{v:zeros}--\ref{v:grade} describe the
spectral action and its filtration. The last two sections
recover the arithmetic returns and express traces of the
layers in terms of arithmetic sums.

Appendix~\ref{vdr:sec} returns to the integral geometry of
SHTUKA~IV. On a cover by compatible roots it locates the
missing differential module on the arrows of the cover and
recovers the variable-target extension on finite Frobenius
relations. The extra condition on a triple in characteristic
two is essential even in affine space.

Appendix~\ref{ram:ap} relates the two Fourier projections
to the prolate equation by the analytic methods of Ramis
and his collaborators \cite{ram:frrt,ram:rrtf,ram:rrt}.
It recovers the concentration factors in both parities
from the classical and negative levels at one radius.
It also computes the two phase offsets and the least mean
square discrepancy with the zeta ordinates.
Appendix~\ref{den:begin} illustrates the use of the trace
of a square in counting simple points.

\smallhead{Conventions}
All complex Hilbert products are linear in the first
argument. The Fourier transform of a test at a spectral
parameter is $F(z)=\int f(t)e^{zt}\,dt$. The operators on
a prime circle and the logarithmic radius act by pullback
under $x\mapsto x+t$. In \eqref{v:mainQ} we translate the
kernel itself. Reflection interchanges the two conventions.
Notation for the integral rings is local to the geometric
sections. In the analytic sections a strip width is denoted
by $a$ and its inner function by $B$. We distinguish this
width from a shift in a local gamma factor.

\vgroup{Integral geometry}

\secmark{Making the marked ideals Cartier}{Cartier ideals}\label{vleg:sec}

The choice of a lattice in the completed conormal line in
SHTUKA~IV \cite[Theorem~11.1]{IV} produces a Cartier ideal,
with a square-zero error on its divisor. The action of the
cyclotomic Galois group does not preserve such a choice.
Here we keep the kernel of evaluation itself and change the
ambient scheme. Its blow-up is affine, even though the kernel
is infinitely generated. We give the algebraic details from
the finite cyclotomic stages to make the construction independent
of a classification of the available lines.

\subsection{Finite interpolation}

Let $\Gamma=\Q_{>0}^{\times}$, $P=\Z[\Q]$ with basis $T^a$,
$B=\Z[\mu_\infty]$ and $G=\widehat\Z^\times$ acting on $B$.
For $s\in\Gamma$ put
\[
  \theta_s(T^a)=\exp(2\pi i sa),\qquad I_s=\ker(\theta_s:P\to B).
\]
The evaluation label and the pullback label in SHTUKA~I
are related by
\[
  Y(s)=\Sp(P/I_s)=Y^{\rm I}_{1/s},
  \qquad I_s=\psi_{1/s} I_1,\qquad \psi_u(T^a)=T^{ua}.
\]
Thus in \cite[Theorem~19.1]{AG} the projection to the
central branch for the pullback by $p^j$, $j>0$, evaluates
at the larger of the two labels $1,p^{-j}$.
For a finite nonempty $F\subset\Gamma$ write
\[
 D_F=\im\left(P\longrightarrow B^F\right),\qquad
 D=\varprojlim_F D_F,\qquad J_s=\ker(\theta_s:D\to B).
\]
Use hats for completion over the nonzero integer ideals,
so $\widehat B=\prod_p\widehat B_p$ with
$\widehat B_p=\lim_n B/p^nB$. Put
\[
 A=\varprojlim_F\widehat D_F,\qquad x_s=\widehat\theta_s(x)
       \in\widehat B\quad(x\in A).
\]
The action of $G$ on the entries preserves $D_F$. Indeed for
a given polynomial and a finite list of evaluations an integral
power of $T$ induces the prescribed action on all the roots
of unity involved. The rescalings $(\psi_u x)_s=x_{us}$ commute
with $G$ on $D$ and $A$.

For $s\ne t$ we use the formula
\begin{equation}\label{vleg:pairvals}
 \mathfrak a(s,t)=\theta_s(I_t)=
 \begin{cases}
  pB & s/t=p^j,\quad j>0,\\
  \Phi_p(\zeta_{p^{j+1}})B & t/s=p^j,\quad j>0,\\
  B&\text{otherwise},
 \end{cases}
 \qquad \zeta_N=\exp(2\pi i/N).
\end{equation}
Here $\Phi_m$ is the cyclotomic polynomial. To see the first
formula, apply $\theta_s$ to
$d_{t,p}=\Phi_p(T^{1/(pt)})\in I_t$ and use
$\theta_s\equiv\theta_t^{p^j}\bmod p$ on $P$.
In the reverse case $b\in B$ belongs to $\theta_s(I_t)$
precisely when $b^{p^j}\in pB$. Indeed the value at $t$
of a lift at $s$ can be corrected by any element of $pB$.
The $p^j$th power of the displayed generator generates $pB$,
by the factorization of $\Phi_{p^k}(1)$ and the fact that
all primitive $1-\zeta_{p^k}^a$ differ by units. Now use
integral closedness of $B$, a directed union of cyclotomic
integer rings. If $s/t=u/v$ in lowest terms with both
$u,v>1$, the relation $T^{1/t}=1$ on branch $t$ forces
$\zeta_v^u=1$ on the intersection. The geometric sum forces
$v=0$ there, and similarly $u=0$. If only one of $u,v$
is larger than one with two distinct prime factors, use
$d_{t,p}$ or $d_{s,p}$ at these two primes.

At a stage $\Z[T^{1/N},T^{-1/N}]$ with $N$ divisible by the
numerators of all labels in $F$, the kernels are generated
by the distinct prime elements $\Phi_{N/s}(T^{1/N})$.
Thus intersections of these ideals equal products, also
after passing to $P$. The allowed values at a new label $s$
of extensions from $F$ form one coset modulo
\[
                \mathfrak f=\prod_{t\in F}\mathfrak a(s,t).
\]
Equivalently $D_{F\cup\{s\}}=D_F\times_{B/\mathfrak f}B$,
both arrows being onto. The zero quotient is allowed.
The same square holds after completion, with $B/\mathfrak f$
unchanged. In fact $D_F$ contains $mB^F$ for some positive
integer $m$, by applying the product formula separately at each
label. The two integer topologies on $D_F$ are equivalent by
this bound, and completion realizes $\widehat D_F$ as the
inverse image of $D_F/mB^F$ in $\widehat B^F$.
The same argument with $m$ enlarged to kill $B/\mathfrak f$
proves the completed square.

These descriptions give
\begin{equation}\label{vleg:ghost}
  D=\{x\in A:x_s\in B\ \text{for all }s\},\qquad
  A/D\xrightarrow{\ \sim\ }\prod_{s\in\Gamma}(\widehat B/B).
\end{equation}
The second map is additive and $D$-linear via the evaluations.
For surjectivity enumerate the labels. At each step an
arbitrary representative of the prescribed class can be
corrected by an element of $B$ to have the required residue
modulo $\mathfrak f$. Each $\widehat B/B$ is uniquely
divisible since $B/mB=\widehat B/m\widehat B$ and both
rings are torsion-free. It is a vector space over
$B\otimes\Q=\Q(\mu_\infty)$, since every nonzero cyclotomic
integer divides a nonzero integer. In particular
$D/mD=A/mA$ and $A=\widehat D$.
For the last equality one may also reduce $D=\lim_F D_F$
modulo $m$ first. Along a countable exhaustion the transition
maps are surjective and division by $m$ is unique, so reduction
commutes with this limit by successive correction of lifts.

\subsection{Local factors and their equations}

Writing $\Gamma_p=\{c\in\Gamma:v_p(c)=0\}$, one has
\begin{equation}\label{vleg:charts}
                 A=\prod_p\prod_{c\in\Gamma_p} A_{p,c}.
\end{equation}
Here $A_{p,c}$ is the inverse limit of the $p$-completions
on finite subsets of $cp^\Z$. At each finite stage the different
orbits separate over $\Z_{(p)}$ by \eqref{vleg:pairvals} and
the Chinese remainder theorem. Passage to the limit gives
\eqref{vleg:charts}. Rescaling by $c$ identifies $A_{p,c}$
with $A_{p,1}$, the period chart of
\cite[(4.1)--(4.2), Proposition~4.2]{IV}.
In these coordinates $\psi_p$ acts by the shift $\phi$
of the $p$-tower, and for $s=cp^i$ the evaluation at $s$
in the $p$-component is $\widehat\theta_1\phi^i$ on the
identified chart.

\begin{lemma}\label{vleg:regular}
For $s=cp^i$ the kernel of evaluation
$A_{p,c}\to\widehat B_p$ at $s$ is generated by the regular
element $d_{s,p}$. The quotient is $\widehat B_p$. Under
rescaling the equation is $\phi^{-i}(d_{1,p})$.
\end{lemma}
\begin{proof}
Surjectivity follows from the completed squares. A tuple
supported only at $s$ vanishes since its value is divisible
by $p^k$ for every $k$, using $s/p,\ldots,s/p^k$.
The values of $d_{s,p}$ off $s$ on this orbit divide
nonzero integers, hence are regular in $\widehat B_p$.
This proves regularity.

On any finite subset of this orbit containing $s$, the
kernel is generated by $d_{s,p}$ after $p$-completion.
Indeed before completion the kernel is the image of $I_s$.
For a sufficiently divisible $N$ put $X=T^{1/N}$ and
$N/s=p^a m$ with $a\ge1$ and $p\nmid m$. Then
\[
 d_{s,p}=\Phi_{p^a}(X^m)=\prod_{l\mid m}\Phi_{p^a l}(X).
\]
Only the factor for $l=m$ vanishes at the reduced points
of these branches in characteristic $p$, since $X$ there
has order $m$. The other factors are units in the completed
finite ring. To check this, the product of the completed
branches is integral over that ring, being generated by
the coordinate idempotents and the ring itself by surjectivity
on individual branches. Every maximal ideal therefore lifts
to a branch, where the unit assertion follows by reduction
modulo $p$. This proves divisibility for images of $I_s$.
The completed kernel is their closure, since projection to
the $s$th coordinate is onto and has the quotient $p$-adic
topology. Here is the closedness needed to pass from this divisibility
to the completed kernel. For a finite list $F$ containing $s$
write $A_F$ for the completed order in $\widehat B_p^F$.
It is closed and contains $p^e\widehat B_p^F$ for some $e$.
For $t\ne s$ let $\alpha_t$ be the value of $d_{s,p}$ at $t$.
Choose $b_t$ with $p^{b_t}\in\alpha_t\widehat B_p$.
Then $\alpha_t\widehat B_p$ is open and closed, and
\[
  \alpha_t z\in p^{b_t+m}\widehat B_p
             \quad\Longrightarrow\quad z\in p^m\widehat B_p
\]
by cancellation. In particular division on this ideal is
continuous. A tuple $y\in A_F$ belongs to $d_{s,p}A_F$
exactly when $y_s=0$, the other entries are in these ideals
and $(y_t/\alpha_t)_{t\ne s}\in A_{F\setminus\{s\}}$.
Indeed a tuple on the shorter list extends to the full list
by the completed square. All three conditions are closed.

For compatible dividends the quotient entries off $s$ are
thus uniquely determined. The possible entries at $s$ form
nested cosets along an exhaustion, with moduli
$\prod_{t\ne s}\mathfrak a(s,t)\widehat B_p$ on each list.
Each ideal contains a power of $p$. Once the list includes
$s/p,\ldots,s/p^m$, it is contained in $p^m\widehat B_p$
by \eqref{vleg:pairvals}. Choosing one entry from each coset
therefore gives a Cauchy sequence. Its limit lies in every
coset by closedness and is unique by separatedness.
This argument uses completeness even when the residue
rings are infinite.
\end{proof}

For the label $s$ and a family $\mathbf n=(n_p)_p$ of
positive integers define $\Delta_{s,\mathbf n}\in A$ by
using $d_{s,p}^{n_p}$ in the factor containing $s$ at each
$p$, and $1$ in the other factors. This element is regular.
Its ideal is $G$-stable by Lemma~\ref{vleg:regular}. Its
evaluation at $s$ vanishes. At each $t\ne s$ its value is
a unit of $\widehat B$ times a nonzero element of $B$, by
\eqref{vleg:pairvals}, since at most one prime contributes.
For $\mathbf n=\mathbf 1$ the ideal is the full kernel
of $A\to\widehat B$ at $s$.

\subsection{A two-generator construction}

For any set $S\subseteq\Gamma$ put
\[
 R_S=\{x\in A:x_t\in B\text{ for }t\notin S\}.
\]
Thus $R_\varnothing=D$. For units $u_t\in\widehat B^\times$
at $t\notin S$ put
\[
 M_S(u)=\{z\in A:z_t\in u_tB\text{ for }t\notin S\}.
\]
The following observation supplies all the lines needed below.

\begin{lemma}\label{vleg:line}
$M_S(u)$ is an invertible $R_S$-module with inverse $M_S(u^{-1})$
under multiplication. For a larger set the line extends to
the corresponding line with the omitted conditions removed.
Its scalar extension to $A$ is $A$ by multiplication.
\end{lemma}
\begin{proof}
We construct a matrix $g\in\operatorname{SL}_2(A)$ whose
evaluation at $t\notin S$ belongs to
$\diag(u_t,u_t^{-1})\operatorname{SL}_2(B)$.
Proceed through the labels using the completed finite squares.
With $g$ chosen on earlier labels, its required residue at
$t$ is a determinant-one matrix over $B/\mathfrak f$.
Multiply on the left by the inverse diagonal matrix modulo
$\mathfrak f$, taking $u_t=1$ on $S$. The result lifts to
$\operatorname{SL}_2(B)$. Indeed it descends together with
its determinant relation to a quotient of a finite cyclotomic
integer ring by a nonzero principal ideal. This quotient is
a finite product of local rings, over which elimination
expresses determinant-one matrices as products of elementary
matrices. Lift the elementary entries. Multiplication back
by the diagonal gives the new evaluation. The completed
square patches entries and preserves the determinant.

The first row of $g$ consists of elements $x_i\in M_S(u)$
and the first column of $g^{-1}$ of elements $y_i\in M_S(u^{-1})$.
Thus $\sum_i x_i y_i=1$ and the two modules multiply into
$R_S$. This identity gives the dual basis and proves the
claims after removing conditions as well, since then every
$z$ in the enlarged line still has $y_i z$ in the enlarged ring.
\end{proof}

\subsection{The universal change of the ambient scheme}

Write $R_s=R_{\{s\}}$. The ring on which we shall keep all
the marked divisors is
\begin{equation}\label{vleg:R}
 R=\bigcup_{S\subset\Gamma\ {\rm finite}}R_S
   =\{x\in A:x_t\in B\text{ for all but finitely many }t\}.
\end{equation}
In particular the union is taken before forming a spectrum.

\begin{theorem}\label{vleg:blowup}
The blow-up of $\Sp D$ along $J_s$ is $\Sp R_s$. One has
\[
 R_s=\operatorname{End}_D(J_s),\qquad
 J_sR_s=J_s,\qquad R_s/J_s=\widehat B,\qquad
 R_s/D=\widehat B/B.
\]
The conductor of $D$ in $R_s$ is $J_s$. For finite $S$ the
fibre product of the blow-ups at the distinct labels in $S$
over $\Sp D$ is $\Sp R_S$, also as a derived fibre product.
The map $\Sp R\to\Sp D$ is universal among maps
$T\to\Sp D$ for which every image ideal $J_s\OO_T$ defines
an effective Cartier divisor. It is equivariant for $G$ and
$\Gamma$ and induces an isomorphism modulo every positive
integer. It is not flat.
\end{theorem}
\begin{proof}
Fix $s$ and write $\Delta=\Delta_{s,\mathbf 1}$. Express
$\Delta_t=\delta_t u_t^{-1}$ for $t\ne s$ with $\delta_t$
a nonzero element of $B$ and $u_t$ a unit in $\widehat B$.
Take $u_s=1$. The inverse image of $B$ under multiplication
by $\delta_t$ in $\widehat B$ is $B$ by unique divisibility
of $\widehat B/B$. Thus
\[
 J_s=R_s\cap\Delta A=\Delta M_{\{s\}}(u),\qquad
 L=\Delta M_\varnothing(u)\subset D,\qquad J_s=L R_s.
\]
The first equality uses the vanishing at $s$. Both displayed
ideals in their respective rings are Cartier, and multiplication
identifies $L\otimes_D R_s$ with $J_s$ by Lemma~\ref{vleg:line}.
Evaluation at $s$ maps $R_s$ onto $\widehat B$ by
\eqref{vleg:ghost} followed by correction in $D$. This
proves the quotient statements. The annihilator in $D$
of $\widehat B/B$ with this action is $J_s$, proving the
conductor formula. In particular $J_s^2=LJ_s$.

Locally on $\Sp D$ choose a generator $f$ for $L$.
It is regular also over $R_s$ since multiplication by $L$
there gives a Cartier inclusion. In the Rees algebra of
$J_s$ the square of the positive-degree ideal lies in the
ideal of $f$ in degree one, by $J_s^2=fJ_s$. Thus the single
affine chart of that degree-one element covers the blow-up
on this open. Its ring is $D[J_s/f]=R_s$ in the localized
notation, since $J_s=f R_s$. These identifications agree on
overlaps. Equivalently, if $J_s$ generates a Cartier ideal
on a test scheme, the identity $J_s^2=LJ_s$ implies by
cancellation that $L$ generates the same ideal. Division by
the image of $f$ then defines the unique lift to the chart.

Every $D$-endomorphism $h$ of $R_s$ is multiplication by
$h(1)$. For $z\in R_s$, multiplication of $h(z)-zh(1)$
by $J_s$ gives zero by the conductor formula, and $J_s$
is faithful over $R_s$. Tensoring by the line $L$ gives
the stated endomorphism formula.

By \eqref{vleg:ghost}, $R_S/D$ is the sum of the modules
$Q_s=\widehat B/B$ supported via $\theta_s$ for $s\in S$
when $S$ is finite. For $s\ne t$ one has
$Q_s\otimes_D^{\mathbf L}Q_t=0$ because the sum of their
annihilators contains a nonzero integer by
\eqref{vleg:pairvals}, and this integer acts invertibly.
Consequently adjoining a new factor $R_t$ by derived tensor
to $R_S$ adds just $Q_t$ in degree zero. Explicitly tensor
$D\to R_t\to Q_t$ with $R_S$ and use
$Q_t\simeq R_S\otimes_D^{\mathbf L}Q_t$.
Multiplication identifies the resulting extension with
$R_{S\cup\{t\}}$ by the identity on the submodule and quotient.
This proves the assertion about fibre products. For $s\in S$
one has $J_s R_S=LR_S=\Delta M_S(u)$ by
Lemma~\ref{vleg:line}, so the ideal remains Cartier, even
after passing to $R$. Indeed the same dual basis works
throughout and $\Delta$ is regular in $A$. The universal
property now follows by taking the inverse limit of the
finite fibre products, since the individual lifts are unique. The actions preserve the
construction and permute the marked labels by rescaling.
The quotient $R/D=\bigoplus_s Q_s$ gives the assertion
modulo integers. Each $\psi_p$ is still a Frobenius lift
on $R$. Indeed on the polynomial ring this is immediate,
and on $D$ it follows by lifting a finite list together with
its $p$-translate and dividing $\psi_p x-x^p$ by $p$.
The resulting quotients are compatible by torsion-freeness.
Now use $D/pD=R/pR$.

The space $Q_s$ is nonzero since $B$ is countable and
$\widehat B$ contains $\widehat\Z$. Thus $J_s/L=L\otimes_D Q_s$
is a nonzero vector space over $\Q(\mu_\infty)$. As a
$B$-module it remains nonzero upon localization at any
prime above $2$ and is divisible by $2$. Nakayama's
lemma excludes finite generation of $J_s/L$ and hence
of $J_s$.

Finally $J_s/L$ remains nonzero upon tensoring with $R$.
In fact evaluation at $s$
gives a surjection $R\to\widehat B$, and
$Q_s\otimes_B\widehat B\ne0$ by extension of the nonzero
vector space $Q_s$ over $\Q(\mu_\infty)$ to the nonzero
algebra $\widehat B\otimes\Q$. Yet $J_sR=LR$, contrary
to flatness. This argument also applies to $R_s$.
\end{proof}

The map $D/L\to R_s/J_s$ is the composite
$D/L\to B\hookrightarrow\widehat B$. Its kernel $J_s/L$
has square zero by $J_s^2=LJ_s$. The change of scheme
therefore removes precisely this kernel and replaces the
branch $B$ by $\widehat B$. In particular the map on
conormal modules is now the one for an actual equivariant
Cartier divisor. On the old base, faithfulness of equivariant
evaluation obstructs precisely such an inclusion
\cite[Theorems~5.6 and 5.7]{IV}.

\begin{corollary}\label{vleg:domain}
The ring $R$ is a domain with the same fraction field as $D$.
\end{corollary}
\begin{proof}
We extend the argument of \cite[Theorem~6.1]{IV}.
A nonzero element of $A$ cannot be supported on a finite
set of labels. On each $p$-tower, vanishing on all sufficiently
negative exponents forces vanishing at every label $s$, since
$k$ zeros among $s/p^i$, $i>0$, force divisibility at $s$
by $p^k$ in $\widehat B_p$ by finite interpolation.
Thus for nonzero $x,y\in R$ we can choose $s,t$ with
$x_s,y_t$ nonzero in $B$. If $s\ne t$, fix a prime $p$
with $v_p(s/t)\ne0$.
Only finitely many $x_{s/p^i}$ can vanish, since $x_s$
has nonzero image in $\widehat B_p$, and the same holds
for $y_{t/p^i}$. Lower the two $p$-valuations to the same
sufficiently negative value, keeping both coordinates
nonzero in $B$. Doing this for the finitely many primes
of $s/t$ yields a common label with nonzero product.

For finite $F$ the inclusion
$(\prod_{s\in F}J_s)R_F\subset D$ follows by evaluation.
This product contains a nonzero element by the domain
assertion and the equations $d_{s,p}\in J_s$.
Thus every element of $R$ has a denominator in $D$.
\end{proof}

\subsection{Base change on closed subschemes}

The map to the product of the charts is exact on a class of
modules that includes all the jets used below. The criterion
uses common zeros at the rational labels. For a finitely
generated ideal $H=(x_1,\ldots,x_m)$ of $R$ put
\[
 Z(H)=\{t\in\Gamma:x_{1,t}=\cdots=x_{m,t}=0\}.
\]
This is independent of the chosen generators by evaluation
in $\widehat B$. Write $Q=\widehat B/B$ and use $Q^{(Z)}$
for the finitely supported families in $Q^Z$.

\begin{proposition}\label{vleg:basechange}
For $Z=Z(H)$ one has an additive isomorphism
\[
 \operatorname{coker}(R/H\longrightarrow A/HA)
              \simeq Q^Z/Q^{(Z)} .
\]
The map is an isomorphism exactly when $Z$ is finite.
In that case for every $R$-module $M$ killed by some
positive power of $H$ one has
\[
           M\xrightarrow{\sim} A\otimes_R^{\mathbf L}M .
\]
When $H=rR$ with $r$ regular in $A$, the kernel of
$R/H\to A/HA$ is also isomorphic to $Q^Z/Q^{(Z)}$.
\end{proposition}
\begin{proof}
By \eqref{vleg:ghost} and \eqref{vleg:R} one has
$T=A/R=Q^\Gamma/Q^{(\Gamma)}$. An element of $R$ acts
coordinatewise through $B$ away from a finite set, which
suffices to determine its action on $T$. Thus any family
of scalars in $\Q(\mu_\infty)$ acts diagonally by an
$R$-linear endomorphism of $T$, since $Q$ is a vector
space over that field.

Ignore the finitely many labels at which some $x_{i,t}$
lies outside $B$. At each remaining $t\notin Z$ choose
one $i$ with $x_{i,t}\ne0$ and set $b_{i,t}=1/x_{i,t}$.
Set all the other entries of the $b_i$ to zero.
Then $\sum_i x_i b_i$ acts on $T$ as projection onto
the labels outside $Z$. Since all $x_i$ vanish
on $Z$, the cokernel $T/HT$ is as stated. It is nonzero
for infinite $Z$ since $Q\ne0$.

For finite $Z$ the sum acts as the identity. If $HM=0$,
on $T\otimes_R^{\mathbf L}M$ each summand acts by zero
because multiplication by $x_i$ can be applied on the
$M$ factor. Thus this derived tensor product vanishes.
The exact sequence $0\to R\to A\to T\to0$ gives the
asserted comparison, in particular for $M=R/H$.
For $H^n M=0$ use the same argument with the $x_i^n$.
Finally multiplication by $r$ on the exact sequence
identifies the kernel in the principal case with $T[r]$,
which consists precisely of the classes supported on $Z$.
\end{proof}

For a finite set $F$, over $R_F$ the analogous sufficient
condition is that there be no common zero outside $F$.
Indeed $A/R_F=\prod_{t\notin F} Q$ and the same reciprocal
construction works on every factor. Here no labels are
discarded from the product.

\secmark{Adelic jets and integral modifications}{Adelic jets}\label{vleg:mod}

We show that actual finite projectives over the new ring realize
modifications prescribed on all the period charts. The order
of a pole at one prime puts no bound on its order at another.
The set of rational labels at which poles are allowed will
be finite.

\subsection{The jet calculation}

Let $S$ be a nonempty finite subset of $\Gamma$. For each
$s\in S$ prescribe integers $n_{s,p}\ge1$ at every prime.
Write
\[
  \Delta=\prod_{s\in S}\Delta_{s,\mathbf n_s},\qquad
  K_{s,\mathbf n_s}=R\cap\Delta_{s,\mathbf n_s} A,\qquad
  K=R\cap\Delta A.
\]
Use $K_s$ when the exponents are all one. For a finite
set $F$ containing $S$ the analogous ideals over $R_F$
are defined by contraction. A leg means the Cartier
divisor $C_s=V(K_s)\subset\Sp R$. For comparison, in the
single-leg completion of \cite[(21.2), Theorem~21.2]{AG}
the residues at all primes come from one element of $B$.
Here the blow-up allows the entire $\widehat B$ as residue
ring on each marked leg.

\begin{theorem}\label{vleg:jets}
These ideals are $G$-stable Cartier ideals and
\begin{align}
  K_s&=J_s R,\qquad K=\prod_{s\in S}K_{s,\mathbf n_s},
       \qquad K A=\Delta A,\label{vleg:extend}\\
  R/K&\xrightarrow{\ \sim\ } A/\Delta A
     =\prod_p\prod_{c\in\Gamma_p}
       A_{p,c}\Big/
      \left(\prod_{s\in S\cap cp^\Z}d_{s,p}^{n_{s,p}}\right).
                                                \label{vleg:jetsiso}
\end{align}
The same statements hold with $R$ replaced by $R_F$,
and extension of the ideals from $R_F$ to $R$ gives the
ones above. In particular $C_s=\Sp\widehat B$ via
evaluation, and $K_{s,\mathbf n_s}K_{s,\mathbf m_s}=
K_{s,\mathbf n_s+\mathbf m_s}$. With the powers of the
$K_s$ and all their finite products as neighbourhoods of
zero the separated completion of $R$ is $A$.
\end{theorem}
\begin{proof}
For $t\notin F$ write $\Delta_t=\delta_t u_t^{-1}$ as
in the proof of Theorem~\ref{vleg:blowup}. Then
$R_F\cap\Delta A=\Delta M_F(u)$.
Lemma~\ref{vleg:line} proves the assertion on invertibility
and extension. It also gives
$M_F(u)M_F(v)=M_F(uv)$ by inserting a dual-basis
identity for $M_F(u)$. These facts give the product
formulas on $R_F$. Passing to the filtered union over
$F$ proves them on $R$, including $K_s=J_sR$ by the
single-label calculation. Stability under $G$ follows
from the chart description.

At $t\notin S$ the value $\Delta_t$ is regular, since
it is a unit times a nonzero cyclotomic integer. Thus the
common zero labels of $K$ are precisely $S$, by $KA=\Delta A$.
Proposition~\ref{vleg:basechange} and its variant for $R_F$
give \eqref{vleg:jetsiso} over both rings, also for derived
base change of modules over these quotients. When $S=\{s\}$
and all exponents are one, apply Lemma~\ref{vleg:regular}
on each factor.

For the last assertion pass to the inverse limit of
\eqref{vleg:jetsiso}, first using exponents all equal to
one at the labels of each finite set. On an individual
factor $A_{p,c}$, the product of the equations at distinct
members of a finite subset of $cp^\Z$ generates the kernel
of restriction to that subset. Indeed divisibility by one
equation follows from Lemma~\ref{vleg:regular}, and the
quotient still vanishes at all other prescribed entries
because the value of the equation there is regular.
The restriction map is onto by the finite squares. Thus
the limit with simple exponents is $A$ by its definition.
For arbitrary powers, the limit still projects to this
one and $A$ gives a section. To see injectivity, fix
$p,c$ and use the following elementary closedness argument.
For any finite product $h$ of equations on this factor,
including repetitions, $h A_{p,c}$ is closed in the topology
of $p$-adically convergent evaluations. For one equation
the image is the kernel of evaluation. Division on this
image is continuous. Away from its zero label $s$ this
follows by division by a fixed nonzero cyclotomic integer.
At $s$ set $F_m=\{s/p,\ldots,s/p^m\}$.
On $F_m\cup\{s\}$ the values of a lift at $s$ form one
coset modulo $p^m\widehat B_p$. Choose $e$ such that
$p^e\widehat B_p^{F_m}\subset A_{F_m}$. If two quotient
tuples agree modulo $p^{m+e}$ on $F_m$, their difference
there belongs to $p^m A_{F_m}$. Lift it as a multiple of
$p^m$ on the larger list. The discrepancy at $s$ is in the
kernel of restriction and hence is also divisible by $p^m$.
By the off-label estimate of Lemma~\ref{vleg:regular} finitely
many congruences on the dividend suffice for this test.
This proves continuity at the missing entry. Products follow
by composition of homeomorphisms onto closed subspaces.

Now let an element of the larger inverse limit vanish on
all simple lists. Represent its component at a fixed powered
list by $y\in A$. Given any finite set of additional labels,
choose a common refinement of that powered list and the
simple list on those labels. A representative there agrees
with $y$ modulo $\Delta A$ and vanishes on all the additional
labels. Thus $y$ lies in the closure of $\Delta A$ for the
topology of convergent evaluations. This ideal is a product
of the closed ideals $hA_{p,c}$ just treated, so $y\in\Delta A$.
No estimate on the division maps uniform in $p$ is required.
The same proof therefore includes unbounded exponents.
\end{proof}

\begin{corollary}\label{vleg:unique}
The Cartier ideal $K$ of Theorem~\ref{vleg:jets} is the unique
finitely generated ideal of $R$ with the prescribed extensions
on every $A_{p,c}$. In particular no choice of lattice remains
in the equivariant Cartier ideal. Nevertheless $A$ is not flat
over $R$.
\end{corollary}
\begin{proof}
Every proper ideal of $R$ extends to a proper ideal of $A$.
Indeed a representation of $1$ in the extended ideal would
use finitely many generators from the original ideal. They
have no common zero by evaluation in $\widehat B$. Hence
they generate the unit ideal over $R$ by
Proposition~\ref{vleg:basechange}.

If $H$ has the stated extensions and is finitely generated,
then $HA=\Delta A$ since one can choose coefficients of the
fixed finite list of generators component by component.
Thus $H\subset K$ by contraction. The ideal $HK^{-1}$ in
$R$ extends to the unit ideal of $A$ by invertibility of
$K$ and regularity of $\Delta$. The preceding argument
gives $HK^{-1}=R$, as claimed.

To test flatness list the primes $p_1<p_2<\cdots$ and put
$X=\{p_{2i-1}p_{2i}:i\ge1\}$. There exists $r\in D$ vanishing
exactly at $X$. Set the entries there to zero and enumerate
the complement. At each new label $t$ only finitely many
previously assigned labels have prime power ratio with $t$
in either direction. Indeed a pair in $X$ must include a
prime of the numerator or denominator of $t$ to do so.
Choose a nonzero entry extending this finite list by the
coset calculation above \eqref{vleg:ghost}. This preserves
membership on every finite sublist, since for each $p$
one can check the $p$-completion separately on each
$p$-orbit by \eqref{vleg:charts} and its finite-stage proof.

The element $r$ is regular in $A$. On each $p$-tower an
annihilator would be supported at most at one label, since
all nonzero entries of $r$ divide nonzero integers and
each tower meets $X$ at most once. Apply the singleton
calculation in Lemma~\ref{vleg:regular}. By
Proposition~\ref{vleg:basechange} the map $R/rR\to A/rA$
has both kernel and cokernel isomorphic to $Q^X/Q^{(X)}$.
Flatness together with preservation of proper ideals would
give faithful flatness, contradicting the nonzero kernel.
\end{proof}

\smallhead{The role of finite generation}
With $X$ as above let $I$ be the ideal of elements of $R$
vanishing on all but finitely many labels of $X$. It is
proper but generates the unit ideal on every separate
chart. Indeed, given $(p,c)$ prescribe $1$ at $c$ and zero
on $X$ except at $c$ and the finitely many labels having
prime power ratio with $c$ in either direction. On each
finite sublist this is possible by \eqref{vleg:pairvals}
and interpolation. Extend to $D$ exactly as in the
preceding proof. Its image in $A_{p,c}$ is a unit, since
the kernel of evaluation at $c$ modulo $p$ is in the
Jacobson radical as proved below in
Theorem~\ref{vleg:patch}. Thus $IK\subsetneq K$ by
invertibility of $K$, although the two ideals have the
same extensions on all $A_{p,c}$.

There is an alternative description of the orders at a
single leg. The ideals $K_{s,\mathbf n}$ with bounded
exponents lie between two powers of $K_s$. Their images
in a sufficiently high ordinary jet ring are determined
by the corresponding powers on each prime component of
\eqref{vleg:jetsiso}. Allowing unbounded exponents
generally makes the system of neighbourhoods strictly
finer. In fact no product of finitely many ordinary powers
is contained in $K_{s,\mathbf n}$ if the $n_p$ are unbounded.
To see this extend to $A$ and evaluate the divided
equations at $s$ on a prime where $n_p$ exceeds the
exponent at $s$. Every factor from a different label has
regular value there.

\subsection{Modifications on a fixed bundle}

Let $E$ be a finite projective $R$-module. Its rank $r$
is constant by Corollary~\ref{vleg:domain}. Write $U=\Sp R\setminus\bigcup_{s\in S} C_s$.
A modification of $E$ on these legs means a finite
projective $E'$ with a specified isomorphism
$E'|_U\simeq E|_U$. Isomorphisms of modifications commute
with the given identifications.

We also consider a more general framing. For each array
$\mathbf n=(n_{s,p})$ let $U_{\mathbf n}=\Sp R\setminus
V(K)$ with $K$ as in \eqref{vleg:extend}. Give $E'$ an
isomorphism with $E$ on one $U_{\mathbf n}$, identifying
two such isomorphisms if they agree on some $U_{\mathbf m}$
for $\mathbf m$ at least as large as both arrays. We call
this a germ of a framing. The opens shrink as the orders
increase by contraction of ideals. Bounded orders always
give $U$. For an unbounded array the open is strictly
smaller. Otherwise some power of $\prod_{s\in S} K_s$
would lie in $K$ by finite generation and radical
containment, contradicting the preceding calculation.
On each individual chart, however, all these opens give
the same principal open obtained by inverting
\[
                 h_{p,c}=\prod_{s\in S\cap cp^\Z}d_{s,p}.
\]
An empty product is one. Put $E_{p,c}=E\otimes_R A_{p,c}$.

\begin{theorem}\label{vleg:patch}
Restriction gives a bijection from isomorphism classes
of projectives with a germ of a framing relative to $E$
to families of finite projective lattices
\[
       N_{p,c}\subset E_{p,c}[1/h_{p,c}],\qquad
       N_{p,c}[1/h_{p,c}]=E_{p,c}[1/h_{p,c}].
\]
The usual modifications on the legs correspond precisely
to families admitting one integer $b\ge1$ such that
\[
       h_{p,c}^{b}E_{p,c}\subset N_{p,c}
             \subset h_{p,c}^{-b}E_{p,c}
                     \quad\text{for all }(p,c).
\]
An isomorphism preserving a germ, if it exists, is unique.
When $E$ carries a semilinear $G$-action, equivariant
objects in either case correspond to stable families.
These statements concern algebraic actions and respect
simultaneous rescaling of the labels and bundles.
\end{theorem}

\begin{proof}
\smallhead{Bounds}
For an invertible ideal $K$ we use fractional powers
$K^{-j}E$ inside the restriction to $\Sp R\setminus V(K)$.
Sections there are the union of $K^{-j}E$ for $j\ge0$.
This follows on a finite cover trivializing the ideal, by
writing sections over a principal open as fractions and
taking the largest of the finitely many pole orders.
Equality on overlaps follows by regularity on projectives.
The same reasoning applies to maps of bundles.
Thus a framing and its inverse realize the given projective
as a lattice between $KE$ and $K^{-1}E$ after increasing
all orders by a common factor. For a framing on $U$ one
can take a fixed power of $\prod_{s\in S}K_s$.

For a framed bundle $E'$, passing to $A$ preserves the embedding despite
the failure of flatness in Corollary~\ref{vleg:unique}. The induced map
$E'\otimes_R A\to\Delta^{-1}E_A$ becomes an isomorphism
on inverting $\Delta$, by the framing. Its source is
projective over $A$ and $\Delta$ is regular, so its
kernel is zero.

Conversely, given local lattices, choose $\mathbf n$ such
that
\[
       \Delta_{p,c}E_{p,c}\subset N_{p,c}
                      \subset\Delta_{p,c}^{-1}E_{p,c},
\]
where $\Delta_{p,c}$ is the corresponding component of
$\Delta$. Finite generation gives the bounds on each chart,
and for each $p$ there are only finitely many nonempty
sets $S\cap cp^\Z$. Each $N_{p,c}$ has rank $r$.
Indeed $h_{p,c}$ is regular so the open of inversion is
schematically dense, and rank is locally constant.
Each such lattice is free. To see this directly, the kernel
of $A_{p,c}\to B/p$ at the label $c$ is in the Jacobson
radical. Its elements are topologically nilpotent on every
finite sublist, since the reduced points above $p$ there
all come from that label by the Frobenius congruence and
integrality of the product of branches. More explicitly,
on each finite list containing $c$ their entries are
nilpotent modulo $p$ and powers therefore tend to zero in
the completed order by the conductor bound. Geometric
series on the lists give the required inverses. A constant
rank projective over $B/p$ is free by descending an
idempotent and its rank conditions to a finite product
of Artinian local rings. Lifting a basis and applying
Nakayama's lemma to the cokernel and the split kernel
proves freeness on the chart.
Choose a basis of each lattice. The number of basis vectors
is the same on every chart, so taking their componentwise
products identifies $A^r$ with $\prod_{p,c}N_{p,c}$. This
step uses the uniform rank. The bounds by $\Delta$ put
the product in $\Delta^{-1}E_A$ without interchanging an
infinite product and localization.
Consequently $N=\prod_{p,c}N_{p,c}$ is finite free of
rank $r$ over $A$. With $E_A=E\otimes_R A$ it satisfies
\[
               \Delta E_A\subset N\subset\Delta^{-1}E_A .
\]
Here finite projectives over a product are identified with
the product of their components by applying the same
idempotent matrix on every factor.

\smallhead{Contraction and the dual lattice}
Set
\[
   M=\{x\in K^{-1}E:x_A\in N\},\qquad
   M'=\{y\in K^{-1}E^\vee:y_A\in N^\vee\},
\]
where $N^\vee$ is the dual lattice inside
$E_A^\vee[1/\Delta]$. The jet isomorphism implies
\begin{equation}\label{vleg:fraction}
    K^{-a}P_0/K^bP_0
        \ \simeq\
    \Delta^{-a}(P_0)_A/\Delta^b(P_0)_A
        \qquad(a,b\ge0,\ a+b>0)
\end{equation}
for every finite projective $P_0$ over $R$, by tensoring
the isomorphism for $K^{a+b}$ with $K^{-a}P_0$.
In particular $M'$ pairs integrally with $M$ by testing
in $K^{-2}R/R$. Moreover $M$ maps onto
$N/\Delta^k N$ for every $k\ge1$. Given $x\in N$,
lift its class modulo $\Delta^{k+1} E_A$ using
\eqref{vleg:fraction} with $a=1,b=k+1$. The error lies
in $\Delta^k N\subset N$, giving the assertion.
The same lifting works for $M'$.

\smallhead{A finite dual basis}
Lift a dual basis of $N,N^\vee$ modulo $\Delta^4$ to
elements $x_i\in M$, $y_i\in M'$. Then
\[
       T=1-\sum_i x_i y_i\in K^{-2}\operatorname{End}_R(E)
\]
acts on $N$ with image in $\Delta^4N$. Indeed the lifted
functionals and vectors give the identity on $N/\Delta^4N$.
The two possible losses of a power of $\Delta$ are explicit
in the inclusions
\[
   T(E_A)\subset\Delta^{-1}T(N)\subset\Delta^3N
                         \subset\Delta^2 E_A .
\]
Applying \eqref{vleg:fraction} to endomorphisms gives
$T\in K^2\operatorname{End}_R(E)$. Every element of this
module is a finite sum of tensors from
$KE\otimes_R KE^\vee$, and both factors lie in $M,M'$
respectively. Appending these tensors gives a genuine
dual-basis identity on $M$. Hence $M$ is finite projective.
The same identity on $N$ shows that
$M\otimes_R A\to N$ is onto. It is an isomorphism after
inverting $\Delta$ by the bounds, hence injective by
regularity on the projective source. The inclusions
$KE\subset M\subset K^{-1}E$ give its framing on
$U_{\mathbf n}$.

\smallhead{Uniqueness}
If two lattices between these bounds have the same image
over $A$, they are equal by \eqref{vleg:fraction} for
$a=b=1$. Indeed their images modulo $KE$ are already
modules over $R/K^2=A/\Delta^2 A$ and extension therefore
does not enlarge these images. One can take common bounds
for two different arrays by increasing them entry by
entry and restricting the framings. A map respecting the
framing is unique by schematic density. This also proves
the claim about $U$ since a uniform bound permits the
choice of a bounded array. A stable family yields the
induced action by the contraction formula and uniqueness,
including the group law. Rescaling permutes the factors
and transports the defining ideals, so commutes with the
construction.
\end{proof}

For instance the inclusion $K_{s,\mathbf n}\subset R$
defines a framed line on its open of inversion. Its
local orders can be prescribed independently. If the
orders are unbounded, the resulting germ cannot be
represented by a modification on the ordinary open
$\Sp R\setminus C_s$. In this case passing only to the
separate period charts would miss a genuine distinction
in the geometry of the global ring.

\secmark{Intersections and the prime circles}{Intersections}\label{vleg:circles}

We compute the time parameter directly from intersections
of the Cartier legs. The labels of the intersections will
be kept in forming the suspension. This specifies the
topology and avoids making a separation assertion about
the entire space $\Sp R$.

\subsection{The constants after blow-up}

\begin{proposition}\label{vleg:constant}
The elements of $R$ fixed by some open subgroup of $G$
are exactly the ordinary integers. In particular $R^G=\Z$.
\end{proposition}
\begin{proof}
We adapt the argument of \cite[Theorem~4.3]{IV} to towers
with missing entries. For such an element $x$ choose a finite
set $F$ so that $x_s\in B$ for $s\notin F$. All these entries
belong to one ring $\Z[\zeta_M]$ since a common open subgroup
fixes them. Fix $p$. Call a label $u$ admissible in this proof
if $u/p^i\notin F$ for all $i\ge0$. For every $r\ge1$
there are $z_0,\ldots,z_r\in\Z[\zeta_M]$ with
\[
  x_{u/p^{r-i}}=\sum_{h=0}^i p^h z_h^{p^{i-h}}
                      \qquad(0\le i\le r).
\]
Indeed the integral entries on this list lie in the finite
order by \eqref{vleg:ghost} and its finite-stage proof.
Lift them to one $f\in P$. To solve the triangular equations
with left sides $\psi_p^i f$ in $P$, apply $\psi_p$ to the
preceding equation and use $\psi_p a\equiv a^p\bmod p$.
Raising a congruence modulo $p$ to the power $p^k$ gives
one modulo $p^{k+1}$, so division by $p^i$ is exact.
Evaluate at $u/p^r$. The solutions lie in $B$ and by
recursion in $\Q(\zeta_M)$, hence in $\Z[\zeta_M]$.

An automorphism $\sigma$ acting only on the $p$-power
roots fixes all reductions modulo any place over $p$.
If the ramification index there in $\Q(\zeta_M)$ is $e$,
then $v(\sigma z_h-z_h)\ge1/e$ with $v(p)=1$. On integral
elements a difference of valuation $w\ge1/e$ acquires
valuation at least $\min(1+w,pw)\ge w+1/e$ on taking
$p$th powers. The last equation gives
$v(\sigma x_u-x_u)\ge(r+1)/e$ for every $r$.
Hence every admissible entry lies in $\Z[\zeta_{M'}]$,
where $M'$ is the prime-to-$p$ part of $M$.
The same is now true of all $z_h$ in these equations.
Choose $\sigma_p\in G$ acting by the $p$th power on
prime-to-$p$ roots and trivially on $p$-power roots.
On $\Z[\zeta_{M'}]$ this lifts Frobenius. Comparing the
last two equations gives
$x_u\equiv\sigma_p x_{u/p}\bmod p^r$ for every $r$,
hence equality.

In each factor $A_{p,c}$ the element
$x-\sigma_p\psi_{1/p}x$ now vanishes on a whole tail
$c p^i$ for $i$ sufficiently negative. An element vanishing
on such a tail is zero there on the entire tower. At the
next label the conductor calculation with the preceding
$k$ labels forces divisibility by $p^k$ for every $k$,
and induction applies. It follows that even the
$p$-component of an exceptional entry is recovered by the
unramified shift from an admissible one.
For $s\notin F$, injectivity of $B\to\widehat B_p$ now
shows $x_s$ is fixed by the $p$-component of $G$.
Doing this at every $p$ proves $x_s\in\Z$.
Two such entries on one $p$-tower agree by the shift.
The labels outside $F$ are connected by steps of prime
power ratio. Indeed take any finite path between two
of them, multiply all its labels by a prime avoiding
the finitely many forbidden ratios, and join the two
ends to the original labels. Thus all these integers
are equal. The same shift recovers this integer at the
exceptional labels component by component.
\end{proof}

\subsection{Primitive length}

\begin{proposition}\label{vleg:length}
Let $s\ne t$. For positive integers $a,b$ the intersection of
$aC_s$ and $bC_t$ is underived. It is empty unless one
index divided by the other is a positive integral power
of a prime. When $s/t=p^j$, $j>0$, the simple intersection
has ring $B/pB$ via evaluation at $s$. The ring of the
intersection with multiplicities has a filtration with
$ab$ quotients free of rank one over $B/pB$.
Its normalized logarithmic size on finite cyclotomic
models is $ab\log p$.
\end{proposition}
\begin{proof}
Modulo $K_s$ the image of $K_t$ is the ideal in $\widehat B$
obtained by evaluating $\Delta_{t,\mathbf 1}$ at $s$.
Indeed $R\to\widehat B$ is onto and $K_t A$ is generated
by this equation. Thus the image is $\mathfrak a(s,t)\widehat B$
by \eqref{vleg:pairvals}. When $s/t=p^j$ the resulting
quotient is $\widehat B/p=B/p$. The restricted equation
generates a Cartier ideal, since its value is regular in
$\widehat B$. The map from the restricted line onto this
ideal is an isomorphism by local freeness of rank one.
The two-term resolution by the Cartier inclusion computes
the simple derived intersection. Filtration of each
thickening by its powers gives the same vanishing of the
higher intersection groups by induction and gives $ab$
line quotients. The lines over $B/p$ are free as in
the proof of Theorem~\ref{vleg:patch}.

For the normalization, rescale to $(s,t)=(p^j,1)$, and
take a cofinal set of integers $N$ divisible by $p^{j+1}$.
Put $m=N/p^j$ and $X=T^{1/N}$. The finite models are
\[
       W_N=\Z[X,X^{-1}]/\big(\Phi_m(X)^a,\Phi_N(X)^b\big).
\]
At the simple intersection $\Phi_N(\zeta_m)$ generates
$p\Z[\zeta_m]$. In fact, if $m=p^e l$ with $p\nmid l$,
write $\Phi_N(X)=\Phi_l(X^{p^{e+j}})/
\Phi_l(X^{p^{e+j-1}})$. Evaluation at the common simple
zero of numerator and denominator gives $p$ times a root
of unity times a ratio of two conjugate values of
$\Phi_l'$ at primitive $l$th roots. The latter ratio is
a unit. For $l=1$ this is immediate. Otherwise use
$\Phi_l(Y)=\prod_{d\mid l}(Y^d-1)^{\mu(l/d)}$
at the simple zero, isolating $Y^l-1$. The ratios for
$d<l$ are units by the geometric sum and the inverse
power modulo $l$. Thus $W_N$ for $a=b=1$ is
$\Z[\zeta_m]/p$. The same filtration as above applies
since the two polynomials are distinct prime elements.
It follows that
\begin{equation}\label{vleg:normalized}
 \frac{\log\#W_N}{[\Q(\zeta_m):\Q]}=ab\log p .
\end{equation}

We justify that these finite models recover the stated
intersection. In the filtered union of polynomial rings
the quotient is $P/(I_s^a+I_t^b)$. For the simple quotient
the map to $R/(K_s+K_t)$ is the identity on $B/p$.
For the successive layers, the images of both finite-stage
generators trivialize the respective Cartier ideals along
this intersection. Indeed on the common $p$-chart this
is the factorization in Lemma~\ref{vleg:regular} applied
at each of $s,t$. Restriction to $B/p$ factors through
this chart by evaluation at $s$, and invertible ideals
extend there as lines by Lemma~\ref{vleg:line}.
Thus on each layer the maps to the global line identify
$\Z[\zeta_m]/p$ with the corresponding scalar submodule
in a basis given by the stage generators. For clarity,
one may choose the first stage as a basis and compare
all higher stages to it. At a divisible stage the old
generator is the new generator times a polynomial which
is a unit on that finite simple quotient. To see this,
at each branch write $d_{s,p}$ or $d_{t,p}$ as the
generator times the complementary product from
Lemma~\ref{vleg:regular}. Both complementary products
are invertible modulo $p$ on the reduced points, hence
also on the simple quotient. Cancellation in the
polynomial ring gives the asserted unit ratio.
In this basis the transition on a layer is the scalar
map $\Z[\zeta_m]/p\to\Z[\zeta_{m'}]/p$ for $N\mid N'$.
The union is $B/p$, proving the comparison by the finite
filtrations.
\end{proof}

At multiplicity one there is also a description using
the global constants and the overlap ring $W$.
Its characteristic is $p$, and by
Proposition~\ref{vleg:constant} the image of
$R^G\to W$ has logarithmic cardinality $\log p$. Thus the primitive length
uses no choice of cyclotomic level, even for the $j$th
iterate. Formula~\eqref{vleg:normalized} checks the
normalization against all the higher intersections.

\smallhead{Three or more legs}
For $k\ge2$ distinct simple legs on one $p$-tower the derived
intersection has cohomology in degree $-i$ free of rank
$\binom{k-2}{i}$ over $B/pB$ for $0\le i\le k-2$, and zero
otherwise. Start with the two largest labels. On the largest
leg the ideal from each smaller label restricts to $(p)$.
Thus every further Cartier inclusion restricts to the zero
map on the first overlap. Tensoring with its two-term
resolution adds a shifted copy twisted by a line, free on
that overlap. This proves the formula by induction. Away
from a single prime tower a pair is disjoint or two pairs
have different residue characteristics, so the derived
intersection is empty. These intersections of the divisors
on $\Sp R$ are distinct from the fibre products of blow-ups
over $\Sp D$ in Theorem~\ref{vleg:blowup}.

\subsection{Time from the resolved divisors}

\smallhead{Reading the displacement on the two branches}
Let two distinct divisors meet, and let $p$ be the
characteristic of their intersection. On $C_s$ write
$\mathcal I_{s\mid t}$ for the ideal of this intersection.
There is a unique positive integer $e(s\mid t)$ such that
\[
  \mathcal I_{s\mid t}^{\,e(s\mid t)}=p\,\OO_{C_s}.
\]
Indeed $\mathcal I_{s\mid t}$ corresponds to
$\mathfrak a(s,t)\widehat B$ by Proposition~\ref{vleg:length}.
When $s/t=p^j$, $j>0$, \eqref{vleg:pairvals} gives
\[
          e(s\mid t)=1,\qquad e(t\mid s)=p^j.
\]
Powers are distinct by cancellation of a proper Cartier ideal.
Thus the two closed immersions of the overlap determine both
the direction and the order of the return before reduction.

Set $d(s\mid t)=(\log p)/e(s\mid t)$. These degrees give the
two normalizations of the same finite intersection. In
\eqref{vleg:normalized} dividing $\log\#W_N$ by the degree
of $\Q(\zeta_m)$ gives $ab\,d(s\mid t)$, while dividing by
that of $\Q(\zeta_N)$ gives $ab\,d(t\mid s)$, since
$p\mid m$ and $\varphi(N)=p^j\varphi(m)$.
The larger degree is the primitive weight. Their logarithmic
ratio gives the signed displacement from $t$ to $s$,
\begin{equation}\label{vleg:displacement}
 \tau(s,t)=\log\frac{d(s\mid t)}{d(t\mid s)}
           =\log(s/t).
\end{equation}
The common factor $ab$ cancels. Join two labels when their
divisors meet. The graph is connected by prime factorization,
and the sum of the displacements along any path telescopes.
Thus the edge values extend uniquely to an additive displacement
on all pairs. Simultaneous rescaling preserves it, so
$\tau(us,s)=\log u$ descends to the action on the reduced
overlaps. At the first positive return it agrees with
the primitive weight.

\begin{theorem}\label{vleg:period}
Form the disjoint union $\Sigma$ of the underlying spaces
of the distinct nonempty reduced pairwise intersections
of the $C_s$, counting equal reduced subschemes just once.
Write $a_u$ for the map of spectra induced by $\psi_u$.
The suspension
\[
 \big((\Sigma/G)\times\R\big)/\Gamma,\qquad
       u(x,t)=(a_u x,t-\tau(us,s))\quad(s\in\Gamma)
\]
with its translation flow is canonically the disjoint
union of oriented circles $\R/(\log p)\Z$, one per prime.
Their origins come from the overlaps at the central leg.
The least period equals the primitive length above.
\end{theorem}
\begin{proof}
For $s/t=p^j$, $j>0$, the reduced overlap is the
characteristic $p$ locus on $C_s$ with its reduced
structure. The same is true on $C_t$, since
$\mathfrak a(t,s)^{p^j}=pB$. Thus every pair in one
coset of $p^\Z$ gives the same reduced subscheme.
Two different cosets for the same prime have disjoint
loci by \eqref{vleg:pairvals}, and distinct characteristics
are disjoint. Each such subscheme has ring $(B/p)_{\rm red}$.
Its points are the primes above $p$ in $B$. The group
$G$ is transitive on them by transitivity in each finite
cyclotomic field and compactness of $G$ applied to the
nested conditions of agreeing at finite levels.
Consequently $\Sigma/G$ is the discrete union of the
sets $\Gamma/p^\Z$. The action on each is multiplication
on the labels. On the component at $p$ the map
$([s],t)\mapsto t+\log s\bmod(\log p)\Z$ induces the
claimed homeomorphism, with inverse represented by the
central label. Translation preserves this orientation.
\end{proof}

\smallhead{Normalization of time}
One could start with a different displacement on every
labelled overlap. We show exactly which part of the resulting
flow is fixed by the intersections.

\begin{theorem}[Rigidity of the time coordinate]\label{vleg:rigid}
Put $Y=\Sigma/G$ and let $o_p=[1]$ in the component
$Y_p=\Gamma/p^\Z$. Suppose $c:\Gamma\times Y\to\R$ satisfies
\[
 c(uv,x)=c(u,a_vx)+c(v,x)
\]
and the signed displacement $c(p,o_p)$ equals the normalized
size of $C_p\cap C_1$ in Proposition~\ref{vleg:length}.
There is a unique $b:Y\to\R$ with $b(o_p)=0$ for every $p$
such that
\begin{equation}\label{vleg:cob}
        c(u,x)=\log u+b(a_ux)-b(x).
\end{equation}
The suspension with action $(x,t)\mapsto(a_ux,t-c(u,x))$
is conjugate, equivariantly for real translation, to that
of Theorem~\ref{vleg:period}.
\end{theorem}
\begin{proof}
The stabilizer of $o_p$ is $p^\Z$. The restriction of $c$
there is additive on powers, so
$c(p^j,o_p)=j\log p$ for every $j\in\Z$. Define
\[
        b([s])=c(s,o_p)-\log s\qquad([s]\in Y_p).
\]
Replacing $s$ by $sp^j$ adds $j\log p$ to both terms.
The cocycle identity applied to $us$ gives
\eqref{vleg:cob}. Conversely this equation at $o_p$ forces
the displayed formula. Since $Y$ is discrete, the map
$(x,t)\mapsto(x,t+b(x))$ and its inverse are continuous.
It carries the new action to the original one and commutes
with translations.
\end{proof}

The normalization uses only a primitive intersection and
the orientation of its stabilizer. The intersection at $p^j$
still has size $\log p$ for $j>0$, whereas the time of this
return is the sum of $j$ displacements. If the normalization
is omitted, the homomorphisms on the different stabilizers
can be chosen independently.

We use the origins of Theorem~\ref{vleg:period} and the time convention of \cite[\S7]{IV}. For a smooth
test $f$ of compact support in positive time, put
\[
     U_p(f)g(b)=\int_\R f(t)g(b+t)\,dt
       \quad\text{on }L^2(\R/(\log p)\Z,db).
\]
Integration by parts gives absolute summability of the
Fourier eigenvalues for each $p$. Evaluating the Fourier
series of the periodization at zero gives
\begin{equation}\label{vleg:trace}
 \sum_p\operatorname{Tr}U_p(f)
   =\sum_{p,j\ge1}(\log p) f(j\log p)
   =\sum_{n\ge2}\Lambda(n) f(\log n).
\end{equation}
Here $\Lambda$ is the von Mangoldt function. The trace
sum is finite after taking each individual trace. For
$f\ne0$ the direct sum operator has essential norm
$\sup_\xi|\int_\R f(t)e^{i\xi t}\,dt|>0$. For compressions of finite
codimension $c_p$ on each circle, compactness would
require $c_p/\log p\to\infty$ by
\cite[Propositions~24.4 and 24.4a]{IV}.
Proposition~\ref{pn:returns} identifies each summand with
the positive-time Poisson--Newton formula for its local
determinant and extends it to nontrivial returns.

\begin{corollary}[The finite terms on the central leg]\label{vleg:both}
For $f\in C_c^\infty(\R)$ the entire finite-place contribution
to \eqref{v:introtrace} is
\begin{equation}\label{vleg:centraltrace}
 \sum_{\substack{s\ne1\\C_s\cap C_1\ne\varnothing}}
      d(s\mid1)\, f\big(\tau(s,1)\big)
 =\sum_{p,j\ge1}(\log p)
   \big(f(j\log p)+p^{-j}f(-j\log p)\big).
\end{equation}
\end{corollary}
\begin{proof}
The terms on the left occur in pairs $s=p^j,p^{-j}$.
Their displacements are opposite and their degrees are
$\log p$ and $p^{-j}\log p$, respectively.
Only finitely many pairs meet the support of $f$.
\end{proof}
In particular the factor $e^{-t}$ in the negative return
is the ratio of the two branch degrees. Centering the test by
$f(t)=e^{-t/2}g(t)$ gives the same weight $p^{-j/2}\log p$
in the two directions.

\subsection{The prime circle and the metric on a rank-one group}
\label{vcomp:pic}

The length in \eqref{vleg:trace} also occurs in the Picard
monoid description of Connes and Consani
\cite[\S4.1]{vcomp:CCJ}. The class
$\Theta(p)=[\Z[1/p]]$ of the underlying group is a point.
Equip its real line with the norm $e^t|x|$. Every automorphism
of the group is multiplication by a unit $\pm p^n$. Thus the
isometry class of the norm has parameter $t\bmod(\log p)\Z$.
Increasing the logarithm of the norm gives the orientation in
\eqref{vleg:trace}. Forgetting the metric collapses the circle.

One can also keep track of the choice of a place. Write
$\mathcal U_p=\prod_{\ell\ne p}\Z_\ell^\times$ and
$H_p=\overline{\langle p\rangle}\subset \mathcal U_p$. Equip the fibre
over this circle with its homogeneous quotient topology
from the idèle class group $C_\Q$, using the identification
with $C_\Q/\iota_p(\Q_p^\times)$ of
\cite[Theorem~7.4 and Remark~7.5]{vcomp:CCJ}. In coordinates
with real component $e^t$ the fibre is
\[
  (\mathcal U_p\times\R)/((u,t)\sim(pu,t+\log p)).
\]
Indeed one sets the component at $p$ equal to zero and
normalizes the remaining finite components to be units by
rational scaling. The residual positive scalars are $p^\Z$.
For the topology, the valuations away from $p$ on the idèles
give a locally constant vector in $\bigoplus_{\ell\ne p}\Z$.
The normalization by the corresponding positive rational
number is therefore continuous, as is the choice of sign
giving positive real component. This gives a continuous
inverse to the map from the displayed quotient to the fibre.
The quotient is compact Hausdorff since it is obtained from
$\mathcal U_p\times[0,\log p]$ by gluing the two ends by multiplication
by $p$. Quotienting by $H_p$ on the first coordinate gives the
homeomorphism
\[
 [u,t]\longmapsto (uH_p,t\bmod(\log p)\Z)
      \quad\text{onto}\quad (\mathcal U_p/H_p)\times\R/(\log p)\Z.
\]
The two coordinates are independent after this quotient, and
the map is a continuous bijection between compact Hausdorff
spaces. After choosing a reference place this gives the
parameter space in \cite[(9.3)]{IV} for $\Sp\Z$, with time
increasing with the logarithm of the norm. In this residue
degree one case the time-preserving identification of
\cite[Theorem~10.5]{IV} is also $G$-equivariant.
Forgetting the place gives exactly the circle used here.
In particular the trace counts one primitive period per prime.

The topology is essential. The subspace topology from the
adèle class space $\Q^\times\backslash\mathbb A_\Q$ would
be indiscrete on this fibre. Take normalized representatives
$(u,t)$ and $(v,s)$ as above. Given a positive modulus $M$
prime to $p$, choose for every sufficiently large $k$ a
positive integer $a$ with
\[
        a\equiv p^k vu^{-1}\pmod M,\qquad
        |a/p^k-e^{s-t}|\le M/p^k .
\]
One takes a nearest integer in the prescribed residue class.
Multiplying the first representative by $a/p^k$ gives the
specified congruences at the primes dividing $M$ and a real
coordinate tending to $e^s$. The $p$-component stays zero
and the other finite components remain integral. As $M$
can impose arbitrary finite congruences away from $p$, every
class lies in the closure of every other class.

\subsection{Symmetries of the marked ring}

The displacements in \eqref{vleg:displacement} also
constrain the symmetries of the entire family of divisors.

\begin{theorem}\label{vleg:symmetry}
The group of ring automorphisms of $R$ permuting the
marked ideals $\{K_s:s\in\Gamma\}$ is $G\times\Gamma$
via the cyclotomic action and rescaling. No continuity
assumption is needed.
\end{theorem}
\begin{proof}
Any such automorphism preserves the characteristic of
each nonempty overlap and both exponents in the definition
of $e(s\mid t)$. Thus it preserves the ratio $s/t$ on each
edge by \eqref{vleg:displacement}. Connectedness forces the
permutation to be a simultaneous rescaling. As
$\psi_u K_s=K_{s/u}$, we may compose with a rescaling and
assume the resulting automorphism $\alpha$ fixes every $K_s$.

The induced automorphism on $R/K_s=\widehat B$ fixes
$\widehat\Z$ pointwise, since it fixes the integers and
preserves the ideals generated by positive integers.
In particular it fixes the idempotent for each prime
$p$ and induces a $p$-adically continuous automorphism
$\alpha_{s,p}$ on $\widehat B_p$.

For $x\in R$ we have $x_{ps}\equiv x_s^p\bmod p$ by the
Frobenius lift in Theorem~\ref{vleg:blowup}. Apply this to
$\alpha(T^a)$, choosing $a$ with $\theta_s(T^a)=\eta$ for a
given root of unity $\eta$. We obtain
\[
             \alpha_{ps,p}(\eta^p)
                   \equiv\alpha_{s,p}(\eta^p)\pmod p .
\]
Every root has a $p$th root, so this holds on all roots.
Applying the congruence to a $p^n$th root and taking
$p^n$th powers gives agreement modulo $p^{n+1}$.
Separation and density of $B$ give
$\alpha_{ps,p}=\alpha_{s,p}$.

Fix $s,\eta,a$ as above. For $u=s/m$, $m\in\Z_{>0}$,
outside finitely many exceptions, the element
$z_u=\theta_u(\alpha(T^a))$ lies in $B$. Since
$\theta_u(T^a)^m=\eta$, the root of unity $z_u^m$
represents $\alpha_{u,p}(\eta)$ for every prime $p$.
These roots agree in $B$ along every prime-power edge
between the unexceptional labels, by the tower equality
just proved and injectivity of $B\to\widehat B_p$.
The remaining labels are connected. Indeed one can
multiply all denominators $m$ along a finite path by a
fresh prime avoiding the exceptions and rejoin both ends
as in Proposition~\ref{vleg:constant}.

For each $p$ take $m=p^i$ sufficiently large. The common
root therefore represents $\alpha_{s,p}(\eta)$ even if
$s$ itself was exceptional. For two starting labels $s,t$
the sets $\{s/m:m\ge1\}$ and $\{t/m:m\ge1\}$, with $m$
integral, have infinitely many common labels. The resulting root is independent of the
starting label as well. This gives a single action on
$\mu_\infty$, compatible with products and preserving orders,
hence an element of $G$. Its action agrees with $\alpha$
by density on each completed branch and separation by all
evaluations. Conversely, the two indicated actions commute,
act faithfully and preserve the marked family, with only
the identity rescaling fixing every label.
\end{proof}

\vgroup{Relative traces at the places}

\secmark{Relative translation on the prime circles}{Relative translation}\label{vtr:section}

The scalar prime circles have lengths $L_p=\log p$.
Translation on their Hilbert direct sum has a compactness
obstruction even after deleting the constant functions
\cite[Propositions~24.4 and 24.4a]{IV}. We give a relative construction on the same
space. On a circle make several cuts, with absorption at the
cuts. Take the alternating difference over all subsets of the
cuts \emph{before} taking a trace. A path must now reach every
cut to contribute. This requires nearly a full turn if the gaps
are small. It also removes the contribution of the constant
path at every prime.

There is a related cancellation for Brownian loops meeting
a family of obstacles in \cite[(5), (15)]{vtr:Schaden}. For
relative traces and determinants in obstacle scattering see
\cite[Theorems~1.5--1.7]{vtr:HSW}. Here a path is a directed
interval. We shall use the sizes of the gaps to control
summability over the primes and the action of Frobenius on
geometric points to pass between the two descriptions of the
periodic locus.

\subsection{Translation with absorption}

Let $C_L=\R/L\Z$, $L>0$, with length measure. For an
invertible endomorphism $A$ of a finite dimensional complex
Hermitian space $E$, use the convention of \cite[Proposition~24.3]{IV}.
A section satisfies $g(b+L)=A g(b)$, and its Hilbert norm is
the $L^2$ norm on $[0,L)$. Take a finite set $S$ of $k\ge2$
cuts, with the origin at one of them. Write
\[
  0=b_0<b_1<\cdots<b_{k-1}<b_k=L,\qquad
  I_i=(b_i,b_{i+1}),\qquad \delta(S)=\max_i |I_i|.
\]
For $J\subseteq S$ and $t\ge0$ put
\[
 (U_J(t)g)(b)
   =\mathbf 1_{\{(b,b+t]\cap(J+L\Z)=\varnothing\}}\,g(b+t).
\]
We use the representatives of $J$ in $[0,L)$. The condition
on a concatenation is the conjunction of the two conditions
on its pieces. Thus $U_J$ is a semigroup. Strong continuity
at zero follows first for continuous sections supported away
from the cuts and then by density and the local norm bound.
For nonempty $J$ it vanishes for $t\ge L$.

Let $f$ be smooth with compact support on $[0,\infty)$,
allowing $f(0)\ne0$. Write $P_i$ for multiplication by
$\mathbf 1_{I_i}$. Form the operators
\begin{equation}\label{vtr:cut}
 D_S(f)=\int_0^\infty f(t)
        \sum_{J\subseteq S}(-1)^{|J|} U_J(t)\,dt,\qquad
 R_S(f)=\sum_i P_i D_S(f)P_i .
\end{equation}
The integral acts on vectors. We call the second operation
pinching to the cells. Individual terms in the alternating
sum need not give trace class operators.

\begin{theorem}\label{vtr:main}
Both operators in \eqref{vtr:cut} are trace class. They vanish
if $\sup\operatorname{supp} f<L-\delta(S)$ and have common trace
\begin{equation}\label{vtr:localtrace}
     L\sum_{m\ge1} f(mL)\operatorname{Tr}(A^m).
\end{equation}
For $S'\supseteq S$, with cell projections $P'_j$,
\begin{equation}\label{vtr:refine}
          R_{S'}(f)=\sum_j P'_j R_S(f)P'_j .
\end{equation}
In particular take $L=L_p$, $A=1$ and choose $S_p$ with
$\sup_p\delta(S_p)<\infty$. The operators
\[
       D(f)=\bigoplus_p D_{S_p}(f),\qquad
       R_{\mathcal S}(f)=\bigoplus_p R_{S_p}(f),
       \qquad\mathcal S=(S_p)_p,
\]
are trace class on $\bigoplus_p L^2(C_{L_p})$, with
\[
 \operatorname{Tr}D(f)=\operatorname{Tr}R_{\mathcal S}(f)=d(f),
 \qquad d=\sum_p(\log p)\sum_{j\ge1}\delta_{j\log p}.
\]
\end{theorem}
\begin{proof}
A path missing a set $B$ of cuts is counted with coefficient
$\sum_{J\subseteq B}(-1)^{|J|}$. This is one if $B$ is empty
and zero otherwise. To visit all cuts the path has length at
least $L-\delta(S)$. Indeed for such a path of length less
than $L$ the complementary arc avoids every cut and is
therefore contained in the closure of one gap.

For $b\in I_i$ and $c\in I_j$, the path from $b$ to $c+mL$
of nonnegative length crosses $j-i+mk$ cuts with repetitions,
in cyclic order. It visits all of them exactly when this
number is at least $k$. The integral kernel from $c$ to $b$
therefore equals
\begin{equation}\label{vtr:kernel}
 K_{ij}(b,c)=\sum_{m\ge 1+\mathbf 1_{\{j<i\}}}
                   f(c-b+mL)A^m .
\end{equation}
Each rectangle has a smooth kernel up to its boundary. To
see trace class directly, extend $f$ smoothly to the line
and use the finite sum relevant to the rectangle, multiplied
by smooth cutoffs equal to one there. Periodize on a larger
square. The absolutely summable double Fourier coefficients
give a trace norm convergent series of rank one operators,
also after restriction. On a diagonal rectangle the integral
of the diagonal gives the trace, term by term. Off-diagonal
rectangles have zero trace. This proves \eqref{vtr:localtrace}
including the asserted independence of $S$. On a smaller
diagonal rectangle the lower bound in \eqref{vtr:kernel}
is still one, proving \eqref{vtr:refine}. Finally only
$p\le\exp(\sup\operatorname{supp}f+\sup_p\delta(S_p))$
can contribute a nonzero operator.
\end{proof}

The alternating operator can have nonzero off-diagonal
entries even when its trace is zero. It is not a representation
of the convolution algebra. For example, take just one
circle with $A=1$, and nonnegative tests concentrated near
$L/2$ whose convolution is positive at $L$. If the gaps are
smaller than $L/4$, the two operators vanish separately,
whereas the trace on the convolution is strictly positive.
Thus this construction gives no positivity argument by
factoring a test.

\subsection{Geometric points and descent along a finite cycle}

Let $X$ be of finite type over $\Z[1/N]$. At each $p\nmid N$
take the discrete set $Y_p=X_p(\overline{\F}_p)$ and its
Frobenius permutation. Write $A_p$ for the unitary permutation
of the basis $(e_y)_{y\in Y_p}$ of $\ell^2(Y_p)$ induced by
$x\mapsto x^p$ on the field. Consider the Hilbert space
\[
       \mathcal H_X=\bigoplus_{p\nmid N}
                    L^2([0,L_p),\ell^2(Y_p)).
\]
Both the translation and the cuts are defined on these
fibres as above. Write $P_{i,y}$ for the projection onto
the $y$-coordinate in the cell $I_i$ at that prime. Use
the same bounded gap assumption and put
\begin{equation}\label{vtr:geom}
 R_{X,\mathcal S}(f)=
   \bigoplus_{p\nmid N}\sum_{i,y} P_{i,y}D_{S_p}(f)P_{i,y}.
\end{equation}
Here the sum at each prime denotes the orthogonal sum of
the compressions. The projection onto a geometric point
matters when $Y_p$ is infinite.

\begin{theorem}\label{vtr:points}
The operator \eqref{vtr:geom} is unitarily equivalent to the
sum over closed points $x$ of the scalar $R_{\widetilde S_x}(f)$
on circles of length $L_x=\log|\kappa(x)|$, with the cuts
lifted from the prime circle. It is trace class and
\begin{align}
 \operatorname{Tr}R_{X,\mathcal S}(f)
  &=\sum_x L_x\sum_{j\ge1}f(jL_x) \notag\\
  &=\sum_{p\nmid N}(\log p)\sum_{m\ge1}
                     \#X_p(\F_{p^m}) f(m\log p).
                                            \label{vtr:pointstrace}
\end{align}
The construction is compatible with subdivision as in
\eqref{vtr:refine} and is independent up to unitary
equivalence of the labelling of the Frobenius orbits.
\end{theorem}
\begin{proof}
All closed points have finite residue fields. Indeed a field
of finite type as a ring over $\Z[1/N]$ in characteristic
zero would be a number field by Zariski's lemma, yet its
ring generators are integral away from finitely many
primes. In positive characteristic the same lemma gives a
finite field. Every point of $Y_p$ is defined over a finite
extension and its orbit of size $r$ corresponds to a closed
point of degree $r$. For a representative $y$ unfold a section on that orbit
onto $[0,rL_p)$ by taking at $b+jL_p$, $0\le j<r$,
the $y$-coordinate of $A_p^j g(b)$. This is an isometry onto
the scalar space. Changing the representative rotates by an
integral multiple of $L_p$. The coordinate projections on each
cell become the projections onto its separate lifts.

In a diagonal cell of the original circle the $y$-entry
of $A_p^m$ on the diagonal is $\mathbf 1_{\{r\mid m\}}$.
By \eqref{vtr:kernel} the surviving kernel is
$\sum_{j\ge1} f(c-b+jrL_p)$, exactly the diagonal cell
kernel for the lifted cuts. This proves the equivalence.
The lifted cuts still have bounded gaps, and only finitely
many closed points have $L_x$ below any prescribed bound,
since each $X_p(\F_{p^m})$ is finite. Thus the sum of
trace class operators has only finitely many nonzero blocks.
The trace follows from \eqref{vtr:localtrace}, since an orbit
of size $r$ contributes $r$ fixed points of the $m$th power
when $r\mid m$ and none otherwise. The subdivision claim
follows on every lifted circle.
\end{proof}

The same proof works when each point carries a finite
dimensional Hermitian fibre and the return around the prime
circle permutes these fibres by unitary isomorphisms. On
unfolding, the return is the restriction of $A_p^r$ to the
chosen fibre. In \eqref{vtr:pointstrace} each fixed point
then contributes the trace of the return on its fibre.

For the cohomological version, suppose finite dimensional
invertible returns $A_{p,i}$ in finitely many degrees satisfy
\[
  \sum_i(-1)^i\operatorname{Tr}(A_{p,i}^m)=
                       \#X_p(\F_{p^m})\qquad(m\ge1).
\]
These are the fixed-scheme trace identities of
\cite[Theorems~22.9 and 24.2]{IV} for admissible $X$. Formula
\eqref{vtr:localtrace} identifies \eqref{vtr:pointstrace}
with the supertrace of the direct sum of the $D_{S_p}(f)$
with these returns. Compact support and the gap bound give
only finitely many primes before taking the supertrace.
No uniform choice of norms on their coefficients is needed.
This proves an equality of relative traces. The unfolding
unitary concerns the permutation fibres alone.

\subsection{Resolvents and the size of the gaps}

For $f(t)=e^{-st}$ write $D_S[s]$ and $R_S[s]$ for the
local operators. In the scalar case $\sigma=\Re s>0$ suffices.
Each integral before subtraction is the resolvent of the
corresponding generator. Indeed applying the semigroup for
a time $h>0$ to the integral and changing variables gives,
after subtracting the integral and dividing by $h$, the
limit $s$ times the integral minus the original vector.
The converse identity follows by integrating the derivative
on the domain of the generator.

\begin{proposition}\label{vtr:res}
For $A=1$ the rank of $D_S[s]$ is at most $k$. With
$\|\cdot\|_1$ denoting trace norm,
\begin{align}
 \|R_S[s]\|_1
    &=\left|\frac{e^{-sL}}{1-e^{-sL}}\right|
                   \sum_i\frac{\sinh(\sigma |I_i|)}{\sigma},
                                              \label{vtr:norm}\\
 \|R_S[s]\|_1\le\|D_S[s]\|_1
    &\le \sqrt{k}\,L\,
                   \frac{e^{-\sigma(L-\delta(S))}}{1-e^{-\sigma L}}.
                                              \label{vtr:rawnorm}
\end{align}
On the prime circles with uniformly bounded gaps the sum of
the $R_{S_p}[s]$ is trace class exactly for $\sigma>1$ in the
range $\sigma>0$. The same holds for the $D_{S_p}[s]$ if
$k_p=O(1+L_p)$, for instance with
$k_p=\max(2,\lceil L_p\rceil)$ equally spaced cuts. In contrast,
with a fixed number $k\ge2$ of equally spaced cuts the exact
condition in both cases is $\sigma>k/(k-1)$.
\end{proposition}
\begin{proof}
In \eqref{vtr:kernel} the sum on each rectangle is a constant
times $e^{sb}e^{-sc}$. The range is spanned by the $k$
restrictions of $e^{sb}$ extended by zero. The diagonal block
has scalar multiplier $e^{-sL}/(1-e^{-sL})$. The product
of the two $L^2$ norms on an interval of length $a$ is
$\sinh(\sigma a)/\sigma$, proving \eqref{vtr:norm}.
Pinching is an average of unitary conjugations by independent
signs on the cells. For the upper bound use the rank bound
times the Hilbert--Schmidt estimate in the form
$\|D\|_1\le\sqrt{k}\,\|D\|_{\rm HS}$. The first path in any
rectangle has length at least $L-\delta(S)$ and the subsequent
lengths increase by $L$.

With bounded gaps the sum in \eqref{vtr:norm} is comparable
to $L$ with constants depending on $\sigma$ and the gap bound.
The denominator in absolute value is bounded above and away
from zero for $L\ge\log 2$. The convergence criterion is
therefore that of $\sum_p(\log p)p^{-\sigma}$. This series
diverges for $0<\sigma\le1$ by divergence of $\sum_p1/p$
and converges for $\sigma>1$ even with any fixed additional
power of $\log p$. This proves both assertions for bounded
gaps. For fixed $k$ and $L$ large, \eqref{vtr:norm} is
comparable to $e^{-\sigma L(1-1/k)}$. The upper bound
\eqref{vtr:rawnorm} has only an extra factor of order $L$,
so the same argument gives the asserted threshold.
\end{proof}

\begin{proposition}\label{vtr:entropy}
Let $\sigma=\Re s>0$, $L\ge\log 2$ and $\delta(S)\le \Delta$.
Write $d_i=|I_i|$ and $H(S)=\sum_i d_i\log^+(1/d_i)$, where
$\log^+u=\max(0,\log u)$. Then
\[
  \|D_S[s]\|_1=e^{-\sigma L}
        \left(\frac{H(S)}{\pi}+O_{\sigma,\Delta}(L)\right).
\]
Consequently the unpinched direct sum with uniformly bounded
gaps is trace class exactly when
$\sum_p p^{-\sigma}(L_p+H(S_p))<\infty$.
\end{proposition}
\begin{proof}
Put $z=e^{-sL}$ and $\eta=(\log 2)/2$. Group consecutive
cells until their total length reaches $\eta$, merging a last
short group into its predecessor. Each group has length
$r\in[\eta,2\eta+\Delta]$. Between distinct groups the kernel of
$z^{-1}D_S[s]$ is $e^{-su}/(1-z)$ with $u=(c-b)\bmod L$.
Each such rectangle has rank one and trace norm
$O_{\sigma,\Delta}(e^{-\sigma h})$ where $h$ is the directed gap
between the groups. These bounds sum to $O_{\sigma,\Delta}(L)$
by geometric summation around the circle.

Within one group remove the factors $e^{i(\Im s)(b-c)}$ by
unitary conjugation. The kernel of $z^{-1}D_S[s]$ on
$I_i\times I_j$ becomes
$e^{\sigma(b-c)}(\ind_{i\le j}+z/(1-z))$. The second term
has trace norm $O_{\sigma,\Delta}(r)$. In the first one replacing
$e^{\sigma(b-c)}$ by $1$ costs $O_{\sigma,\Delta}(r^2)$ in trace norm.
Indeed $\ind_{i\le j}$ is the upper triangle $b<c$ plus
the lower triangles inside the cells, up to null sets.
On the upper triangle use
\[
 e^{\sigma(b-c)}-1=-\sigma\int_b^c e^{\sigma(b-u)}\,du .
\]
This factors the error into two Hilbert--Schmidt operators
with norms $O_{\sigma,\Delta}(r)$. On a lower cell triangle reverse
the integral, giving total cost $O_{\sigma,\Delta}(\sum_i d_i^2)$.

On normalized cell indicators the remaining operator has
matrix $T_{ij}=\sqrt{d_i d_j}\,\ind_{i\le j}$ and it kills
their orthogonal complement. Since $T+T^*$ is positive of
trace $2r$, its trace norm calculation reduces to
$\|T\|_1=\frac12\|K\|_1+O(r)$, $K=T-T^*$.
The positive eigenvalues $x$ of $-iK$ are determined by
\[
 \Phi(x)=\sum_i\arctan(d_i/x)=(m-\tfrac12)\pi,\qquad m\ge1 .
\]
Indeed for $Ku=ixu$ put
$h_i=\sum_j\sqrt{d_j}u_j-2\sum_{j<i}\sqrt{d_j}u_j$.
Then $(ix+d_i)u_i=\sqrt{d_i}h_i$ and
$h_{i+1}/h_i=(ix-d_i)/(ix+d_i)$. A nonzero initial value
must end at its negative. Conversely the recurrence with
this endpoint condition gives an eigenvector, unique up to
scale. The ratios have arguments $2\arctan(d_i/x)$.

Since $\|K\|\le\|K\|_{\rm HS}\le r$ and the eigenvalues
of $-iK$ occur in opposite pairs, integration of the counting
function gives
\[
 \tfrac12\|K\|_1
   =\frac1\pi\int_0^r\Phi(x)\,dx+O(r)
   =\frac1\pi\sum_i d_i\log(r/d_i)+O(r).
\]
Here the count differs from $\Phi(x)/\pi$ by at most one,
and $\int_0^r\arctan(d/x)\,dx=d\log(r/d)+O(d)$ for $d\le r$.
Replacing $\log(r/d_i)$ by $\log^+(1/d_i)$ costs
$O_\Delta(r)$ after summation. Summing over the groups proves
the estimate. Finally \eqref{vtr:norm} and pinching give
$\|D_S[s]\|_1\ge \frac12 L e^{-\sigma L}$, which absorbs
the error in the two-sided comparison.
\end{proof}

For a general $X$ the unfolded form of \eqref{vtr:geom} uses
the same estimates on its closed point circles. With bounded
gaps and $\sigma>0$ it is trace class precisely when
$\sum_x L_x e^{-\sigma L_x}<\infty$. In the interior of this region,
writing $Z_X(s)=\prod_x(1-e^{-sL_x})^{-1}$, one has
\begin{equation}\label{vtr:log}
  \operatorname{Tr}R_{X,\mathcal S}[s]
        =\sum_x L_x\frac{e^{-sL_x}}{1-e^{-sL_x}}
        =-\frac{Z_X'(s)}{Z_X(s)} .
\end{equation}
The region contains a right half-plane by bounding point counts on a finite affine cover
by the counts of ambient affine spaces. For $X=\Sp\Z$ this
gives $-\zeta'/\zeta$ for $\sigma>1$.

There is a direct local interpretation for an invertible
return $A$. Take $\sigma$ large enough that $e^{-sL}A$
has spectral radius less than one. The diagonal block in
the proof now has matrix multiplier
$e^{-sL}A(1-e^{-sL}A)^{-1}$. Thus
\begin{equation}\label{vtr:det}
    \operatorname{Tr}D_S[s]
        =\frac{d}{ds}\log\det(1-e^{-sL}A).
\end{equation}
The determinant here belongs to the two-term complex obtained
from the circle differential $\partial_b-s$. Indeed solving
$(\partial_b-s)u=g$ with $u(0)=v$ gives the boundary equation
\[
      (e^{-sL}A-1)v=\int_0^L e^{-sb}g(b)\,db .
\]
This describes kernel and cokernel since the integral maps
onto $E$ by testing on interior bumps. It is the same
comparison as for the differential modules in
\cite[Proposition~24.3]{IV}. The cut construction represents the
logarithmic derivative by a relative resolvent even when
the individual resolvents have no ordinary trace.

\subsection{The character of a primitive length}\label{vcomp:witt}

There is a direct comparison with the Witt construction in
characteristic one \cite{vcomp:CoW,SF}. In the max-times example
of \cite[Chapter~12]{SF}, use the constant lift $\tau(x)(T)=x$
and the character $\chi_T(f)=f(T)^{1/T}$ for $T>0$. Put
$s=1/T$. For a finite integral sum of lifts $f=\sum c_i\tau(x_i)$,
$x_i>0$, its character is $L_f(s)=\sum c_i x_i^s$, continued
as an exponential polynomial. The operation
$f(T)\mapsto f(T/\lambda)^\lambda$ on positive representatives
acts on characters by $s\mapsto\lambda s$.

To compare with the integral indices of the big Witt ring,
write, with formal variable $z$,
\[
 W_m(f)=\prod_i(1-x_i^{1/m}z)^{c_i},\qquad
 [z^n]\frac{-zW_m'(f)}{W_m(f)}=L_f(n/m).
\]
It follows that $F_k W_{km}(f)=W_m(f)$ for Witt Frobenius
$F_k$. Products of lifts go to eñe products at every stage,
since the ghosts multiply and are injective over $\R$
\cite{PM,BPR}. The resulting map on the integral group ring
of positive real numbers is injective. For $d$ distinct bases,
the first $d$ ghosts at $m=1$ give a Vandermonde matrix times
an invertible diagonal. This comparison uses finite sums of
lifts and makes no assertion about every element of the
completed characteristic-one construction.

For the length $\ell=\log p$ the character of $\tau(e^{-\ell})$
is $U=p^{-s}$. The multiplier of the rank-one modification
in \cite[(2.1)]{WP} is $[m]_U=(1-U^m)/(1-U)$. Iterating it
at $U,U^m,\ldots$ gives, for $m\ge2$,
\[
 \prod_{i=0}^{r-1}[m]_{U^{m^i}}=[m^r]_U
           \longrightarrow(1-p^{-s})^{-1}\qquad(\Re s>0).
\]
The reciprocal of this limit is the return determinant
$1-p^{-s}$. The negative logarithmic
derivative of its reciprocal gives exactly the lengths in
\eqref{vleg:trace}.

\subsection{The Poisson--Newton formula for a return}
\label{pn:local}

The logarithmic derivative in \eqref{vtr:det} admits two
descriptions. On the circle one counts returns. On the spectral
side one sums the exponentials of the divisor. We fix the
normalization relating the two, following Muñoz and Pérez-Marco
\cite[Theorem~3.15]{MP1}, \cite[\S2 and Theorem~3.1]{MP2}.

\smallhead{The one-sided distribution}
Let $Y$ be meromorphic of order at most one with divisor
bounded to the right. Write $n_\omega=\ord_\omega Y$, with
negative orders at poles. For $\sigma$ outside the
divisor use the genus-one convention
\begin{equation}\label{pn:def}
 \mathcal N_\sigma[Y](f)=
 \sum_\omega n_\omega\left(
       \int_0^\infty e^{\omega t}f(t)\,dt
                    -\frac{f(0)}{\sigma-\omega}\right)
\end{equation}
for smooth tests of compact support on the closed half-line.
This is the Newton--Cramer distribution with one subtraction,
also when the divisor is finite. We use $\mathcal N[Y]$ for
its restriction to $t>0$. A distribution supported in
$[0,\infty)$ acts on the restriction of a smooth test to this
half-line, with $\delta_0(f)=f(0)$.

The two terms in parentheses must be kept together. Two
integrations by parts give $O_{f,\sigma,Y}((1+|\omega|)^{-2})$,
and $\sum_\omega |n_\omega|/(1+|\omega|)^2<\infty$.
For the Laplace transform with kernel $e^{-wt}$ we obtain
\begin{equation}\label{pn:transform}
 \mathcal L\mathcal N_\sigma[Y](w)
     =\sum_\omega n_\omega
       \left(\frac1{w-\omega}-\frac1{\sigma-\omega}\right)
     =\frac{Y'}Y(w)-\frac{Y'}Y(\sigma).
\end{equation}
Indeed, for $\Re w$ to the right of the divisor, smooth
truncations of $e^{-wt}$ satisfy the same summable estimate
uniformly as the cutoff tends to infinity. The second equality
is logarithmic differentiation of the Hadamard products for
the zeros and poles. The exponential factor has constant
logarithmic derivative and drops out. Thus the extension to
zero differs from the inverse transform of $Y'/Y$ by
$-(Y'/Y)(\sigma)\delta_0$. This term will be important when
we sum over primes.

\smallhead{An invertible return}
Apply the Poisson--Newton formula for Dirichlet series
\cite[Theorem~4.1 and \S\S5.1--5.2]{MP2} to the determinant
in \eqref{vtr:det}.
Write $P_A(X)=\det(1-XA)$, $F_A(s)=P_A(e^{-Ls})$ and
let $\alpha$ run over the eigenvalues of $A$ with algebraic
multiplicity. The zeros of $F_A$, listed with their orders,
are $\rho_{\alpha,n}=(\log\alpha+2\pi i n)/L$ for $n\in\Z$.
Any choice of logarithm gives the same list.

\begin{proposition}\label{pn:returns}
For $t>0$ the Newton--Cramer distribution of $F_A$ is
\[
  \mathcal N[F_A]=\sum_{\alpha,n}e^{\rho_{\alpha,n}t}
     =L\sum_{m\ge1}\operatorname{Tr}(A^m)\delta_{mL}.
\]
Extend the return measure by zero to $t\le0$.
Its pairing with a smooth compactly supported $f$ on the
closed half-line is the common trace
of $D_S(f)$ and $R_S(f)$, including when $f(0)\ne0$.
\end{proposition}
\begin{proof}
For large $\Re s$ one has
\[
  -\log F_A(s)=\sum_{m\ge1}\frac{\operatorname{Tr}(A^m)}m e^{-mLs}.
\]
The positive-time Poisson--Newton formula multiplies each
coefficient by its frequency $mL$, giving the stated measure.
The assertion at zero follows from \eqref{vtr:localtrace},
since the first return has length $L$. If $\nu_A$ denotes the
return measure extended by zero, \eqref{pn:transform} gives
\[
  \mathcal N_\sigma[F_A]
    =\nu_A-\frac{F_A'}{F_A}(\sigma)\delta_0
\]
for every $\sigma$ outside the zero set. Thus the cut trace
uses $\nu_A$ even on tests meeting the origin.

One can also keep both time directions. Multiply the ordinary
Poisson formula for the lattice $L\Z$ by
$e^{(\log\alpha)t/L}$ and sum over $\alpha$. This gives
\[
  \sum_{\alpha,n} e^{\rho_{\alpha,n}t}
      =L\sum_{m\in\Z}\operatorname{Tr}(A^m)\delta_{mL}
             \qquad\text{in }\mathcal D'(\R).
\]
The spectral series converges after pairing with every compact
smooth test by integration by parts. The term at zero is now
$L\dim E\,\delta_0$. Negative times use $A^{-1}$, whereas
reflecting the positive distribution uses $A$ again.
\end{proof}

\smallhead{Frobenius cycles and the eñe product}
A cycle of length $r$ with return $A$ after one circuit has
determinant $P_A(X^r)$ for the one-step permutation of the
fibres. Indeed its $m$th power has trace zero unless $r\mid m$,
when its trace is $r\operatorname{Tr}(A^{m/r})$. This is
the local identity behind \eqref{vtr:pointstrace}. For an
infinite set of geometric points it applies cycle by cycle,
since a bounded interval of positive times sees only finitely
many contributing cycles.

In the eñe convention of \cite{PM,BPR} the ghost of index
$m$ is $[X^m](-XP'/P)$. Thus each positive return has weight
$L$ times the corresponding ghost. For cycles of lengths
$r,q$ put $g=\gcd(r,q)$ and $h=\lcm(r,q)$. Then
\begin{equation}\label{pn:cycles}
  P_A(X^r)\star P_B(X^q)
      =P_{A^{q/g}\otimes B^{r/g}}(X^h)^g .
\end{equation}
Indeed both sides have zero ghosts outside multiples of $h$.
At $m=kh$ both ghosts are
$rq\operatorname{Tr}(A^{kq/g})\operatorname{Tr}(B^{kr/g})$
since $gh=rq$. Ghosts determine the series over $\C$.
Geometrically the diagonal permutation of the product has
$g$ cycles of length $h$ with the displayed return.

For a scheme as in \eqref{vtr:log} the sum of the local
distributions is locally finite on $t>0$. If $Z_X$ admits
a meromorphic continuation of finite order to the plane,
the general Poisson--Newton formula \cite[Theorem~3.1]{MP2}
identifies this sum there with the Newton--Cramer distribution
of $1/Z_X$, by inversion of $-Z_X'/Z_X$ on a right half-plane.
For order greater than one the discrepancy polynomial of
\cite[Theorem~3.15]{MP1} can have positive degree. Its inverse
Laplace transform is supported at zero, so this identification
on the open half-line requires no summation of local masses
at the origin.

\subsection{A canonical Hilbert--Schmidt limit and the first return}

Subdivision has different effects on the two operators in
\eqref{vtr:cut}. First keep the off-diagonal rectangles.
Write $T_tg(b)=g(b+t)$ on a scalar circle, and let
$\Theta_p$ denote the generator on $C_{L_p}$.

\begin{theorem}\label{vtr:dense}
For a smooth compactly supported test on $[0,\infty)$,
as $\sup_p\delta(S_p)\to0$ one has Hilbert--Schmidt convergence
\[
     D(f)\longrightarrow D_\infty(f)
       =\bigoplus_p\int_{L_p}^\infty f(t)T_t\,dt.
\]
Let $r_\epsilon$ be smooth, nonnegative, of integral one and
supported in $(0,\epsilon)$. Take
$Q_\epsilon^-=\int r_\epsilon(u)T_{-u}\,du$ simultaneously on
all circles. Then
\begin{equation}\label{vtr:onesided}
 \lim_{\epsilon\downarrow0}
       \operatorname{Tr}\big(Q_\epsilon^-D_\infty(f)\big)=d(f).
\end{equation}
Replacing $Q_\epsilon^-$ by its self-adjoint part gives instead
$d(f)-\tfrac12\sum_p L_p f(L_p)$. The limit operator
$D_\infty(f)$ is trace class exactly when $f(L_p)=0$ for every $p$.

For $\Re s>1/2$ the direct sums of the unpinched relative
resolvents converge in Hilbert--Schmidt norm to
\begin{equation}\label{vtr:limitres}
     D_\infty[s]=\bigoplus_p p^{-s}(s-\Theta_p)^{-1}.
\end{equation}
In the range $\Re s>0$ this operator is Hilbert--Schmidt
exactly for $\Re s>1/2$, and it is never trace class.
\end{theorem}
\begin{proof}
On the circle of length $L$ the proposed limit for $f$ has
kernel $g_L((c-b)\bmod L)$, where
\[
       g_L(u)=\sum_{m\ge1}f(u+mL)\qquad(0\le u<L).
\]
Its difference from \eqref{vtr:kernel} is supported on the
triangles $b,c\in I_i$, $c<b$, where the cut kernel has
one additional term $f(c-b+L)$. Their total area is at most
$L\delta(S)/2$. For compactly supported tests only finitely
many circles occur once the mesh is bounded. This proves
convergence.

On each of these circles the smoothed kernel is smooth, and
its diagonal value for $\epsilon<L$ is
$\int r_\epsilon(u)g_L(u)\,du$. For the adjoint smoothing
replace $u$ by $L-u$. The two limits differ by $f(L)$, which
proves both assertions about traces. The eigenvalues on the
modes of frequency $\omega_n=2\pi n/L$ are, for $n\ne0$,
\[
   \int_0^L g_L(u)e^{i\omega_n u}\,du
           =-\frac{f(L)}{i\omega_n}+O_{L,f}(n^{-2})
\]
by two integrations by parts. This proves the trace class
criterion.

For the exponential test the full return $T_L=1$ gives the
local formula in \eqref{vtr:limitres}. The same triangles
give a squared Hilbert--Schmidt error at most
$\tfrac12 L\delta(S)e^{-2\sigma(L-\delta(S))}$.
The limit block itself has squared Hilbert--Schmidt norm
\[
      L\int_0^L\left|\frac{e^{-s(L+u)}}{1-e^{-sL}}\right|^2\,du
      =\frac{L e^{-2\sigma L}(1-e^{-2\sigma L})}
             {2\sigma |1-e^{-sL}|^2}.
\]
Summing proves the convergence and the exact threshold.
Each circle already has divergent trace norm, by the
eigenvalues $p^{-s}/(s-i\omega_n)$.
\end{proof}

\begin{proposition}\label{vtr:volterra}
Let $1<q<\infty$ and write $\|\cdot\|_q$ for the Schatten norm.
On one scalar circle put $d_i=|I_i|$,
$M=\sup_{L-\delta(S)\le t\le L}|f'(t)|$ and
$c_q=\pi^{-1}(\sum_{j\ge1}(j-1/2)^{-q})^{1/q}$. Then
\[
 \left|\|D_S(f)-D_{\infty,L}(f)\|_q
         -c_q|f(L)|\Big(\sum_i d_i^q\Big)^{1/q}\right|
 \le \frac M2\Big(\sum_i d_i^{2q}\Big)^{1/q},
\]
where $D_{\infty,L}$ denotes the block of $D_\infty$.
When $f(L)=0$ the upper bound holds also for $q=1$,
omitting the term with $c_q$.
For the exponential test and $\sigma=\Re s>0$,
\[
   D_\infty[s]\in\mathfrak S_q
       \quad\Longleftrightarrow\quad q\sigma>1
                 \qquad(1<q<\infty).
\]
With uniformly bounded gaps, $\bigoplus_p D_{S_p}[s]$
belongs to $\mathfrak S_q$ exactly in the same range.
In this range the unpinched sums converge in $\mathfrak S_q$
with error $O_{s,q}(\delta^{1-1/q})$ as
$\delta=\sup_p\delta(S_p)\to0$.
\end{proposition}
\begin{proof}
On $I_i$ let $Jh(b)=\int_{b_i}^b h(c)\,dc$ and let $H$
have kernel $-\ind_{c<b}f'(L+c-b)$. The triangular error
in Theorem~\ref{vtr:dense} is $f(L)J+JH$ by integration.
The singular values of $J$ are $d_i/(\pi(j-1/2))$ for
$j\ge1$, since $J^*J$ inverts the negative second derivative
with Neumann condition at the left endpoint and Dirichlet
condition at the right. Also
$\|JH\|_1\le\|J\|_2\|H\|_2\le Md_i^2/2$.
Taking the direct sum proves the estimate.

For the resolvent, comparison with an integral gives
$\sum_{j\in\Z}|s-2\pi i j/L_p|^{-q}\asymp_{s,q} L_p$
uniformly for $L_p\ge\log 2$. The criterion follows from
\eqref{vtr:limitres} and the convergence criterion for
$\sum_p L_p p^{-q\sigma}$. In the error estimate use
$M\le |s|p^{-\sigma} e^{\sigma\delta}$ and
$\sum_i d_i^r\le L_p\delta^{r-1}$ for $r\ge1$, then sum
the $q$-th powers over $p$.

For necessity in the unpinched assertion, choose disjoint
pairs of consecutive intervals $I,J$ of length $(\log 2)/4$,
in the linear order along the circle. There are $\asymp L_p$
such pairs. Pinch onto their unions and then keep just the
blocks $I\times J$ by left and right compression. Both
operations are contractive in Schatten norm. For $b\in I$
and $c\in J$ the kernel is
$p^{-s}e^{s(b-c)}/(1-p^{-s})$ independently of the cuts.
Each retained rank one block has norm comparable to
$p^{-\sigma}$, which gives the required divergence.
\end{proof}

The threshold in \eqref{vtr:limitres} concerns a sum of
squared norms. In contrast, the Hilbert--Schmidt threshold at
a fixed stage of the pinched construction can be moved by a
choice of subdivision.

\begin{corollary}\label{vtr:schatten}
Take $a\ge0$ and divide each prime circle into
$k_p\asymp (1+L_p)p^a$ equal cells with $k_p\ge2$.
For $1\le q<\infty$ and $\sigma=\Re s>0$ one has
\[
       \bigoplus_p R_{S_p}[s]\in\mathfrak S_q
             \quad\Longleftrightarrow\quad q\sigma+a(q-1)>1 ,
\]
where $\mathfrak S_q$ denotes the operators with $q$-summable
singular values.
\end{corollary}
\begin{proof}
Each diagonal cell contributes one singular value,
$|p^{-s}/(1-p^{-s})|\sinh(\sigma L_p/k_p)/\sigma$,
by \eqref{vtr:norm}. This is comparable to
$p^{-\sigma} L_p/k_p$. Sum the $q$th powers with multiplicity
$k_p$ to obtain the criterion by the same prime sum as before.
\end{proof}

\subsection{The pinched limit under subdivision}

We make precise what survives on a single scalar circle
when the cuts become dense. Let $\mathcal B_L$ be the
norm-closed unital algebra on $L^2(C_L)$ generated by all
continuous multiplication operators $M_a$, all translations
$T_t g(b)=g(b+t)$ and the compact operators. It is closed
under adjoints. Put $c_L(f)=\sum_{m\ge1}f(mL)$.

\begin{proposition}\label{vtr:singular}
There is a unique tracial state $\tau_L$ on $\mathcal B_L$.
It annihilates the compact operators and satisfies
\[
  \tau_L(M_aT_t)=\mathbf 1_{\{t\in L\Z\}}\,L^{-1}\int_{C_L}a(b)\,db .
\]
For every $B\in\mathcal B_L$,
\begin{align*}
 \lim_{\delta(S)\to0}\operatorname{Tr}(B R_S(f))
      &=L c_L(f)\,\tau_L(B),\\
 \lim_{\delta(S)\to0}\|R_S(f)\|_1&=L|c_L(f)|,\qquad
 \lim_{\delta(S)\to0}\|R_S(f)\|=0 .
\end{align*}
\end{proposition}
\begin{proof}
Let $Q_S$ have kernel $\sum_i\mathbf 1_{I_i}(b)\mathbf 1_{I_i}(c)$.
It is positive with trace $L$ and operator norm $\delta(S)$.
The states $B\mapsto L^{-1}\operatorname{Tr}(B Q_S)$ give
the asserted value on $M_aT_t$ as soon as the mesh is smaller
than the nonzero distance of $t$ to $L\Z$, and for every
mesh if $t\in L\Z$. For compact operators their limit is zero
by finite rank approximation. These tests span a dense subspace
since $T_t M_a=M_{a(\cdot+t)}T_t$. The limits give a state,
tracial by this identity and invariance of length. Conversely
a tracial state vanishes on the compacts because arbitrarily
many mutually orthogonal rank one projections have the same
value. Translation invariance fixes the state on continuous
functions by averaging rotations. Conjugation by multiplication
by $e^{2\pi i b/L}$ forces its value on $M_aT_t$ to vanish
when $t\notin L\Z$.

For $\delta(S)<L/3$ the diagonal cell kernels in
\eqref{vtr:kernel} are restrictions of a single smooth function
of $c-b$ near $[-L/3,L/3]$, of value $c_L(f)$ at zero.
Extend it smoothly to an $L$-periodic function. Its Fourier
series $\sum_n a_n e^{2\pi i n(c-b)/L}$ has
$\sum_n |n a_n|<\infty$. On a cell of length $u$ the kernel
$e^{i\omega(c-b)}-1$ has trace norm at most $2|\omega|u^2$.
Indeed subtract the rank one constant kernel by replacing
one exponential factor at a time by its value at the left
endpoint. Summing over the cells gives
\[
       \|R_S(f)-c_L(f)Q_S\|_1=O_{L,f}(\delta(S)).
\]
This proves all the limits.
\end{proof}

For the prime circles only finitely many of the limits can
be nonzero for fixed $f$, uniformly as the mesh tends to
zero. Thus testing against bounded families of the indicated
operators gives a canonical limit. The limit in operator
norm alone loses the trace. In particular the tracial state
cannot simply be applied to an integrated translation to
deduce the arithmetic distribution. It vanishes on every
compact operator. The trace of the relative operator must
be taken before passing to the limit.

\subsection{The distribution of frequencies at the summability threshold}

The count on long circles in \cite[Proposition~24.4a]{IV}
concerns one prime at a time. For the relative resolvent we
can count the modes simultaneously at all primes. In
particular, the endpoint of Proposition~\ref{vtr:volterra}
has an explicit weak Schatten law.

Write $\Theta=\bigoplus_p\Theta_p$ for the generator of scalar
translation $T_t$ on the direct sum of the prime circles.
For a compact operator $B$ put
\[
 P_u(B)=\ind_{(u,\infty)}(|B|),\qquad
 N_B(u)=\operatorname{Tr}P_u(B)\qquad (u>0),
\]
and write $s_j(B)$ for its singular values in decreasing order,
with multiplicities.

\begin{theorem}[Frequencies of the relative resolvent]\label{e2:frequencies}
Let $s=\sigma+i\tau$ with $0<\sigma<1$, and put $q=1/\sigma$.
Take $B=D_\infty[s]$ or $B=\bigoplus_p D_{S_p}[s]$ with
$\delta(S_p)\to0$ as $p\to\infty$. For every bounded continuous
function $h$ on $\R$,
\begin{equation}\label{e2:freq-law}
 \lim_{u\downarrow0}u^q
       \operatorname{Tr}\big(h(-i\Theta)P_u(B)\big)
    =\frac{1}{2\pi}\int_\R
        \frac{h(y)}{(\sigma^2+(y-\tau)^2)^{q/2}}\,dy .
\end{equation}
Let $C_\sigma$ be the right side for $h=1$, independent of $\tau$. Then
$s_j(B)\sim (C_\sigma/j)^{1/q}$. In particular $B$ belongs
to the weak Schatten class $\mathfrak S_{q,\infty}$, defined by
$\sup_j j^{1/q}s_j(B)<\infty$, and lies outside $\mathfrak S_q$.
At $\sigma=1/2$ one has
\[
 s_j(B)\sim j^{-1/2},\qquad
 \lim_{u\downarrow0}u^2\operatorname{Tr}(T_t P_u(B))
                   =e^{i\tau t-|t|/2}\qquad(t\in\R).
\]
\end{theorem}

\begin{proof}
\smallhead{The limiting resolvent}
Put $B_0=D_\infty[s]$ and $X=u^{-q}$. Formula~\eqref{vtr:limitres}
selects on the $p$th circle the frequencies $y=2\pi n/L_p$
in the interval given by
\[
             (y-\tau)^2<(X/p)^{2\sigma}-\sigma^2 .
\]
This interval is empty for $p\ge cX$, where $c=\sigma^{-1/\sigma}$.
For fixed $0<\varepsilon<1$ and $\varepsilon X\le p<cX$
the intervals lie in a common compact set. The sums of $h$
on these grids are therefore the integrals over the intervals
times $L_p/(2\pi)$ with errors $o_{\varepsilon,h,s}(L_p)$
uniformly in $p$. This follows by uniform continuity, allowing
two end cells of length at most $2\pi/L_p$.
The prime number theorem in the form
$\sum_{p\le x}\log p\sim x$ (see, for instance,
\cite[Corollary~1.2]{sem:JY}) gives
\[
 \lim_{u\downarrow0}\frac1X
 \sum_{\varepsilon X\le p<cX}
     \operatorname{Tr}\big(h(-i\Theta_p)P_u(B_0|_p)\big)
 =\frac1{2\pi}\int_\varepsilon^c
       \int_{(y-\tau)^2<x^{-2\sigma}-\sigma^2} h(y)\,dy\,dx ,
\]
where $B_0|_p$ is the block on the $p$th circle. Indeed the
inner integral is continuous in $x$ on $[\varepsilon,c]$.
For $p<\varepsilon X$ the number of retained modes is at most
$1+L_p(X/p)^\sigma/\pi$ per prime. Their total is $O_s(X\varepsilon^{1-\sigma})$, since
$\sum_{p\le z}L_p p^{-\sigma}\ll_\sigma z^{1-\sigma}$
by partial summation.
Let $\varepsilon\downarrow0$ and interchange the integrals.
At each $y$ the interval of $x$ has length
$(\sigma^2+(y-\tau)^2)^{-q/2}$, integrable since $q>1$.
This proves \eqref{e2:freq-law} for $B_0$.

\smallhead{The effect of the cuts}
Write $\delta_p=\delta(S_p)$, $\Delta=\sup_p\delta_p<\infty$,
$B_1=\bigoplus_p D_{S_p}[s]$ and $E=B_1-B_0$.
Choose $1<r<q$. The triangular kernels in the proof of
Theorem~\ref{vtr:dense} and the estimate of
Proposition~\ref{vtr:volterra} give
\[
 \|E|_p\|\ll_{s,\Delta}p^{-\sigma}\delta_p,\qquad
 \|E|_p\|_r^r\ll_{s,r,\Delta}
       L_p p^{-r\sigma}\delta_p^{\,r-1}.
\]
For the first bound each cell kernel has absolute value at
most $p^{-\sigma}e^{\sigma\Delta}$ on a square of side at
most $\delta_p$. Thus only $p\ll_{s,\Delta}X$ contribute to
$N_E(u)$. We obtain
\[
 N_E(u)\ll_{s,r,\Delta} u^{-r}
       \sum_{p\ll_{s,\Delta}X} L_p p^{-r\sigma}\delta_p^{\,r-1}
       =o(X).
\]
Indeed the sum without the mesh factor is $O(X^{1-r\sigma})$
and $\delta_p\to0$. This also proves compactness directly
from the block norm bound and compactness on each circle.

For compact operators $A,B$ the inequality
$N_{A+B}(u+v)\le N_A(u)+N_B(v)$ follows by restricting to
the intersection of the two low singular subspaces.
For $0<\eta<1$ it gives
\[
 N_{B_0}((1+\eta)u)-N_E(\eta u)
 \le N_{B_1}(u)\le
 N_{B_0}((1-\eta)u)+N_E(\eta u).
\]
Letting $\eta\downarrow0$ after $u\downarrow0$ proves the
same asymptotic $C_\sigma X$ for both counts.

The spectral projections for $B_1$ need not commute with the
translations. Write $P_i=P_u(B_i)$, $i=0,1$. We show
$\|P_1-P_0\|_1=o(X)$. On the sum over $p<\varepsilon X$
both ranks are $O_s(X\varepsilon^{1-\sigma})+o(X)$ by the
small-prime count, applied also at $u/2$, and the bound for
$N_E(u/2)$. On the remaining circles both operators have
norm $O_{s,\varepsilon,\Delta}(u)$ and their difference has
norm $o_\varepsilon(u)$, by the first block estimate. Hence
$A_i=B_i^*B_i/u^2$ satisfy $\|A_1-A_0\|=o_\varepsilon(1)$
there. For a unit eigenvector $v$ of $A_0$ with eigenvalue
$\lambda>1+\eta$ in this part of the sum,
\[
 \|(1-P_1)v\|\le\eta^{-1}\|(A_1-\lambda)v\|
                 \le\eta^{-1}\|A_1-A_0\|.
\]
The remaining band $1<\lambda\le1+\eta$ has rank
$O_s(\eta X)+o_\eta(X)$ by the count at $u$ and at
$u\sqrt{1+\eta}$. Sum the squares of these bounds and use
the same argument with the roles interchanged. Since
\[
 \|P_1-P_0\|_{\rm HS}^2
   =\|(1-P_1)P_0\|_{\rm HS}^2+\|(1-P_0)P_1\|_{\rm HS}^2,
\]
letting $u$, then $\eta$ and $\varepsilon$, tend to zero
gives $\|P_1-P_0\|_{\rm HS}^2=o(X)$. The rank is $O(X)$,
which gives the asserted trace norm estimate. This proves
\eqref{e2:freq-law} for $B_1$.

Inverting the count gives the singular value asymptotic.
For $\sigma=1/2$ the density in \eqref{e2:freq-law} is the
Cauchy probability density of centre $\tau$ and scale $1/2$.
Taking $h(y)=e^{ity}$ gives the last identity by the Fourier
transform of $e^{-|t|/2}$ and inversion.
\end{proof}

Here $u$ cuts off the singular values of the relative
resolvent. The trace in \eqref{vtr:onesided} instead uses a
one-sided average in the time variable and retains the
individual first returns.

\secmark{A trace on the common time line}{A common time line}\label{varch:line}

The local terms at the finite places and at infinity can be
obtained with the same cut on a single copy of the real line.
The cut has two uses. It computes a one-sided distribution
from logarithms and a distribution on the whole line from
unitary operators. The latter construction at the real place
for the unit coefficient is the commutator formulation of the
local trace in Connes and Consani \cite[\S1, Appendices D--E]{varch:CC}.
For the logarithmic derivative of a local factor as a spectral
function see Burnol \cite{varch:Burnol}. We will keep track of
the finite jets before passing to the unitary operator. This
gives a way of measuring the subtraction at zero on spaces of
radial functions.

\subsection{The cut and its normalization}

On $L^2(\R,dx)$ write
\[
 Du=-i\partial_xu,\qquad V_tu(x)=u(x+t),\qquad
 V(f)=\int_\R f(t)V_t\,dt,\qquad F(z)=\int_\R f(t)e^{zt}\,dt
\]
for $f\in C_c^\infty(\R)$. The domain of $D$ is the Sobolev
space $H^1(\R)$. The Fourier transform of a vector
is $\int u(x)e^{-ix\xi}\,dx$, with measure $d\xi/(2\pi)$ on
the target. Thus $V(f)$ has symbol $F(i\xi)$. A smooth cut
$\chi$ is multiplication by a smooth real function equal to
zero far to the left and one far to the right. Let $P$ denote
the sharp cut, multiplication by $\ind_{[0,\infty)}$.

\begin{lemma}\label{varch:cut}
Suppose $\ell$ is smooth and every derivative, including the
zeroth, has at most polynomial growth. The operator
$[\chi,\ell(D)]V(f)$ on Schwartz functions extends to a trace
class operator, with
\begin{equation}\label{varch:logtrace}
 \operatorname{Tr}\bigl([\chi,\ell(D)]V(f)\bigr)
   =\int_\R i\ell'(\xi)F(i\xi)\,\frac{d\xi}{2\pi}.
\end{equation}
For a smooth function $S$ of modulus one with the same
growth conditions and $U=S(D)$, put $E_C(U)=U^*CU-C$.
Then for $C=\chi$ or $P$,
\begin{equation}\label{varch:phase}
 \operatorname{Tr}\bigl(E_C(U)V(f)\bigr)
   =\int_\R i\overline{S(\xi)}S'(\xi)F(i\xi)\,\frac{d\xi}{2\pi}.
\end{equation}
In both formulas, convergence of the symbols with all
derivatives locally uniformly, subject to polynomial bounds
uniform along the sequence for each derivative, gives
convergence in trace norm of the displayed operators.
\end{lemma}

\begin{proof}
In Fourier coordinates the kernel for \eqref{varch:logtrace} is
\[
 \widehat{\chi'}(\xi-\eta)
       \frac{\ell(\eta)-\ell(\xi)}{i(\xi-\eta)}F(i\eta).
\]
Indeed multiplication of $\widehat\chi$ by $i(\xi-\eta)$
gives $\widehat{\chi'}$. Factoring the difference of the
symbols before applying this identity removes the ambiguity
at zero. The divided difference has polynomial bounds with
all derivatives by integration along a segment. The two
rapidly decreasing factors make the kernel Schwartz in the
two variables. Its diagonal gives \eqref{varch:logtrace}
since $\int\chi'=1$. For the smooth cut in \eqref{varch:phase}
multiply the kernel with $\ell=S$ by $\overline{S(\xi)}$.

Here and below we use the elementary estimate
\begin{equation}\label{varch:osc}
 \|K\|_1\le C \|(1+\eta^2-\partial_\eta^2)K(x,\eta)\|_{L^2_{x,\eta}}
\end{equation}
for an integral operator with input variable $\eta$,
where $\|\cdot\|_1$ on operators denotes trace norm.
Indeed the inverse of the indicated oscillator has Hermite
eigenvalues $(2j+2)^{-1}$, $j\ge0$, so is Hilbert--Schmidt.
Factor on the right through this inverse and use the
Hilbert--Schmidt inequality. The trace formula for Schwartz
kernels also follows by expansion in Hermite functions,
whose coefficients in the two variables decrease rapidly by
applying oscillator powers. The resulting series converges on
the diagonal in $L^1$ by Cauchy--Schwarz. This argument and
dominated convergence give the asserted trace norm continuity
for the smooth cut.

For the sharp cut put $b=P-\chi$. It is a bounded function
of compact support. The operator $bV(f)$ is trace class by
\eqref{varch:osc} applied to $b(x)e^{ix\eta}F(i\eta)$.
The difference for the two cuts is
$U^*bV(f)U-bV(f)$, of trace zero. Strong convergence of the
unitaries and their adjoints suffices for convergence of this
difference in trace norm, by finite rank approximation.
\end{proof}

\subsection{The finite returns}

Write $L_p=\log p$ and let $b_{p,j}$ be real multiplicities
of the returns of length $jL_p$. For a smooth projective
model $X$ over $\Z[1/N]$ use
$b_{p,j}=\#X_p(\F_{p^j})$ if $p\nmid N$, and zero otherwise.
These numbers are the ranks in the fixed scheme calculation
of \cite[Theorem~7.6]{IV}. For the unit coefficient over $\Z$ they are
all one.

\begin{proposition}\label{varch:prime}
Suppose $|b_{p,j}|\le C p^{hj}$ and $\sigma>h+1$. The symbol
\[
 \ell_{\mathrm{fin},\sigma}(\xi)=
       \sum_{p,j\ge1}\frac{b_{p,j}}{j}p^{-\sigma j}
                                         e^{-i\xi j L_p}
\]
gives the trace
\[
 \operatorname{Tr}\bigl([\chi,\ell_{\mathrm{fin},\sigma}(D)]V(f)\bigr)
       =\sum_{p,j\ge1} b_{p,j} L_p p^{-\sigma j} f(jL_p).
\]
Finite subsums converge after the indicated operations in
trace norm. Each prime may separately be treated for $\sigma>h$.
\end{proposition}
\begin{proof}
Every differentiated series converges absolutely and uniformly,
since it costs a power of $jL_p$ and there is a strict margin
in the exponent. Apply Lemma~\ref{varch:cut} and Fourier
inversion. Equivalently, for a single return of length $r>0$ the
commutator $[\chi,V_{-r}]V(f)$ has diagonal
$(\chi(x)-\chi(x-r))f(r)$. Its integral is $rf(r)$, cancelling
the iteration number $j$ and retaining $L_p$.
\end{proof}

For the indicated model a finite affine cover and an embedding
of each chart in some affine space give the assumed bound.
The identity concerns traces of operators with a cut. The
translation operators on the whole line have infinite volume.

\subsection{Jets at the real place}

At the fixed augmentation the power $s$ sends the logarithmic
coordinate $w$ to $sw$ and inversion sends $w$ to $-w$.
For the unit coefficient the invariant lattice is $\C[[v]]$,
$v=w^2$. More generally a homogeneous tower $w^d\C[[v]]$ has
weights $d+2j$, $j\ge0$, for inverse dilation at positive
time. These are the towers of the invariant Rees lattice of
\cite[(26.2)--(26.4)]{IV}. Fix a real shift $\sigma$ with $a=\sigma+d>0$.
The eigenvalues of the shifted generator on the quotient by
$v^n$ are $\lambda_j=a+2j$, $0\le j<n$. Set
\begin{align}
 \tau_n&=\log(n/\pi),\qquad
 \ell_{a,n}(\xi)=\tfrac12 i\xi\tau_n-
       \sum_{j=0}^{n-1}\log(1+i\xi/\lambda_j),\label{varch:jet}\\
 \ell_a(\xi)&=\log\frac{\Gamma_\R(a+i\xi)}{\Gamma_\R(a)},
 \qquad \Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2).\nonumber
\end{align}
All logarithms are continued from zero value at $\xi=0$.
The product in \eqref{varch:jet} comes from an ordinary finite
determinant. The factor involving $\pi$ will be fixed below by
the self-dual Fourier transform.

\begin{theorem}\label{varch:trace}
For $f$ as above one has
\begin{align}
 \operatorname{Tr}\bigl([\chi,\ell_{a,n}(D)]V(f)\bigr)
  &=\sum_{j<n}\int_0^\infty e^{-\lambda_j t} f(t)\,dt
                        -\tfrac12\tau_n f(0),\label{varch:jetcut}\\
 \operatorname{Tr}\bigl([\chi,\ell_a(D)]V(f)\bigr)
  &=\int_0^\infty\frac{e^{-at}f(t)-e^{-2t}f(0)}
                               {1-e^{-2t}}\,dt
                 +\frac{\gamma+\log\pi}{2}f(0)
                  =:\mathcal A_a(f).\label{varch:contact}
\end{align}
The operators in \eqref{varch:jetcut} converge to the operator
in \eqref{varch:contact} in trace norm with error $O_{a,f,\chi}(n^{-1})$.
For
\[
 s_a(\xi)=\frac{\Gamma_\R(a+i\xi)}{\Gamma_\R(a-i\xi)},
 \qquad \mathcal U_a=s_a(D),\qquad \check f(t)=f(-t),
\]
the corresponding two-sided formula, for $C=\chi$ or $P$, is
\begin{equation}\label{varch:both}
    \operatorname{Tr}\bigl(E_C(\mathcal U_a)V(f)\bigr)
                   =\mathcal A_a(f)+\mathcal A_a(\check f).
\end{equation}
It is the trace norm limit obtained by using the finite
symbols $\exp(\ell_{a,n}-\overline{\ell_{a,n}})$.
\end{theorem}

\begin{proof}
Euler's limit for the gamma function gives
$\ell_{a,n}\to\ell_a$. Indeed the limit for $\Re z>0$
of $n^z(n-1)!/\prod_{j<n}(z+j)$ is the limit of
$\int_0^n u^{z-1}(1-u/n)^{n-1}du$, by integration by parts.
Dominated convergence gives $\Gamma(z)$ locally uniformly.
Take the ratio at $(a+i\xi)/2$ and $a/2$.
Differentiating the finite logarithm gives
\[
   i\ell'_{a,n}(\xi)=
   \sum_{j<n}\left(\frac1{\lambda_j+i\xi}-\frac1{2j+2}\right)
                 +\frac{H_n-\log n+\log\pi}{2},
        \qquad H_n=\sum_{l=1}^n\frac1l .
\]
Each difference inside the sum is bounded by
$C_a(1+|\xi|)/(1+j)^2$. Differentiating it a positive number
of times gives a bound $C_{a,r}/(1+j)^2$. Together with
$H_n-\log n=\gamma+O(1/n)$ this gives polynomial bounds on
all derivatives of $n(\ell_{a,n}-\ell_a)$, uniformly in $n$.
For order zero integrate from the origin. The proof of
Lemma~\ref{varch:cut} gives the stated trace norm rate.

Writing $(\lambda_j+i\xi)^{-1}$ as a Laplace integral gives
\eqref{varch:jetcut}. In the subtracted expression the finite
geometric sum supplies the factor $1-e^{-2nt}$ multiplying
the integrand in \eqref{varch:contact}. That integrand is
bounded at zero and integrable at infinity, proving the
one-sided formula. Finally $\overline{\ell_a(\xi)}=\ell_a(-\xi)$.
Differentiate the phase in \eqref{varch:phase} and change
$\xi$ to $-\xi$ in the second term. The same polynomial
bounds apply to the derivatives of the finite phases, since
they have modulus one. This proves \eqref{varch:both} and the
assertion about the limit.
\end{proof}

\smallhead{The Newton--Cramer distribution of the real jets}
Put $Y_a(z)=1/\Gamma_\R(a+z)$ and
$\psi_\R=\Gamma_\R'/\Gamma_\R$. At centre zero,
\begin{equation}\label{pn:gauss}
 \mathcal N_0[Y_a](f)
    =\int_0^\infty e^{-at}\frac{f(t)-f(0)}{1-e^{-2t}}\,dt
    =\mathcal A_a(f)+\psi_\R(a)f(0).
\end{equation}
Indeed the zeros of $Y_a$ are the negatives of the jet
weights $a+2j$. Summing \eqref{pn:def} is justified by
$|f(t)-f(0)|\ll_f t$. Subtracting the resulting integral
from \eqref{varch:contact} gives $-\psi_\R(a)f(0)$ by
the digamma integral. Thus the cut trace restores the
constant removed by the genus-one subtraction. The
self-dual Fourier transform fixes this constant in
Proposition~\ref{varch:rad}.

\begin{corollary}\label{varch:joint}
For a finite signed list of towers with weights $d_i$ and signs
$\epsilon_i\in\{1,-1\}$, take $\sigma>h+1$ and $\sigma+d_i>0$.
Put
\[
 \ell_\sigma^{\rm tot}=\ell_{\mathrm{fin},\sigma}
                    +\sum_i\epsilon_i\ell_{\sigma+d_i},
 \qquad U_\sigma^{\rm tot}
       =\exp\bigl((\ell_\sigma^{\rm tot}-\overline{\ell_\sigma^{\rm tot}})(D)\bigr).
\]
Define
\[
 T_\sigma(f)=\sum_{p,j\ge1} b_{p,j} L_p p^{-\sigma j} f(jL_p)
                     +\sum_i\epsilon_i\mathcal A_{\sigma+d_i}(f).
\]
Then
\[
 \operatorname{Tr}\bigl([\chi,\ell_\sigma^{\rm tot}(D)]V(f)\bigr)=T_\sigma(f),
 \qquad
 \operatorname{Tr}\bigl(E_P(U_\sigma^{\rm tot})V(f)\bigr)
       =T_\sigma(f)+T_\sigma(\check f).
\]
For the cohomology of $X$ the signs are the alternating
cohomological signs. This gives the distribution of
\cite[(27.1), Theorem~27.1]{IV} on $e^{-\sigma t} f(t)$ and its reflection.
\end{corollary}
\begin{proof}
Apply \eqref{varch:logtrace} and \eqref{varch:phase}. The
multiplicities at the primes are real, so
$\ell_\sigma^{\rm tot}(-\xi)=\overline{\ell_\sigma^{\rm tot}(\xi)}$.
\end{proof}

The convergence of the global symbols was proved on a line
of absolute convergence. Even though a given compactly
supported test sees only finitely many prime returns in the
trace, this observation does not justify moving the global
unitary to the critical line.

\secmark{Invariant jets and radial Fourier transformation}{Radial Fourier transformation}\label{varch:radial}

\subsection{The normalization from additive Fourier transformation}

Suppose $k=2a$ is a positive integer. Let $\mathcal F_k$
be the Euclidean Fourier transform with kernel
$\exp(-2\pi i x\cdot y)$ and Lebesgue measure. On radial
functions the map
\[
  \mathcal R_k g(x)=|\mathbb S^{k-1}|^{1/2} e^{kx/2} g(e^x)
\]
is an isometry onto $L^2(\R,dx)$, where $g(r)$ denotes
the value at radius $r$. Write $Ju(x)=u(-x)$.

\begin{proposition}\label{varch:rad}
On the logarithmic radius line
\[
              \mathcal U_a=J \mathcal R_k \mathcal F_k \mathcal R_k^{-1}.
\]
In particular the unit coefficient at $\sigma=1/2$ gives
ordinary Fourier transformation of even functions followed
by inversion of the radius. The Fourier normalization fixes
the additive constant in the logarithmic derivative.
\end{proposition}
\begin{proof}
The operator on the right commutes with the translations $V_t$
because both reflection and Fourier transformation reverse
normalized dilations. It is therefore a multiplier. The
self-dual Gaussian $g(r)=\exp(-\pi r^2)$ gives
\[
  \widehat{\mathcal R_k g}(\xi)=\tfrac12|\mathbb S^{k-1}|^{1/2}
                                           \Gamma_\R(a-i\xi).
\]
Its image after the two transformations has Fourier transform
$\widehat{\mathcal R_k g}(-\xi)$. Division gives $s_a(\xi)$ since the
gamma function has no zeros. If $\pi$ in the subtraction
$\log(n/\pi)$ were changed to $c>0$, the limiting phase
would acquire the multiplier $e^{i\xi\log(\pi/c)}$.
It would agree with the Gaussian calculation only for $c=\pi$.
\end{proof}

For a pure Hodge structure of weight $l$, a tower attached
to type $(p,q)$ with $p\le q$ has $d=-p$ or $1-p$.
At $\sigma=(l+1)/2$ this gives
$k=2(\sigma+d)=q-p+1$ or $q-p+3$. Thus the radial construction
works for every tower at this shift. The multiplicity space
of the tower is retained separately.

\subsection{Finite jets as spaces of exponentials}

Put $\mathcal H_+=P L^2(\R)$ and $\mathcal H_-=(1-P)L^2(\R)$.
For $a>0$, $m\ge0$, define the finite Blaschke product on
the right half-plane and its boundary operator by
\[
 B_{a,m}(z)=\prod_{0\le j<m}\frac{z-(a+2j)}{z+(a+2j)},
 \qquad B=B_{a,m}(iD).
\]
The product for $m=0$ is one. The operator is unitary on the
line. Write
\[
    \mathfrak L_\lambda u=\int_0^\infty e^{-\lambda x}u(x)\,dx
                           \qquad(\lambda>0).
\]

\begin{lemma}\label{varch:finite}
The subspace $B\mathcal H_+\subset\mathcal H_+$ is the common
kernel there of the $m$ functionals $\mathfrak L_{a+2j}$.
Its orthogonal complement within $\mathcal H_+$ is
\[
 K_{a,m}=\operatorname{span}
       \{\ind_{[0,\infty)}(x)e^{-(a+2j)x}:0\le j<m\}.
\]
The quotient $\mathcal H_+/B\mathcal H_+$ carries the right
shifts $V_{-t}$, $t\ge0$. In the coordinates
$\mathfrak L_{a+2j}$ they act by $e^{-(a+2j)t}$. Moreover
\begin{equation}\label{varch:exptrace}
 \operatorname{Tr}\bigl(E_P(B)V(f)\bigr)=
       \int_\R f(t)\sum_{j<m}e^{-(a+2j)|t|}\,dt .
\end{equation}
\end{lemma}
\begin{proof}
For one factor with parameter $\lambda$ the operator acts by
\[
   u(x)\longmapsto
     u(x)-2\lambda\int_{-\infty}^x e^{-\lambda(x-y)}u(y)\,dy .
\]
This preserves positive support. Its adjoint applied to an
element of $\mathcal H_+$ has on $x<0$ the value
$-2\lambda e^{\lambda x}\mathfrak L_\lambda u$. This proves
the codimension one assertion. In products the codimensions
add since each factor is an isometry. The factors commute,
so every indicated functional vanishes on the image. Their
independence follows from that of the distinct exponentials.
The change of variable for a right shift gives the assertion
on the quotient.

With $\Pi_K$ the orthogonal projection onto $K_{a,m}$ one has
$BPB^*=P-\Pi_K$. Thus $E_P(B)=B^*\Pi_K B$. Move the
unitaries through $V(f)$ in the trace. For $t\ge0$, $PV_t$
acts on each of the displayed exponentials by $e^{-(a+2j)t}$.
For $t<0$ its compression to $K_{a,m}$ is the adjoint of the
compression for $-t$. The finite rank trace gives
\eqref{varch:exptrace}.
\end{proof}

The phase associated to the first $n$ jets in
\eqref{varch:jet} acts by $(-1)^n V_{\tau_n} B_{a,n}(iD)$.
For $\tau_n>0$ the difference $E_P(V_{\tau_n})$ is minus
the projection onto $[0,\tau_n]$. Indeed
$V_{-\tau_n} P V_{\tau_n}$ cuts at $\tau_n$.
For $\tau_n<0$ the difference is the projection onto
$[\tau_n,0]$. For any bounded interval $I$,
\begin{equation}\label{varch:interval}
 \operatorname{Tr}(\ind_I V(f))=|I|f(0).
\end{equation}
To see this take a compact smooth cutoff equal to one on $I$.
Its product with $V(f)$ has Schwartz kernel. Multiplication by
$\ind_I$ preserves trace class, and the diagonal formula follows
by approximating $\ind_I$ by uniformly bounded smooth cutoffs
with common compact support. Thus at finite level the trace is
the sum in \eqref{varch:exptrace} less the volume contribution
$\tau_n f(0)$. Here we used the identity
\begin{equation}\label{varch:cocycle}
 E_P(UV)=V^*E_P(U)V+E_P(V)
\end{equation}
for unitaries $U,V$, and the commutation of multipliers with
$V(f)$.

\subsection{An exact sequence of Sonin spaces}\label{varch:sonblock}

For $a>0$ define
\[
  G_a=P\mathcal U_a|_{\mathcal H_+},\qquad
  C_a=P\mathcal U_a|_{\mathcal H_-},\qquad
  Z_a=\ker G_a .
\]
Let $\Pi_a$ be the orthogonal projection onto $Z_a$ in $L^2(\R)$.
For $k=2a$ a positive integer, Proposition~\ref{varch:rad}
identifies $Z_a$ with the radial Sonin space. Both the
function and its Euclidean Fourier transform vanish inside
the unit ball. The kernel formulation for the real local
factor and its semilocal analogues is studied in
\cite{varch:QI}. Here multiplication by $v$ increases $a$ by
two and hence the Euclidean dimension by four. We first give
the corresponding integral transform for every real $a>0$.

\smallhead{The Hankel transform}
Let $R:L^2(\R_{>0},dr)\to L^2(\R,dx)$ be the unitary map
$Rh(x)=e^{x/2}h(e^x)$. Put
\[
 \mathcal F^{(a)}=R^{-1}J\mathcal U_a R,\qquad
 K_a(r,t)=2\pi\sqrt{rt}\,J_{a-1}(2\pi rt),
\]
where $J_{a-1}$ denotes the Bessel function of the first kind.
The first operator is a unitary involution since
$s_a(-\xi)s_a(\xi)=1$. On functions $h$ supported in $(0,1]$
it has kernel $K_a$. To prove this use
$g_b(t)=t^{a-1/2}e^{-\pi b t^2}$ for $b>0$. We have
\[
 \widehat{Rg_b}(\xi)
   =\tfrac12 b^{-(a-i\xi)/2}\Gamma_\R(a-i\xi),\qquad
 \mathcal F^{(a)} g_b=b^{-a}g_{1/b}.
\]
The same identity holds for integration of $g_b$ against $K_a$.
Indeed the power series is
\[
 K_a(r,t)=
  \sum_{j\ge0}\frac{2(-1)^j\pi^{a+2j}}{j!\,\Gamma(a+j)}
                                (rt)^{a+2j-1/2}.
\]
Integration in $r$ against $g_b(r)$ gives the exponential
series for $b^{-a}g_{1/b}(t)$. With absolute values on the
terms the integral is $b^{-a}t^{a-1/2}e^{\pi t^2/b}$, in
$L^2(0,1)$. Fubini, symmetry of the kernel and self-adjointness
of $\mathcal F^{(a)}$ show that
$\int_0^1 K_a(r,t)h(t)\,dt$ and $\mathcal F^{(a)}h$ have the
same integrals against every $g_b$. Substitution of $r^2$
as variable and uniqueness of the Laplace transform give
equality almost everywhere. The absolute integrability for
every $b>0$ required for uniqueness follows from the preceding
bound and Cauchy--Schwarz.

The operator $C_a$ thus has the same singular values as
the compression of $K_a$ to $(0,1)$. Indeed $R$ takes
$(0,1)$ to the negative half-line in logarithmic coordinates
and $J$ takes that half-line to the positive one. The kernel
on the unit square is Hilbert--Schmidt since it is bounded
in absolute value by a constant times $(rt)^{a-1/2}$.
In particular $\|C_a\|<1$. Otherwise compactness and unitarity
would give a nonzero $h$ supported in $(0,1]$ with transform
supported there as well. The series for $K_a$
expresses its transform as $r^{a-1/2}$ times an entire
function of $r^2$, by locally uniform convergence after
integration. Vanishing on $(1,\infty)$ forces it to vanish
everywhere.

\begin{theorem}\label{varch:sonin}
For every real $a>0$ the map $G_a$ is onto $\mathcal H_+$.
For every integer $m\ge0$, with $B=B_{a,m}(iD)$, there is an
exact sequence
\begin{equation}\label{varch:sonseq}
 0\longrightarrow Z_a\xrightarrow{\ B\ } Z_{a+2m}
   \longrightarrow \mathcal H_+/B\mathcal H_+\longrightarrow0 .
\end{equation}
The last map is restriction of the quotient map. These
inclusions compose under successive shifts of $a$.
\end{theorem}
\begin{proof}
Unitarity gives $G_aG_a^*=1-C_aC_a^*$. This is invertible
since $\|C_a\|<1$, proving surjectivity.

The recursion for $\Gamma_\R$ gives
\begin{equation}\label{varch:shift}
              \mathcal U_{a+2m}B=(-1)^m \mathcal U_a .
\end{equation}
Consequently $B Z_a=Z_{a+2m}\cap B\mathcal H_+$.
Given $u\in\mathcal H_+$, choose $v\in\mathcal H_+$ with
$G_a v=(-1)^m P\mathcal U_{a+2m}u$. Then $u-Bv$ belongs to $Z_{a+2m}$
and represents the prescribed class. Composition follows
by multiplication of the factors in order.
\end{proof}

The quotient on the right of \eqref{varch:sonseq} carries
the right shift semigroup of Lemma~\ref{varch:finite}.
We transport it through the induced isomorphism on the
quotient of the two Sonin spaces. This argument uses the
invariance of $B\mathcal H_+$ under right shifts. It requires
no translation invariance of $Z_a$ or $Z_{a+2m}$.

\smallhead{Two projections and the prolate spectrum}
In the Euclidean case of \eqref{varch:sonseq}, increasing
$k=2a$ by four raises the Bessel order in $K_a$
by two and leaves one new quotient line.
The prolate problem instead varies the radius at fixed dimension
\cite{vcomp:SP,vcomp:CM,ACL}. The following calculation explains
which part of that comparison is visible to the Sonin projection.

On even functions of one real variable let $P_L$ cut to
$[-L,L]$, let $\mathcal F$ be the self-dual Fourier transform
and put $\widehat P_L=\mathcal F P_L\mathcal F$.
If $P_Lv=v$ and $P_L\mathcal F v=\chi v$ for a unit vector
$v$, then $\chi$ is real and $0<|\chi|<1$. Indeed the
Fourier transform of a compactly supported vector extends
to an entire function. Either endpoint would force it to
vanish on an interval, hence everywhere. On the resulting
two-dimensional block one has
\[
  (2-P_L-\widehat P_L)(v\pm\mathcal Fv)
                    =(1\mp\chi)(v\pm\mathcal Fv).
\]
Indeed $\widehat P_L v=\chi\mathcal Fv$. The smaller eigenvalue
is $1-|\chi|$, in the Fourier eigenspace of sign
$\operatorname{sgn}\chi$. For the even prolate indices these
signs correspond to $0$ and $2$ modulo four, respectively
\cite[\S2.5]{ACL}. On the common kernel of the projections
the operator is exactly $2$. Subtracting the identity therefore
leaves a positive Sonin contribution and a signed contribution
from the two-dimensional blocks. This is the splitting used
in Section~\ref{vck:semilocal}. Section~\ref{ram:son}
expands the Sonin contribution on the negative prolate
spectrum. Appendix~\ref{ram:ap} relates the concentration
factors in these blocks to the analytic connection
problem of \cite{ram:frrt,ram:rrtf,ram:rrt}.

\subsection{The defect of duality and its residue pairing}

We recall the two lattices in \cite[Theorem~26.4,
(26.7)--(26.9)]{IV}. Let $H$ have
the real Frobenius $c_\infty$ interchanging the Hodge types.
Group the types $(p_i,q_i)$ and $(q_i,p_i)$ with $p_i\le q_i$,
counting a diagonal type only once. Decompose each such
space by $c_\infty$, and denote the nonzero sign spaces by
$W_i$, with signs $\varepsilon_i$. The corresponding spaces of
$H^\dagger=H^\vee(1)$ are $W_i^\dagger=W_i^\vee\otimes\C(1)$.
Define
\[
 d_i=\min\{j\ge-p_i:(-1)^j=\varepsilon_i\},\qquad
 e_i=\min\{j\ge q_i+1:(-1)^j=-\varepsilon_i\}.
\]
Here the minima are over integers. The invariant lattice of $H$
has summands $w^{d_i}W_i\C[[v]]$, $v=w^2$. Its dual into
$w\C(1)[[v]]$ starts at $w^{1-d_i}$ on $W_i^\dagger$, whereas
the invariant lattice of $H^\dagger$ starts at $w^{e_i}$.
The parity of $e_i$ equals the parity of $1-d_i$ and
$e_i\ge q_i+1\ge p_i+1\ge 1-d_i$. Thus the second lattice
really is contained in the first. Their quotient is
\[
 Q_\infty(H)=\bigoplus_i
   W_i^\dagger\otimes w^{1-d_i}\bigl(\C[[v]]/(v^{m_i})\bigr),
       \qquad m_i=(d_i+e_i-1)/2\in\Z_{\ge0},
\]
with truncation in each free summand. Let $N_\infty$ act
by the exponent of $w$.

\begin{corollary}\label{varch:defect}
Choose $\sigma\in\R$ large enough that
$a_i=\sigma+1-d_i>0$ for every $i$. There is an isomorphism
\begin{equation}\label{varch:quot}
 \bigoplus_i W_i^\dagger\otimes
       \frac{Z_{\sigma+e_i}}{B_{a_i,m_i}(iD) Z_{a_i}}
 \ \simeq\ Q_\infty(H).
\end{equation}
It respects the transported semigroup on the left and
$e^{-t(\sigma+N_\infty)}$ on the right. It is natural for
maps preserving the types and signs. The coefficient of
$w^{-1}$ in the residue pairing with $Q_\infty(H^\dagger)$
has, on representatives of corresponding summands, the
integral kernel
\begin{equation}\label{varch:link}
 e^{-a_i x-a'_i y}
      \sum_{j=0}^{m_i-1}e^{-2jx-2(m_i-1-j)y},\qquad x,y\ge0 ,
\end{equation}
where $a'_i=\sigma'+1-e_i>0$ for the other real shift
$\sigma'$. The coefficient vectors are paired by evaluation
into $\C(1)$ as in \cite[Corollary~26.8]{IV}.
\end{corollary}
\begin{proof}
We have $a_i+2m_i=\sigma+e_i$. Apply
\eqref{varch:sonseq} and send a representative $u$ to
\[
      w^{1-d_i}\sum_{j<m_i}\mathfrak L_{a_i+2j}(u)v^j.
\]
This is an isomorphism by Lemma~\ref{varch:finite} and has the
specified action. It operates independently of any basis of
$W_i^\dagger$. For the other quotient the two exponents
$d_i,e_i$ interchange. A pair of coefficients contributes
to the residue precisely when $j+j'=m_i-1$. Substituting
the Laplace evaluations gives \eqref{varch:link}. This pairing
is perfect since both lists of evaluations are independent
coordinates. Under the two semigroups it scales by
$e^{-t(\sigma+\sigma'-1)}$, in agreement with the sum $-1$
of the unshifted exponents.
\end{proof}

\smallhead{The finite divisor of the duality defect}
The same calculation identifies a polynomial whose
Newton--Cramer distribution is the return trace on the
defect in \eqref{varch:quot}. Put
\[
 H_\sigma(s)=
   \prod_i\left(
    \frac{\Gamma_\R(s+\sigma+e_i)}{\Gamma_\R(s+a_i)}
          \right)^{\dim W_i} .
\]
Each ratio is $(2\pi)^{-m_i}\prod_{j<m_i}(s+a_i+2j)$
by the gamma recursion, giving the shifted determinant in
\cite[Proposition~26.7, (26.13)]{IV}. Thus for $t>0$
\[
 \mathcal N[H_\sigma](t)
   =\operatorname{Tr}\big(e^{-t(\sigma+N_\infty)}
                             \mid Q_\infty(H)\big).
\]
Using the continuous right limit of this finite sum, one
has for tests meeting the origin
\[
 \sum_i (\dim W_i)\big(\mathcal A_{a_i}(f)
                  -\mathcal A_{\sigma+e_i}(f)\big)
   =\int_0^\infty \mathcal N[H_\sigma](t) f(t)\,dt ,
\]
since the common terms at zero in \eqref{varch:contact} cancel.
The length of the defect is the degree of $H_\sigma$.

For example, the first cohomology of an elliptic curve over
$\Q$ has $d_i=0,1$ and $e_i=3,2$ in the corresponding order.
Both lengths are one. At $\sigma=1$ the two inclusions in
\eqref{varch:quot} go from dimension four to eight and from
dimension two to six in the Euclidean Fourier models.
Their one-dimensional quotients have rates $2$ and $1$.
Removing the common shift leaves the weights $1,0$ of the
finite correction.

The shift matters. A comparison made only with the unitary
phases at an arbitrary centre can lose information.
A linear factor with parameter zero would give the constant
phase $-1$ away from zero, and two opposite parameters would
give reciprocal factors. Positive parameters retain every
elementary divisor.

\subsection{The Sonin quotient of a pair of lattices}

For duality the two lattices come with corresponding summands.
In a tensor product the decompositions of the source and target
can differ. We now realize the finite tensor correction of
\cite[Proposition~26.9]{IV} without choosing a simultaneous
splitting of two filtrations.

Let $S\subset T$ be two homogeneous $\C[[v]]$-lattices with
$S[1/v]=T[1/v]$, where $v=w^2$. Treat the two parities of
the weights separately. Fix a parity that occurs and identify
the homogeneous spaces of the localization in that parity
by multiplication by powers of $v$. In the resulting finite dimensional space $E$
the two lattices give increasing filtrations $S(k)\subset T(k)$,
where $k$ varies in this parity in steps of two. Both are zero
for $k$ sufficiently negative and equal $E$ for $k$ sufficiently
positive. Thus the quotient in weight $k$ is $T(k)/S(k)$,
and $v$ acts by the maps induced by inclusion at weight $k+2$.

Choose a Hermitian metric on $E$. Let $k_0$ be the first jump of
$T$ and take $\sigma$ real with $\sigma+k_0>0$. For $F=S,T$
write $P_{F,k}$ for the projection onto $F(k)\ominus F(k-2)$.
On $L^2(\R,E)$ form the unitary multipliers
\[
 \mathcal U_F=\sum_{k\ge k_0}P_{F,k}\mathcal U_{\sigma+k},\qquad
 D_F=\sum_{k\ge k_0} P_{F,k}(-1)^{m_k}B_{\sigma+k_0,m_k}(iD),
 \qquad m_k=(k-k_0)/2 .
\]
Use $\mathcal H_\pm$ for the vector-valued half-lines, and put
$G_F=P\mathcal U_F|_{\mathcal H_+}$, $Z_F=\ker G_F$.
By \eqref{varch:shift}, $\mathcal U_F D_F=\mathcal U_{\sigma+k_0}I_E$.
In particular the operator
\[
                 B_{S,T}=D_SD_T^*=\mathcal U_S^*\mathcal U_T
\]
is unchanged if one takes a smaller common starting index
with positive shifted parameter. For three
nested lattices $S\subset T\subset T'$ with the same metric
we have $B_{S,T}B_{T,T'}=B_{S,T'}$ whenever the shifts are defined.

\begin{theorem}[A pair of filtrations]\label{e2:tensor}
The operator $B_{S,T}$ maps $\mathcal H_+$ into itself and
there is an exact sequence
\[
 0\longrightarrow Z_T\xrightarrow{\ B_{S,T}\ }Z_S
   \longrightarrow\bigoplus_k T(k)/S(k)\longrightarrow0 .
\]
The right shifts on $\mathcal H_+/B_{S,T}\mathcal H_+$,
transported to the Sonin quotient $Z_S/B_{S,T}Z_T$,
act on the last space by $e^{-t(\sigma+k)}$ on weight $k$.
\end{theorem}

\begin{proof}
Put $e_k^-(x)=\ind_{\{x<0\}}e^{(\sigma+k)x}$. Then
\begin{equation}\label{e2:flag-space}
 D_F^*\mathcal H_+=\mathcal H_+\oplus
              \sum_{k\ge k_0} e_k^- F(k)^\perp .
\end{equation}
Indeed, for the scalar Blaschke multiplier $B=B_{a,m}(iD)$ of
Lemma~\ref{varch:finite} we have $JBJ=B^*$. Reflecting
$B\mathcal H_+=\mathcal H_+\ominus K_{a,m}$ and taking
orthogonal complements in $L^2(\R)$ gives
$B^*\mathcal H_+=\mathcal H_+\oplus JK_{a,m}$.
Apply this on each jump of $F$. The factor at a jump of
index $l$ contributes exactly the exponentials $e_k^-$
with $k_0\le k<l$. The jump spaces with $l>k$ sum to
$F(k)^\perp$. The sum in \eqref{e2:flag-space} is finite
and direct by linear independence of the exponentials,
even though they need not be orthogonal.

Since $T(k)^\perp\subset S(k)^\perp$, \eqref{e2:flag-space}
gives $D_T^*\mathcal H_+\subset D_S^*\mathcal H_+$, as required
for $B_{S,T}\mathcal H_+\subset\mathcal H_+$. Now
$G_SB_{S,T}=G_T$. Given $u\in\mathcal H_+$, choose $v_0$ with
$G_Tv_0=G_Su$ by Theorem~\ref{varch:sonin} on the jump spaces.
Then $u-B_{S,T}v_0\in Z_S$. Restriction of the quotient map gives
the first of the isomorphisms
\[
 \frac{Z_S}{B_{S,T}Z_T}
 \simeq\frac{\mathcal H_+}{B_{S,T}\mathcal H_+}
 \xrightarrow[\ \simeq\ ]{D_S^*}
 \frac{D_S^*\mathcal H_+}{D_T^*\mathcal H_+}
 \simeq\bigoplus_k\frac{S(k)^\perp}{T(k)^\perp}
 \simeq\bigoplus_k\frac{T(k)}{S(k)} .
\]
The last arrow projects to $T(k)$ and passes to the quotient.
Its kernel before dividing by $T(k)^\perp$ is precisely
$T(k)^\perp$, since $S(k)\subset T(k)$. Every class has a
representative in $T(k)\ominus S(k)$, proving surjectivity.
All the multipliers commute with translations. Modulo
$\mathcal H_+$, the right shift $V_{-t}$ multiplies $e_k^-$
by $e^{-(\sigma+k)t}$. This proves the assertion about the
transported action.
\end{proof}

The action of $v$ can also be read on the coefficients in
\eqref{e2:flag-space}. Lower the index of $e_k^-$ by two, killing
the term at $k_0$. This descends to the quotient of the two
sums since their coefficient spaces decrease with $k$.
Equip the quotient with the orthogonal sum of the coefficient
metrics on $E_k=T(k)\ominus S(k)$. In these coordinates the
lowering map from $E_{k+2}$ to $E_k$ is orthogonal projection
onto $E_k$. Its adjoint in this metric is projection from
$E_k$ to $E_{k+2}$, exactly the map induced by $v$ on $T/S$.
Thus one can retain the elementary divisors as well as the
character. This adjoint uses the coefficient metric. We make no
identification of that metric with the Hilbert quotient metric.

\smallhead{The tensor correction}
For two Hodge structures $H,K$ with real Frobenius take
\[
 T=\mathcal L(H\otimes K),\qquad
 S=\im\big(\mathcal L(H)\otimes_{\C[[v]]}\mathcal L(K)
                                     \longrightarrow T\big)
\]
as in \cite[(26.6)]{IV}, using the invariant lattices above.
Add the two parities and write $Q(H,K)=T/S$.
Let $d_i(H)$ run over the initial exponents with their
multiplicities and put
$\mathcal F_H(q,Z)=\prod_i(1-q^{d_i(H)}Z)$.
The ghost of index one of a series $P$ with constant term
one is $w_1(P)=[Z](-ZP'/P)$, with differentiation in $Z$.
For $q=e^{-t}$, $t>0$, the trace on the quotient of
Theorem~\ref{e2:tensor} is
\[
 \operatorname{Tr}\big(e^{-t(\sigma+N_\infty)}\mid Q(H,K)\big)
   =\frac{e^{-\sigma t}}{1-q^2}\,
          w_1\!\left(\frac{\mathcal F_{H\otimes K}}
                          {\mathcal F_H\star\mathcal F_K}\right).
\]
Indeed the source generators start at $d_i(H)+d_j(K)$.
Multiplication of ghosts under the eñe product gives the
sum of the corresponding monomials. Subtracting these from
the target character and summing each tower gives the
formula of \cite[Proposition~26.9]{IV}. This trace is independent
of the Hermitian metric. It extends continuously to time zero.
The integral of this trace against $f(t)$ on the half-line
equals the difference of the sums in \eqref{varch:contact}
for target and source, in that order. Both subtractions
at zero cancel since the two lattices have equal rank.

For $H=K=H^1$ of an elliptic curve the source starts at
$0,1,1,2$. On the target, types $(2,0)$ and $(0,2)$ give
$0,1$ together, and type $(1,1)$ has both signs, giving
$-1,0$. The character difference divided by $1-q^2$ is thus
$q^{-1}+1$. For $\sigma>1$ the shifted
trace is $e^{-(\sigma-1)t}+e^{-\sigma t}$. Its Laplace
transform is the negative logarithmic derivative of the
gamma quotient
\[
 \frac{\Gamma_\R(s+\sigma-1)\Gamma_\R(s+\sigma)}
      {\Gamma_\R(s+\sigma+1)\Gamma_\R(s+\sigma+2)}
       =\frac{(2\pi)^2}{(s+\sigma-1)(s+\sigma)} .
\]

\secmark{The subtraction at zero as a projection}{Subtraction at zero}\label{varch:subtraction}

There is an alternative to introducing the interval in
\eqref{varch:interval} by the scalar normalization of the
finite determinant. One can retain the Sonin projection of
the remaining towers. The following limit measures exactly
how far the two operations differ after integration of the flow.

\begin{theorem}\label{varch:asymp}
Let $a>0$ and $f\in C_c^\infty(\R)$.
For $A=a+2n$ and $n>\pi$ let $M_n$ be multiplication by
$\ind_{[0,\tau_n]}$, with $\tau_n=\log(n/\pi)$.
Then $\Pi_A V(f)$ is trace class and
\begin{align}
 \operatorname{Tr}\bigl(\Pi_A V(f)\bigr)
   &=\tau_n f(0)+O_{a,f}(n^{-1}),\label{varch:vol}\\
 \lim_{n\to\infty} n^{1/3}\|(\Pi_A-M_n)V(f)\|_1
   &=c_* \|f\|_{L^2(\R)},\qquad
 c_*^2=\int_\R\frac{|e^{iu^3/24}-1|^2}{u^2}
                                  \frac{du}{2\pi}.\label{varch:sharp}
\end{align}
In trace norm the difference in \eqref{varch:sharp} is
a rank at most one operator up to an error $O_{a,f}(n^{-1})$.
\end{theorem}

\begin{proof}
\smallhead{Compression to the unit interval}
Use the blocks $G_A,C_A$ of $\mathcal U_A$ from
Theorem~\ref{varch:sonin}. Put
$v_A=\pi^A/\Gamma(1+A)$, the volume of the Euclidean unit
ball when $2A$ is an integer. Then
\begin{equation}\label{varch:ball}
                        \|C_A\|_1\le e^{2\pi}v_A .
\end{equation}
Indeed the series for $K_A$ in Section~\ref{varch:sonblock}
expresses the compression on $0<r,t<1$ as a sum of rank one
operators of trace norms
\[
  \frac{\pi^{A+2j}}{(A+2j)j!\,\Gamma(A+j)}=v_A b_j(A),\qquad
  b_0(A)=1 .
\]
For $j\ge1$ one has
\[
 b_j(A)=\frac{\pi^{2j}}{j!(A+2j)\prod_{l=1}^{j-1}(A+l)}
                         \le\frac{\pi^{2j}}{(j!)^2}.
\]
The sum of these bounds, including the first term, is at most
$e^{2\pi}$. This proves \eqref{varch:ball}, since the compression
and $C_A$ have the same singular values. The bound decreases
faster than every power of $1/n$ by
$v_{A+2}/v_A=\pi^2/((A+1)(A+2))$.

On $\mathcal H_+\oplus\mathcal H_-$ the operator
$E_P(\mathcal U_A)+\Pi_A$ has diagonal blocks $G_A^*G_A-1+\Pi_A$
and $C_A^*C_A$ and off-diagonal blocks $G_A^*C_A$ and
its adjoint. Since $G_A$ is onto, its polar decomposition
identifies the first block away from the kernel with
$-C_A C_A^*$. Put $R_A=E_P(\mathcal U_A)+\Pi_A$. Since $\Pi_A$ projects
onto the kernel of $G_A$ in $\mathcal H_+$, squaring gives
\[
 R_A^2=
 \begin{pmatrix}
  1-\Pi_A-G_A^*G_A & 0\\
  0 & C_A^*C_A
 \end{pmatrix}.
\]
The two blocks have the same nonzero spectrum with
multiplicity by the preceding polar decomposition. Thus
\begin{equation}\label{varch:small}
       \|E_P(\mathcal U_A)+\Pi_A\|_1=2\|C_A\|_1 .
\end{equation}
In particular
$\Pi_A V(f)$ is trace class by \eqref{varch:both}.

\smallhead{The phase after translation}
Set $T_n(\xi)=e^{-i\xi\tau_n} s_A(\xi)$ and $W_n=T_n(D)$.
Write $T_n=e^{i\theta_n}$ with $\theta_n(0)=0$.
Subtract the linear term in the finite gamma products in
\eqref{varch:jet} and take the limit in their length. This gives
\begin{equation}\label{varch:theta}
 \theta_n(\xi)=\delta_n\xi+
      2\sum_{j\ge0}\left(\frac{\xi}{A+2j}
                         -\arctan\frac{\xi}{A+2j}\right),
\end{equation}
where
\[
  \delta_n=\lim_{r\to\infty}
    \left(\log(r/n)-\sum_{j<r}\frac{1}{n+a/2+j}\right)
              =O_a(n^{-1}).
\]
The bound follows by comparison with the integral of the
decreasing function $(n+a/2+x)^{-1}$. Since
$|s-\arctan s|\le |s|^3/3$, we get
\begin{equation}\label{varch:phasebd}
 |T_n(\xi)-1|\le
  \min\{2,C_a(|\xi|/n+|\xi|^3/n^2)\}.
\end{equation}
All derivatives of $n(T_n-1)$ have uniform polynomial bounds.
Indeed the first derivative of the phase is
$O_a(n^{-1}+\xi^2/n^2)$ and derivatives of order $r\ge2$
are $O_{a,r}(n^{1-r})$ by summation of $(A+2j)^{-r}$.
By \eqref{varch:cocycle}
\begin{equation}\label{varch:reduce}
 E_P(\mathcal U_A)=-M_n+V_{-\tau_n}E_P(W_n)V_{\tau_n}.
\end{equation}
The trace of $E_P(W_n)V(f)$ is $O_{a,f}(n^{-1})$ by
\eqref{varch:phase}. Equations \eqref{varch:interval},
\eqref{varch:small} and \eqref{varch:reduce} give
\eqref{varch:vol}.

\smallhead{The jump of the cut}
It remains to evaluate the trace norm of $[P,W_n]V(f)$,
by \eqref{varch:small}, \eqref{varch:reduce} and unitarity.
Use $b=P-\chi$ again. Then
\[
 [P,W_n]V(f)=[\chi,W_n]V(f)+b(W_n-1)V(f)
                                    -(W_n-1)bV(f).
\]
The first term is $O_{a,f,\chi}(n^{-1})$ in trace norm
by the kernel proof of Lemma~\ref{varch:cut} applied to
$n(T_n-1)$. For the second, apply \eqref{varch:osc} to
$b(x)e^{ix\eta}(T_n(\eta)-1)F(i\eta)$, with the same bound.

Choose a compact smooth function $r_0$ equal to one near zero
and put $r=P r_0$. Write $\lambda_f(u)=(V(f)u)(0)$.
It has norm $\|f\|_2$ as a linear functional. We claim
\begin{equation}\label{varch:lead}
 [P,W_n]V(f)=-\bigl((W_n-1)r\bigr)\otimes\lambda_f
                           +O_1(n^{-1}),
\end{equation}
where $O_1$ denotes trace norm error for fixed $a,f,\chi,r_0$.
Indeed $bV(f)-r\otimes\lambda_f$ has kernel
\[
   G(x,\eta)=\bigl(b(x)e^{ix\eta}-r(x)\bigr)F(i\eta).
\]
The jump at zero cancels for every $\eta$. The same is true
after differentiation in $\eta$. The functions of $x$ are
piecewise smooth with common compact support. Two integrations
by parts, allowing a jump in the first derivative, therefore give
\[
 \left|(1+\eta^2-\partial_\eta^2)\widehat G(\xi,\eta)\right|
           \le C_{f,\chi,r_0}\,(1+\xi^2)^{-1}(1+\eta^2)^{-1},
\]
where the transform is in $x$ alone. The bound in $\eta$
uses rapid decrease of $F(i\eta)$ and its derivatives.
By \eqref{varch:phasebd}, splitting at $|\xi|=n^{2/3}$,
\[
  \int_\R\frac{|T_n(\xi)-1|^2}{(1+\xi^2)^2}\,d\xi
       =O_a(n^{-2}).
\]
On the inner interval the linear term contributes $O(n^{-2})$,
and the cubic term costs $O(n^{-4}\int_0^{n^{2/3}}\xi^2d\xi)$.
The outer integral is $O(n^{-2})$ by the constant bound.
Equation \eqref{varch:osc} now proves \eqref{varch:lead}.

\smallhead{The cubic limit}
For fixed $u$ one has
\[
      \theta_n(n^{2/3}u)\longrightarrow u^3/24 .
\]
In fact $\sum_{j\ge0}(A+2j)^{-3}=1/(16n^2)+O_a(n^{-3})$
by integral comparison, while the fifth-order remainder of
\eqref{varch:theta} is $O_{a,u}(n^{10/3}n^{-4})$.
Also $\widehat r(\xi)=1/(i\xi)+O_{r_0}(|\xi|^{-2})$ at
infinity by integration by parts on the positive half-line.
Plancherel and $\xi=n^{2/3}u$ give
\[
 n^{2/3}\|(W_n-1)r\|_2^2
 =\int_\R |T_n(n^{2/3}u)-1|^2
          |n^{2/3}\widehat r(n^{2/3}u)|^2\,\frac{du}{2\pi}
 \ \longrightarrow\ c_*^2 .
\]
An integrable majorant is $C\min(1,|u|^{-2})$ by
\eqref{varch:phasebd} and $|\widehat r(\xi)|\le C/(1+|\xi|)$.
The limiting integral is strictly positive.
The trace norm of the rank one term in \eqref{varch:lead}
is the product of the two norms, which proves
\eqref{varch:sharp}.
\end{proof}

\begin{corollary}\label{varch:renorm}
For $a>0$,
\begin{align*}
 \mathcal A_a(f)+\mathcal A_a(\check f)
    =\lim_{n\to\infty}\biggl(
       \sum_{j<n}\int_\R e^{-(a+2j)|t|} f(t)\,dt
                    -\operatorname{Tr}(\Pi_{a+2n} V(f))\biggr).
\end{align*}
The error is $O_{a,f,M}(n^{-M})$ for each $M>0$.
\end{corollary}
\begin{proof}
By \eqref{varch:shift} and \eqref{varch:cocycle} the trace for
$\mathcal U_a$ is exactly the sum of that for $B_{a,n}(iD)$ and that
for $\mathcal U_{a+2n}$, since both commute with $V(f)$. Apply
\eqref{varch:exptrace}, \eqref{varch:ball} and \eqref{varch:small}.
\end{proof}

This formula uses the complementary Sonin space at the
parameter prescribed by the next jet. The polynomial rate in
\eqref{varch:sharp} concerns its replacement by an interval.
Both operations are local at infinity. In particular the
difference of traces here gives no general positivity
statement for the global distribution.

\subsection{The successive one-dimensional quotients}

The finite correction can also be followed one weight at a
time. This gives a trace class expansion before integration
of the flow. For a unit vector $u$ let $[u]$ denote the
orthogonal projection onto its span. For $\lambda>0$ set
\[
  k_\lambda(x)=\sqrt{2\lambda}\,\ind_{[0,\infty)}(x)e^{-\lambda x},
  \qquad B_\lambda=B_{\lambda,1}(iD).
\]
Choose the unit vector $g_\lambda$ spanning
$Z_{\lambda+2}\ominus B_\lambda Z_\lambda$ with
$\mathfrak L_\lambda(g_\lambda)>0$. The choice exists and
is unique by \eqref{varch:sonseq}. The two vectors describe
the same one-dimensional quotient, first in $\mathcal H_+$
and then inside the radial Sonin space, with their respective
unit norm normalizations.

\begin{theorem}\label{varch:series}
For $a>0$ let $\lambda_j=a+2j$ and
$B^{(j)}=B_{a,j+1}(iD)$. Then
\begin{align}
 E_P(\mathcal U_a)+\Pi_a
   &=\sum_{j\ge0} (B^{(j)})^*
       \bigl([k_{\lambda_j}]-[g_{\lambda_j}]\bigr) B^{(j)},
                                                    \label{varch:rank}\\
 \|[k_\lambda]-[g_\lambda]\|_1
   &\le 2\|C_\lambda\|\le 2e^{2\pi}v_\lambda.
                                                    \label{varch:tail}
\end{align}
Here $C_\lambda=P\mathcal U_\lambda|_{\mathcal H_-}$ and the unindexed
norm is the operator norm. In particular \eqref{varch:rank}
converges absolutely in trace norm and its trace is zero.

For $c_f=f*\widetilde f$, $\widetilde f(t)=\overline{f(-t)}$,
the real contribution with the sign of the Weil form is
\begin{equation}\label{varch:Weil}
\begin{aligned}
 -\mathcal A_a(c_f)-\mathcal A_a(\check c_f)
   &=\|V(f)\Pi_a\|_{\rm HS}^2\\
   &\quad+\sum_{j\ge0}\left(
     \|V(f)g_{\lambda_j}\|_2^2-\|V(f)k_{\lambda_j}\|_2^2\right).
\end{aligned}
\end{equation}
The tail from $j=n$ has absolute value bounded by
$2e^{2\pi}\|f\|_{L^1}^2\sum_{j\ge n}v_{\lambda_j}$.
\end{theorem}
\begin{proof}
Put $R_\lambda=E_P(\mathcal U_\lambda)+\Pi_\lambda$.
The identity $B_\lambda P B_\lambda^*=P-[k_\lambda]$ and
$\Pi_{\lambda+2}=B_\lambda\Pi_\lambda B_\lambda^*+[g_\lambda]$
give, by \eqref{varch:shift},
\[
  B_\lambda R_\lambda B_\lambda^*
       =R_{\lambda+2}+[k_\lambda]-[g_\lambda].
\]
After $n$ iterations the difference between $R_a$ and the
sum over $0\le j<n$ is exactly
\[
       B_{a,n}(iD)^* R_{a+2n} B_{a,n}(iD).
\]
Its trace norm tends to zero by \eqref{varch:small} and
\eqref{varch:ball}. For absolute convergence observe also that
the successive values of $v_\lambda$ in \eqref{varch:tail} have ratio
$\pi^2/((\lambda+1)(\lambda+2))$. Thus the following
individual bound suffices even before cancellation between
different weights.
For the individual bound, abbreviate $A=G_\lambda$,
$C=C_\lambda$, $B=B_\lambda$ and $k=k_\lambda$.
Since $B^*k\in\mathcal H_-$,
\[
   \|G_{\lambda+2}k\|_2=\|P\mathcal U_\lambda B^*k\|_2\le\|C\|.
\]
Set $v=A^*(AA^*)^{-1} G_{\lambda+2}k$. Then
$v\perp Z_\lambda$ and
$\|v\|_2\le\|C\|/\sqrt{1-\|C\|^2}$ since $AA^*=1-CC^*$.
By \eqref{varch:shift}, $k+Bv$ belongs to $Z_{\lambda+2}$
and is orthogonal to $B Z_\lambda$. Its normalized vector is
$g_\lambda$ since $\mathfrak L_\lambda$ vanishes on the
second term. As $k\perp Bv$, the difference of the two rank
one projections has trace norm
$2\|v\|_2/\sqrt{1+\|v\|_2^2}\le 2\|C\|$, by the two-dimensional
matrix calculation. This proves \eqref{varch:tail}.

Multiply \eqref{varch:rank} by $V(c_f)=V(f)^* V(f)$ and take
traces. The unitaries $B^{(j)}$ commute with this multiplier.
The operator $\Pi_a V(c_f)$ is trace class by
\eqref{varch:small} and \eqref{varch:both}, so its compression
to $Z_a$ has the stated Hilbert--Schmidt interpretation.
The trace norm bound gives the tail estimate.
\end{proof}

\begin{corollary}\label{varch:exacttail}
Put $A=a+2n$, $v_A=\pi^A/\Gamma(1+A)$, and let $T_n$
denote the tail of \eqref{varch:rank} starting at $j=n$.
Then
\[
 \|T_n\|_1=2\|C_A\|_1,\qquad
 \left|\frac{\|C_A\|_1}{v_A}-1\right|\le e^{\pi^2/A}-1,
 \qquad \|[k_A]-[g_A]\|_1\sim 2v_A .
\]
The corresponding signed tail of \eqref{varch:Weil}
has absolute value at most $\|f\|_{L^1}^2\|C_A\|_1$.
More precisely, as $A\to\infty$,
\[
 \frac{\|C_A\|_1}{v_A}
   =1-\frac{\pi^2}{A+2}
       +\frac{\pi^4}{2(A+1)(A+4)}+O(A^{-3}).
\]
\end{corollary}
\begin{proof}
Iteration identifies $T_n$ unitarily with
$R_A=E_P(\mathcal U_A)+\Pi_A$. The norm identity follows
from \eqref{varch:small}. Since $\operatorname{Tr}T_n=0$, the positive and negative
parts each have trace $\|C_A\|_1$. Apply
$0\le V(c_f)\le\|f\|_{L^1}^2$ to obtain the signed estimate.

Write $b_j=b_j(A)$ as in the proof of \eqref{varch:ball}.
The bound $b_j\le(\pi^2/A)^j/j!$ for $j\ge1$ gives the
stated inequality for $\|C_A\|_1/v_A$ by comparison to the
first rank one term. Since $T_n-T_{n+1}$ is unitarily
equivalent to $[k_A]-[g_A]$ and $v_{A+2}/v_A\to0$, the
asymptotic for the individual term follows as well.

For the expansion use the unit vectors
$u_\lambda(r)=\sqrt{2\lambda}\,r^{\lambda-1/2}$ on $(0,1)$. The compression of
$\mathcal F^{(A)}$ divided by $v_A$ is the self-adjoint operator
\[
             \sum_{j\ge0}(-1)^j b_j [u_{A+2j}].
\]
The trace norm from $j=3$ on is $O(A^{-3})$. The sum through
$j=2$ has negative part of trace $O(A^{-3})$. Indeed the term
at $j=2$ is positive, while the first two terms together have
trace $1-b_1$ and determinant on their span
\[
 -b_1\bigl(1-|\langle u_A,u_{A+2}\rangle|^2\bigr)
                       =-b_1/(A+1)^2 .
\]
For large $A$ their positive eigenvalue is at least $1-b_1$,
so the negative eigenvalue is $O(A^{-3})$ in absolute value.
Adding the positive third term can only decrease the trace
of the negative part, by the min--max principle.
The trace norm through $j=2$ is consequently
$1-b_1+b_2+O(A^{-3})$. This proves the expansion.
\end{proof}

At $a=1/2$ the first term of \eqref{varch:Weil} is the trace
on even functions which vanish, together with their Fourier
transforms, on the unit interval in radius. The series gives
the correction by comparing the two norms on each successive
quotient. For $f\ne0$ the two nonnegative series diverge separately.
Indeed Plancherel and dominated convergence give
\[
  \lambda\|V(f)k_\lambda\|_2^2
  =\int_\R\frac{2\lambda^2}{\lambda^2+\xi^2}
                   |F(i\xi)|^2\,\frac{d\xi}{2\pi}
          \ \longrightarrow\ 2\|f\|_2^2 .
\]
The same limit holds for $g_\lambda$ by \eqref{varch:tail}.
This explains why the comparison is made on each quotient
before summation.

\subsection{The complete expansion of the trace at zero}

The term of order $1/n$ in \eqref{varch:vol} can be absorbed
into the length of the interval. This also separates the
higher derivatives of the test at the origin.

\begin{proposition}\label{e2:interval}
Let $a>0$, $A=a+2n$ and $f\in C_c^\infty(\R)$. Write
$\psi=\Gamma'/\Gamma$ and
$\tau_n^*=\psi(n+a/2)-\log\pi$. For any fixed integer $m\ge0$,
\[
 \operatorname{Tr}\bigl(\Pi_A V(f)\bigr)
   =\tau_n^*f(0)-2\sum_{r=1}^m f^{(2r)}(0)
            \sum_{j\ge0}(A+2j)^{-2r-1}+O_{a,f,m}(n^{-2m-2}).
\]
In particular
\[
 \operatorname{Tr}\bigl(\Pi_A V(f)\bigr)
      =\tau_n^* f(0)-\frac{f''(0)}{8n^2}+O_{a,f}(n^{-3}).
\]
For large $n$ one may replace $M_n$ in \eqref{varch:sharp}
by multiplication by $\ind_{[0,\tau_n^*]}$ with the same limit,
where
\[
                   c_*^2=\frac{\sqrt3\,\Gamma(2/3)}
                                    {\pi\,24^{1/3}} .
\]
\end{proposition}
\begin{proof}
The logarithmic derivative of Euler's limit gives
$\tau_n+\delta_n=\tau_n^*$, with $\delta_n$ as in
\eqref{varch:theta}. Put $\mu_j=A+2j$.
By \eqref{varch:small} and \eqref{varch:ball}, replacing
$\Pi_A$ by $-E_P(\mathcal U_A)$ introduces an error in the
trace of at most $2e^{2\pi}v_A\|f\|_{L^1}$. The formula
\eqref{varch:phase} for this negative of the cut operator
uses the positive derivative of the argument of $s_A$.
From \eqref{varch:theta} this derivative is
\[
  \tau_n^*+2\sum_{j\ge0}\frac{\xi^2}{\mu_j(\mu_j^2+\xi^2)}
  =\tau_n^*+2\sum_{r=1}^m (-1)^{r-1}\xi^{2r}
                    \sum_{j\ge0}\mu_j^{-2r-1}+R_m(\xi),
\]
where $|R_m(\xi)|\le 2|\xi|^{2m+2}\sum_{j\ge0}\mu_j^{-2m-3}$
by finite geometric division. Integrate against
$F(i\xi)\,d\xi/(2\pi)$. The contribution of $\xi^{2r}$ is
$(-1)^r f^{(2r)}(0)$ by Fourier inversion. Rapid decay of $F$
on this line and integral comparison of the last sum give
the asserted remainder. Taking $m=1$ and using
$\sum_j\mu_j^{-3}=1/(16n^2)+O_a(n^{-3})$ proves the second
formula.

With the new interval the translated symbol is
$e^{-i\xi\tau_n^*}s_A(\xi)$. Its phase is exactly
\eqref{varch:theta} with the linear term removed.
The bounds \eqref{varch:phasebd} and the derivative estimates
used in \eqref{varch:lead} therefore still hold. At
$\xi=n^{2/3}u$ the removed term is $O_{a,u}(n^{-1/3})$,
so the proof of \eqref{varch:sharp} gives the same limit.
To compute the constant, substitute $v=u^3/24$ on the
positive half-line and integrate by parts to get
\[
 c_*^2=\frac{2}{\pi\,24^{1/3}}\int_0^\infty v^{-1/3}\sin v\,dv .
\]
The integral is $\Gamma(2/3)\sin(\pi/3)$ by inserting
$e^{-\epsilon v}$ and taking the imaginary part of
$\Gamma(2/3)(\epsilon-i)^{-2/3}$ as $\epsilon\downarrow0$.
The tails past $R$ are $O(R^{-1/3})$ uniformly in
$\epsilon\ge0$ by monotonicity of the damped amplitude.
\end{proof}

\vgroup{The global correspondence}

\secmark{A correspondence on the time line}{The theta correspondence}\label{v:theta}

We specialize to the unit coefficient. We describe two arrows
on a common space. The two missing moments on the source will
give the even degrees. The closed span of the images on the
target will determine the middle degree.

\subsection{Effective divisors and the Gaussian}

From the reduced overlaps of Section~\ref{vleg:circles} take one
primitive orbit of length $L_p=\log p$ for each prime, after the
indicated quotient. Consider the free commutative monoid on these
orbits. Give $D=\sum_p n_p[p]$ the degree
$\ell(D)=\sum_p n_p L_p$ and norm $N(D)=e^{\ell(D)}$.
Unique factorization identifies this monoid with the positive
integers under multiplication. In particular
\begin{equation}\label{v:renewal}
 \nu=\sum_D\delta_{\ell(D)},\qquad
 t\,\nu=\nu * \sum_{p,j\ge1} L_p\,\delta_{jL_p}.
\end{equation}
Indeed a divisor admits $n_p$ subtractions of a positive multiple
of $[p]$. The convolutions make sense on bounded sets. Conversely,
the atom of mass one at the origin and the second identity determine
$\nu$ among locally finite measures on the half-line, successively on intervals of length less
than $\log 2$. This passes from primitive lengths to effective
divisors and counts each divisor once.

\smallhead{Integrating the prime trace}
Write $\Pi=\sum_{p,j\ge1}L_p\delta_{jL_p}$ and let
$\exp_* M=\delta_0+\sum_{k\ge1}M^{*k}/k!$ for a measure
supported in $[\log 2,\infty)$. Then
\begin{equation}\label{pn:exp}
          \nu=\exp_*(\Pi/t),\qquad
          \Pi/t=\sum_{p,j\ge1}\frac1j\delta_{jL_p}.
\end{equation}
Indeed the series is locally finite and multiplication by
$t$ is a derivation for convolution. Hence the right side
satisfies \eqref{v:renewal} with the prescribed initial atom.
Division by time uses the positive return measure, with the
term at zero already removed. Under Laplace transformation
the exponent is $\log\zeta(s)$ for $\Re s>1$. This integrates
the positive-time Poisson--Newton formula for $1/\zeta$.
The Gaussian summation below uses ordinary additive Poisson
summation.

At the real place use the self-dual Euclidean line with Fourier
kernel $e^{-2\pi i xy}$. Its Gaussian is $e^{-\pi x^2}$. Put
\begin{equation}\label{v:gauss}
 g(u)=e^{u/2}e^{-\pi e^{2u}},\qquad
 k(u)=\sum_D N(D)^{-1/2}g(u+\ell(D))
      =e^{u/2}\sum_{n\ge1}e^{-\pi n^2e^{2u}} .
\end{equation}
The real metric and the passage to effective divisors are explicit
inputs. The choice at infinity agrees with the unit tower in the
real trace calculation. The sublattice $n\Z$ contributes one
term, for its positive generator.

Poisson summation on $\Z$ gives
\begin{equation}\label{v:kpoisson}
 k(u)-k(-u)=\tfrac12(e^{-u/2}-e^{u/2}).
\end{equation}
All series and all their derivatives converge locally uniformly.
At $+\infty$ the function and each derivative decrease faster
than any exponential, by the Gaussian bound. Set
\[
 b(z)=z^2-\tfrac14,\qquad
 k_0=(\partial_u^2-\tfrac14)k,\qquad
 X(z)=\int_{\R} k_0(u)e^{zu}\,du .
\]
Then $k_0$ is even and has this rapid decrease at both ends.
With $s=1/2+z$ we obtain, first for $\Re z>1/2$,
\begin{equation}\label{v:xi}
 \int_{\R} k(u)e^{zu}\,du
       =\tfrac12\Gamma_\R(s)\zeta(s),\qquad
 X(z)=\tfrac12s(s-1)\Gamma_\R(s)\zeta(s).
\end{equation}
Substitute $x=ne^u$ in each integral and integrate the derivatives
by parts. Here $\Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2)$.
The second identity continues the product to an entire function,
even and real on the real axis. On every closed vertical strip
$X$ and its derivatives decrease faster than inverse powers of
$|\Im z|$ by integration by parts. The pole of $\zeta$ at $1$
has residue one, hence $X(1/2)=X(-1/2)=1/2$.

\begin{lemma}[Normalization of the theta function]\label{vcomp:theta}
Write $K_{\rm III}$ for the real kernel of
\cite[(4.1)--(4.2)]{WP} and $A_{\rm III}$ for its centered
transform, defined after \cite[Lemma~4.1]{WP}. Let
$\Psi$ denote the theta sum below, in the normalization of
\cite[Chapter~13]{SF}. Then
\[
 \begin{split}
 k_0(u)&=\tfrac12 e^{-u/2}K_{\rm III}(u)=4\Psi(e^u),\\
 A_{\rm III}(z)&=2X(z),\qquad
 \int_0^\infty\Psi(x)x^z\,\frac{dx}{x}=\tfrac14 X(z).
 \end{split}
\]
In particular $k_0$ is strictly positive.
\end{lemma}
\begin{proof}
Write $D_x=x\partial_x$ and put
$\Phi(x)=(\pi/2)x^2(2\pi x^2-3)e^{-\pi x^2}$. Then
\[
 D_x(D_x+1)e^{-\pi x^2}=4\Phi(x),\qquad
 \Psi(x)=\sqrt{x}\sum_{n\ge1}\Phi(nx).
\]
Conjugating $\partial_u^2-1/4$ by $e^{u/2}$ gives
$\partial_u(\partial_u+1)$. Apply this to \eqref{v:gauss}.
With $\vartheta(u)=e^{-u/2}k(u)$ the kernel in
\cite[(4.2)]{WP} is
$2e^u\partial_u(\partial_u+1)\vartheta(u)$. These formulas
give the first line. Integrate against $e^{zu}\,du$ and use
$x=e^u$ for the second. For $u\ge0$ each $\Phi(ne^u)$ is
positive. Evenness gives positivity on the whole line.
\end{proof}

This identity fixes the normalization before any spectral
limit is taken. The comparison with a normalized lowest
eigenfunction in \cite[\S6, especially Lemma~6.1]{ACL}
uses positivity on the window and a spectral gap. Neither
hypothesis enters the identity.

\subsection{The two projections}

For $a>1/2$ write
\[
 \mathcal L_a=L^2(\R,2\cosh(2au)\,du),\qquad
 S_a=\{z\in\C:|\Re z|<a\}.
\]
We use the transform $F(z)=\int f(u)e^{zu}\,du$. Its isometric
image is denoted by $H_a$. A translation $f(u-t)$ acts by
multiplication by $e^{tz}$. Cauchy--Schwarz gives continuous
point evaluations on $S_a$. The square of the norm is the sum
of the squared $L^2(dy/(2\pi))$ boundary norms on $z=\pm a+iy$.
This is the ordinary Hardy space on the strip.
Indeed, for a holomorphic function with uniformly bounded vertical
$L^2$ norms, inverse Fourier transformation in $y$ turns the
Cauchy--Riemann equations into $\partial_x f_x(u)=u f_x(u)$.
Testing first on compact $u$-intervals gives $f_x=e^{xu}f_0$.
Fatou's lemma at the two ends gives $f_0\in\mathcal L_a$.
The converse and boundary convergence follow by Plancherel
and dominated convergence. Thus bounded holomorphic functions
act by multipliers with the supremum norm bound.

Let $\mathcal G_a$ be the closure in $\mathcal L_a\oplus\mathcal L_a$
of the pairs
\[
            (v,k*v),\qquad v\in C_c^\infty(\R),\
                              k*v\in\mathcal L_a .
\]
Write $p,q$ for its first and second projections. This is a
linear relation obtained by summing the real kernel over effective
divisors. No regularization of a divergent convolution is needed.

\begin{theorem}[Domain and reduced range]\label{v:relation}
In the transform model $\mathcal G_a$ is the graph of
\[
   F\longmapsto XF/b,\qquad
   F\in D_a=\{F\in H_a:F(-1/2)=F(1/2)=0\}.
\]
This map is bounded on $D_a$ and is injective. The reduced
cokernels of $p,q$, meaning the quotients by the closures
of their images, are respectively
\begin{equation}\label{v:cohom}
       \C_{-1/2}\oplus\C_{1/2},\qquad
       Q_a=H_a/\overline{XH_a}.
\end{equation}
Here $\C_\lambda$ denotes the translation character $e^{\lambda t}$.
The same second quotient results if the relation on the target
is generated by all translates of the single function $k_0$.
\end{theorem}
\begin{proof}
For compactly supported $v$ with transform $F$ the negative tail
of $k*v$ in \eqref{v:kpoisson} is
\[
        \tfrac12 e^{-u/2}F(1/2)-\tfrac12 e^{u/2}F(-1/2)
\]
up to a function decreasing faster than any exponential.
Both terms must vanish because $a>1/2$. Conversely their
vanishing suffices. For these $v$ the transform is $XF/b$
by \eqref{v:xi} and continuation. Such compact smooth inputs
are dense in $D_a$. Approximate without the conditions and
correct the two moments using two fixed distinct translates
of a nonzero nonnegative bump. Their moment matrix is invertible.

Division by $b$ carries $D_a$ boundedly into $H_a$. Away
from small discs about its roots use boundedness of $1/b$,
and on the discs use point evaluation on slightly larger circles
and the maximum principle. This proves the assertion about the
graph and one inclusion for the closed range. For every $G\in H_a$
one has $b(z)e^{\epsilon z^2}G\in D_a$ for $\epsilon>0$.
Its image tends to $XG$ in norm by boundary domination as
$\epsilon\downarrow0$. This proves the range identity. Finally
the closed linear span of translates of $k_0$ contains
$k_0*v$ for compact smooth $v$ by norm continuity.
These images are dense in $\overline{XH_a}$. Conversely
approximate a point mass by smooth compactly supported
probability densities to get the translates themselves.
\end{proof}

Equivalently take the two complexes
$[\mathcal G_a\xrightarrow{p}\mathcal L_a]$ and
$[\mathcal G_a\xrightarrow{q}\mathcal L_a]$, with targets in
degrees zero and one. Their reduced cohomology is concentrated
in their targets. The two characters of the first cokernel are intrinsic to
the graph. We place the negative exponent in degree zero and
the positive exponent in degree two. This grading convention
records the two pole terms separately. Twisting all three
degrees by $e^{t/2}$ gives the actions
\begin{equation}\label{v:phi}
     \Phi_t^0=1,\qquad \Phi_t^1=e^{t/2}U_t,\qquad \Phi_t^2=e^t,
      \qquad U_t[F]=[e^{tz}F].
\end{equation}
The second projection imposes the single
relation \eqref{v:gauss} involving all divisors.

\subsection{Summation with all even Schwartz functions}

We now construct both spaces without choosing a generator at
the real place. Use the summation map of
\cite{Connes,vco:Meyer} in the following normalization. For an
even Schwartz function $\varphi$ on $\R$ put
\[
 J\varphi=(\varphi(0),\widehat\varphi(0)),\qquad
 H_\cap=\ker J,\qquad
 k_\varphi(u)=e^{u/2}\sum_{n\ge1}\varphi(ne^u).
\]
Here the hat is the additive Fourier transform with kernel
$e^{-2\pi i xy}$. The summation uses precisely the effective
divisors of \eqref{v:renewal}. Set
$\mathcal D_t\varphi(x)=e^{-t/2}\varphi(e^{-t}x)$.

\begin{theorem}[The closed summation image]\label{vcomp:closure}
The map $J$ is onto the two characters in \eqref{v:cohom}
for the action $\mathcal D_t$. For any $a>1/2$ one has
\[
 k_\varphi\in\mathcal L_a\ \Longleftrightarrow\
          \varphi\in H_\cap,\qquad
 \overline{\{k_\varphi:\varphi\in H_\cap\}}
   =\overline{\operatorname{span}}\{k_0(\cdot-t):t\in\R\}.
\]
Thus the identity induces an equivariant isometry from the
quotient by the full closed summation image onto $Q_a$.
Here $k_0$ is the differentiated Gaussian sum in
\eqref{v:mainQ}.
\end{theorem}
\begin{proof}
Dilation translates the sum by $t$ and acts on the two
components of $J$ by $e^{-t/2},e^{t/2}$. Two distinct
dilates of the Gaussian therefore suffice for surjectivity.
Poisson summation gives
\begin{equation}\label{v:testpoisson}
 k_\varphi(u)=k_{\widehat\varphi}(-u)+
    \tfrac12\widehat\varphi(0)e^{-u/2}
       -\tfrac12\varphi(0)e^{u/2}.
\end{equation}
At $+\infty$ the sum and every derivative decrease faster
than each exponential, by summing the Schwartz bounds.
Both terms outside the reflected sum must therefore vanish
for membership in $\mathcal L_a$, and this suffices.

Put $s=1/2+z$ and write
\[
 M_\varphi(s)=\int_0^\infty\varphi(x)x^s\,\frac{dx}{x},
 \qquad m_\varphi(z)=\frac{2M_\varphi(s)}{\Gamma_\R(s)}.
\]
Taylor subtraction at zero continues $M_\varphi$ with at
most simple poles at $0,-2,-4,\ldots$. Thus $m_\varphi$ is
entire and
\[
 m_\varphi(-1/2)=\varphi(0),\qquad
 m_\varphi(1/2)=\widehat\varphi(0).
\]
For $\varphi\in H_\cap$, $R=m_\varphi/b$ is entire.
Unfolding for $\Re s>1$ and continuing gives the transform
of $k_\varphi$ as $\zeta(s)M_\varphi(s)=XR(z)$. On a fixed
vertical strip, Taylor subtraction on $(0,1)$ bounds
$M_\varphi$ at large height. Stirling's formula bounds $R$
there by a polynomial times $e^{\pi|\Im z|/4}$. It follows
that $e^{\epsilon z^2}R\in H_a$ for $\epsilon>0$. Since
$XR\in H_a$, the products $Xe^{\epsilon z^2}R$ converge
to $XR$ on the two boundaries in norm. Theorem~\ref{v:relation}
gives one inclusion.

Conversely $\varphi_*=D_x(D_x+1)e^{-\pi x^2}$, with
$D_x=x\partial_x$, vanishes at zero and has integral zero
by integration by parts. Lemma~\ref{vcomp:theta} gives
$k_{\varphi_*}=k_0$. Dilation supplies all the translates.
\end{proof}

\subsection{Changing the real kernel}

The real metric in \eqref{v:gauss} supplies a convenient
representative of the relation. We describe a class of
changes which preserve both reduced cokernels. Call a
bounded holomorphic multiplier $m$ on $S_a$ outer if
$mH_a$ is dense in $H_a$.

\begin{proposition}[Invariance of the reduced correspondence]\label{v:change}
For an outer $m$, replace the second projection in the
transform model by $F\mapsto mXF/b$ on $D_a$. The reduced
cokernels with their translation actions are canonically the
same as in Theorem~\ref{v:relation}. In particular this holds
if $g$ in \eqref{v:gauss} is replaced by $r_\epsilon*g$, where
\[
 r_\epsilon(u)=\frac{e^{-\epsilon/4}}{\sqrt{4\pi\epsilon}}\,
             e^{-u^2/(4\epsilon)}\qquad(\epsilon>0).
\]
This change preserves both coefficients in
\eqref{v:kpoisson}.
\end{proposition}
\begin{proof}
The first projection has image $D_a$. Continuity of
multiplication by $m$ and the range calculation give
\[
 \overline{m(X/b)D_a}=\overline{mXH_a}=\overline{XH_a}.
\]
The second equality uses density of $mH_a$ and boundedness
of $X$. Hence the identity on $H_a$ induces the required
isometry of quotients and intertwines translation.

For the stated example the multiplier is
$m_\epsilon(z)=e^{\epsilon(z^2-1/4)}$. To verify density,
for $\delta>0$ the function $e^{-\delta z^4}/m_\epsilon(z)$
is bounded on the strip by the negative quartic term at
large height. Moreover $\Re z^4\ge-8a^4$ on the strip.
Thus $e^{-\delta z^4}$ tends strongly to one as a multiplier
by dominated convergence on the two boundaries. This proves
density of $m_\epsilon H_a$.

The divisor sum for the new $g$ is $r_\epsilon*k$ by
positivity and the Gaussian decay of $r_\epsilon$.
Convolution commutes with reflection and fixes $e^{\pm u/2}$
because $m_\epsilon(\pm1/2)=1$. At $+\infty$ the new kernel
still decreases faster than any exponential, by applying
an exponential weight to each factor in the convolution.
Consequently the two moment conditions are unchanged, and
the graph calculation gives exactly the modified second
projection. The three averages therefore have the same
traces whenever they are trace class.
\end{proof}

\secmark{The global trace formula from the strip boundary}{The global trace formula}\label{vco:strip}

\subsection{The strip and the disc}\label{vco:setup}

Keep the space $H_a$ of Section~\ref{v:theta} and use the convention
that a reproducing kernel is holomorphic in its first argument.
With $\kappa=\pi/(4a)$ the reproducing kernel is
\begin{equation}\label{vco:kernel}
 \int_{\R}\frac{e^{t(z+\overline\lambda)}}{2\cosh(2at)}\,dt
   =\kappa\sec\bigl(\kappa(z+\overline\lambda)\bigr)
   =\frac{w'(z)^{1/2}\overline{w'(\lambda)^{1/2}}}
          {1-w(z)\overline{w(\lambda)}},\qquad
 w(z)=\tan(\kappa z).
\end{equation}
The first equality follows from Euler's beta integral after the
substitution $u=e^{4at}$. The square root is
$\sqrt{\kappa}\sec(\kappa z)$. The map $w$ takes $S_a$ conformally
onto the unit disc $\mathbb D$. Thus
$g\mapsto (w')^{1/2}g\circ w$ is a unitary map from
$H^2(\mathbb D)$ onto $H_a$, since the kernels agree and their
spans are dense. In particular every bounded analytic multiplier
on the strip has operator norm at most its supremum.

On the quotient in \eqref{v:cohom} we use the following notation.
For a bounded holomorphic function $F$ let $T_F$ denote multiplication
on $Q_a$. This is a unital contractive algebra representation.
In particular
\[
                 U_t=T_{\exp(tz)},\qquad
                 \Phi_t=e^{t/2}U_t,\qquad \|U_t\|\le e^{a|t|}.
\]
Strong continuity follows by dominated convergence on the two
boundaries before taking the quotient. For any compactly
supported smooth $f$, the strong integral $\int f(t)U_t\,dt$
is $T_F$ for the transform $F(z)=\int_\R f(t)e^{tz}\,dt$. One can test this first
by the continuous point evaluations before passing to the quotient.

\subsection{The boundary metric without the zero divisor}\label{v:metric}

We shall compute a trace on the quotient using data on just
two vertical lines. It is important that neither a factorization
over zeros nor a trace formula for zeros is needed at this step.
Write $x=\Re z$ and $y=\Im z$. The two boundary values of
$\log|X|$ coincide at the same height by the symmetries of
$X$. Let
\[
      g_a(y)=\log|X(a+iy)|,\qquad \sigma=1/2+a>1.
\]
There are no zeros there by the convergent Euler product.
The series for the logarithmic derivatives of $\zeta$ converge
absolutely at $\sigma$. Stirling's formula with derivatives
gives
\begin{align}
 g_a(y)&=-\tfrac{\pi}{4}|y|+
       (\tfrac32+\tfrac{\sigma}{2})\log(2+|y|)+O_a(1),
                      \label{v:stirling}\\
 \Re\frac{X'}X(a+iy)&=\tfrac12\log(2+|y|)+O_a(1).
                      \label{v:densityorder}
\end{align}
Every positive order derivative of $g_a$ is bounded.
For the first derivative use the bounded imaginary part of
the logarithmic derivative of the gamma factor. These statements
also follow by differentiating the uniform sector expansion on
smaller sectors \cite[\S5.11]{DLMF}.

Let $u$ be the harmonic extension of $g_a$ from the two
boundaries by the Poisson integral. For clarity the measures
on $\pm a+iv$ at $z=x+iy$ are
\begin{equation}\label{vco:poisson}
 P_\pm(x,v-y)\,dv=
 \frac{1}{4a}\frac{\cos(2\kappa x)}
 {\cosh(2\kappa(v-y))\mp\sin(2\kappa x)}\,dv ,
 \qquad \kappa=\frac{\pi}{4a}.
\end{equation}
This follows by transporting the half-plane Poisson kernel under
$z\mapsto\exp(2i\kappa z)$. The measures together have mass one
and uniformly bounded first absolute moment in $v-y$.
Thus $u(x,y)=g_a(y)+O_a(1)$.
Differentiation in $y$ acts on $g_a$ under the integral,
so $u_y,u_{yy}$ are bounded and continuous up to the boundary.
As $u$ is even in $x$,
\begin{equation}\label{v:dn}
                u_x(x,y)=-\int_0^x u_{yy}(r,y)\,dr .
\end{equation}
In particular the full gradient is bounded. Iterating this
argument gives smoothness at the two finite boundaries.

Choose the holomorphic $L$ of real part $u$ with
$\Im L(0)=0$ and put $O=\exp L$, $B=X/O$. The symmetries
make $O$ and $B$ even and real on the real axis. The function
$O$ is zero free and
\begin{equation}\label{vco:outer}
 |O(x+iy)|\asymp_a
 (2+|y|)^{3/2+\sigma/2}\exp(-\pi|y|/4)
 \qquad (|x|\le a).
\end{equation}
In particular $O$ is bounded. On the boundary $|B|=1$.
Inside, $|B|$ grows at most exponentially in $|y|$, since
$X$ is bounded. Apply the maximum principle on expanding
rectangles to $B(z)e^{\epsilon(z^2-a^2)}$, then let
$\epsilon\downarrow0$. This gives $|B|\le1$. Reflection
across either boundary gives a holomorphic continuation of
$B$ near every finite boundary point. Finally
$e^{\epsilon z^2}/O$ is a bounded holomorphic multiplier
and $e^{\epsilon z^2}$ converges strongly to the identity
as a multiplier. Hence $OH_a$ is dense, $BH_a$ is closed
by the boundary isometry and
\[
     \overline{XH_a}=BH_a,\qquad
     Q_a\simeq K_a=H_a\ominus BH_a .
\]
This construction of the inner multiplier $B$ uses just the
boundary metric and $X$. The letter $B$ in this analytic part
is independent of the cyclotomic integer ring.

\subsection{An ordinary trace on the two boundaries}

Define the real function
\[
 d_a(y)=\Re\frac{X'}X(a+iy)-u_x(a,y).
\]
It is the outward normal derivative of $\log|B|$ on either
boundary at height $y$. In particular $d_a$ is nonnegative,
even and equal to $\tfrac12\log(2+|y|)+O_a(1)$.
The identity $|B|=1$ along the boundary means that $B'/B$
itself is real there. It takes the values $d_a$ on the right
and $-d_a$ on the left.

Bounded holomorphic multipliers have boundary values here in
the usual almost-everywhere sense. One can first take the $L^2$
boundary values of $F(z)/(c^2-z^2)$ with $c>a$, then multiply
back. Along a subsequence of interior lines the convergence is
pointwise almost everywhere, enough to identify products.

\begin{theorem}[Boundary trace]\label{v:boundary}
If $F$ is bounded and holomorphic on $S_a$ and
\[
  I_a(F)=\sum_{\pm}\int_{\R}|F(\pm a+iy)|d_a(y)\,\frac{dy}{2\pi}
          <\infty,
\]
then $T_F$ is trace class on $Q_a$, with
$\|T_F\|_1\le I_a(F)$ and
\begin{equation}\label{v:bt}
   \operatorname{Tr}T_F
      =\sum_\pm\int_\R F(\pm a+iy)d_a(y)\,\frac{dy}{2\pi}.
\end{equation}
For $F(z)=\int_\R f(t)e^{zt}\,dt$ with $f\in C_c^\infty(\R)$
this gives
\begin{equation}\label{v:boundaryx}
 \operatorname{Tr}T_F
  =\int_{\R}\left(F(a+iy)+F(-a-iy)\right)
       \frac{X'}{X}(a+iy)\,\frac{dy}{2\pi}.
\end{equation}
\end{theorem}
\begin{proof}
The kernel of $K_a$ is
\[
    K_a(z,w)=\bigl(1-B(z)\overline{B(w)}\bigr)
           \kappa\sec\bigl(\kappa(z+\overline w)\bigr).
\]
Indeed one subtracts the kernel of the isometric image $BH_a$.
At a finite point of either boundary the apparent singularity
on the diagonal is removable. The numerator vanishes on the
complex hypersurface of reflection $z+\overline w=\pm2a$
by the reflection identity for $B$. For $z=w$ at inward
distance $r$ the denominator in the secant is asymptotic to
$2\kappa r$, and the numerator is $2r d_a(y)+o(r)$.
The limiting diagonal is therefore $d_a(y)$.

This is the regular boundary case of the Ahern--Clark
criterion \cite{AC} (see also \cite[Theorem~6.11]{vco:GR}).
In the present normalization one can check norm convergence
directly. For $w_1,w_2$ approaching the same finite boundary
point from the strip,
\[
 \|K_a(\cdot,w_1)-K_a(\cdot,w_2)\|^2
  =K_a(w_1,w_1)+K_a(w_2,w_2)-2\Re K_a(w_1,w_2)\longrightarrow0
\]
by the joint removable singularity just proved. Completeness
gives a vector of squared norm $d_a(y)$, independent of the
approach. Pairing with any element of $K_a$ gives its
boundary value. These evaluations
coincide almost everywhere with the $L^2$ boundary values,
by taking a subsequence of interior restrictions. Thus
the boundary evaluation $e_{\pm,y}:K_a\to\C$ has squared
norm $d_a(y)$. The quotient multiplier is the compression of
multiplication to $K_a$. Pairing with two vectors in the
boundary norm expresses this compression as
\[
     \sum_\pm\int_\R F(\pm a+iy)
            e_{\pm,y}^*e_{\pm,y}\,\frac{dy}{2\pi}.
\]
This integral converges in trace norm by the hypothesis.
Its trace proves \eqref{v:bt}. The same formula and norm
bound apply to the compression of multiplication by any
bounded measurable pair of boundary functions with finite
$I_a$. Indeed the argument up to this point uses only their
values on the two lines. Equivalently, on the sum of
the two boundary $L^2$ spaces, the projection onto $K_a$ is
$P-M_BP M_B^*$, where $P$ projects onto $H_a$.

For a compact smooth test the decay is rapid uniformly on
the closed strip. The integral \eqref{v:bt} is the difference
of the two upward integrals of $F B'/B$ divided by $2\pi i$.
Since $B'/B=X'/X-L'$, the term with $L'$ cancels by Cauchy's
theorem and the gradient bound \eqref{v:dn}. Apply the theorem
first on an inner rectangle and pass to the boundary for $L'$.
Reflect the left line and use oddness of $X'/X$ there to obtain
\eqref{v:boundaryx}. Only the term with $L'$ was moved across the strip.
\end{proof}

There is an alternative description of the same density. It
measures the rate of change of the phase left over after removing
the real boundary metric from the theta transform. Formula
\eqref{v:bt} is a positive integral on the two boundaries.
The function occurring there for $f*\widetilde f$, with
$\widetilde f(t)=\overline{f(-t)}$, is
$F(a+iy)\overline{F(-a+iy)}$ on the right. Thus the sign
of $d_a$ alone does not give Weil positivity.

\subsection{The global trace formula}

For a smooth function $h$ of compact support on the closed
half-line set
\begin{align}
 \mathcal T(h)&=\sum_{p,j\ge1} L_p\,h(jL_p)
   +\int_0^\infty\frac{h(t)-h(0)e^{-2t}}{1-e^{-2t}}\,dt
   +c_\infty h(0), &
 c_\infty&=\frac{\gamma+\log\pi}{2}.
 \label{v:realT}
\end{align}
The first term is the finite trace above. The other terms
are the regularized even jets. For $f\in C_c^\infty(\R)$
put $f^+(t)=f(t)+f(-t)$ for $t\ge0$. Use $\Phi^j(f)$ for the
integral of \eqref{v:phi} against $f$.

\begin{theorem}[Global trace formula, including time zero]\label{v:lefs}
All three $\Phi^j(f)$ are trace class. On the middle space
the centered trace is
\begin{equation}\label{v:trace}
 \operatorname{Tr}U(f)=
    \int_{\R} f(t)(e^{t/2}+e^{-t/2})\,dt
                    -\mathcal T(e^{-t/2}f^+(t)).
\end{equation}
In particular
\begin{equation}\label{v:all}
 \sum_{j=0}^2(-1)^j\operatorname{Tr}\Phi^j(f)
              =\mathcal T\bigl(f(t)+e^{-t}f(-t)\bigr).
\end{equation}
Thus for a positive-time test the alternating trace is exactly
$\mathcal T(f)$. No statement on the location or multiplicity
of zeros is used in this comparison.
\end{theorem}
\begin{proof}
On the right boundary of \eqref{v:boundaryx} use
\[
 \frac{X'}X(z)=\frac{1}{z-1/2}+\frac{1}{z+1/2}
       +\frac{\Gamma_\R'}{\Gamma_\R}(s)
       +\frac{\zeta'}{\zeta}(s),\qquad s=1/2+z .
\]
There the last term is $-\sum_{p,j\ge1}L_p e^{-sjL_p}$ by
\eqref{v:renewal}, with absolute convergence. The real factor
gives
\[
 -\frac{\Gamma_\R'}{\Gamma_\R}(s)
       =c_\infty+\int_0^\infty
                    \frac{e^{-st}-e^{-2t}}{1-e^{-2t}}\,dt
\]
by the digamma expansion. In the integrals of these expressions
against $F(z)+F(-z)$ on the vertical line, Fourier inversion
sends $e^{-zt}$ to $f(t)+f(-t)$, including $2f(0)$ at the origin.
For the gamma integral the combined numerator divided by the
denominator is bounded by $C_a(1+|y|)$ near zero and decays
exponentially at infinity. This justifies inversion before
integration. Finally $1/(z-c)$ for $c=\pm1/2$ is the transform
$\int_0^\infty e^{-zt}e^{ct}\,dt$. Adding these two contributions
gives the first term of \eqref{v:trace}.

To identify the operator giving the subtraction, take
$\sigma=1/2+a$, the unit coefficient and
$g(t)=e^{at}(f(t)+f(-t))$. Its transform on the imaginary
axis is $F(a+iy)+F(-a-iy)$. With $D=-i\partial_x$ on
the common time line of Section~\ref{varch:line},
Corollary~\ref{varch:joint} gives
\[
 \operatorname{Tr}\bigl([\chi,\ell_\sigma^{\rm tot}(D)]V(g)\bigr)
   =T_\sigma(g)=\mathcal T(e^{-t/2}f^+(t)).
\]
Here the logarithmic commutator gives the one-sided term.
The unitary cut in the same corollary adds
$T_\sigma(\check g)$, which would count a second contribution
at the origin. Finally apply \eqref{v:trace} to $e^{t/2}f(t)$
and use the even characters to get \eqref{v:all}.
\end{proof}

\smallhead{One average detecting every spectral value}
We recall the test from SHTUKA~IV \cite[\S27.1]{IV} to
specify the average used later. Let $a_n=2^{-n}$ for $n\ge1$.
Take $h$ to be the infinite convolution of the densities
$e^{-u}\ind_{[0,a_n]}(u)/(1-e^{-a_n})$. Its Laplace transform is
\[
 H(z)=\int_0^1 e^{-zu}h(u)\,du
 =\prod_{n\ge1}\frac{1-e^{-(1+z)a_n}}
                      {(1+z)(1-e^{-a_n})}.
\]
Indeed the sum of independent variables with these laws
converges in $[0,1]$. Each factor is $1+O_K(a_n)$ on a
compact set $K$ by integrating $e^{-zu}-1$. The product
therefore has no zeros in $\Re z>-1$, where each factor is
nonzero. On the imaginary axis the tail after any $k$
factors has modulus at most one, and the first $k$ factors
give decay $O_k((1+|\Im z|)^{-k})$. Fourier inversion gives
a smooth probability density on the line supported in $[0,1]$.
Put $A=\int h(u)U_{-u}\,du$.
For $b>1$ take $f_b(t)=e^{-t/2}h(b-t)$. Then
\begin{equation}\label{v:onesample}
 \operatorname{Tr}(U_b A)
  =\int_0^1 h(u)(e^{(b-u)/2}+e^{-(b-u)/2})\,du
             -\mathcal T(e^{-t/2}h(b-t)).
\end{equation}
Theorem~\ref{v:lefs} gives trace class for $A$. The
right side of \eqref{v:onesample} is the function $G(b)$
of \cite[Theorem~27.2]{IV}. Thus the difference in
\cite[(27.3)]{IV} vanishes pointwise for this representation,
and both the frequency means and the mean absolute error
vanish. The spectral conclusions of
\cite[Theorems~27.4 and 27.12]{IV} use a further hypothesis.
The polarization there makes the centered group unitary,
so the trace is bounded by $\|A\|_1$ on every translate.
Here the bound is $e^{a|b|}\|A\|_1$, and in fact
Theorem~\ref{vco:annulus} below excludes unitarity in any
equivalent Hilbert norm on $Q_a$.

\subsection{The determinant from the two boundaries}\label{v:detsec}

Let $D$ be the infinitesimal generator of the centered group
$U_t$. For $\Re w>a$ write $R_w=(w-D)^{-1}$. The usual
Laplace integral for the group gives $R_w=T_{1/(w-z)}$.
The regularization used below is
$\det_2(1+K)=\det((1+K)e^{-K})$ for a Hilbert--Schmidt
operator $K$, as in \cite{det2}.

\begin{theorem}\label{v:det}
For $c>a$ real and every complex $w$,
\begin{equation}\label{v:detformula}
 \det\nolimits_2\bigl(1+(w-c)R_c\bigr)
       =\frac{X(w)}{X(c)}
          \exp\left(-(w-c)\frac{X'}X(c)\right).
\end{equation}
The normalization is independent of the width $a<c$.
\end{theorem}
\begin{proof}
Write $r_w(z)=(w-z)^{-1}$. Boundary evaluation as in
Theorem~\ref{v:boundary} gives the Hilbert--Schmidt bound
\[
  \|R_w\|_2^2\le
    \sum_\pm\int_\R |r_w(\pm a+iy)|^2 d_a(y)\,\frac{dy}{2\pi}
            <\infty\qquad(\Re w>a).
\]
Indeed sum the squared boundary norms of $r_w$ times an
orthonormal basis of $K_a$ before orthogonal projection.
For $F=r_w-r_c$ the calculation of \eqref{v:boundaryx}
still applies, by decay of order two and boundedness of $L'$.
Move the right line to the right past $w,c$.
On $\Re z\ge a$ one has $X'/X=O_a(\log(2+|z|))$ by
Stirling's formula and the Euler product. The new vertical
integral tends to zero, bounded by $O_{w,c}((\log R)/R)$
at real part $R$ large. Only $F(z)$ has poles to the right,
with residues $-1,1$. The resulting clockwise contour gives
\[
       \operatorname{Tr}(R_w-R_c)=
                   X'(w)/X(w)-X'(c)/X(c).
\]
At $w=c$ use continuity.

Near $w=c$ the left hand side of this last identity is the
logarithmic derivative of the determinant in
\eqref{v:detformula}. Indeed the logarithm has the series
$\sum_{k\ge2}(-1)^{k-1}(w-c)^k\operatorname{Tr}(R_c^k)/k$,
by finite rank approximation in Hilbert--Schmidt norm.
Differentiation and the resolvent identity give the assertion.
Both sides of \eqref{v:detformula} take value one at $c$.
Both are entire, since the regularized operator minus the
identity is an entire trace class family by its power series.
This proves the formula.
\end{proof}

For instance, on the line of absolute convergence put $s=1/2+w$,
$s_0=1/2+c$. The derivative of the logarithm of the right side is
the difference of $1/s+1/(s-1)$ at $s,s_0$, minus
$\mathcal T(e^{-s\,\cdot}-e^{-s_0\,\cdot})$.
The finite term is consequently a difference of ordinary traces
of cut resolvents. The real subtraction disappears in this
difference. Formula \eqref{v:trace} determines the information
at zero which would be lost by considering only differences.

\subsection{The Poisson--Newton formula and completion}\label{pn:completion}

\smallhead{Summing the local discrepancies}
For $F_p(s)=1-p^{-s}$ put $\Pi_p=L_p\sum_{j\ge1}\delta_{jL_p}$.
By \eqref{pn:transform} and the Euler product, at a center
$\sigma$ regular for the respective divisor one has
\begin{equation}\label{pn:contacts}
 \mathcal N_\sigma[F_p]=\Pi_p-\frac{L_p}{p^\sigma-1}\delta_0,
 \qquad
 \mathcal N_\sigma[1/\zeta]=\Pi+\frac{\zeta'}\zeta(\sigma)\delta_0 .
\end{equation}
Take $Y>1$ and a center regular for $1/\zeta$ and all $F_p$
with $p\le Y$. On $(-\infty,\log Y)$ one has
\[
 \mathcal N_\sigma[1/\zeta]-\sum_{p\le Y}\mathcal N_\sigma[F_p]
 =\left(\frac{\zeta'}{\zeta}(\sigma)
                    +\sum_{p\le Y}\frac{L_p}{p^\sigma-1}\right)\delta_0 .
\]
For $\Re\sigma>1$ the coefficient tends to zero. At
$\sigma=1/2$ it tends to $+\infty$, already by divergence
of the reciprocal prime sum. Thus the positive returns sum
locally, but the extensions at the central point require a
global correction. As a meromorphic function of the centre,
$\mathcal N_\sigma[1/\zeta]$ has residue
$(\ord_\rho\zeta)\delta_0$ at any zero or pole $\rho$.

\smallhead{The signed divisor and the completed divisor}
For $Z(z)=\zeta(1/2+z)$ the one-sided formula becomes
\begin{align}
 \mathcal N_0[Z]&=c_0\delta_0-e^{-t/2}\Pi, \notag\\
 c_0&=-\frac{\zeta'}\zeta(1/2)=\psi_\R(1/2)
     =-c_\infty-\frac{\pi}{4}-\frac32\log 2 .
                                                      \label{pn:signed}
\end{align}
This is the normalization of Muñoz and Pérez-Marco
\cite[Theorem~7.1]{MP2}. Indeed translating the variable
in \eqref{pn:contacts} and taking the reciprocal gives the
first line. The logarithmic derivative at zero of
$X(z)=(z^2-1/4)Z(z)/(2Y_{1/2}(z))$ vanishes by evenness,
and $X(0)\ne0$ by the alternating series for $\zeta(1/2)$.
The reflection and duplication identities for the digamma
function give the last value. Symmetrizing \eqref{pn:signed}
doubles the mass at zero.

Put $\mathcal W_X=\mathcal N_0[X]$. Additivity of
\eqref{pn:def} gives
\[
 \mathcal W_X=\mathcal N_0[Z]-\mathcal N_0[Y_{1/2}]
                       +\mathcal N_0[z^2-1/4].
\]
The two roots of the polynomial cancel the pole of $Z$ and
the first gamma pole. The other gamma poles cancel the trivial
zeros. The subtractions for the two polynomial roots add to
zero. By \eqref{pn:gauss} the term $c_0\delta_0$ cancels
as well, leaving
\begin{equation}\label{pn:completed}
 \mathcal W_X(f)=\int_0^\infty (e^{t/2}+e^{-t/2})f(t)\,dt
                         -\mathcal T(e^{-t/2}f).
\end{equation}
In particular the constant built into $\mathcal T$ is
$c_\infty$ whereas the discrepancy for the signed divisor
in \eqref{pn:signed} is $c_0$.

For $f\in C_c^\infty(\R)$, pair opposite zeros of $X$ in
\eqref{pn:def}. Their subtractions cancel. With
$F(z)=\int_\R f(t)e^{zt}\,dt$ this gives
\begin{equation}\label{pn:symmetric}
 \mathcal W_X(f)+\mathcal W_X(\check f)
      =\sum_{X(\lambda)=0}F(\lambda)=\operatorname{Tr}U(f),
\end{equation}
counting orders. The last equality follows by comparing
\eqref{pn:completed} with \eqref{v:trace}. Equivalently,
starting with the spectral trace in Theorem~\ref{vco:trace}
one obtains the scalar formula \eqref{v:trace} from
Poisson--Newton, as in \cite[Theorem~7.3]{MP2}.
The boundary argument also proves trace class and computes
the trace without using a list of zeros.

\secmark{Comparison with the semilocal trace}{The semilocal trace}\label{v:semi}
\subsection{Two cutoffs on the logarithmic radius line}\label{vck:semilocal}

For a multiplicative test $H$ the product cutoff
$\widehat P_R P_R$ gives a volume term $2H(1)\log R$ as
$R\to\infty$. For the two cutoffs in the semilocal trace
formula see Connes and Khalkhali \cite[Chapter~13]{SF}.
The projections enter additively in
\cite[Theorem~8.1 and Lemma~8.2]{ACL}. We derive the additive
formula from the sharp cut of Section~\ref{varch:line} and compare
it with the middle trace, including the two pole characters.
The window and the cutoff radius can be varied independently.

Let $S$ be a finite set of places containing $\infty$. Put
\[
 G_S(s)=\Gamma_\R(s)\prod_{p\in S,\ p<\infty}(1-p^{-s})^{-1},
 \qquad
 s_S(\xi)=\frac{G_S(1/2+i\xi)}{G_S(1/2-i\xi)},\qquad
 M_S=s_S(D).
\]
On the logarithmic radius line use
$\mathcal F_S=JM_S$, $Ju(x)=u(-x)$, and
$\vartheta(f)=V(\check f)$. These are the Fourier and scaling
operators in the semilocal representation on functions invariant
under the compact units, in the coordinates of
\cite[\S8.1]{ACL}. Indeed positive dilation by $e^t$ acts by
translation of the argument by $-t$, and our Fourier transform
of vectors uses $e^{-ix\xi}$, reversing the Mellin frequency
in that reference. The identity $s_S(-\xi)=\overline{s_S(\xi)}$
makes $\mathcal F_S$ a unitary involution. For $R\ge1$ put
\[
 \begin{aligned}
 P_R&=\ind_{(-\infty,\log R]},&
 \widehat P_R&=\mathcal F_S P_R\mathcal F_S,\\
 S_R&=1-(P_R\vee\widehat P_R),&
 B_R&=(P_R\vee\widehat P_R)-P_R-\widehat P_R .
 \end{aligned}
\]
The join projects onto the closed sum of the ranges.
Thus $S_R$ projects onto their common kernel, the Sonin space.
Both $S_R$ and the defect $B_R$ depend on $S$.

\begin{proposition}[The two cutoffs and the middle trace]\label{vck:split}
Let $f,g\in C_c^\infty(-\log\lambda,\log\lambda)$, $\lambda>1$,
$h=f*\widetilde g$, $\widetilde g(t)=\overline{g(-t)}$.
Write $F,G$ for the transforms of $f,g$. Suppose $S$ contains the primes $p<\lambda^2$.
With inner products linear in the first variable,
\begin{align}
 \operatorname{Tr}U(h)
   &=F(1/2)\overline{G(-1/2)}+F(-1/2)\overline{G(1/2)}
        +2\log R\,\langle f,g\rangle \notag\\
   &\quad+\operatorname{Tr}\bigl(\vartheta(f)S_R\vartheta(g)^*\bigr)
         +\operatorname{Tr}\bigl(\vartheta(f)B_R\vartheta(g)^*\bigr).
                                                     \label{vck:identity}
\end{align}
Both operators under the traces on the right are trace class.
For $g=f$ the Sonin term equals $\|\vartheta(f)S_R\|_{\rm HS}^2$.
\end{proposition}
\begin{proof}
For arbitrary finite $S$ write $\mathcal T_S$ for \eqref{v:realT}
with the prime sum restricted to $S$. At radius one $P_1=1-P$
and $\widehat P_1=M_S^* P M_S$. Thus
\[
 A_1:=1-P_1-\widehat P_1=-E_P(M_S),\qquad
 \operatorname{Tr}\bigl(A_1\vartheta(h)\bigr)
             =-\mathcal T_S(e^{-t/2}h^+(t)).
\]
Indeed Lemma~\ref{varch:cut} applies since the finite local phases
have bounded derivatives and the real phase satisfies
\eqref{varch:both}. The logarithmic derivatives add. Each finite
factor contributes to the subtracted distribution
\[
 L_p\sum_{j\ge1}p^{-j/2}\bigl(h(jL_p)+h(-jL_p)\bigr)
\]
by Proposition~\ref{varch:prime} at a single prime. Reflection
of the test leaves this expression and the real sum unchanged.

For $A_R=1-P_R-\widehat P_R$ and $I_R=\ind_{(0,\log R]}$ we have
$A_R=A_1-I_R-\mathcal F_S I_R\mathcal F_S$.
The operator $I_R\vartheta(g)^*$ is trace class by
\eqref{varch:osc} as in the sharp-cut argument.
The same applies after Fourier conjugation since
$\mathcal F_S\vartheta(g)\mathcal F_S=\vartheta(\check g)$.
Inserting $I_R$ between $\vartheta(f)$ and $\vartheta(g)^*$
gives trace $(\log R)\langle f,g\rangle$ by integrating
the two Hilbert--Schmidt kernels. Reflection preserves the
inner product, so the second interval gives the same trace.
Since $A_R\vartheta(g)^*$ is trace class, so is
$S_R\vartheta(g)^*=S_RA_R\vartheta(g)^*$, and subtraction
gives the assertion for $B_R=A_R-S_R$.

Finally $\operatorname{supp}h\subset(-2\log\lambda,2\log\lambda)$,
so $\mathcal T_S$ gives the full local sum on this test.
At radius one, $A_1\vartheta(g)^*$ is trace class. Cycling
$\vartheta(f)$ past this operator and commuting the two
convolutions gives
\[
 \operatorname{Tr}\big(\vartheta(f)A_1\vartheta(g)^*\big)
         =\operatorname{Tr}\big(A_1\vartheta(h)\big).
\]
Since the transform of $h$ is $F(z)\overline{G(-\bar z)}$,
\eqref{v:trace} now gives \eqref{vck:identity}.
\end{proof}

For $H(e^t)=h(t)$ one has $H(1)=\langle f,g\rangle$.
The volume term now compensates exactly for moving the two
cuts. Enlarging $S$ beyond the support bound preserves the sum
of the two traces. This scalar stabilization uses no convergence
of the semilocal Fourier operators and no identification of
their spaces with $Q_a$.

\smallhead{The defect at the first prime}
Take $\lambda=\sqrt2$, $S=\{\infty\}$ and $R=1$.
Here $S_1=\Pi_{1/2}$ by Theorem~\ref{varch:sonin}, and
\eqref{varch:Weil} applied to $\check f$ expands the defect
in successive radial dimensions. For $g=f$, either pole
condition makes the sum of the pole terms zero. On the
subspace $F(-1/2)=0$ the Hermitian form
\[
             f\longmapsto
             \operatorname{Tr}\bigl(\vartheta(f)B_1\vartheta(f)^*\bigr)
\]
has negative index at most one. In fact, for the constant
$c$ of Connes and Consani \cite[Theorem~6.11]{varch:CC},
\[
       \operatorname{Tr}\bigl(\vartheta(f)B_1\vartheta(f)^*\bigr)
                          \ge -c|F(0)|^2 .
\]
Apply their inequality to $u\mapsto f(\log u)$. The required
moment against $u^{-1/2}\,du/u$ is $F(-1/2)$ and their
archimedean functional has the sign of the Weil form.
Subtract the Sonin trace using \eqref{vck:identity}.
Thus the additional mean condition $F(0)=0$ gives
nonnegativity. This condition is distinct from the other
pole condition. For larger windows the defect of the
semilocal pair enters the same comparison.

\subsection{The Sonin trace in a basis of prolate eigenfunctions}
\label{ram:son}

There are two spectra in the prolate calculation. The classical
one governs the two-dimensional blocks of the projections.
The negative one gives a basis for their common kernel.
We use the analytic description of Ramis, Richard-Jung and
Thomann \cite{ram:rrt} to compute the positive term in
\eqref{vck:identity} and the effect of adding primes.

\smallhead{The real place}
Use the Connes--Moscovici realization \cite{vcomp:CM} of
\[
 W_R=-\frac{d}{dx}\left((R^2-x^2)\frac{d}{dx}\right)
                         +(2\pi R x)^2 .
\]
Under $x=Rt$ its differential expression becomes
\[
 {\cal D}_\tau=-\frac{d}{dt}\left((1-t^2)\frac{d}{dt}\right)
                    +\tau^2t^2,\qquad \tau=2\pi R^2 .
\]
The singularities at $t=\pm1$ are regular and the singularity
at infinity is irregular. The classical solutions are regular
at both finite endpoints. For the other spectrum, Ramis,
Richard-Jung and Thomann connect solutions decaying in opposite
directions on the imaginary axis. Taking the jump across the
two real cuts reverses parity. In particular a decaying odd
solution on the imaginary axis gives an even exterior mode.
See \cite[Proposition~13, Theorem~14 and Proposition~16]{ram:rrt}
for this correspondence and the two entire spectral determinants.

Let $\phi_j$ be the even negative eigenfunctions, orthonormal
in $L^2(\R,dx)$, and let
\[
 a_j(u)=\sqrt2\,e^{u/2}\phi_j(e^u),\qquad
 M_j(s)=\int_R^\infty \phi_j(x)x^{s-1}\,dx .
\]
The $a_j$ form an orthonormal basis for the real Sonin space
at radius $R$. Indeed the negative eigenfunctions lie in the
common kernel. Each classical even eigenspace is spanned by
an interior mode extended by zero and its Fourier transform.
These are independent by the strict concentration inequality.
The classical spaces therefore lie in the orthogonal complement
of the common kernel. Completeness follows from discreteness,
the multiplicities and negativity of the nonclassical spectrum
\cite[Lemma~2, Theorem~3 and Corollary~15]{ram:rrt}.

\begin{proposition}[Mellin transforms of the exterior modes]
\label{ram:mellin}
Write $W_R\phi_j=\mu_j^-\phi_j$ and
$\mathcal F\phi_j=\eta_j\phi_j$, where $\eta_j=\pm1$.
Then $M_j$ and $H_j=M_j/\Gamma_\R$ extend to entire
functions. They satisfy
\begin{align}
 H_j(1-s)&=\eta_j H_j(s),\label{ram:reflect}\\
 (\mu_j^--s(s-1))H_j(s)
   &=2\pi R^2\big(sH_j(s+2)+(1-s)H_j(s-2)\big).
 \label{ram:rec}
\end{align}
For $S=\{\infty\}$ the Sonin trace in \eqref{vck:identity} is
\begin{equation}\label{ram:positive}
 \operatorname{Tr}\big(\vartheta(f)S_R\vartheta(f)^*\big)
  =\frac1\pi\sum_j\int_\R |F(iy)|^2
                         |M_j(1/2+iy)|^2\,dy .
\end{equation}
\end{proposition}
\begin{proof}
The Fourier sign follows from simplicity and commutation.
The analytic solution at $R$ has zero boundary flux.
The asymptotic expansion at infinity gives
$\phi_j(x)=O(1/x)$, so the integral converges for $\Re s<1$
\cite[Corollary~4 and Proposition~6]{ram:rrt}. For $\Re s<-1$
move $W_R$ onto $x^{s-1}$. This gives
\[
 (2\pi R)^2 M_j(s+2)=(\mu_j^--s(s-1))M_j(s)
                        +R^2(s-1)(s-2)M_j(s-2).
\]
One may first multiply the power by a smooth cutoff at $A$,
constant below $A$ and zero beyond $2A$. The differentiated
cutoff terms are $O_s(A^{\Re s-1})$. The recursion continues
$M_j$ to the right in steps of two, with a constant nonzero
divisor. Now use $\Gamma_\R(s+2)=s\Gamma_\R(s)/(2\pi)$.
On $\Re s=1/2$ the even Fourier transform acts by reflection
and the quotient $\Gamma_\R(s)/\Gamma_\R(1-s)$, giving
\eqref{ram:reflect} by continuation.

The Fourier transform of $a_j$ in logarithmic coordinates
is $\sqrt2\,M_j(1/2-i\xi)$ and the symbol of $\vartheta(f)$
is $F(-i\xi)$. Expand the Hilbert--Schmidt norm in this
basis and apply Plancherel. This proves \eqref{ram:positive}.
\end{proof}

For the first-prime window above, assume $F(-1/2)=F(0)=0$.
For any one $j$ the corresponding summand in
\eqref{ram:positive} gives a positive lower bound
\[
 \operatorname{Tr}U(f*\widetilde f)\ \ge\
  \frac1\pi\int_\R |F(iy)M_j(1/2+iy)|^2\,dy>0
                    \qquad(f\ne0).
\]
Indeed the defect is nonnegative there and neither entire
factor vanishes identically.

One can obtain a uniform bound by combining this estimate
with the logarithmic norm calculation in the proof of
Corollary~\ref{vtr:inertia}. On our fixed interval it gives
\[
 \mathcal W(f)=\|f\|_{\log}^2+O(\|f\|_2^2),\qquad
 \|f\|_{\log}^2=\int_\R(1+\log(1+|y|))|F(iy)|^2\,\frac{dy}{2\pi},
\]
where $\mathcal W(f)=\operatorname{Tr}U(f*\widetilde f)$ by
\eqref{vtr:weil}. If $\mathcal W(f_n)\to0$ for a sequence
of unit $L^2$ tests satisfying both conditions, their
logarithmic norms stay bounded. Their Fourier tails are
uniformly small in $L^2$, and the Fourier transform from
a bounded time interval to a bounded frequency interval is
Hilbert--Schmidt. Hence a subsequence converges in $L^2$
to a unit vector supported on the closed interval. Its
transform is entire, and convergence of the transforms is
locally uniform by Cauchy--Schwarz. Fatou's lemma in the
one-mode bound forces the product of the limiting transform
and $M_j$ to vanish identically, a contradiction. This proves
an $L^2$ gap, and the norm calculation upgrades it to
$\mathcal W(f)\gg\|f\|_{\log}^2$.

For the full Weil form, Theorem~\ref{e2:window} below gives
an explicit lower bound without either moment condition,
even for an interval extending slightly beyond this length.
The signed defect alone has a different role in
\eqref{vck:identity}.

\smallhead{Adding the finite places}
Write $S_{S,R}$ for the projection previously denoted $S_R$,
and $\Pi=S_{\{\infty\},R}$. Put
\[
 (T_b h)(u)=h(u-b),\qquad
 C_S=\prod_{p\in S,\ p<\infty}(1-p^{-1/2}T_{\log p}).
\]
In these coordinates the Sonin isomorphism of Connes,
Consani and Moscovici \cite[(58), Theorem~4.6]{ram:ccm} is
\begin{equation}\label{ram:sonmap}
              \operatorname{ran} S_{S,R}=C_S\operatorname{ran}\Pi .
\end{equation}
Indeed $M_S=M_{\{\infty\}}C_S^*C_S^{-1}$ and $JC_S^*=C_SJ$,
whence $\mathcal F_S C_S=C_S\mathcal F_{\{\infty\}}$.
Both $C_S$ and its inverse preserve the condition of vanishing
on $(-\infty,\log R]$, by the convergent geometric series
for the inverse of each factor. This proves \eqref{ram:sonmap}
in both directions.

\begin{corollary}[Finite lower bounds for the Sonin trace]
\label{ram:gram}
The vectors $b_j=C_S a_j$ form a Riesz basis of
$\operatorname{ran} S_{S,R}$. Let $B_m:\C^m\to L^2(\R)$ have
columns $b_1,\ldots,b_m$, and set $G_m=B_m^*B_m$,
$A_m=B_m^*\vartheta(f)^*\vartheta(f)B_m$. Then
\begin{equation}\label{ram:limit}
 \operatorname{Tr}(G_m^{-1}A_m)\ \nearrow\
             \operatorname{Tr}(\vartheta(f)S_{S,R}\vartheta(f)^*).
\end{equation}
If $E_S(s)=\prod_{p\in S,\ p<\infty}(1-p^{-s})$, the columns
of $\vartheta(f)B_m$ on the Fourier side at frequency $-y$ are
\[
      \sqrt2\,F(iy)E_S(1/2-iy)M_j(1/2+iy),\qquad j\le m .
\]
\end{corollary}
\begin{proof}
The basis assertion follows from bounded invertibility.
The orthogonal projections $B_mG_m^{-1}B_m^*$ increase
strongly to $S_{S,R}$. Apply normality of the positive trace
and cyclicity at finite rank. The column formula follows by
multiplication of the translation symbols.
\end{proof}

The inverse Gram matrix compensates for the change of metric
under $C_S$. For general $S$ the monotone bounds apply to
the Sonin term of \eqref{vck:identity}. The separate term
with $B_R$ still has to be included in the middle trace.

\smallhead{The signed term at the real place}
For $S=\{\infty\}$ the complementary trace can also be
bounded by finite sums. Take the normalized interior modes
$v_n$ extended by zero, with even $n$. Write $\chi_n$ for
the signed eigenvalue defined by $\mathcal Fv_n=\chi_n v_n$
on $[-R,R]$, and set
\[
 w_n^\pm=\frac{v_n\pm\mathcal Fv_n}{\sqrt{2(1\pm\chi_n)}} .
\]
The two-projection calculation of Section~\ref{varch:sonblock}
gives
\[
 \operatorname{Tr}(\vartheta(f)B_R\vartheta(f)^*)
  =\sum_{n\ {\rm even}}\chi_n
       \big(\|\vartheta(f)w_n^-\|^2-\|\vartheta(f)w_n^+\|^2\big).
\]
If we retain the $m$ largest moduli, the omitted part is
bounded in absolute value by
\[
  2R\|f\|_1^2\sum_{j\ge m}
                   \frac{(2\pi R^2)^{2j}}{(2j)!(4j+1)} .
\]
Indeed $\|\vartheta(f)\|\le\|f\|_1$ and the difference of
the two squared norms has modulus at most $\|f\|_1^2$.
On $[-1,1]$ the even finite Fourier kernel is
$R\cos(2\pi R^2tu)$. Its first $m$ Taylor terms have rank
at most $m$, and the displayed series without $\|f\|_1^2$
bounds the trace norm of the remainder since
$\|t^{2j}\|_2^2=2/(4j+1)$. The singular value tail is no
larger than this error. Together with \eqref{ram:limit}
this gives finite lower bounds, with a controlled signed
remainder, for the two real-place traces combined.

\subsection{Cancellation as the set of places grows}
\label{sem:sec}

Formula~\eqref{vck:identity} fixes the sum of two traces
for a fixed test and cutoff. We now let the radius $L$ grow
and include exactly the primes $p<L^2$ along with the real
place. The signs in this sum have rather different origins.
To distinguish them put $a=\log L$, $I=(-a,a)$ and abbreviate
\[
 P=P_L,\qquad U=\mathcal F_S,\qquad E=UPU,\qquad
 A=1-P-E=\Pi+B,\quad \Pi=S_{S,L},\quad B=B_L .
\]
Here $U$ is the semilocal Fourier involution, distinct from
the centered translations $U_t$. For a self-adjoint operator
$H$ let $H_\pm=(|H|\pm H)/2$. Since $\Pi B=0$,
$A_+=\Pi+B_+$ and $A_-=B_-$. Write $Q_g=\vartheta(g)$
for logarithmic convolution by $g$.

\begin{theorem}[Positive and negative parts of the semilocal correction]\label{sem:signs}
Suppose $f_L\in C_c^\infty(I)$ converges to $f\ne0$ in Schwartz
space. Set $Q=Q_{f_L}$. Then
\begin{equation}\label{sem:linear}
 \operatorname{Tr} Q A_+ Q^*\sim \operatorname{Tr} Q A_- Q^*\sim c_f L,\qquad
 c_f=\frac2\pi\int_{\R}\frac{|\widehat f(y)|^2}{\sqrt{1/4+y^2}}\,
                     \frac{dy}{2\pi}>0 .
\end{equation}
\end{theorem}
Throughout let $\widehat g(y)=\int_\R g(u)e^{-iuy}\,du$.
Choose a smooth phase $s_S(-y)=e^{i\phi_L(y)}$ with
$\phi_L(0)=0$ and put $\theta(y)=\phi_L(y)+2ay$.
Logarithmic differentiation gives
\begin{equation}\label{sem:phase}
 \theta'(y)=2a+\phi_\infty'(y)+
        2\Re\sum_{p<L^2}\sum_{j\ge1}(\log p)p^{-j/2+ijy}.
\end{equation}
The real place contributes
$\phi_\infty'(y)=-2\Re(\Gamma_\R'/\Gamma_\R)(1/2+iy)$.
The following estimate separates the two signs before taking
any prime number limit.

\begin{lemma}[The two signs of the phase derivative]\label{sem:abs}
For $L\ge3$ and $Q=Q_{f_L}$ with $f_L$ in a bounded family
of Schwartz functions, there is a common error $e_L$ such that
\begin{align}
 \operatorname{Tr}(Q A_\pm Q^*)
 &=\int_\R(\mp\theta'(y))_+|\widehat f_L(y)|^2\,\frac{dy}{2\pi}
          + e_L,\qquad 0\le e_L\ll(\log L)^2. \label{sem:phaseparts}\\
 \|[P,E]Q^*\|_1+\|(|A|-A^2)Q^*\|_1
 &\ll(\log L)^2. \label{sem:absbd}
\end{align}
The constants are uniform on the family.
\end{lemma}
\begin{proof}
Move the cut to zero by $v(u)\mapsto v(u+a)$. In the new
coordinates write $P_-=\ind_{u\le0}$, $P_+=1-P_-$ and
$M_b$ for the Fourier multiplier with symbol $b$. Then
\[
 P=P_-,\qquad 1-E=M_g P_- M_{\bar g}=:K,\qquad
 A=K-P_-,\qquad g(y)=e^{i\theta(y)} .
\]
The multiplier $Q^*$ is unchanged. The kernel of $A$ against
$dz/(2\pi)$ in Fourier coordinates is
\[
                i\,\frac{g(y)\overline{g(z)}-1}{y-z}.
\]
Indeed $\widehat{\ind_{u\le0}}=\pi\delta_0+i\,{\rm pv}(1/y)$
and the numerator cancels the diagonal singularity.
For each fixed $L$ the derivatives of $g$ grow at most
polynomially by \eqref{sem:phase} and Stirling's formula.
After multiplication on the right by
$\overline{\widehat f_L(z)}$, the kernel satisfies
\eqref{varch:osc}. Near $y=z$ use the smooth divided
difference, and for $|y-z|\ge1$ the first two input derivatives
have decay $O_N((1+|z|)^{-N}|y-z|^{-1})$. Thus $AQ^*$ and
$|A|Q^*$ are trace class. The kernel of $QAQ^*$ is Schwartz
with diagonal $-\theta'(y)|\widehat f_L(y)|^2$.

\smallhead{One frequency interval}
Let $I$ now denote a frequency interval of centre $y_0$
and length $h$. Write $\Theta(v)=\theta(y_0+hv)$ on $|v|\le1$.
Suppose either all derivatives of orders one through five
are bounded by a fixed constant there, or for some $d\ge1$
\[
 |\Theta'|\ge d,\qquad |\Theta^{(j)}|\le C d
                         \quad(2\le j\le5).
\]
Take $\sigma=\operatorname{sgn}\Theta'$ in the latter case,
and either sign $\sigma=\pm1$ in the bounded case. We claim
\begin{equation}\label{sem:local}
 \|(A^2+\sigma A)M_{\ind_I}\|_1+
          \|[P,E]M_{\ind_I}\|_1\ll1
\end{equation}
independently of $d$. Modulation and positive dilation commute
with $P_\pm$ and reduce the frequency coordinate to $v$.
In these coordinates $g=e^{i\Theta}$. Choose a real
smooth cutoff $b$ equal to one on $[-1/2,1/2]$ and supported
in $(-1,1)$.

The operator $P_- M_{b e^{-i\sigma\Theta}}P_+$ has trace
norm $O(1)$.
Reflecting the negative half-line gives kernel $H(x+z)$,
$x,z>0$, where
\[
 H(t)=\int b(v)\exp(i(-\sigma\Theta(v)-tv))\,\frac{dv}{2\pi}.
\]
For $0\le j\le2$, four integrations by parts give
$|H^{(j)}(t)|\ll (1+t)^{-4}$ for $t\ge0$. Indeed the phase
derivative has modulus at least $d+t$ in the second case,
and the reciprocal and its first four derivatives are
$O((d+t)^{-1})$. In the bounded case one integrates only
for $t$ larger than twice the derivative bound plus one.
To get the trace norm, extend the kernel to the plane as
$\eta(x)\eta(z)H(x+z)$, with $\eta$ smooth, one on the
positive half-line and zero below $-1$. The same bounds
on $[-2,0]$ in the sense of a uniform constant follow
directly from the integral. The right side of
\eqref{varch:osc} is bounded since
$\int_0^\infty(1+t)^5(1+t)^{-8}\,dt<\infty$.
Restrict back to the quadrant. Taking zero phase and adjoints
also gives $\|[P_-,M_b]\|_1\ll1$.

Set $X_+=P_+K$ and $X_-=P_-(1-K)$. Moving $M_b$
through $P_\pm$ costs bounded trace norm. Thus
$X_\sigma M_b$ has trace norm $O(1)$, since the relevant
factor is $P_+M_{bg}P_-$ for $\sigma=1$ and
$P_-M_{bg}P_+$ for $\sigma=-1$. The first is the
adjoint of the estimated operator in its case. Also
$[K,M_b]=M_g[P_-,M_b]M_{\bar g}$ has bounded trace norm,
so the same conclusion holds for $X_\sigma^* M_b$.
Now $A^2+\sigma A=X_\sigma+X_\sigma^*$, and
$X_\sigma-X_\sigma^*$ equals $[P,E]$ up to sign. This proves
\eqref{sem:local} since the interval multiplier factors
through $M_b$.

\smallhead{Counting intervals}
Divide the line into intervals of length $1/8$ with centres
$y_k=k/8$, $k\in\Z$. Set $B_k=(L+|k|+2)^2$. The derivative
$\theta'$ extends holomorphically to $|y-y_k|\le1/4$ with
modulus $O(B_k)$. Indeed in \eqref{sem:phase} write twice the
real part as the sum of the two opposite frequencies. The
geometric series then cost
$O(\sum_{p<L^2}(\log p)p^{-1/4})=O(L^{3/2})$.
The two gamma logarithmic derivatives have arguments
bounded away from their poles and contribute
$O(\log(2+|k|))$. Taylor expansion about $y_k$ gives a real
polynomial $p$ of degree $O(\log B_k)$ with
$\|\theta'-p\|_{C^4}\le1$ on $|y-y_k|\le1/8$.
This follows from the geometric tail on a disc of radius
$3/16$ and Cauchy's inequalities on the smaller disc.

Bisect each interval successively. Stop on $I$ of length
$h$ if $h\le B_k^{-1}$ or
\[
              h\sum_\zeta\frac1{|y_0-\zeta|}\le\tfrac14 ,
\]
where $y_0$ is its centre and $\zeta$ runs over the complex
roots of $p$ with multiplicities. At a root the reciprocal
is infinite. If $p$ is constant, stop immediately.
For the first stopping rule all required scaled derivatives
are bounded by Cauchy's inequalities. For the second,
factor $p(y_0+hv)/p(y_0)$ into factors
$1+hv/(y_0-\zeta)$. On $|v|\le1$ the modulus is bounded
below by $3/4$, and on $|v|\le2$ it is at most $e^{1/2}$.
Thus the first four derivatives in $v$ on $[-1,1]$ are
bounded by a constant times $|p(y_0)|$ before normalization.
Since $\Theta'(v)=h p(y_0+hv)+O_{C^4}(h)$, the interval
satisfies the preceding claim, according as $h|p(y_0)|$
is bounded or large. The constant case follows directly.

Each final interval other than an unsplit initial interval
has a parent of length $2h>B_k^{-1}$ which failed the second
test. At every $y$ in the final interval,
\[
           \sum_\zeta \frac1{|y-\zeta|+B_k^{-1}}\gg h^{-1}.
\]
Indeed if a root is within $2h$ of the parent centre,
one term suffices. Otherwise each denominator is at most
a fixed multiple of its distance from that centre.
Integrate over the disjoint final intervals. Each root costs
$O(\log B_k)$ by projection onto the real axis, so each initial
interval has $O(1+(\log B_k)^2)$ pieces.

\smallhead{Recovering the signed traces}
Let $R_+$ and $R_-$ be the frequency projections onto
$\theta'\ge0$ and $\theta'<0$, respectively. By
\eqref{sem:local},
\begin{equation}\label{sem:polar}
 \|[P,E]Q^*\|_1+
 \sum_{\sigma=\pm1}\|(A^2+\sigma A)Q^*R_\sigma\|_1
      \ll (\log L)^2 .
\end{equation}
Indeed on each piece restrict the estimate to the indicated
sign and multiply by $\sup_I|\widehat f_L|$. Both choices
are available on pieces with bounded scaled derivatives.
Sum first over the pieces and then over $k$, using uniform
Schwartz decay. The series converges in trace norm and
represents the operator by strong convergence of the
frequency cutoffs.

For $-1\le t\le1$ both $(\sigma t)_+$ and $|t|-t^2$
are bounded by $|t^2+\sigma t|$. Factoring each through
$t^2+\sigma t$ by a bounded Borel multiplier proves
\eqref{sem:absbd} and
\[
  0\le e_L:=
       \sum_{\sigma=\pm1}\operatorname{Tr}
                (R_\sigma Q A_\sigma Q^*R_\sigma)
       \ll (\log L)^2 .
\]
On each summand use $A_{-\sigma}=A_\sigma-\sigma A$.
The trace of $R_\sigma QAQ^*R_\sigma$ is the integral of
the diagonal over the corresponding sign set. This follows
by approximating its indicator almost everywhere by smooth
compactly supported functions bounded by one and passing
to the limit against the trace class operator. Summing
the two compressions for either $A_+$ or $A_-$ now gives
\eqref{sem:phaseparts}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sem:signs}]
Put $a=\log L$. We use the classical de la Vallée Poussin
remainder in the prime number theorem, for instance
\cite[Corollary~1.2]{sem:JY},
\[
 \sum_{p\le x}\log p=x+O(x e^{-c\sqrt{\log x}})
\]
for some $c>0$. Partial summation in the first power of
each prime in \eqref{sem:phase} gives, with $c_1>0$,
\begin{equation}\label{sem:pnt}
 \theta'(y)=2L\Re\frac{e^{2iay}}{1/2+iy}
       +O\big((1+|y|)L e^{-c_1\sqrt a}\big).
\end{equation}
Indeed integrate $x^{-1/2+iy}$ against the prime sum up
to $L^2$. The endpoint convention costs $O((\log L)/L)$.
For the remainder split the integral at $L$ and use
$|(x^{-1/2+iy})'|\ll(1+|y|)x^{-3/2}$. The powers $j\ge2$
cost $O(\sum_{p<L^2}(\log p)/p)=O(\log L)$.
We also have $|\theta'(y)|\ll L+\log(2+|y|)$ by absolute
values and Stirling's formula.

By \eqref{sem:phaseparts} and \eqref{sem:pnt}, after division
by $L$ we need the angular mean of
\[
 (y,v)\longmapsto
     \left(\mp 2\Re\frac{e^{iv}}{1/2+iy}\right)_+,
              \qquad v=2ay .
\]
Uniform Schwartz bounds control the tails and allow the
replacement of $\widehat f_L$ by $\widehat f$. On compact
$y$-intervals approximate the displayed function uniformly
by trigonometric polynomials in $v$ with continuous
coefficients in $y$. The nonconstant terms vanish after
integration by Riemann--Lebesgue. The circular average is
$2/(\pi\sqrt{1/4+y^2})$ for either sign. This proves
\eqref{sem:linear}.
\end{proof}

\begin{corollary}[Quantitative cancellation]\label{sem:quant}
For the test families of Theorem~\ref{sem:signs} there is
$c_2>0$ such that
\[
 \operatorname{Tr}(QA_\pm Q^*)=
 Lc_{f_L}\ \pm\ \tfrac12\operatorname{Tr}(QAQ^*)
       +O\big(L e^{-c_2\sqrt{\log L}}\big).
\]
For a fixed compactly supported smooth $f$, each trace is
$c_f L+O_f(L e^{-c_2\sqrt{\log L}})$.
\end{corollary}
\begin{proof}
It suffices to estimate half the sum. By
\eqref{sem:phaseparts} and \eqref{sem:pnt} we integrate
\[
 L\,\frac{|\widehat f_L(y)|^2}{|1/2+iy|}
       \big|\cos(2ay-\arg(1/2+iy))\big|
\]
against $dy/(2\pi)$ up to the stated error. The absolutely
convergent Fourier series of $|\cos v|$ has constant term
$2/\pi$ and only even harmonics. For a positive index $n\ge2$
the integrand of the harmonic, apart from $L$ and its
Fourier coefficient, continues as
\[
 e^{2inaz}\widehat f_L(z)\overline{\widehat f_L(\bar z)}
     (1/2-iz)^{(n-1)/2}(1/2+iz)^{-(n+1)/2}.
\]
Shift to $\Im z=1/4$ using the branches positive at zero
and rapid decay for fixed $L$ on the closed strip.
The two powers together are bounded by $4\cdot 3^{n/2}$.
The product of the transforms has integral of its modulus
at most $e^{a/2}\|f_L\|_2^2$ in measure $dy/(2\pi)$, by
Cauchy--Schwarz, Plancherel and support in $(-a,a)$.
With the exponential factor $e^{-na/2}$ the nonconstant
terms sum to $O(e^{-a/2})$ before multiplication by $L$,
including negative indices by conjugation. This proves
the estimate. For fixed $f$, the signed trace is $O_f(a+1)$
by the diagonal formula and \eqref{sem:phase}, since
$|\widehat f|^2$ has compactly supported inverse transform.
\end{proof}

The same argument applies to Lipschitz functions $H$ on
$[-1,1]$ with $H(0)=0$. Indeed
$H(t)+\sigma H(-\sigma)t$ vanishes at $0,-\sigma$, hence
its modulus is at most $4\operatorname{Lip}(H)|t^2+\sigma t|$.
By \eqref{sem:polar} and the diagonal computation,
\[
 \operatorname{Tr}(QH(A)Q^*)=
    \int_\R H(-\operatorname{sgn}\theta'(y))\,|\theta'(y)|
       |\widehat f_L(y)|^2\frac{dy}{2\pi}
       +O\bigl(\operatorname{Lip}(H)(\log L)^2\bigr).
\]

For the family in Theorem~\ref{sem:signs} this gives
\[
 \operatorname{Tr}(QH(A)Q^*)=
        (H(1)+H(-1))c_f L+o(L).
\]
In particular for $0<\epsilon<1/2$ the contribution of the
intermediate singular values satisfies
\[
 \operatorname{Tr}\bigl(Q\,\ind_{[\epsilon,1-\epsilon]}(|A|)Q^*\bigr)
   \ll \frac{(\log L)^2}{\epsilon(1-\epsilon)}
\]
by \eqref{sem:absbd}, since $v-v^2\ge\epsilon(1-\epsilon)$
on that interval. The error in \eqref{sem:phaseparts}
is relative to the integral of the actual phase.
Theorem~\ref{e2:phase} below gives its exact order. Passage to
$c_f L$ also involves the distribution of primes and the
convergence of the tests.

\smallhead{The contribution of the Sonin space}
We give a pointwise bound on Mellin evaluation that
retains the Euler factors at their common frequency. Use
physical coordinates on $x>0$ with measure $dx$, so the
logarithmic representative of $v$ is $e^{u/2}v(e^u)$.
The real Fourier transform becomes the unitary cosine
transform. Set $E_S(s)=\prod_{p<L^2}(1-p^{-s})$.

\begin{lemma}\label{sem:ev}
For $v\in\operatorname{ran}\Pi$ let
$\mathcal M v(s)=\int_L^\infty v(x)x^{s-1}\,dx$ for
$\Re s<1/2$. This extends across the critical line and,
for any orthonormal basis $(v_j)$ of that subspace,
\begin{equation}\label{sem:density}
 \sum_j|\mathcal M v_j(1/2+iy)|^2
 \ll |E_S(1/2+iy)|^2\cosh(\pi y)\, L^{-3}e^{-4\pi L^2}.
\end{equation}
\end{lemma}
\begin{proof}
Write $v=C_S u$ with $u$ in the real Sonin space. The physical
form of the inverse and the support of $v$ give
\[
 u(x)=\sum_{n:\ p\mid n\Rightarrow p<L^2}\frac1n v(x/n),
 \qquad
 \int_L^\infty |u(x)|\frac{dx}{x^2}
 \le\zeta(2)\int_L^\infty |v(x)|\frac{dx}{x^2}
 \ll L^{-3/2}\|v\|_2.
\]
The sum includes one. Also $\mathcal M v(s)=E_S(1-s)\mathcal M u(s)$.
For $-1<\Re s<1/2$ use
\[
 x^{s-1}=\frac2\pi\cos(\pi s/2)
                  \int_0^\infty\frac{z^s}{x^2+z^2}\,dz.
\]
For each $z>0$ the even function
\[
 b_z(x)=\frac{1}{x^2+z^2}
 \left(1-\frac{\cos(2\pi L\sqrt{x^2-L^2})}
                   {\cosh(2\pi L\sqrt{L^2+z^2})}\right)
\]
is entire of exponential type at most $2\pi L$ and square
integrable on the real axis. The square root disappears in the
cosine series, and both apparent poles are removable.
By Paley--Wiener its Fourier transform is supported in $[-L,L]$.
Thus the pairing of $u$ with $b_z$ is zero. Subtract $b_z$
inside the pairing. On $x\ge L$ the remainder in the rational
kernel is bounded by $2x^{-2} e^{-2\pi L\sqrt{L^2+z^2}}$.
The initial interchange is absolutely convergent by Cauchy--Schwarz,
and this remainder continues the Mellin transform to $\Re s>-1$.
Since
\[
 \int_0^\infty z^{1/2} e^{-2\pi L\sqrt{L^2+z^2}}\,dz
       \ll e^{-2\pi L^2}
\]
by splitting at $z=L$, the claimed bound follows by squaring
the norm of the evaluation functional on the semilocal space.
On the line $|E_S(1-s)|=|E_S(s)|$.
\end{proof}

\begin{corollary}\label{sem:rapid}
Under the hypotheses of Theorem~\ref{sem:signs},
for each $N>0$,
\begin{equation}\label{sem:main}
 \operatorname{Tr}(Q\Pi Q^*)=O_N(L^{-N}),\qquad
 \operatorname{Tr}(QB_\pm Q^*)\sim c_f L .
\end{equation}
\end{corollary}
\begin{proof}
Split the symbol of $Q$ by a smooth cutoff $\eta(y/L^2)$
equal to one on $[-1,1]$ in the scaled variable and supported
in $[-2,2]$. Write $Q=Q_{\rm lo}+Q_{\rm hi}$. On the first
support the density in \eqref{sem:density} is
$O(\exp(-2\pi L^2+O(L/\log L)))$, since
$\sum_{p<L^2}p^{-1/2}\ll L/\log L$. The continued values
agree almost everywhere with the $L^2$ Mellin transform,
by Plancherel and passage to the boundary from the left.
For an orthonormal basis $(v_j)$ of the Sonin space and
$q_{\rm lo}$ the low frequency multiplier, Tonelli gives
\[
  \|Q_{\rm lo}\Pi\|_{\rm HS}^2
  =\int_\R |q_{\rm lo}(-y)|^2
      \sum_j|\mathcal M v_j(1/2+iy)|^2\,\frac{dy}{2\pi}.
\]
It is exponentially small by the density estimate and
the uniform $L^2$ bound on the test family.

For the other part the inverse transform $g_L$ of the high
frequency symbol is $O_N(L^{-N})$ in each fixed Schwartz
seminorm, by the uniform seminorm bounds on $f_L$.
For each $M$, $L^M g_L$ belongs to a bounded Schwartz family.
Apply \eqref{sem:phaseparts} to that family. Since
$\Pi\le A_+$ and $|\theta'(y)|\ll L+\log(2+|y|)$, we get
\[
 \|Q_{\rm hi}\Pi\|_{\rm HS}^2\ll_M L^{-2M}(L+(\log L)^2).
\]
Finally use the triangle inequality for the two
Hilbert--Schmidt norms and square. This proves the first
assertion without an orthogonality assumption on the two
frequency cutoffs. Subtract it from
\eqref{sem:linear} to obtain the second.
\end{proof}

All the preceding Lipschitz trace estimates transfer to $B$
up to a rapidly decreasing error, since
$H(A)=H(B)+H(1)\Pi$ for $H(0)=0$.

For a fixed $f\in C_c^\infty(\R)$ the total signed trace
$\operatorname{Tr}(QAQ^*)$ is exactly
$-2(\log L)\|f\|_2^2$ plus a constant for all large $L$,
by \eqref{vck:identity}. Both terms of order $L$ therefore
occur inside the complementary trace. Their cancellation
precedes the compensation by the volume term.

\subsection{The cost of a change of sign}

The two phase integrals in \eqref{sem:phaseparts} omit the
interaction of frequencies on opposite sides of a stationary
point. This interaction gives a lower bound for their common
error.

\begin{theorem}[Sharp order of the common phase error]\label{e2:phase}
For the test families of Theorem~\ref{sem:signs} the error
$e_L$ of Lemma~\ref{sem:abs} satisfies
\[
 \liminf_{L\to\infty}\frac{e_L}{(\log L)^2}
     \ \ge\ \frac{1}{2\pi^2}\|f\|_2^2 .
\]
In particular $e_L\asymp_f(\log L)^2$ for a fixed nonzero test.
\end{theorem}

\begin{proof}
Use Fourier measure $dy/(2\pi)$ and set $a=\log L$.
Recall the two projections $R_\pm$ onto the sets
$\theta'\ge0$ and $\theta'<0$. The error is
\[
 e_L=\sum_{\sigma=\pm1}\|R_\sigma Q A_\sigma^{1/2}\|_{\rm HS}^2 .
\]
Partition a compact interval into finitely many intervals $J$
of positive length with disjoint interiors. Write
$D_{J,\pm}=\ind_J R_\pm$ and
$m_{J,L}=\inf_J|\widehat f_L|$. We have
\[
  2e_L\ \ge\
   \sum_J m_{J,L}^2\|D_{J,+} A D_{J,-}\|_{\rm HS}^2 .
\]
Indeed split $A=A_+-A_-$ and use the squared triangle
inequality with factor two. Abbreviating $D_{J,\pm}$ to
$D_\pm$, we can bound the first squared norm by
$\|D_+ A_+^{1/2}\|_{\rm HS}^2$, since $A_+^{1/2}D_-$
is a contraction. Use the adjoint for the second squared
norm, giving the analogous bound with $D_-$ and $A_-$.
After multiplication by $m_{J,L}^2$ each bound is at most
$\|D_\pm Q A_\pm^{1/2}\|_{\rm HS}^2$ for the respective sign.
Sum over the disjoint pieces, omitting those with $m_{J,L}=0$.

\smallhead{Stationary points}
Put $\rho(y)=2/|1/2+iy|$ and
$\alpha(y)=2ay-\arg(1/2+iy)$ with argument zero at $y=0$.
Uniformly on each fixed $J$,
\[
 \theta'(y)=L\rho(y)\cos\alpha(y)+o_J(L),\qquad
 \theta''(y)=-2aL\rho(y)\sin\alpha(y)+o_J(aL).
\]
The first formula is \eqref{sem:pnt}. For the second,
differentiate the prime sum in \eqref{sem:phase} and apply
partial summation with weight $i(\log x)x^{-1/2+iy}$.
On $J$ its derivative in $x$ is $O_J(x^{-3/2}(1+\log x))$,
so the same split at $L$ costs $O_J(aL e^{-c\sqrt a})$ for
some $c>0$. The higher powers cost
$O(\sum_{p<L^2}(\log p)^2/p)=O(a^2)$. Differentiation
of the factor $(1/2+iy)^{-1}$ in the main term costs $O_J(L)$.

Since $\alpha'=2a+O(1)$, there are
$2a|J|/\pi+O_J(1)$ intervals in $J$ given by
$|\alpha(y)-(\ell+1/2)\pi|\le\pi/6$ with $\ell\in\Z$,
discarding the ones meeting the endpoints. On each,
$\theta'$ has opposite signs at the two ends and
$\theta''$ has constant sign and magnitude comparable to
$aL$. There is a unique zero $x$ of $\theta'$ there.
Its phase differs from $(\ell+1/2)\pi$ by $o_J(1)$.
Thus each such interval contains $[x-c_J/a,x+c_J/a]$
for some fixed $c_J>0$ and all large $L$.

\smallhead{A lower bound near each zero}
For $(aL)^{-1/2}\le r\le c_J/a$ and $0<v<1$ take
\[
                   y=x+rv,\qquad z=x-r(1-v).
\]
Interchange $y,z$ if necessary to put $y$ in the positive
and $z$ in the negative derivative set. These regions are
disjoint for different $x$. The absolute Jacobian is $r$.
For $\psi=\theta(y)-\theta(z)$, the mean value theorem gives
\[
 |\partial_v\psi|=r|\theta'(y)-\theta'(z)|\asymp_J aLr^2,
 \qquad |\partial_v^2\psi|\ll_J aLr^2 .
\]
One integration by parts including the endpoints gives
$\int_0^1e^{i\psi}\,dv\ll_J(aLr^2)^{-1}$.
By the kernel in the proof of Lemma~\ref{sem:abs}, the squared
modulus to integrate is $(2-2\cos\psi)/r^2$. Consequently
each region contributes to the squared Hilbert--Schmidt norm
\[
 \frac{1}{4\pi^2}\int_{(aL)^{-1/2}}^{c_J/a}
       \big(2+O_J((aLr^2)^{-1})\big)\,\frac{dr}{r}
      =\frac{a-\log a+O_J(1)}{4\pi^2}.
\]
Multiply by the number of zeros just found and divide by
$a^2$. Uniform convergence of the transforms on the partition
gives
\[
 \liminf_{L\to\infty}\frac{e_L}{a^2}
       \ge\frac{1}{4\pi^3}\sum_J |J|\inf_J|\widehat f|^2 .
\]
Refine the lower sums and exhaust the line. Plancherel proves
the assertion, and \eqref{sem:phaseparts} supplies the upper
bound.
\end{proof}

\secmark{The zero divisor and the trace of an average}{The zero divisor}\label{v:zeros}

\subsection{The two ends of the strip}\label{vco:ends}

Here and below we use the elementary factorization and model
space facts reviewed in \cite[Theorem~2.16, \S5.4 and
Proposition~7.1]{vco:GR}. We give the arguments that involve the
particular symbol $X$. Write $\xi(s)=s(s-1)\Gamma_\R(s)\zeta(s)/2$,
so that $X(z)=\xi(1/2+z)$. Write $\lambda=\rho-1/2$ for a
zero $\rho$ of $\xi$, and list the $\lambda$ with multiplicities
unless specified otherwise. They lie in $|\Re\lambda|\le1/2$
by the Euler product and reflection. In particular none is real,
since the alternating Dirichlet series gives $\zeta(s)<0$ for
real $0<s<1$ and $X(\pm1/2)=1/2$.

\begin{lemma}[Exclusion of singular factors]\label{vco:factor}
Let $Y\ne0$ be entire and bounded on every finite vertical
strip. Its inner factor $B_Y$ on $S_a$ is a Blaschke product
and
\[
 \overline{YH_a}=B_YH_a
    =\{F\in H_a:F/Y\text{ is holomorphic on }S_a\}.
\]
In particular $B=B_X$ is the even Blaschke product with
zeros $\lambda$, up to a constant of modulus one.
\end{lemma}
\begin{proof}
In the coordinates of \eqref{vco:kernel}, $Y$ continues
across the boundary away from $i,-i$. Its Blaschke product
continues there too, since interior zeros can accumulate
only at these ends. On compact arcs avoiding also the
boundary zeros, the logarithm of the modulus of their
quotient is bounded near the arc. By weak radial limits of
its Poisson representation there is no singular measure
there. At an isolated boundary zero, finite order of
vanishing excludes an atom, whose negative logarithm would
grow like $(1-r)^{-1}$ on the radius.

An atom at $i$ would give along $w(iy)=i\tanh(\kappa y)$
\[
 \log |Y(iy)|\le C-c e^{2\kappa y}\qquad(y\to+\infty)
\]
for some $c>0$. To exclude it take $b_1>2a$ and bound $|Y|$
by $M$ on $0<\Re z<b_1$. Jensen's inequality for the
subharmonic function $\log|Y|$ in a disc model of this strip,
centred at a point where $Y\ne0$, and Fatou's lemma give
\[
 \int_\R \log\frac{M}{|Y(iy)|}\,e^{-\pi|y|/b_1}\,dy<\infty .
\]
Indeed the boundary density of harmonic measure on this
line is comparable to the indicated weight by the map
$z\mapsto e^{i\pi z/b_1}$. Since $\pi/b_1<2\kappa$ we
have a contradiction. The same argument at the other end
excludes the last possible atom.

Cyclicity of the outer factor gives the closed range.
For the division assertion divide by finite Blaschke
subproducts, preserving the norm, and take a weak limit.
For $X$ the required bounds follow from \eqref{v:xi}.
Pairing opposite zeros gives an even product.
\end{proof}

We identify $Q_a$ with $H_a\ominus BH_a$ and, after the unitary
map \eqref{vco:kernel}, with the disc model space
$K_B=H^2(\mathbb D)\ominus BH^2(\mathbb D)$, using the same
letters for multipliers in the two coordinates. In these
realizations $T_F$ is compressed multiplication.

\subsection{When a single test gives the trace}

Theorem~\ref{vcomp:closure} allows all even Schwartz functions
with two moment conditions. We can now decide exactly when
one differentiated sum generates their closed image.

\begin{theorem}[Criterion for a single test]\label{v:single}
Let $\varphi$ be even Schwartz with
$\varphi(0)\widehat\varphi(0)\ne0$. Replace $k$ by $k_\varphi$
in the convolution graph. Its first projection has the
same image $D_a$. Its closed second image agrees with the
original one if and only if $m_\varphi$ has no zero in
$S_a$. In that case the identity gives the same three
actions on the reduced spaces.

Suppose more generally that the extra divisor of
$m_\varphi$ in $S_a$ is finite, with orders $d_\omega$.
For $f\in C_c^\infty(\R)$ of transform $F$, the change
in the alternating trace \eqref{v:introtrace} is exactly
\begin{equation}\label{v:cost}
                  -\sum_\omega d_\omega F(1/2+\omega).
\end{equation}
This includes zeros shared with $X$.
\end{theorem}
\begin{proof}
By \eqref{v:testpoisson} the two tail conditions are
unchanged. The sum
$(\partial_u^2-1/4)k_\varphi$ decreases with all derivatives
faster than any exponential at both ends. Its transform
$Y=Xm_\varphi$ is therefore entire and bounded on every
finite vertical strip, even when $m_\varphi$ is unbounded
on $S_a$. The proof of Theorem~\ref{v:relation}, with $Y$
in place of $X$, gives the graph $F\mapsto YF/b$ on $D_a$
and identifies the closed second image with
$\overline{YH_a}$ and with the closed span of the translates
of the differentiated sum. Lemma~\ref{vco:factor} proves
the criterion. Indeed $X\in H_a$ lies in the original
closed image and fails the new division condition as soon
as $m_\varphi$ has a zero in the strip.

For a finite extra divisor let $B_1$ be its Blaschke
product. The natural map from the new quotient to the old
one has kernel
\[
        BH_a/BB_1H_a\simeq H_a/B_1H_a .
\]
Multiplication by $B$ realizes the isometry and intertwines
all the multipliers. The latter quotient consists of the
jets of orders $0,\ldots,d_\omega-1$ at the extra points.
Indeed the kernel is given by division and one interpolates
the jets by a polynomial times $e^{z^2}$. The action on
these jets is triangular with diagonal $F(1/2+\omega)$
after the twist. The extra space is finite dimensional.
Trace class on the old quotient follows from
Theorem~\ref{v:lefs}, so the trace adds across this exact
sequence. The middle degree contributes the minus sign.
\end{proof}

For the Gaussian $m_\varphi=1$. The smoothing of
Proposition~\ref{v:change} also has no extra divisor at
any width. More generally, if the two moments are nonzero,
the criterion holds at every width precisely when the entire
function $m_\varphi$ has no zero anywhere. In contrast take
$\varphi=4(D_x+1/2)^2 e^{-\pi x^2}$. Integration by parts
gives $m_\varphi(z)=4z^2$. Both moments are still one, yet
the trace changes by $-2F(1/2)$. Thus fixing the two pole
characters alone does not determine the middle trace.
Theorem~\ref{e2:extra} below treats an arbitrary extra
divisor.

\subsection{Upper and lower counts on finite intervals}

\begin{lemma}\label{vco:counts}
For a constant $L>0$ and all $|T|$ sufficiently large,
\[
 \#\{\lambda:|\Im\lambda-T|\le 1\}\ll \log(2+|T|),\qquad
 \#\{\lambda:|\Im\lambda-T|\le L\}\gg \log(2+|T|).
\]
\end{lemma}
\begin{proof}
The entire function $X$ has order at most one. For example
in the integral for $k_0$ its growth at radius $r$ is bounded
by $C\int_0^\infty \exp(ru-c_1 e^{2u})\,du$ for some
$c_1>0$, using the Gaussian and evenness. This is at most
$\exp(O((r+1)\log(2+r)))$ by the gamma integral.
The Hadamard expansion gives, at fixed $c>1/2$,
\begin{equation}\label{vco:countproof}
 \sum_{\lambda}
 \frac{c-\Re\lambda}{(c-\Re\lambda)^2+(T-\Im\lambda)^2}
       =\Re\frac{X'}{X}(c+iT)
       =\tfrac12\log(2+|T|)+O_c(1).
\end{equation}
For the first equality group the logarithmic derivatives
for $\lambda$ and $-\lambda$. Their series converges locally
normally off the divisor since $\sum_{\lambda\ne0}|\lambda|^{-2}$
converges. The possible constant is zero by oddness. The second equality follows
from the Euler product and Stirling's formula. Each summand is
comparable to $(1+(T-\Im\lambda)^2)^{-1}$. Positivity gives
the upper bound. Using it in unit intervals shows that the
tail with $|T-\Im\lambda|>L$ is
\[
 \ll_c \sum_{n\ge L-1}
       \frac{\log(2+|T|)+\log(2+n)}{1+n^2}.
\]
Choose $L$ large and then $|T|$ large. The tail is at most half
the total, proving the second bound.
\end{proof}

\subsection{Ordinary traces on the quotient}

\begin{theorem}\label{vco:trace}
Let $F$ be bounded and holomorphic on $S_a$ with boundary values
$F(\pm a+iv)=O_N((1+|v|)^{-N})$ for every $N$. The singular
values of $T_F$ decrease faster than every power, and
\begin{equation}\label{vco:traceformula}
             \operatorname{Tr}T_F=\sum_\lambda F(\lambda)
\end{equation}
with absolute convergence. The conclusion applies in particular
to every smooth compactly supported time average.
\end{theorem}

\begin{proof}
Order the zeros by increasing $|\Im\lambda_n|$ and put
$b_n=w(\lambda_n)$. Let $B_{n-1}$ denote the product of the
first $n-1$ Blaschke factors. In disc coordinates the vectors
\[
   e_n(u)=B_{n-1}(u)\frac{\sqrt{1-|b_n|^2}}{1-\overline{b_n}u}
\]
form an orthonormal basis of $K_B$. Indeed successive divisions
by one factor give orthogonal differences of dimension one,
and the intersection of the successive ranges is $BH^2$.
This proof includes repetitions. On the boundary $|e_n|^2$
is the Poisson kernel of $b_n$. With the inner product linear in
the first argument,
\begin{equation}\label{vco:row}
 \langle T_Fe_n,e_n\rangle=F(\lambda_n),\qquad
 \|T_F^*e_n\|^2\le
     \sum_\pm\int_{\R}|F(\pm a+iv)|^2
       P_\pm(\Re\lambda_n,v-\Im\lambda_n)\,dv .
\end{equation}
The inequality follows by orthogonal projection of
$\overline F e_n$. The parameters $\Re\lambda_n$ lie in
$[-1/2,1/2]\subset(-a,a)$, so the densities are bounded
by $C_a e^{-2\kappa|v-\Im\lambda_n|}$. In particular boundary
decay of order $N\ge0$ gives
$\|T_F^*e_n\|\ll_{a,F,N}(1+|\Im\lambda_n|)^{-N}$.
By Lemma~\ref{vco:counts}, $n\ll (2+|\Im\lambda_n|)
\log(2+|\Im\lambda_n|)$. Under the stated rapid decay
the row norms are therefore rapidly decreasing in $n$.
Keeping the first $k$ rows gives a rank at most $k$
approximation with trace norm error bounded by the sum of
the remaining row norms. The diagonal formula now proves
\eqref{vco:traceformula}. The estimates for smooth time averages
follow by integration by parts.
\end{proof}

The proof requires no separation of distinct zeros. In particular
one need not sum operator norms of spectral projections in order
to obtain an ordinary trace.

\subsection{A one-sided trace on the middle space}\label{pn:operators}

The subtraction in \eqref{pn:def} has an operator realization.
It allows an arbitrary value at zero even if a test is given
only on the positive half-line.

\begin{theorem}[One-sided trace]\label{pn:one}
Let $c>a$ or $c=0$, and let $f$ be smooth of compact
support on $[0,\infty)$. Put $R_c=(c-D)^{-1}$. Then
\begin{align}
 B_c(f)&=\int_0^\infty f(t)U_t\,dt-f(0)R_c
                      \quad\text{is trace class},\notag\\
 \operatorname{Tr}B_c(f)&=\mathcal N_c[X](f)
            =\mathcal W_X(f)-\frac{X'}X(c)f(0).\label{pn:op}
\end{align}
For $c>a$ the Laplace transform of this trace is the
logarithmic derivative in $w$ of the determinant
\eqref{v:detformula}. For $f\in C_c^\infty(\R)$ let
$R$ be the linear reflection induced by $z\mapsto-z$ on
$Q_a$, as in \eqref{vco:conj}.
At centre zero one has an operator identity
\begin{equation}\label{pn:opglue}
      U(f)=B_0(f)+R B_0(\check f)R .
\end{equation}
\end{theorem}
\begin{proof}
For $c>a$ the difference is the multiplier of
\[
  H(z)=\int_0^\infty f(t)e^{zt}\,dt-\frac{f(0)}{c-z}.
\]
Two integrations by parts give $H(z)=O_{a,c,f}((1+|\Im z|)^{-2})$
on the closed strip. Theorem~\ref{v:boundary} gives trace
class since $d_a(y)\ll_a\log(2+|y|)$. The diagonal formula
\eqref{vco:row} applies to every bounded multiplier, hence
the trace is $\sum_\lambda H(\lambda)=\mathcal N_c[X](f)$.
Now use \eqref{pn:transform} and $X'(0)=0$.
Taking $f(t)=e^{-wt}$ for $\Re w>a$ gives the same decay
and the trace of $R_w-R_c$, as in Theorem~\ref{v:det}.

For clarity we use the resolvent description proved independently
in Proposition~\ref{vco:roots}. Zero belongs to the resolvent
set. On that set $R_w-R_c=(c-w)R_wR_c$ is holomorphic in trace
norm since both factors are Hilbert--Schmidt. The set is
connected, being the plane minus a discrete set. Thus the
identity for its trace continues to $w=0$, giving
$\operatorname{Tr}(R_0-R_c)=-X'(c)/X(c)$. This proves
\eqref{pn:op} at zero. Finally $X$ is even, so $R$ is
unitary with $R U_tR=U_{-t}$ and
$R R_0R=-R_0$. The two resolvent terms cancel in
\eqref{pn:opglue}.
\end{proof}

\subsection{Infinite extra divisors}

Theorem~\ref{v:single} compares two closed images. If they
differ, we can ask whether ordinary traces still exist on the
new quotient. Keep an even Schwartz function $\varphi$ with
$\varphi(0)\widehat\varphi(0)\ne0$. Let $\omega$ run over the
distinct zeros of $m_\varphi$ in $S_a$ and write $d_\omega$
for their orders. Set
\[
 Y=Xm_\varphi,\qquad Q_{a,\varphi}=H_a/\overline{YH_a},
 \qquad N_\varphi(T)=\sum_{|\Im\omega|\le T}d_\omega .
\]
Each count is finite since $m_\varphi$ is entire. On this
quotient write $U_{\varphi,t}$ for multiplication by $e^{tz}$.

\begin{theorem}[Trace class for a single real kernel]\label{e2:extra}
The following are equivalent.
\begin{enumerate}
\item $U_\varphi(f)=\int f(t)U_{\varphi,t}\,dt$ is trace
class for every $f\in C_c^\infty(\R)$.
\item $N_\varphi(T)=O((1+T)^A)$ for some $A$.
\item For every $f\in C_c^\infty(\R)$ the singular values of
$U_\varphi(f)$ decrease faster than every inverse power of
their index.
\end{enumerate}
Under these conditions the change in the alternating trace
after twisting is given by \eqref{v:cost}, now with absolute
convergence. The alternating traces agree on all tests
supported in $(0,\infty)$ if and only if $m_\varphi$ has
no zeros in $S_a$.
\end{theorem}
\begin{proof}
By the proof of Theorem~\ref{v:single}, $Y$ satisfies
Lemma~\ref{vco:factor}. For its Blaschke product the basis
and diagonal calculation of \eqref{vco:row} therefore apply,
including at zeros shared by the factors. To prove that (2)
implies (3), we need a uniform row estimate even for zeros
approaching a side of the strip. For $x+iy\in S_a$ the
measures in \eqref{vco:poisson} together have mass one and
satisfy
\[
 P_\pm(x,v-y)\ll_a e^{-2\kappa|v-y|}\qquad(|v-y|\ge1).
\]
On $|v-y|\le|y|/2$ use rapid decay of the boundary values of
$F(z)=\int f(t)e^{zt}\,dt$. For $|y|\ge2$ the complementary
integral is exponentially small by the displayed bound.
Thus the row at $x+iy$ has norm $O_{a,f,M}((1+|y|)^{-M})$
for every $M$. By (2) and Lemma~\ref{vco:counts}, the index
of this row in order of increasing absolute height is bounded
by a polynomial in $1+|y|$. The row norms decrease rapidly
in that index. Truncation as in Theorem~\ref{vco:trace} gives
(3), which implies (1).

Assume (1). On the Fréchet space of smooth tests supported
in $[-1,1]$ the map $f\mapsto U_\varphi(f)$ into the trace
class has closed graph. Indeed convergence of the tests
implies convergence in operator norm by
$\|U_{\varphi,t}\|\le e^{a|t|}$. By the closed graph theorem
its trace norm is bounded by a constant times the sum of
the supremum norms of the first $m$ derivatives and the
function itself, for some $m$. Take
$f(t)=\chi(t)e^{-iTt}$ for a fixed smooth probability
density $\chi$ supported in $[-1,1]$. For $x+iy\in S_a$
with $|y-T|\le1$,
\[
 \Re F(x+iy)=\int\chi(t)e^{xt}\cos((y-T)t)\,dt
                 \ \ge\ e^{-a}\cos(1).
\]
The sum of the absolute diagonal entries is bounded by the
trace norm, hence by $O((1+|T|)^m)$. Counting the extra zeros
in this window and summing over integral $T$ proves (2).

The two pole characters are unchanged. Apply the diagonal
formula on the two quotients to $e^{t/2}f(t)$ and subtract.
The additional entries give exactly \eqref{v:cost}, with
their orders added even at shared zeros. Suppose the change
vanishes on all positive-time tests. For any
$f\in C_c^\infty((0,\infty))$ apply it to
$e^{-t/2}f(t-b)$ for $b\ge0$. Taking the Laplace transform
in $b$ gives
\[
   \sum_\omega\frac{d_\omega F(\omega)}{w-\omega}=0
                                      \qquad(\Re w>a).
\]
Polynomial counting and rapid decay justify integration and
give normal convergence on compact sets off the divisor.
Every residue is zero. At each proposed zero one can choose
$f$ with $F(\omega)\ne0$, for instance by concentrating a
probability density at a positive time. This excludes every
extra zero. The converse follows from Theorem~\ref{v:single}.
\end{proof}

\smallhead{Two dilates}
Write $\varphi_0(x)=e^{-\pi x^2}$ and take $\ell>0$. With
the dilation of Theorem~\ref{vcomp:closure}, put
\[
 \varphi=\frac{\mathcal D_\ell\varphi_0+
                 \mathcal D_{-\ell}\varphi_0}{2\cosh(\ell/2)}.
\]
Both moments are one and $m_\varphi(z)=\cosh(\ell z)/\cosh(\ell/2)$.
The extra zeros are $i\pi(k+1/2)/\ell$, $k\in\Z$.
Poisson summation on $2\ell\Z$ applied to
$e^{t/2+i\pi t/(2\ell)}f(t)$ gives the change in trace
\[
 -\sum_{k\in\Z} F\bigl(1/2+i\pi(k+1/2)/\ell\bigr)
       =-2\ell\sum_{n\in\Z}(-1)^n e^{n\ell}f(2n\ell).
\]

\smallhead{Failure of polynomial counting}
Both moments can also be one when (1) fails. Define entire
functions
\[
 L(z)=\cosh\sqrt{-iz},\qquad d(z)=e^{-L(z)}\sin L(z),\qquad
 m(z)=\frac{d(z)d(-z)}{d(1/2)d(-1/2)} .
\]
The first formula uses the power series with integer powers
of $z$. The denominator is nonzero since
$L(1/2)=\cosh((1-i)/2)$ is nonreal and
$L(-1/2)=\overline{L(1/2)}$. For $z=x+iy$, uniformly for
$|x|\le b$ with $b$ fixed,
\[
 L(z)=\tfrac12 e^{\sqrt y}(1+O_b(y^{-1/2}))\quad(y\to+\infty).
\]
Thus $\Re L-|\Im L|$ tends to infinity at this end and $d$
is bounded there. At the other end the real part of
$\sqrt{-iz}$ is $O_b(|y|^{-1/2})$, so $L$ stays bounded.
Consequently $m$ is bounded on every finite vertical strip.

To realize $m$ as $m_\varphi$, invert
$M(s)=\Gamma_\R(s)m(s-1/2)/2$ on $\Re s=2$,
\[
 \varphi(x)=\frac{1}{2\pi i}\int_{\Re s=2}M(s)x^{-s}\,ds
                                               \qquad (x>0).
\]
Stirling's formula gives exponential decay up to polynomial
factors on each bounded vertical strip at large height.
Shifting right proves rapid decay at infinity. Shifting left
gives an expansion at zero in even nonnegative powers from
the simple poles allowed at $0,-2,-4,\ldots$. The same
shifts apply after each differentiation, with the corresponding
powers of $x$ and polynomial factors in $s$. Thus the even
extension is Schwartz. Mellin inversion gives $M_\varphi=M$,
and the two moments are $m(\pm1/2)=1$. For $n\ge1$ put
$y_n=(\operatorname{arcosh}(n\pi))^2$. Then $L(iy_n)=n\pi$
and $m(iy_n)=0$. Hence $N_\varphi(T)\gg e^{\sqrt T}$, which
excludes trace class for at least one smooth compactly
supported average by Theorem~\ref{e2:extra}.

\subsection{The regularity of the time test}

Return to $Q_a$. Here write $\widehat f(y)=F(iy)$ and for
real $s$ use the norm
\[
 \|f\|_{s,*}^2=\int_\R(1+|y|)\log^{2s}(e+|y|)\,
                                 |\widehat f(y)|^2\,dy .
\]
The logarithm in the boundary density gives a precise
threshold within this scale.

\begin{theorem}[A sharp threshold for time tests]\label{e2:tests}
Fix a compact interval $I$ with nonempty interior. For
$s>3/2$, every $L^2$ function supported in $I$ of finite
$\|\cdot\|_{s,*}$ norm has a continuous representative.
The averages of Theorem~\ref{v:lefs} satisfy
\[
 \|U(f)\|_1+\sum_{j=0}^2\|\Phi^j(f)\|_1
                 \ll_{a,s,I} \|f\|_{s,*}.
\]
Both \eqref{v:trace} and \eqref{v:all} hold with the stated
subtraction at zero. At $s=3/2$ there is a continuous test
supported in $I$ of finite norm for which $U(f)$ and
$\Phi^1(f)$ both fail to be trace class.
\end{theorem}
\begin{proof}
Let $W_s(y)=(1+|y|)^{1/2}\log^s(e+|y|)$. For $s>3/2$,
Cauchy--Schwarz gives
\[
 \int_\R\log(e+|y|)|\widehat f(y)|\,dy\ll_s\|f\|_{s,*},
 \qquad
 \int_2^\infty \frac{dy}{y\log^{2s-2}y}<\infty .
\]
In particular Fourier inversion gives continuity. Multiplication
by a fixed real exponential on $I$ is bounded for this norm.
Indeed multiply the exponential by a compact smooth cutoff
equal to one near $I$. The ratio $W_s(y)/W_s(v)$ is bounded
by a fixed power of $1+|y-v|$ times a constant, by the
triangle inequality. Young's inequality applied to the
convolution with the rapidly decreasing transform of the
cutoff exponential gives the bound.

Apply these estimates to $e^{\pm at}f(t)$ and to
$e^{(1/2\pm a)t}f(t)$. The bound for $d_a$ in
Theorem~\ref{v:boundary} gives trace norm control of both
middle averages. The even characters are bounded on $I$.
For the subtraction use
\[
 \int_0^1\frac{|f(t)-f(0)|}{t}\,dt
 \le\int_\R |\widehat f(y)|\int_0^1
       \frac{|e^{-iyt}-1|}{t}\,dt\,\frac{dy}{2\pi}
 \ll_s\|f\|_{s,*}.
\]
The inner integral is $O(\log(e+|y|))$ by splitting at
$1/|y|$ for $|y|>1$. The same estimate applies after
reflection and multiplication by the fixed exponentials.
All other terms are continuous by uniform convergence on
a fixed compact support. Convolution with a smooth compact
approximate identity converges in $\|\cdot\|_{s,*}$ by
dominated convergence on the Fourier side. Using a slightly
larger common interval proves both identities by passage
to the limit.

\smallhead{The endpoint}
Choose a smooth $\chi$ supported in $(-1,1)$ with
$\chi(0)=1$. Its support can be arbitrarily small. Put
\[
 c_n=\frac1{n\log^2 n\log\log n}\quad(n\ge3),\qquad
 f(t)=\chi(t)\sum_{|n|\ge3}c_{|n|}e^{-int}.
\]
The series converges absolutely and $f$ is continuous.
For $x$ in any fixed bounded interval we claim, uniformly
as $|y|\to\infty$, that
\[
                   F(x+iy)\sim 2\pi c_{\lfloor|y|\rfloor}.
\]
Indeed write $G_x(v)=\int\chi(t)e^{xt}e^{ivt}\,dt$.
Then $F(x+iy)=\sum_{|n|\ge3}c_{|n|}G_x(y-n)$.
The functions $G_x$ decrease rapidly with uniform bounds.
For $|y-n|\le\sqrt{|y|}$ the ratios
$c_{|n|}/c_{\lfloor|y|\rfloor}$ tend uniformly to one and
$\sum_n |G_x(y-n)|$ stays bounded. The complementary sum
is smaller than every inverse power of $|y|$, even without
the coefficients. Finally
$\sum_{n\in\Z}G_x(y-n)=2\pi\chi(0)$ by Poisson summation,
since no other multiple of $2\pi$ meets the support.
This proves the claim.

The norm at $s=3/2$ is finite by convergence of
$\sum_{n\ge3}1/(n\log n(\log\log n)^2)$. To test trace class, take
disjoint windows of radius $L$ from Lemma~\ref{vco:counts}
centered at $T_j=(2L+1)j$. For $\delta=0,1/2$ the sum of
$|F(\lambda+\delta)|$ on the $j$th window, with multiplicities,
is bounded below for all large $j$ by a positive constant
times
\[
                 \frac{1}{j\log j\log\log j}.
\]
This series diverges. The multipliers are bounded on the
strip, so \eqref{vco:row} identifies $F(\lambda)$ and
$F(\lambda+1/2)$ as the respective diagonal entries of
$U(f)$ and $\Phi^1(f)$. Trace class would force absolute
summability. Translating
the example into $I$ multiplies the transform by an exponential
bounded above and bounded away from zero on each finite
vertical strip, leaving both conclusions unchanged.
\end{proof}

\secmark{The smooth cohomology and the primary spaces}{Smooth cohomology}\label{vco:smooth}

\subsection{Comparison with the summation quotient}

The summation representation in \cite[\S\S3--5]{vco:Meyer}
gives a spectral interpretation and a character formula on
nuclear Fréchet spaces. We now compare the spaces themselves.
On $\R_+^\times$ put
\[
 \begin{split}
 H_-&=\{g:e^{cx}g(e^x)\in\mathcal S(\R)
                         \text{ for every }c\in\R\},\\
 H_\cap&=\{\phi\in\mathcal S(\R):
       \phi\text{ even},\ \phi(0)=\textstyle\int_\R\phi=0\},\\
 (Z\phi)(u)&=\sum_{n\ge1}\phi(nu),\qquad
                  H_-^0=H_-/ZH_\cap .
 \end{split}
\]
Use the Schwartz seminorms for integer $c$, which suffice by
exponential domination. The variable $s$ for Mellin transforms
is uncentered. Scaling $g(u)\mapsto g(e^{-t}u)$ corresponds to
multiplication by $e^{ts}$.

\begin{theorem}\label{vco:meyer}
For every $a>1/2$, the map
\[
 g\longmapsto
 \left[z\longmapsto\int_0^\infty g(u)u^{1/2+z}\frac{du}{u}\right]
\]
induces a topological isomorphism
$H_-^0\simeq Q_a^\infty$ onto the smooth vectors, intertwining
scaling with $\Phi_t$. The surjection $H_-\to Q_a^\infty$
has a continuous linear section. For $b>a$, restriction
$Q_b\to Q_a$ is injective with dense image and induces this same
identification on smooth vectors.
\end{theorem}

\begin{proof}
\smallhead{The kernel}
The Mellin image of $H_-$ consists of entire functions $h(s)$
rapidly decreasing in the imaginary direction on every bounded
closed vertical strip, uniformly there. In one direction integrate
by parts after $u=e^x$. Conversely use Fourier inversion on each
vertical line and move the line by Cauchy's theorem. All derivatives
have the same decay by Cauchy's estimates, and the same arguments
give continuity in both directions. The restriction
$F(z)=h(1/2+z)$ belongs to $H_a$, as do all $z^jF$, so its image
is smooth, continuously in $h$.

For $\phi\in H_\cap$, Poisson summation at the lower end gives
$Z\phi\in H_-$. Its Mellin transform on $\Re s>1$ is
$\zeta(s)\int_0^\infty\phi(u)u^s\,du/u$. Thus its centered
transform vanishes on the divisor of $X$ with multiplicities.
Conversely suppose $F$ maps to zero. Then $F/X$ is entire by
Lemma~\ref{vco:factor}, since all the zeros are in $S_a$.
For any $d>1/2$ divide $z^j F$ by the inner factor $B_d$ on
$S_d$. This preserves the $H_d$ norm for every $j$.
By \eqref{vco:kernel}, $F/B_d$ is rapidly decreasing on every
strictly smaller closed strip. Estimate \eqref{vco:outer} for
$d$ and Stirling's formula now give rapid decay on bounded
vertical strips as $|\Im s|\to\infty$ of
\[
 m(s)=\frac{h(s)}{\zeta(s)}
    =\frac{F(z)}{B_d(z)}\,
       \frac{s(s-1)\Gamma_\R(s)}{2O_d(z)},\qquad z=s-1/2 .
\]
Indeed the exponential factors cancel. Its only possible poles
are simple poles at the negative even integers, and $m(1)=0$.
Invert on $\Re s=2$ to obtain $\phi(u)$ for $u>0$.
Shifting right proves rapid decay at infinity. Shifting left
past any finite number of poles gives at zero an expansion
in positive even powers of $u$. Both assertions hold after
differentiation, by inserting the corresponding polynomial
in $s$ and power of $u$ in the inversion integral. Thus the
even extension is Schwartz with $\phi(0)=0$ and integral
$2m(1)=0$. Mellin inversion gives $g=Z\phi$. This verifies the
range condition of \cite[Theorem~4.1]{vco:Meyer} in the present
strip norms.

\smallhead{Lifting a smooth vector}
Write $q:H_a\to Q_a$ for the quotient map and $j$ for its
orthogonal section. Choose $\chi\in C_c^\infty(\R)$ of integral
one. For $x\in Q_a^\infty$ take the lift in $H_a$
\[
       F=\int_\R e^{-tz} j\bigl(\chi(t)U_t x\bigr)\,dt .
\]
Its image is $x$. Multiplication by $e^{rz}$ translates the
argument $t$ of the smooth compactly supported vector inside
$j$ to $t+r$, by a change of integration variable. Hence $F$
is smooth for multiplication by $e^{rz}$ and depends continuously
on $x$ in all smooth seminorms. In particular $z^jF\in H_a$
for every nonnegative integer $j$, by differentiating
point evaluations. Formula \eqref{vco:kernel} yields rapid
decay of $F$ uniformly on smaller closed strips.

\smallhead{Extending across both boundaries}
Choose $1/2<c<d<a$ and a smooth cutoff $\eta(z)$ depending
only on $\Re z$, equal to one for $|\Re z|\le c$ and zero
for $|\Re z|\ge d$. With $dA$ planar area put
\[
  u(z)=\frac1\pi\int_{\C}
        \frac{e^{(z-v)^2}}{z-v}
            \frac{(\partial_{\bar v}\eta)(v)F(v)}{X(v)}
                                                    \,dA(v).
\]
The integrand is taken as zero off the two transition strips.
There $1/X(v)$ is bounded by a polynomial times
$e^{\pi|\Im v|/4}$, by the Euler product and reflection. On
every bounded vertical strip in $z$ the kernel is bounded by
a constant times $e^{-(\Im z-\Im v)^2}/|z-v|$. The singularity
is locally integrable in the plane. Consequently
$e^{-\pi|\Im z|/4}u(z)$ decreases faster than every power on
such strips, continuously in the preceding seminorms.
Indeed after inserting any power of $1+|\Im z|$, one can
absorb the corresponding power of $1+|\Im v|$ in $F(v)$
and the rest in the Gaussian. The fundamental solution
$\partial_{\bar z}(1/(\pi z))=\delta_0$ gives
$\partial_{\bar z} u=(\partial_{\bar z}\eta)F/X$.

The function $\eta F-Xu$ is therefore entire. To see its
rapid decay on a bounded vertical strip, enclose that strip
in $S_b$ with $b>1/2$. Apply \eqref{vco:outer} at width $b$
to $X=B_bO_b$, using $|B_b|\le1$. This gives the factor
$e^{-\pi|\Im z|/4}$ up to a polynomial, as required for $Xu$.
Near the entire divisor $\eta=1$ and $u$ is holomorphic.
Thus the difference from $F$ is divisible there by $X$, and
Lemma~\ref{vco:factor} gives the prescribed class. Undoing the
centering and the Mellin transform gives the continuous linear
section. The choices in the lift disappear after passing to
the quotient.

Finally the restriction $H_b\to H_a$ is contractive by the
weight formula and passes to the quotients. The kernel
criterion of Lemma~\ref{vco:factor} proves injectivity.
The common smooth image is dense by convolution with a smooth
approximate identity. The equivariance follows from the
Mellin convention.
\end{proof}

\begin{corollary}\label{vco:cyclic}
In the Fréchet space $\mathcal E$ of centered Mellin transforms
of $H_-$ the subspace corresponding to $ZH_\cap$ is
\[
  \overline{X\mathcal E}
      =\overline{\operatorname{span}\{e^{tz}X:t\in\R\}} .
\]
Thus the single theta relation generates the relations in
the smooth topology as well.
\end{corollary}
\begin{proof}
Both subspaces lie in the closed kernel by
Lemma~\ref{vco:factor}. For $F$ in the kernel, the proof of
Theorem~\ref{vco:meyer} bounds $F/X$ on every bounded vertical
strip by $e^{\pi|\Im z|/4}$ times a polynomial. Consequently
$e^{\epsilon z^2}F/X\in\mathcal E$ for $\epsilon>0$, and
$e^{\epsilon z^2}F\to F$ in $\mathcal E$ by rapid decay.
Finally if $G(z)=\int g(t)e^{tz}\,dt$ is in $\mathcal E$,
then $XG$ is the integral of the translates $e^{tz}X$
against $g(t)\,dt$ in this topology. On $|\Re z|\le d$
the corresponding supremum seminorms with polynomial weights
grow at most as $e^{d|t|}$, and $g$ decreases faster than
every exponential. Truncation and Riemann sums give the claim.
\end{proof}

Theorem~\ref{vcomp:closure} gives the corresponding identity
of closed images directly, before passage to smooth vectors.
Thus the centered summation map used in the absorption
description \cite{Connes,vco:Meyer} and the single theta
relation give the same closed subspace in this weight.
The smooth quotient retains the full scaling action, while
the Hilbert norm of the quotient depends on $a$.

\subsection{The generator and its generalized eigenspaces}

\begin{proposition}[The local algebra at a zero]\label{vco:roots}
Let $D$ be the generator of $U_t$ on $Q_a$. Its resolvent is
in every Schatten class of exponent $p>1$ and is not trace
class. The spectrum consists of the centered zeros $\lambda$.
For a zero of order $m=m_\lambda$ the primary space $V_\lambda$
of $D$ identifies by Taylor restriction with
\[
              \mathcal O_\lambda/(X)
                 =\C[z-\lambda]/((z-\lambda)^m)
\]
where $\mathcal O_\lambda$ is the ring of holomorphic germs.
On this space $D$ is multiplication by $z$. The algebraic
sum of the primary spaces is dense in $Q_a$.
\end{proposition}

\begin{proof}
For $\sigma>a$ the Laplace integral for the resolvent gives
$(\sigma-D)^{-1}=T_r$ with $r(z)=(\sigma-z)^{-1}$.
By \eqref{vco:row} its $n$th row norm is
$O(\log(2+n)/n)$, using Lemma~\ref{vco:counts}.
The squared Hilbert--Schmidt error after the first $k$ rows
is $O(\log^2(2+k)/k)$. Since the sum of the squares of the
singular values after the first $k$ is no larger, the
$2k$th singular value is $O(\log(2+k)/k)$.
The diagonal $r(\lambda_n)$ is not absolutely summable by
the lower bound of Lemma~\ref{vco:counts} applied to disjoint
intervals. This excludes trace class. The resolvent identity
gives the same ideal assertions at every resolvent point.

For $c_0\ne0$, $r-c_0$ has at most one zero $\mu$ on the
closed strip. In its absence the reciprocal is bounded.
If $\mu$ exists and $B(\mu)\ne0$, then
\[
                  \frac{1-B(z)/B(\mu)}{r(z)-c_0}
\]
is bounded and holomorphic on $S_a$, by continuation at $\mu$
and because $r$ tends to zero at the ends. It gives the inverse
of $T_r-c_0$ on $Q_a$. At a zero $\lambda$ of $B$ factor
$B=b^m B_1$ with $b$ a simple Blaschke factor for $\lambda$.
The two factors $b^m,B_1$ generate the unit ideal in the
bounded analytic functions. Indeed subtract from $1$ the
product of $B_1$ with the Taylor polynomial of $1/B_1$
in $b$ through degree $m-1$, then divide by $b^m$.
Thus the quotient splits as the direct sum of the quotients
by the two factors, by the Chinese remainder identity.
On the quotient by $B_1$ the preceding inverse argument
applies at $c_0=r(\lambda)$. On the quotient by $b^m$,
Taylor restriction identifies the action with multiplication
on the displayed jet space. Surjectivity onto the jets follows
by using polynomials in $b$ times a kernel nonzero at $\lambda$.
Here $r$ is invertible, so $D=\sigma-T_r^{-1}$ on that summand.
The resolvent spectral correspondence proves the claim on
the spectrum.

For density, each $V_\lambda$ consists of classes represented
by $B_1H_a$. A vector in $H_a\ominus BH_a$ orthogonal to
all these classes is orthogonal to every $B_1H_a$.
Equivalently it is in every model space $K_{B_1}$ in disc
coordinates. Under the conjugation $C$ of
\eqref{vco:conj} below this forces divisibility by each
$b^m$, since $C K_{B_1}=b^m K_{B_1}$. Thus its conjugate
belongs to both $BH^2$ and $K_B$, and is zero.
\end{proof}

\secmark{Alternating duality and the norm of the flow}{Duality and the flow}\label{vco:duality}

\subsection{The cup pairing and the local residue}

On $K_B$ in disc coordinates let
\begin{equation}\label{vco:conj}
 (Cg)(u)=B(u)\bar u\,\overline{g(u)}
 \quad(|u|=1),\qquad (Rg)(u)=g(-u),\qquad J_0=CR .
\end{equation}
The first formula is a boundary formula. The condition
$g\perp BH^2$ says that $\bar B g$ has strictly negative
Fourier modes. Hence $Cg$ belongs to $H^2$, and
$\bar B Cg=\bar u\,\overline g$ gives the same orthogonality.
Thus $C$ is an antiunitary involution. Since $B$ is even,
$R$ is a unitary involution of the model space and $RC=-CR$.

\begin{proposition}\label{vco:cup}
The pairing $\omega(x,y)=\langle x,J_0 y\rangle$ on $Q_a$
is bilinear, alternating and identifies $Q_a$ isometrically
with its continuous linear dual. It satisfies
\[
  \omega(T_Fx,y)=\omega(x,T_{F(-\,\cdot)}y),\qquad
  \omega(\Phi_t x,\Phi_t y)=e^t\omega(x,y).
\]
It pairs $V_\lambda$ perfectly with $V_{-\lambda}$ and
annihilates $V_\lambda\times V_\mu$ if $\lambda+\mu\ne0$.
In the jet coordinates of Proposition~\ref{vco:roots},
\begin{equation}\label{vco:residue}
  \omega(x,y)=\operatorname*{Res}_{z=\lambda}
             \frac{F(z)G(-z)}{B(z)}\,dz ,
 \qquad x\in V_\lambda,\quad y\in V_{-\lambda},
\end{equation}
where $F,G$ are representatives of the corresponding germs.
\end{proposition}

\begin{proof}
Antiunitarity and $J_0^2=-1$ give alternation and perfect
duality. In disc coordinates, for arbitrary representatives
$f,g\in H^2(\mathbb D)$,
\[
 \omega([f],[g])=\frac1{2\pi i}
          \int_{|u|=1}\frac{f(u)g(-u)}{B(u)}\,du .
\]
This follows from \eqref{vco:conj} for the orthogonal
representatives. Adding an element of $BH^2$ in either
argument adds the integral of a function in $H^1$, hence
zero. This also proves the adjoint formula. Take the two
multipliers $e^{tz}$ to obtain the scaling assertion.
The centered flow consequently pairs two primary spaces
to zero unless their parameters sum to zero. Indeed on a
pair of such spaces its matrix coefficients in the bilinear
pairing are $e^{(\lambda+\mu)t}$ times polynomials in $t$
and must be constant.

For the opposite parameters take representatives divisible
by the complementary Blaschke products as in the preceding
proof. The integrand in disc coordinates then has only the
pole at $w(\lambda)$, of order at most $m_\lambda$. After
subtraction of the principal part the remainder is in
$H^1$, since only a finite Blaschke denominator remains.
Thus the integral is the residue there. Under
\eqref{vco:kernel} the two square roots multiply to $w'(z)$
by evenness, giving precisely \eqref{vco:residue}.
For $m=m_\lambda$, write $d_\lambda=
\lim_{z\to\lambda}B(z)/(z-\lambda)^m$. The pairing of
$(z-\lambda)^j$ and $(z+\lambda)^k$ is zero for $j+k\ge m$
and equals $(-1)^k/d_\lambda$ for $j+k=m-1$.
This proves nondegeneracy on the stated pair directly.
\end{proof}

Multiplication of $B$ by a phase changes $\omega$ by the
inverse phase. One can fix it by requiring the leading Taylor
coefficient of $B$ at the origin to be positive. Taking
$J=-J_0$ gives $\omega(x,Jy)=\langle x,y\rangle$. The remaining
condition on this operator in the polarization of
\cite[\S27.3]{IV} would be commutation with the flow.

\begin{corollary}\label{vco:transport}
Normalize the outer factors $O_a$ by $O_a(0)>0$. On the
common smooth space of Theorem~\ref{vco:meyer} there is
a transport between widths preserving the alternating forms.
For $b>a$ take multiplication at width $a$
by the even branch
\[
              m_{ab}=(O_a/O_b)^{1/2},\qquad m_{ab}(0)>0,
\]
followed by inverse restriction to width $b$. These continuous
isomorphisms commute with the flow and satisfy the cocycle law.
\end{corollary}
\begin{proof}
The multiplier and its reciprocal have at most polynomial
growth on $S_a$ by \eqref{vco:outer}. They act continuously
on smooth lifts in $H_a$. Indeed all polynomial multiples
of such a lift are in $H_a$, and division of the multiplier
by a sufficiently large power of $c-z$, $c>a$, gives a bounded
one. The smooth lifts in Theorem~\ref{vco:meyer} depend
continuously on the class. By the kernel criterion the action
is independent of the lift. Evenness of each outer factor
follows from the symmetry of its boundary modulus
and the normalization at zero. Thus
\[
            \frac{m_{ab}(z)m_{ab}(-z)}{B_b(z)}
                    =\frac{1}{B_a(z)}.
\]
By \eqref{vco:residue} this preserves the pairing on the
algebraic sum of the primary spaces. This sum is dense even
in the smooth topology. Convolution against a compact smooth
time test maps the Hilbert space continuously into the smooth
vectors by differentiation of the test, and preserves every
primary space. Apply this to Hilbert approximations by primary
sums and then use a smooth approximate identity on each smooth
vector. Continuity proves the assertion. For three increasing
widths the cocycle law follows on the germs from the
normalization at zero and hence on the entire smooth space.
\end{proof}

The weighted transport preserves the alternating cup.
For the Hermitian forms in Theorem~\ref{vtr:weilderivative}
we will use ordinary restriction, which preserves the germs.

\subsection{The essential annulus}

\begin{theorem}\label{vco:annulus}
For $t\ne0$ the essential spectrum of $U_t$ in the Calkin
algebra is exactly
\[
             \{v\in\C:e^{-a|t|}\le |v|\le e^{a|t|}\}.
\]
In particular $\|U_t\|_{\rm ess}=\|U_t\|=e^{a|t|}$.
There is no equivalent Hilbert norm in which the centered
flow is unitary.
\end{theorem}
\begin{proof}
The bounds on the operator and its inverse give the inclusion
in the annulus. We claim that for $x$ in every compact
subinterval of $(-a,a)$,
\begin{equation}\label{vco:vanishing}
             |B(x+iT)|\longrightarrow 0
                            \quad (|T|\to\infty)
\end{equation}
uniformly there. Choose $1/2<d<a$ so that the given
subinterval lies in $[-d,d]$. On the two lines $\Re z=\pm d$,
the Euler product, Stirling's formula and \eqref{vco:outer} give
\[
 |B(\pm d+iT)|\ll_{a,d}(2+|T|)^{-(a-d)/2}.
\]
Fix $c>d$ and apply the maximum principle on expanding
rectangles in $|\Re z|\le d$ to the holomorphic function
\[
       B(z)(c^2-z^2)^{(a-d)/4}e^{\epsilon(z^2-d^2)} .
\]
Use the branch positive on the real interval. The horizontal
bounds tend to zero since $B$ is bounded, and the vertical
bounds are independent of $\epsilon>0$. Letting
$\epsilon\downarrow0$ proves the same decay on the closed
substrip. In particular \eqref{vco:vanishing} requires no
zero count.

Let $k_z$ denote the normalized kernel of $H_a$ at $z$ and
$P$ the orthogonal projection onto $H_a\ominus BH_a$.
Then $\|(1-P)k_z\|=|B(z)|$ by the adjoint of multiplication
by $B$. For $z=x+iT$ with fixed $x$, $k_z$ tends weakly to
zero by \eqref{vco:kernel} and density of the kernel span.
For a bounded multiplier $F$, the full adjoint sends $k_z$
to $\overline{F(z)}k_z$ and preserves the model space. Thus
\[
  \|(T_F^*-\overline{F(z)})Pk_z\|
            \le 2\|F\|_\infty |B(z)|.
\]
For $F(z)=e^{tz}$ choose $T\to\infty$ with $e^{itT}$ any
prescribed phase. The projected kernels give weakly null
approximate eigenvectors of asymptotic norm one for the
adjoint. Invertibility modulo compact operators is impossible
there, since every compact operator sends these vectors to
zero in norm. Taking conjugates and then the closure over
$x$ proves the assertion. Similarity to a unitary operator
would force the spectrum onto the unit circle.
\end{proof}

\begin{corollary}[Uniform limits of sums of translations]\label{e2:annulus}
Let $F$ be a uniform limit on $S_a$ of finite sums of
$c_j e^{t_j z}$ with $t_j$ real. Then
\[
  \operatorname{spec}_{\rm ess}T_F
     =\operatorname{spec}T_F=\overline{F(S_a)},\qquad
  \|T_F\|_{\rm ess}=\|T_F\|=\sup_{z\in S_a}|F(z)|.
\]
\end{corollary}
\begin{proof}
Fix $z\in S_a$. For any one of the finite sums,
compactness of the torus gives arbitrarily large common
approximate returns of the phases $e^{it_j T}$. Indeed take
differences of widely separated indices in a convergent
subsequence of the integer powers of the phase vector.
Uniform approximation therefore gives $T_n\to\infty$ with
$F(z+iT_n)\to F(z)$. By \eqref{vco:vanishing} and the adjoint
estimate above, the projected kernels at $z+iT_n$ are weakly
null approximate eigenvectors for $T_F^*$ at $\overline{F(z)}$,
with norms tending to one. Thus $F(z)$ belongs to the
essential spectrum. Take the closure over $z$. For any
$\mu$ outside that closure the bounded analytic function
$1/(F-\mu)$ supplies an inverse on the quotient.
The essential spectral radius and the multiplier norm bound
now give both norm equalities.
\end{proof}

Smooth averages have rapidly decreasing singular values by
Theorem~\ref{vco:trace}. Compactness of the resolvent and
ordinary traces of all smooth averages still leave the
essential annulus of each nontrivial translation unchanged.

\vgroup{Duality and the spectral decomposition of the trace}

\secmark{The Weil form from the cup pairing}{The Weil form}\label{v:cup}

\subsection{The time coordinate and the derivative of the relation}
\label{vtr:cupderiv}

There is an invariant Hermitian form associated with the
alternating cup of Proposition~\ref{vco:cup}. Its construction
uses multiplication by the time coordinate on the source
of the transform. This operation is $\partial_z$ on transforms.
Let $\iota$ be the antilinear involution on $Q_a$ given by
$[G(z)]\mapsto[\overline{G(\bar z)}]$. It is well defined
since $X$ is real on the real axis. It commutes with the
centered flow.

On the core of transforms $F$ of compactly supported smooth
functions we have
\begin{equation}\label{vtr:comm}
    [\partial_z(BF)]=[B'F],\qquad
    [\partial_z(B^2 F)]=0
          \quad\text{in } Q_a.
\end{equation}
Thus differentiating a relation gives a class in the quotient,
and differentiating a relation divisible by $B^2$ gives zero.
Write $h_\epsilon(z)=e^{\epsilon z^2}$ and set
\[
  W_\epsilon(x,y)=\omega(T_{h_\epsilon B'}x,\iota y).
\]
We use $\epsilon>0$ on $Q_a$ and also allow $\epsilon=0$ on
the smooth vectors $Q_a^\infty$.

\begin{theorem}[The Weil form and its radical]\label{vtr:weilderivative}
These forms are continuous, Hermitian and invariant under $U_t$.
For $\epsilon>0$ the multiplier $T_{h_\epsilon B'}$ is trace
class. For $x=[F]$, $y=[G]$ one has
\begin{equation}\label{vtr:cupvalues}
 W_\epsilon(x,y)=\sum_{\lambda} m_\lambda h_\epsilon(\lambda)
                 F(\lambda)\overline{G(-\bar\lambda)},
\end{equation}
where $\lambda$ runs over the distinct centered zeros and
$m_\lambda$ denotes their multiplicity. On smooth vectors these
forms are independent of $a$ under the ordinary restriction
maps of Theorem~\ref{vco:meyer}, and $W_\epsilon$ tends
pointwise to $W_0$.

For each $\epsilon\ge0$, positive semidefiniteness is equivalent
to the Riemann hypothesis. The radical consists exactly of
the classes vanishing in value at every centered zero, with
no conditions on derivatives. In particular positive definiteness
is equivalent to the Riemann hypothesis together with simplicity
of all the zeros. For a test $f\in C_c^\infty(\R)$ of transform $F$,
\begin{equation}\label{vtr:weil}
        W_0([F],[F])=\operatorname{Tr}U(f*\widetilde f)
                    =\mathcal W(f),
          \qquad \widetilde f(t)=\overline{f(-t)},
\end{equation}
with the Weil form in the normalization of \cite[(1.1)]{WP}
and \cite[Proposition~27.5]{IV}.
\end{theorem}

\begin{proof}
Throughout the closed strip,
$|B'(z)|\ll_a \log(2+|\Im z|)$. Indeed on the two collars
$c\le|\Re z|\le a$ with $1/2<c<a$, use $B'/B=X'/X-L'$,
the Euler product, Stirling's formula and the bounded gradient
of the harmonic extension. On the interior use Cauchy's
estimate and $|B|\le1$. This proves \eqref{vtr:comm} by the
product rule and gives the trace class assertion by
Theorem~\ref{v:boundary}.

For smooth $x$ use the continuous lift in Theorem~\ref{vco:meyer}.
Its representative $F$ and all $z^j F$ belong to $H_a$.
The same is true of $B'F$ since $B'/(1+a^2-z^2)$ is a bounded
multiplier. Thus $[B'F]$ is smooth and depends continuously on
$x$. Any two such representatives differ by a multiple of
$B$, and the difference after multiplication by $B'$ still
belongs to $BH_a$ by division by the Blaschke product.
This defines $T_{B'}$ on smooth vectors. Boundary domination
gives $h_\epsilon B'F\to B'F$ in $H_a$.

For $\epsilon>0$ first take vectors in the algebraic sum
of the primary spaces. The cup pairs only opposite parameters
and $\iota$ conjugates the parameter. In its residue formula
the factor $B'/B$ has a simple pole of residue $m_\lambda$.
This proves \eqref{vtr:cupvalues} on that sum. Evaluation at
$\lambda$ is uniformly bounded on the quotient because
$|\Re\lambda|\le1/2<a$ and $B(\lambda)=0$. The Gaussian
and the zero count of Lemma~\ref{vco:counts} give absolute
summability in the norm of forms. Density now proves the
formula on $Q_a$. On smooth vectors the lifts decrease rapidly
along the divisor, so dominated convergence proves the
formula at $\epsilon=0$ as well. The same entire lift in the
Mellin description works for every strip. This proves the
compatibility even though the inner multiplier and the cup
separately depend on $a$. In particular the identification
here preserves the values of the lifts. The weighted transport
of Corollary~\ref{vco:transport} preserves the alternating cup.
Using it on both arguments of \eqref{vtr:cupvalues} would
multiply the summand at $i\gamma$ by $|m_{ab}(i\gamma)|^2$.

The symmetry $\lambda\mapsto-\bar\lambda$ and the cancellation
of the translation factors give Hermitian symmetry and
invariance. Testing with a vector supported on a single primary
space with prescribed value proves the radical assertion.
Such vectors are smooth since the flow there is an exponential
times a matrix polynomial. On the imaginary axis the weights
$m_\lambda e^{\epsilon\lambda^2}$ are strictly positive. A pair
$\lambda,-\bar\lambda$ of distinct parameters gives instead a
two-dimensional Hermitian matrix with zero diagonal and nonzero
off-diagonal entries. Finally the Taylor description of the
primary spaces and the quotient kernel criterion give the
assertion about simplicity. For \eqref{vtr:weil} apply the
trace formula on the primary spaces to
$F(z)\overline{F(-\bar z)}$. Equation~\eqref{v:trace} gives
the stated arithmetic normalization including the origin.
\end{proof}

The identification in \eqref{vtr:weil} uses the arithmetic
expression in \cite[(1.1)]{WP}. We have used no conclusion
about the location of the zeros from \cite[Theorem~1.1]{WP}.
In particular multiplicity enters the scalar form as a
weight, while the higher jets on the primary spaces belong
to its radical. Compare the scalar completion in
\cite[Corollary~27.6]{IV}.

\subsection{The negative index of the residual forms}
\label{vtr:index}

For comparison, Bombieri \cite[Theorems~8 and~9]{vtr:Bombieri}
counts negative eigenvalues for approximations using finite
sets of zeros. Here we retain the full distribution and use the
finite matrices on the arithmetic side of \cite[\S\S49.5--49.6]{AD}.
We use the moment decomposition of \cite[Corollary~49.7]{AD}
in the case of equal cells on a general compact interval
discussed after that corollary. We give the coercivity
argument for these cells directly.

Let $I$ be a compact interval of positive length.
Complete the smooth tests supported
in $I$ for the squared norm
\[
  \int_{\R} (1+\log(1+|y|)) |F(iy)|^2\,\frac{dy}{2\pi}.
\]
Divide $I$ into sufficiently short equal cells $I_j$ so that
the Weil form is coercive on the kernel of the moment map
\[
          Tf=(x_j^+,x_j^-)_j,\qquad
          x_j^\pm=\int_{I_j} f(t)e^{\pm t/2}\,dt .
\]
Write $S_I$ for the residual matrix defined by
$x^*S_Ix=\min_{Tf=x}\mathcal W(f)$ on the completion,
and $S_I^0$ for its restriction to
$\sum_j x_j^+=\sum_j x_j^-=0$, as in \cite[(49.14)]{AD}.
The negative index $\nu_-$ is the supremum of dimensions of
strictly negative subspaces.

For the comparison with the rational matrices of
\cite[Theorem~13.5]{WP}, recall the inverse Laplacian
$B_N^{\rm inv}$ of \cite[(7.11)]{WP}. For each reciprocal
pair $\{\alpha,\alpha^{-1}\}$ of roots of the Laurent
polynomial in \cite[(6.4)]{WP} it has one diagonal entry
$1/(N^2(2-\alpha-\alpha^{-1}))$. Count pairs with their
multiplicities, using half the multiplicity at $-1$.
Write
\[
 H_{N,d}=
 \left(\operatorname{Tr}\big((B_N^{\rm inv})^{i+j+1}\big)
                                \right)_{0\le i,j\le d}.
\]

\begin{corollary}\label{vtr:inertia}
The negative indices of $S_I$ and $S_I^0$ depend only on
$|I|$ and are nondecreasing in that length. For any intervals
with lengths tending to infinity and any integers
$d_N\to\infty$ with $d_N=o(\log N)$,
\[
 \begin{aligned}
   \lim_{|I|\to\infty}\nu_-(S_I)
    =\lim_{|I|\to\infty}\nu_-(S_I^0)
    &=\#\{\lambda:X(\lambda)=0,\ \Re\lambda>0\}\\
    &=2\lim_{N\to\infty}
            \nu_-\big(H_{N,d_N}+N^{-1}\mathrm{Id}\big),
 \end{aligned}
\]
counting distinct parameters and allowing infinity.
\end{corollary}
\begin{proof}
For fixed $I$ we give the coercivity argument directly.
Denote the norm above by $\|\cdot\|_{\log}$ and the length
of $I$ by $d$. Formula~\eqref{pn:window} below follows directly
from the trace formula. By Plancherel it gives
\[
 \mathcal W(f)=\int_\R |F(iy)|^2
       \left(\int_0^1(1-\cos(dyv))\,\frac{dv}{v}\right)
           \frac{dy}{2\pi}+O_I(\|f\|_2^2)
      =\|f\|_{\log}^2+O_I(\|f\|_2^2).
\]
Indeed the other terms are bounded by Cauchy--Schwarz,
and $\int_1^R\cos v\,dv/v$ is bounded uniformly for $R\ge1$.
Thus the form extends continuously to the completion.
For $Tf=0$, subtract $e^{(iy-1/2)t_j}e^{t/2}$ from
$e^{iyt}$ on each cell with left endpoint $t_j$. For mesh
$\delta$ this gives $|F(iy)|\ll_{I,Y}\delta\|f\|_2$ when
$|y|\le Y$. Splitting Plancherel at $Y$ yields
\[
 \|f\|_2^2\le C_{I,Y}\delta^2\|f\|_2^2+
             \frac{\|f\|_{\log}^2}{1+\log(1+Y)} .
\]
Taking $Y$ large and then $\delta$ small gives
$\mathcal W(f)\ge\tfrac12\|f\|_{\log}^2$ on $\ker T$.
Two interior bumps with independent moments on each cell show that $T$ is
onto. Orthogonal projection for the form onto this coercive
kernel now gives a unique minimizing lift for each moment
vector. The form splits as the residual matrix on these lifts
and a positive summand on $\ker T$.
Restricting
$x$ by the two global equations leaves this term unchanged. Hence the two indices
are precisely those on tests supported in $I$, respectively
without and with the conditions $F(\pm1/2)=0$. Passage to
the completion preserves these indices. Indeed a basis of
a finite negative subspace can be approximated while keeping
its Gram matrix negative definite. To preserve the constraints
correct the two errors with fixed smooth interior bumps with
independent moments. Thus the indices are independent of the
choice of sufficiently fine cells and monotone under inclusion
of intervals. Translation by $b$ preserves $f*\widetilde f$
and multiplies the two moments by $e^{\pm b/2}$. Consequently
both indices depend only on the length and it suffices to
take a nested exhaustion by intervals centered at zero.

By \eqref{vtr:cupvalues}, each distinct pair
$\{\lambda,-\bar\lambda\}$ off the axis contributes one negative
direction on $Q_a^\infty$. The remaining terms are nonnegative.
If there are finitely many pairs, vanishing at every right-hand
member gives a nonnegative subspace of codimension at most their
number. Conversely any finite selection gives that many negative
directions by the primary spaces.

The transforms of compactly supported smooth tests have dense
image in $Q_a^\infty$ even with both constraints. Lift a smooth
vector by Theorem~\ref{vco:meyer}. Subtract a linear combination
of $X$ and $e^zX$ so that the two moments vanish. These functions
represent zero and their values at $\pm1/2$ give an invertible
matrix since $X(\pm1/2)=1/2$. In time coordinates the lift and
the two corrections decrease rapidly with all derivatives after
any exponential weight. Cutting off on expanding intervals thus
gives convergence in every smooth seminorm and in both moments.
Correct the two moment errors as above. Continuity of $W_0$
and \eqref{vtr:weil} now transfer any finite negative subspace to
tests with common compact support. This proves both interval
limits.

The same count follows from \cite[Theorem~27.9]{IV} with
zero correction polynomial at the origin. There are no real
zeros of $X$ by \cite[Lemma~4.1]{WP}, where the centered
function is $2X$. Each off-axis quartet
$\{\lambda,-\lambda,\bar\lambda,-\bar\lambda\}$ contributes
two points in the right half-plane and one nonreal conjugate
pair under $\lambda\mapsto-1/\lambda^2$. By
\cite[Theorem~13.5]{WP} the limiting index of the shifted
Hankel matrices counts these pairs. This explains the factor
two and completes the comparison.
\end{proof}

\subsection{The Weil form as the interval varies}\label{pn:scale}

The mass at time zero can be tested independently by shrinking
the support. Take $g\in C_c^\infty(0,1)$, extended by zero,
and $f_d(u)=d^{-1/2}g(u/d)$ for $d>0$. Translation does
not change the form. Write $c_g=g*\widetilde g$ and set
\begin{align*}
 \mathcal E_{\log}(g)
    &=\int_0^1\|g(\cdot+v)-g\|_2^2\,\frac{dv}{v}
                         -2\gamma_{\rm E}\|g\|_2^2,\\
 J(t)&=4\cosh(t/2)-\frac{2e^{-t/2}}{1-e^{-2t}}+\frac1t
                          \quad(t>0),\qquad J(0)=7/2.
\end{align*}
Here $\gamma_{\rm E}$ denotes Euler's constant.
The form $\mathcal E_{\log}$ belongs to the Dirichlet
logarithmic Laplacian on $(0,1)$ in the normalization of
Chen and Weth \cite[Theorems~1.1 and~1.4]{pn:CW}. Indeed
their constants in dimension one are $1$ and $-2\gamma_{\rm E}$.
For functions supported on this interval, the product
$g(x)\overline{g(y)}$ vanishes almost everywhere on
$|x-y|\ge1$, so the long-range integral is zero.

\begin{proposition}[Dependence on the length]\label{pn:short}
For every $d>0$ the arithmetic expression for the Weil form is
\begin{align}
 \mathcal W(f_d)
    &=\log\frac1{2\pi d}\,\|g\|_2^2+\tfrac12\mathcal E_{\log}(g)
          +d\int_0^1 J(d\,v)\Re c_g(v)\,dv \notag\\
    &\quad-2\sum_{2\le n<e^d}\frac{\Lambda(n)}{\sqrt n}
                              \Re c_g((\log n)/d).
                                                    \label{pn:window}
\end{align}
Let $\eta(d)$ be the infimum of $\mathcal W(f_d)$ over
$\|g\|_2=1$. If $\ell_1$ and $\phi_1$ denote the first
Dirichlet eigenvalue and an $L^2$-normalized first eigenfunction
of the logarithmic Laplacian on $(0,1)$, then
\begin{equation}\label{pn:small}
 \eta(d)=\log\frac1{2\pi d}+\frac{\ell_1}{2}
        +\frac{7d}{4}\left|\int_0^1\phi_1(v)\,dv\right|^2
        +O(d^2)\qquad(d\downarrow0).
\end{equation}
\end{proposition}
\begin{proof}
Test \eqref{pn:completed} and its reflection on
$c_{f_d}(t)=c_g(t/d)$, using \eqref{vtr:weil}. The prime
atoms give the last sum and the two characters give the
$4\cosh(t/2)$ term. The remaining real contribution is
\[
 -\lim_{\epsilon\downarrow0}
 \left(\int_\epsilon^d\frac{2e^{-t/2}\Re c_g(t/d)}
                                       {1-e^{-2t}}\,dt
   +\big(\log(1-e^{-2\epsilon})+2c_\infty\big)\|g\|_2^2\right).
\]
Remove $1/t$ from the kernel. Its integral together with the
subtraction, including the outer minus sign, is
\[
 \int_0^1(\|g\|_2^2-\Re c_g(v))\,\frac{dv}{v}
                  -(\log(2d)+2c_\infty)\|g\|_2^2.
\]
Since $2(\|g\|_2^2-\Re c_g(v))=\|g(\cdot+v)-g\|_2^2$,
we obtain \eqref{pn:window}. The formula extends to the
form domain by density \cite[Theorem~3.1]{pn:CW}, since
$|c_g(v)|\le\|g\|_2^2$ and $J$ is continuous at zero.

For $d\le\log 2$ there is no prime term. Taylor expansion
gives $J(t)=7/2+O(t)$ and
$2\int_0^1\Re c_g(v)\,dv=|\int_0^1g|^2$. Thus the perturbation
of $\mathcal E_{\log}/2$ after removing the scalar logarithm
has first term $(7d/4)|\int_0^1g|^2$ and uniform remainder
$O(d^2\|g\|_2^2)$. The first eigenvalue is simple with a
positive gap by \cite[Theorem~1.4]{pn:CW}. For a unit vector
$g=\alpha\phi_1+h$, $h\perp\phi_1$, the unperturbed excess
is at least $(\ell_2-\ell_1)\|h\|_2^2/2$, while the first
perturbation differs from its value at $\phi_1$ by
$O(d\|h\|_2)$. Completing the square and then testing with
$\phi_1$ proves \eqref{pn:small}. More explicitly, with
$\delta=(\ell_2-\ell_1)/2>0$ the lower error is at least
$\delta\|h\|_2^2-Cd\|h\|_2-Cd^2\ge
-(C+C^2/(4\delta))d^2$. The upper test is permissible in
the completed form domain by the density just established.
\end{proof}

\smallhead{The second-order term}
The coefficient of $d^2$ in \eqref{pn:small} can also be
expressed in terms of the first eigenfunction and the reduced
resolvent. Let $B,C$ be the integral operators on $(0,1)$
with kernels $7/4$ and $|x-y|/48$, respectively. Let $P$
project onto $\phi_1^\perp$ and let $H$ on that subspace
be half the Dirichlet logarithmic Laplacian shifted by
$-\ell_1/2$. Then the final $O(d^2)$ in \eqref{pn:small}
can be replaced by
\[
 d^2\big(\langle C\phi_1,\phi_1\rangle
            -\langle H^{-1}PB\phi_1,PB\phi_1\rangle\big)+O(d^3).
\]
Indeed $J(t)=7/2+t/24+O(t^2)$, so after subtracting the
scalar logarithm the perturbation has the form
$V_d=dB+d^2 C+O(d^3)$ in operator norm by symmetrizing
the autocorrelation. For small $d$ the simple lowest eigenvalue
remains isolated by the gap and moves by $\delta_d=O(d)$
from $\ell_1/2$ by min--max. Its eigenvector has nonzero
projection onto the first eigenspace by the same gap. Write
it as $\phi_1+h_d$ with $h_d\perp\phi_1$. Then
\[
 h_d=-(H+PV_dP-\delta_d)^{-1}PV_d\phi_1
             =-dH^{-1}PB\phi_1+O(d^2),
\]
since $H^{-1}$ is bounded. Substitution in
$\delta_d=\langle V_d(\phi_1+h_d),\phi_1\rangle$
gives the coefficient.

\smallhead{Jumps at the prime powers}
The function $g=\ind_{(0,1)}$ belongs to the form domain,
since its squared translation difference is $2v$ for
$0<v<1$. Write $Q(d)=d\,\mathcal W(f_d)$ for this choice.
Its prime term is
$-2\sum_{n\ge2}(\Lambda(n)/\sqrt n)(d-\log n)_+$.
The other terms are smooth for $d>0$. Thus the right
derivative of $Q$ minus its left derivative at $\log n$
is $-2\Lambda(n)/\sqrt n$. The same weights will occur in
a different measurement in Theorem~\ref{pn:jump}.

\subsection{A finite lower bound across the first prime}

At length $\log 2$ the first prime is just outside the open
range of the sum in \eqref{pn:window}. At a slightly larger
length the translation by $\log 2$ acts only between the two
ends of the interval. We will use the boundary terms of the
logarithmic Laplacian to control it.

\begin{theorem}[The first prime]\label{e2:window}
For $f\in C_c^\infty(\R)$ supported in an interval of
length at most $d$ one has
\[
 \mathcal W(f)\ \ge\
 \begin{cases}
  \|f\|_2^2/2000  & d=\log 2,\\
  \|f\|_2^2/10000 & d=0.69345 .
 \end{cases}
\]
In each case the inequality extends to the completed form
domain and $\mathcal W$ is coercive for the logarithmic norm
on that interval.
\end{theorem}

This is an estimate on the full form with no moment
constraints. The decomposition in \eqref{vck:identity}
also involves a signed defect. The theorem gives no separate
lower bound on that term.

\begin{proof}
Translate and write $f=f_d$ as in Proposition~\ref{pn:short},
so that $\|f\|_2=\|g\|_2$. In the proof all terminating
decimals denote rational numbers.

\smallhead{Separation of the two ends}
On $(0,1)$ put
\[
 \begin{aligned}
 Tg(x)&=\tfrac12\int_0^1\frac{g(x)-g(y)}{|x-y|}\,dy,
 &V(x)&=-\tfrac12\log(1-(2x-1)^2),\\
 K_d(x,y)&=\tfrac d2 J(d|x-y|),
 &c_d&=\log(\pi d)+\gamma_{\rm E}.
 \end{aligned}
\]
Use the same notation for the kernel and its operator.
Splitting $\|g(\cdot+v)-g\|_2^2$ into the part with both
arguments in $(0,1)$ and the two boundary parts gives
\[
 \frac12\int_0^1\|g(\cdot+v)-g\|_2^2\,\frac{dv}{v}
   =\langle Tg,g\rangle
      -\frac12\int_0^1\log(x(1-x))|g(x)|^2\,dx .
\]
Indeed the interior term is the integral of
$|g(x)-g(y)|^2/(2(y-x))$ over $x<y$ in the unit square.
The boundary terms integrate $dv/v$ from $x$ and $1-x$
to one, respectively. As $4x(1-x)=1-(2x-1)^2$,
\eqref{pn:window} becomes
\[
 \mathcal W(f_d)=\langle (T+V+K_d-c_d)g,g\rangle
                  -\frac{2\log 2}{\sqrt2}\Re c_g((\log 2)/d).
\]
The displayed prime term is zero for $d=\log 2$.

Let $H_n=\sum_{j=1}^n1/j$, with $H_0=0$, and put
\[
 V_8(x)=\sum_{k=1}^8\frac{(2x-1)^{2k}}{2k}\le V(x).
\]
For $d=0.69345$ write $b=1-(\log 2)/d<0.00044$.
By $2|uv|\le |u|^2+|v|^2$ the prime term costs at most
\[
 \frac{\log 2}{\sqrt2}\int_{(0,b)\cup(1-b,1)} |g(x)|^2\,dx .
\]
On these ends $4x(1-x)\le4b<1/512$ and
$V-V_8\ge(9\log 2-H_8)/2>1$. Thus for both choices of $d$,
\[
 \mathcal W(f_d)\ge \langle(T+V_8+K_d-c_d)g,g\rangle .
\]

\smallhead{Bounds on the scalar and the continuous kernel}
We use
\[
  0.693147<\log 2<0.693148,\qquad
  c_{\log 2}<1.3555,\qquad c_{0.69345}<1.3559.
\]
Here are rational checks of these bounds. The midpoint
inequality for $1/x$ on the intervals centered at the integers
$51,52,\ldots$ gives $\gamma_{\rm E}\le H_{50}-\log(50.5)$
by passing to the limit. Use $\pi<3.141593$, for instance
by taking nine and four terms respectively in the alternating
series for $16\arctan(1/5)-4\arctan(1/239)$. For $x>1$ and
$t=(x-1)/(x+1)$ we have
\[
 0\le \log x-2\sum_{k=0}^{47}\frac{t^{2k+1}}{2k+1}
           \le\frac{2t^{97}}{97(1-t^2)} .
\]
Apply this first at $x=2$. For the two bounds on $c_d$ take
$d'=0.693148$ and $0.69345$, respectively. Substituting
$x=32\cdot3.141593\,d'/50.5$ bounds $c_d$ from above by
$H_{50}+\log x-5\log2$, giving the stated inequalities.

For $0\le t\le0.7$ we claim
\[
  \left|J(t)-\frac72-\frac{t}{24}-\frac{9t^2}{16}\right|
                                      \le0.006t^3 .
\]
Set $u=t/2$, $z=\cosh u-1$ and $v=\sinh(u)/u-1$, with the
continuous values at zero. Using
$2e^{-t/2}/(1-e^{-2t})=1/(2\sinh u)+1/(2\cosh u)$,
the expression inside the absolute value is
\[
   \frac92(z-u^2/2)-\frac{z^2}{2(1+z)}
        +\frac{v-u^2/6-v^2/(1+v)}{2u}.
\]
The series give
$u^4/24\le z-u^2/2\le0.043u^4$ and
$0\le v-u^2/6\le0.0085u^4$, by geometric majorants with
ratios $0.35^2/30$ and $0.35^2/42$ for the tails starting
at degree four. In particular $z\le0.506u^2$ and
$v\le0.168u^2$. The first two terms together are between
zero and $0.08u^4$, using $z\ge u^2/2$ in the upper bound.
The last term has modulus at most $0.015u^3$, which proves
the claim.

With $r=|x-y|$, use the fixed rational kernel
\[
                  K_0(x,y)=1.213+\frac{r}{100}+\frac{3r^2}{32}.
\]
The first three coefficients of $K_d$ are
$7d/4,d^2/48,9d^3/32$. The constant excess over $1.213$
is nonnegative for both lengths and contributes a positive
semidefinite form. The other coefficients differ from those
of $K_0$ by less than $0.00002$ and $0.0001$, respectively.
After dropping the constant excess, the integral of the
absolute kernel error in each row is at most
\[
     \frac{0.00002}{2}+\frac{0.0001}{3}
                        +\frac{0.006d^4}{8}<0.00025 ,
\]
since $\int_0^1 |x-y|^k\,dy\le1/(k+1)$. Symmetry and the
Schur bound therefore give $K_d\ge K_0-0.00025\,\mathrm{Id}$
as forms.

\smallhead{Reduction to seven modes}
It remains to show
\[
                    B:=T+V_8+K_0-\frac{217}{160}\ge0 .
\]
Let $p_n(x)=P_n(2x-1)$ for the Legendre polynomial normalized by
$P_n(1)=1$. They form a complete orthogonal system with
$\|p_n\|_2^2=1/(2n+1)$. Splitting the defining integral for $T$
at $x$ gives, for $n\ge1$,
\[
            T(x^n)=H_n x^n-\frac12\sum_{j=1}^n\frac{x^{n-j}}{j}.
\]
Thus $T$ preserves polynomial degree bounds. Symmetry gives
$Tp_n=H_n p_n$ also for $n=0$, and the expansion holds for
smooth $g$ by taking the coefficients of $Tg$ against $p_n$.
On the orthogonal complement of $p_0,\ldots,p_6$ the form of
$B$ dominates the squared norm. Indeed $V_8\ge0$, the constant
part of $K_0$ is positive semidefinite and
\[
             H_7-\frac{217}{160}-\frac1{100}-\frac3{32}>1 .
\]

Put $b_{ij}=\langle Bp_i,p_j\rangle$. For $i\le6$ we have
$b_{ij}=0$ if $j>22$. Multiplication by $V_8$ raises the
degree by at most $16$, and integration against $K_0$ raises
it by at most two, by splitting at $x$. Write
$g=\sum_{i=0}^6 a_i p_i+h$ with $h$ in the orthogonal
complement. The squared norm of $h$ absorbs the mixed
terms at a cost bounded by the squared norm of the
projection of $B\sum_i a_i p_i$ onto this complement.
Consequently
\[
 \langle Bg,g\rangle\ge a^*Sa,\qquad
 S_{ij}=b_{ij}-\sum_{k=7}^{22}(2k+1)b_{ik}b_{jk},
                         \qquad 0\le i,j\le6 .
\]

\smallhead{Rational elimination}
For completeness we give all the entries by finite sums.
The coefficients of $p_i$ are
$c_{ia}=(-1)^{i-a}\binom ia\binom{i+a}a$ for $0\le a\le i$,
by the Rodrigues formula. Write
\[
 \begin{aligned}
 U_{ab}&=\sum_{k=1}^8\sum_{j=0}^{2k}
             \frac{(-2)^j\binom{2k}{j}}{2k(a+b+j+1)},\\
 D_{abk}&=\frac{1}{(a+b+k+2)(b+k+1)\binom{b+k}k},\\
 G_{ab}&=U_{ab}+\sum_{k=0}^2 q_k(D_{abk}+D_{bak}),\qquad
     (q_0,q_1,q_2)=\left(\frac{1213}{1000},\frac1{100},\frac3{32}\right).
 \end{aligned}
\]
Here $U_{ab}$ integrates $x^{a+b}V_8(x)$ on the unit interval.
The substitution $y=xs$ gives $D_{abk}$ as the integral
of $x^ay^b(x-y)^k$ on $0<y<x<1$. Hence
\[
 b_{ij}=\frac{H_i-217/160}{2i+1}\ind_{i=j}
           +\sum_{a=0}^i\sum_{b=0}^j c_{ia}c_{jb}G_{ab}.
\]
Starting with $S^{(0)}=S$, compute in increasing order
\[
 s_m=S^{(m)}_{mm},\qquad
 S^{(m+1)}_{ij}=S^{(m)}_{ij}
             -S^{(m)}_{im}S^{(m)}_{mj}/s_m\quad(i,j>m).
\]
The integer parts from these rational operations are
\[
\begin{array}{c|rrrrrrr}
 m&0&1&2&3&4&5&6\\ \hline
 \lfloor10^6s_m\rfloor&
 153965&61438&4538&49804&3496&112226&107572 .
\end{array}
\]
All seven pivots are positive. This proves $B\ge0$ and gives
\[
            \mathcal W(f_d)\ge
               (217/160-c_d-0.00025)\|g\|_2^2 .
\]
The two bounds on $c_d$ prove the asserted constants.
The estimates extend by density. The identity
$\mathcal W(f)=\|f\|_{\log}^2+O_I(\|f\|_2^2)$ in the proof
of Corollary~\ref{vtr:inertia} then gives coercivity.
\end{proof}

\secmark{Growth after averaging and smooth polarization}{Growth and polarization}\label{v:growth}

The essential annulus concerns the whole unit ball of a Hilbert
space. Smooth averages have a different growth exponent, even
in trace norm. We use $D$ for the generator of $U_t$ and put
\[
     \beta=\sup_{X(\lambda)=0}\Re\lambda,\qquad
       0\le\beta\le\tfrac12<a .
\]
Write $\|\,\cdot\,\|_1$ for trace norm. A smooth vector
means a vector in every domain $\operatorname{Dom} D^j$ with
the Fréchet topology of the graph norms. For $c>a$, the
seminorms $\|(c-D)^j x\|$ give this topology, since $(c-D)^{-1}$
is bounded.

\subsection{The exact loss for a finite number of derivatives}
\label{vtr:losssec}

We first measure how the exponential rate of the group changes
under regularization by a finite number of derivatives.
For a real $c>a$ and $M\ge0$ put
\[
  Y_M=T_{(c-z)^{-M}},\qquad
  Y_M=\frac1{\Gamma(M)}\int_0^\infty
                 u^{M-1}e^{-cu}U_u\,du\quad(M>0).
\]
Use the logarithm real on the positive axis. The second formula
follows by the gamma integral before passage to the quotient,
with convergence on vectors by the group bound. Thus $Y_0=1$
and $Y_m=(c-D)^{-m}$ for a positive integer $m$.

\begin{theorem}\label{vtr:reggrowth}
Let $\|\cdot\|_\infty$ be operator norm and $\|\cdot\|_q$
Schatten norm for $1\le q<\infty$. In the latter range $Y_M$
belongs to $\mathfrak S_q$ exactly for $M>1/q$. For such
$M$ in the finite range and for every $M\ge0$ when $q=\infty$,
one has, with $1/\infty=0$,
\begin{equation}\label{vtr:rate}
   \lim_{t\to\pm\infty}
      \frac{\log\|U_tY_M\|_q}{|t|}
          =\max\{\beta,\ a-2(M-1/q)\}.
\end{equation}
\end{theorem}

\begin{proof}
\smallhead{Bounds on a strip to the right of the divisor}
For $\beta<d<a$ and every $\eta>0$ we have
\begin{equation}\label{vtr:power}
  |B(x+iy)|^{-1}\ll_{a,d,\eta}
       (2+|y|)^{(a-x)/2+\eta}
              \qquad(d\le x\le a).
\end{equation}
To verify the small loss, choose $\beta<d_0<d_1<d$ and
take the disc with centre $c+iy$ and radius $c-d_0$ for
$|y|$ large. On this disc $\zeta(1/2+z)$ has no zeros
or poles. Take its logarithm $g$ given at the centre by
the Euler series. On the disc of radius $c-a$, $g$ is
bounded uniformly in $y$. On the largest disc,
$\Re g\ll\log(2+|y|)$, by the elementary formula
\[
 \zeta(s)=\frac{s}{s-1}-s\int_1^\infty
         (u-\lfloor u\rfloor)u^{-s-1}\,du
                         \qquad(\Re s>0,\ s\ne1).
\]
Consequently $|g|\ll\log(2+|y|)$ at radius $c-d_1$.
Indeed subtract the central value and apply Schwarz's lemma
to $h/(2A-h)$ where $h$ is the difference and $A$ a positive
upper bound of this order for its real part. Hadamard's
three-circles theorem, with radii $c-a,c-d,c-d_1$, gives
$|g|\ll(\log(2+|y|))^\theta$ throughout the disc of radius
$c-d$, for a fixed $\theta<1$. This gives the bound
$(2+|y|)^\eta$ for both the zeta factor and its reciprocal
up to a constant at large heights. Stirling's formula and
\eqref{vco:outer} prove \eqref{vtr:power}. At bounded heights
use the absence of zeros of $B$ in this closed region.

\smallhead{Upper bound in operator norm}
Take $t\ge0$ and $F_t(z)=e^{tz}(c-z)^{-M}$. For $M=0$
the group bound suffices. For $M>0$ fix
\[
       \max(\beta,a-2M)<d<d'<a .
\]
Let $\chi$ be a smooth function of $x$ equal to zero on
$x\le d$ and one on $x\ge d'$. By \eqref{vtr:power} with
$\eta<M-(a-d)/2$, the function $\chi F_t/B$ is bounded
on the strip, with zero understood on $x\le d$. Its
$\partial_{\bar z}$ derivative $g_t$ is supported on
$d\le x\le d'$ and bounded by $C e^{d't}$. With planar
area measure $dA$ put
\[
    u_t(z)=\frac1\pi\int_{S_a}
        \frac{e^{(z-v)^2}}{z-v}\,g_t(v)\,dA(v).
\]
The Gaussian gives an integrable bound in the vertical
direction uniformly in $z$, with the local singularity
$|z-v|^{-1}$ integrable in the plane. Thus
$\|u_t\|_\infty\le C' e^{d't}$ and
$\partial_{\bar z}u_t=g_t$ by the Cauchy kernel identity.
The bounded holomorphic function $\chi F_t/B-u_t$ can be
multiplied by $B$ and subtracted from $F_t$ without changing
the operator on the quotient. This gives
\[
        \|T_{F_t}\|\le\|(1-\chi)F_t+Bu_t\|_\infty
                              \ll e^{d't}.
\]
Letting $d'$ decrease gives the desired upper exponent.

\smallhead{Upper bound for a finite Schatten exponent}
Write $d\mu=dy/(2\pi)$ on each boundary, with integration
over both lines understood. For a bounded analytic multiplier
$F$ tending uniformly to zero at the two ends of the strip,
the compression $T_F$ is compact. In the boundary expression
of Theorem~\ref{v:boundary}, truncation to $|y|\le R$ gives
a trace class operator with error in operator norm at most
the supremum of $|F|$ on the omitted part. For $1\le q<\infty$,
\begin{equation}\label{vtr:schupper}
         \|T_F\|_q^q\le\int |F|^q d_a(y)\,d\mu .
\end{equation}
Indeed, for paired unit singular vectors $u_j,v_j$ and
singular value $s_j$, Hölder's inequality and
$\int |u_jv_j|\,d\mu\le1$ give
\[
         s_j^q=\left|\int F u_j\overline{v_j}\,d\mu\right|^q
               \le\int |F|^q |u_jv_j|\,d\mu .
\]
On each boundary $\sum_j|u_jv_j|\le d_a(y)$ by Bessel's
inequality for the evaluation vectors. This proves
\eqref{vtr:schupper}. In particular $Y_m\in\mathfrak S_q$
for real $m>1/q$ since $d_a(y)\ll_a\log(2+|y|)$. For
$1/q<m<M$, use
$\|U_tY_M\|_q\le\|U_tY_{M-m}\|\|Y_m\|_q$ and let $m$
decrease to $1/q$.

\smallhead{Sharpness}
The singular value calculation in Theorem~\ref{vtr:weyl}
uses only the boundary kernels and the row estimates, independently
of the growth assertion here. At $t=0$, \eqref{vtr:weyllaw}
for $M>0$ and $Y_0=1$ give necessity of $M>1/q$ in the
finite Schatten range.
For $\delta>0$ take $n=\lceil e^{(2+\delta)t}\rceil$ as
$t\to+\infty$. The positive part in \eqref{vtr:uniformweyl}
tends to $\delta/(2+\delta)$. Hence for $M>0$,
\[
 \|U_tY_M\|_q\ge n^{1/q}s_n(U_tY_M)
       \gg_\delta e^{at} n^{1/q-M}(\log n)^M .
\]
Letting $\delta\downarrow0$ gives the lower rate
$a-2(M-1/q)$. Evaluation at each zero $\lambda$ also gives
the operator norm lower bound $e^{t\Re\lambda}|c-\lambda|^{-M}$.
For $M=0$ the essential annulus already gives the rate $a$.
Finally reflection replaces $(c-z)^{-M}$ by $(c+z)^{-M}$.
The ratio of the two multipliers and its inverse are bounded
on $S_a$, giving the same exponents at negative time.
\end{proof}

\subsection{Growth after smooth averaging}
\begin{corollary}[Exact exponential growth]\label{v:exactgrowth}
For every $d>\beta$ and $f\in C_c^\infty(\R)$ one has
\[
      \|U_t U(f)\|_1\ll_{a,d,f} e^{d|t|}.
\]
For the average $A$ of \eqref{v:onesample}, and more generally
for any such average whose multiplier is nonzero at every
zero of $X$, one has
\begin{equation}\label{v:exactlimit}
   \lim_{t\to\pm\infty}\frac{\log\|U_t A\|_1}{|t|}
   =\lim_{t\to\pm\infty}\frac{\log\|U_t A\|}{|t|}=\beta .
\end{equation}
The same exponential upper bound holds for each smooth
seminorm along the orbit of any given smooth vector.
\end{corollary}
\begin{proof}
Choose an integer $m>1+(a-\beta)/2$. Integration by parts gives
\[
 U_t U(f)= U_tY_m U\big((c+\partial_u)^m f\big),\qquad
 D^j U_t x=U_tY_m(c-D)^m D^j x\quad(x\in Q_a^\infty).
\]
Theorem~\ref{vtr:reggrowth}, with $q=1$ and $q=\infty$,
therefore gives both upper bounds. On an eigenvector at
$\lambda$ the average acts by its multiplier $F(\lambda)$.
Hence $\|U_t A\|\ge |F(\lambda)|e^{t\Re\lambda}$. Taking
a lower limit for each $\lambda$, then using the symmetry
$\lambda\mapsto-\lambda$, proves both limits. For the average
in \eqref{v:onesample} the product defining $H$ has no zeros
in $\Re z>-1$.
\end{proof}
Thus a smooth average with no vanishing spectral value has
exponential rate $\beta$, independently of the width $a$.
Theorem~\ref{v:smoothpolar} treats uniform boundedness.

\subsection{Singular values and the time scale of the flow}
\label{vtr:weylsec}

The leading term of the singular value count comes from two
frequency intervals, one on each boundary. Translation shifts
both intervals. Their overlap gives a change of behaviour when
$2|t|$ reaches the order of $\log n$.

\begin{theorem}\label{vtr:weyl}
Fix $M>0$ and $0<\delta<(4+4M+1/M)^{-1}$.
The singular values in decreasing order satisfy,
uniformly for $t\in\R$ as $n\to\infty$,
\begin{equation}\label{vtr:uniformweyl}
 \frac{n}{\log n}e^{-a|t|/M}s_n(U_tY_M)^{1/M}
 =\frac{1+e^{-2a|t|/M}}{2\pi}
     \left(1-\frac{2|t|}{\log n}\right)_+
            +O_{a,c,M,\delta}\big((\log n)^{-\delta}\big).
\end{equation}
In particular for each fixed $t$, and even for $|t|=o(\log n)$,
\begin{equation}\label{vtr:weyllaw}
  s_n(U_tY_M)\ \sim\
    \left(\frac{\cosh(at/M)}{\pi}\frac{\log n}{n}\right)^M .
\end{equation}
The error in \eqref{vtr:uniformweyl} is additive, including
when the leading term vanishes.
\end{theorem}
\begin{proof}
Use the two boundary spaces of Theorem~\ref{v:boundary}, with
$d\mu=dy/(2\pi)$ on each line. Write $P$ for the orthogonal
projection of their sum onto $K_a$. Its integral kernel is the
boundary reproducing kernel. Consider the singular values of
\[
  X_Y=Y^M e^{-a|t|}U_tY_M,\qquad
  L=\tfrac12\log Y,\quad \epsilon=(\log Y)^{-\delta},\quad
  R=\epsilon^{-1-1/M}
\]
as $Y\to\infty$. Extend the compressed operators by zero on
the orthogonal complement of $K_a$. All bounds below are
uniform in $t$, and constants may depend on $a,c,M,\delta$.

\smallhead{A window at large heights}
Take a continuous piecewise linear $\chi(u)$ equal to one for
$2\epsilon\le|u|\le R$, zero for $|u|\le\epsilon$ or $|u|\ge2R$,
and linear in between. On the side $z=\sigma a+iy$,
$\sigma=\pm1$, put
\[
 b_\sigma(y)=e^{\sigma at-a|t|}
          Y^M(c-\sigma a-iy)^{-M}\chi(y/Y),\qquad
 A=P E_t M_b P ,
\]
where $E_t$ is multiplication by $e^{ity}$ and $M_b$ denotes
multiplication by $b$ on the two sides. Direct differentiation
on each linear piece gives
\[
       \|b_\sigma\|_\infty\le\epsilon^{-M},\qquad
       \|b_\sigma'\|_\infty\ll\epsilon^{-M-1}/Y .
\]

On each side let $P_0$ project onto the frequencies between
$0$ and $\sigma L$, with kernel
$\int_{\min(0,\sigma L)}^{\max(0,\sigma L)}e^{is(y-v)}\,ds$.
We claim that
\[
   \|(P-P_0)M_b\|_2^2
       \ll RY\epsilon^{-2M}(1+\log\log Y)^2
\]
with the same bound after inserting an arbitrary unimodular
factor in $b$. Indeed for $v$ in the support and $|y-v|\le1$,
the argument of $B(\sigma a+iy)$ has derivative
$\sigma d_a(y)=\sigma L+O(1+\log\log Y)$ by the bounds on
$|v|/Y$. Hence, with $h=y-v$, the kernel on that side is
\[
 \frac{\sigma i\kappa}{\sinh(\kappa h)}
       \big(1-e^{i\sigma Lh}+O(|h|(1+\log\log Y))\big).
\]
Its difference from the kernel of $P_0$ is
$O(1+\log\log Y)$ even at the diagonal.
On opposite sides the kernel is bounded for $|h|\le1$.
For $|h|>1$ the original kernel decreases exponentially and
the new one is $O(1/|h|)$. Squaring and integrating gives
the claim since the support has length $O(RY)$. Taking
adjoints as well proves the same squared Hilbert--Schmidt
bound for $A-P_0 E_t M_b P_0$.

\smallhead{Overlap of the frequency intervals}
For any projection $Q$ given by a frequency interval on each
side, the kernel bound $2/|h|$ gives
\[
 \|[Q,M_b]\|_2^2\ll R\epsilon^{-2M-2},\qquad
 \|[Q,M_{|b|^2}]\|_2^2\ll R\epsilon^{-4M-2}.
\]
Indeed at least one height is in the support, the difference
of the values of $b_\sigma$ is
$O(\epsilon^{-M-1}\min(1,|h|/Y))$, and
$Y\int_\R \min(1,|h|/Y)^2\,dh/h^2=O(1)$.
For $|b_\sigma|^2$ the difference costs an additional factor
$2\epsilon^{-M}$. Put
\[
 A_0=P_0 E_t P_0 M_b=E_t Q_t M_b,\qquad
 Q_t=E_{-t}P_0 E_t P_0 .
\]
Using the first commutator bound with $Q=P_0$, and
$\epsilon^{-2}\le Y$ for large $Y$, we get
\begin{equation*}
 \|A-A_0\|_2^2\ll RY\epsilon^{-2M}(1+\log\log Y)^2 .
\end{equation*}
The two projections in $Q_t$ commute. Their intersection on
each side is a band of length $\ell=(L-|t|)_+$, possibly zero.
Consequently $A_0 A_0^*$ is unitarily equivalent to
$Q_t M_{|b|^2}Q_t$.

\smallhead{Counting on the band}
Write $Q=Q_t$, $W=M_{|b|^2}$ and
$N(H,s)=\#\{j:s_j(H)>s\}$. The diagonal of $Q$ on either
side is $\ell$ in our normalization. In particular
$Q M_b$ is Hilbert--Schmidt with squared norm
$\ell\int |b|^2\,d\mu$, so $QWQ$ is positive trace class.
Choose an orthonormal eigenbasis $u_j$ of $QWQ$ on
$\im Q$ with eigenvalues $\nu_j$, including the kernel.
Then $\sum_j|u_j(y)|^2=\ell$ on either side by Parseval
for point evaluation on the band. Since
$(W-\nu_j)u_j=(1-Q)Wu_j$, we have
\[
 \int\sum_j \big||b|^2-\nu_j\big|^2|u_j|^2\,d\mu
        =\|(1-Q)WQ\|_2^2\ll R\epsilon^{-4M-2}.
\]
Thus for $s>0$ the count $N(A_0,s)$ is bounded below and
above by
\[
 \ell\int\ind_{\{|b|>(1\pm\epsilon)s\}}\,d\mu
\]
respectively, up to errors $O(R\epsilon^{-4M-4}s^{-4})$.
Indeed compare $\ind_{\{\nu_j>s^2\}}$ with each of the
two indicators and integrate with weights $|u_j|^2$.
Where the desired inequality of indicators fails one has
$\big||b|^2-\nu_j\big|\ge\epsilon s^2$, which proves the bound.

\smallhead{Removing the cutoffs}
Take $s=r^M$, $\epsilon\le r\le1$. In replacing $A_0$ by
$A$ one can shift the threshold in either direction by
$\epsilon s$ at a cost in the count of at most
$\|A-A_0\|_2^2/(\epsilon s)^2$. Indeed approximate the
difference by its singular terms above $\epsilon s$ and
apply the variational characterization of singular values
to the remainder. Divided by $Y\log Y$ this cost is
\[
 \ll\frac{\epsilon^{-3-1/M-4M}(1+\log\log Y)^2}{\log Y}
        =O(\epsilon)
\]
by the choice of $\delta$. The error in the count on the
band is smaller after the same division, since it is at
most a fixed power of $\log Y$ before division.

The omitted part of $X_Y$ at $|y|\ge RY$ contributes
operator norm at most $R^{-M}=\epsilon^{M+1}\le\epsilon s$.
For the part at $|y|\le2\epsilon Y$ use the orthonormal
basis of \eqref{vco:row}. The row norm bound there applies
to any compressed bounded boundary symbol by the same
orthogonal projection argument. In a row at
$\gamma=\Im\lambda_n$ with $|\gamma|>4\epsilon Y$, the
squared norm for this part is at most
$C Y^{2M+1}e^{-\kappa|\gamma|}$ by the exponential bound
on harmonic measure. Summing by Lemma~\ref{vco:counts}
gives an exponentially small error in $\epsilon Y$.
The remaining rows have total rank $O(\epsilon Y\log Y)$.
Thus the combined errors shift the threshold by a factor
$1+O(\epsilon)$ and change the normalized count by $O(\epsilon)$.

\smallhead{Inverting the count}
On writing $y=Yu$, the quantity compared with $r$ on
side $\sigma$ is
\[
 |b_\sigma(Yu)|^{1/M}=
 \frac{e^{(\sigma at-a|t|)/M}\chi(u)^{1/M}}
      {\sqrt{u^2+((c-\sigma a)/Y)^2}} .
\]
For thresholds $r(1+O(\epsilon))$ the level sets above
threshold have lengths in $u$ equal to
\[
 2 e^{(\sigma at-a|t|)/M}r^{-1}(1+O(\epsilon))+O(\epsilon).
\]
Indeed the central cutoff removes at most $4\epsilon$,
the correction in the denominator changes the length by
$O(1/Y)$, and $R\epsilon\to\infty$ makes the outer cutoff
irrelevant. Summing over the two sides gives
\[
 \frac{N(X_Y,r^M)}{Y\log Y}
   =\frac{d}{r}(1+O(\epsilon))+O(\epsilon),\qquad
 d=\frac{\ell}{L}\,\frac{1+e^{-2a|t|/M}}{2\pi}.
\]
Take $Y=n/\log n$. Then $Y\log Y/n=1+o(\epsilon)$.
Since $0\le d\le1/\pi$, taking $r=d+C\epsilon$
for a sufficiently large fixed $C$ gives a count less
than $n$. Taking $r=d-C\epsilon$ gives a count at least
$n$ whenever $r\ge\epsilon$. When $d-C\epsilon<\epsilon$
the lower bound zero suffices. Thus
$s_n(X_Y)^{1/M}=d+O(\epsilon)$ uniformly in $t$.
Replacing $\log Y$ by $\log n$ in
$(1-2|t|/\log Y)_+$ changes it by
$O(\log\log n/\log n)=o(\epsilon)$ uniformly in $t$.
This proves \eqref{vtr:uniformweyl}. For $|t|=o(\log n)$
the overlap factor tends to one and the other factor is
bounded below by $1/(2\pi)$, giving \eqref{vtr:weyllaw}.
\end{proof}

\smallhead{Moments on a fixed window}
For fixed $0<2\epsilon<R$ the same comparison
also gives the moment formula
\[
 \operatorname{Tr}\big((AA^*)^j\big)
     =\ell\sum_{\sigma=\pm1}\int_\R |b_\sigma(y)|^{2j}
                              \,\frac{dy}{2\pi}
         +O_{j,\epsilon,R}(Y\sqrt{\log Y})\qquad(j\ge1)
\]
for integer $j$. Indeed with fixed cutoffs the phase derivative
is $\sigma L+O_{\epsilon,R}(1)$ on the window, giving
$\|A-A_0\|_2=O_{\epsilon,R}(\sqrt Y)$. Both operators have
bounded norm and Hilbert--Schmidt norm $O_{\epsilon,R}(\sqrt{Y\log Y})$
by the diagonal kernels. Telescoping therefore permits
replacing $A$ by $A_0$ at the indicated cost.
The trace of $Q_t M_{|b|^{2j}}Q_t$ is the displayed integral
with factor $\ell$. On inserting $1=Q_t+(1-Q_t)$ between
multiplications, each term leaving and returning to the
range of $Q_t$ contains two off-diagonal factors of bounded
Hilbert--Schmidt norm by the commutator estimate.

For instance, take any sequence along which
$e^{\sigma at-a|t|}\to p_\sigma$ and $\ell/L\to b_*$. For
every continuous $h$ vanishing near zero one obtains
\[
 \lim_{Y\to\infty}\frac{\operatorname{Tr}h(AA^*)}{Y\log Y}
 =\frac{b_*}{4\pi}\sum_{\sigma=\pm1}\int_\R
        h\big(p_\sigma^2|\chi(u)|^2|u|^{-2M}\big)\,du .
\]
Indeed change variables $y=Yu$ in the moment formula,
approximate $h(v)/v$ uniformly by polynomials on a fixed
bounded spectral interval and use the first moment to
control the error. This also applies to the indicator of
$(s^2,\infty)$ for $s>0$ by continuous majorants and
minorants. Each positive level set of $|\chi(u)||u|^{-M}$
has measure zero by analyticity and nonconstancy on each
linear piece on which $\chi>0$.

At a marked time $t=\log(p^k)$ the overlap
factor in \eqref{vtr:uniformweyl} is
$(1-2\log(p^k)/\log n)_+$. Its vanishing describes a change
of scale in the singular values. The prime return in the
trace formula retains its weight $\log p$.

\subsection{What a polarization on smooth vectors requires}

The pairing $\omega$ in Proposition~\ref{vco:cup} is fixed.
A smooth polarization will mean a continuous antilinear
automorphism $J$ of $Q_a^\infty$ commuting with $U_t$ for
which $\omega(x,Jy)$ is positive definite Hermitian.

\begin{theorem}\label{v:smoothpolar}
The following are equivalent.
\begin{enumerate}
\item The smooth vectors admit a smooth polarization.
\item Every smooth vector has a bounded centered orbit in $Q_a$.
\item For every $f\in C_c^\infty(\R)$ one has
$\sup_{t\in\R}\|U_t U(f)\|_1<\infty$.
\item All zeros of $X$ are imaginary and simple, and for some $N$
\begin{equation}\label{v:derivative}
    |\zeta'(1/2+i\gamma)|^{-1}\ll (1+|\gamma|)^N
       \quad\text{at every zero }i\gamma\text{ of }X .
\end{equation}
\end{enumerate}
Under these conditions one can take $J^2=-1$.
\end{theorem}
\begin{proof}
We first show that each of the first three conditions implies
that for some $M$ and a fixed $c>a$,
\begin{equation}\label{v:loss}
       \sup_{t\in\R}\|U_t x\|\le C\|(c-D)^M x\|,
                        \qquad x\in Q_a^\infty .
\end{equation}
Under the first condition, invariance, Cauchy--Schwarz in the
positive metric and continuity give
\[
    |\omega(U_t x,y)|\le C\|(c-D)^j x\|\,\|(c-D)^j y\|.
\]
Indeed put $y=Jv$ and use continuity of $J^{-1}$ as well.
Substitute $(c+D)^{-j}y$ for $y$, using boundedness of $(c-D)(c+D)^{-1}=2c(c+D)^{-1}-1$. By the adjoint identity in
Proposition~\ref{vco:cup} this moves $(c-D)^{-j}$ to the
first entry. Taking the supremum over smooth $y$ of norm
one and replacing $x$ by $(c-D)^j x$ proves
\eqref{v:loss} with $M=2j$. Under the second condition the
uniform boundedness principle on the Fréchet space gives
\eqref{v:loss} directly.

For the third condition apply the uniform boundedness
principle to $f\mapsto U_t U(f)$ on tests supported in
$[-1,1]$. The maps are continuous by the boundary trace
estimate. This gives
$\|U_t U(f)\|\le C\max_{j\le m}\|f^{(j)}\|_\infty$,
uniformly in $t$. Choose a smooth compact partition of unity
on $\R$ by integer translates of a function supported in
$[-1,1]$. For $M>m+1$ apply it to
\[
    f_M(u)=\mathbf 1_{u\ge0}e^{-cu}u^{M-1}/(M-1)! .
\]
After translating back, each piece is a $C^m$ limit of
smooth tests supported in $[-1,1]$ (take the partition
generator supported in its interior). Its $C^m$ norm is
summable over the pieces. Translation is absorbed by the
supremum in $t$. Hence $\sup_t\|U_t(c-D)^{-M}\|<\infty$,
since the integral for this power of the resolvent converges
in the strong sense with an integrable norm bound.
This proves \eqref{v:loss}.

On a primary space \eqref{v:loss} rules out both nonimaginary
eigenvalues and nontrivial Jordan blocks. Assume now that
all zeros are simple and imaginary. Denote the one-dimensional
spectral projections by $P_\lambda$. We record the exact norm
\begin{equation}\label{v:project}
       \|P_\lambda\|=\frac{\kappa}{|B'(\lambda)|}
            \asymp_a\frac{(2+|\gamma|)^{a/2}}
                           {|\zeta'(1/2+i\gamma)|},
               \qquad \lambda=i\gamma.
\end{equation}
Indeed, divide $B$ by the simple disc factor $b_\lambda$
of $\lambda$. The evaluation functional on $Q_a$ has norm
$\sqrt{\kappa}$ by \eqref{vco:kernel}. On the primary line,
represented in the model space by $(B/b_\lambda)K_{b_\lambda}$,
its norm is $\sqrt{\kappa}|(B/b_\lambda)(\lambda)|$.
The projection preserves evaluation, and
$|b_\lambda'(\lambda)|=\kappa$ by the disc map.
This gives the first identity. Since $B'(\lambda)=X'(\lambda)/O(\lambda)$,
Stirling and \eqref{vco:outer} give the second.

Average $e^{-t\lambda} U_t(c-D)^{-M}$ from $0$ to $T$,
dividing by $T$. On finite sums of eigenvectors the limit
is $(c-\lambda)^{-M}P_\lambda$. Density and the uniform
bound \eqref{v:loss} show that
$\|P_\lambda\|\le C|c-\lambda|^M$. Thus
\eqref{v:derivative} follows.

Conversely the fourth condition and \eqref{v:project} bound
$\|P_\lambda\|$ by a polynomial. Since the counting function
has polynomial growth, for every smooth $x$ the vectors
\[
       P_\lambda x=(c-\lambda)^{-k}P_\lambda(c-D)^k x
\]
decrease faster than every power in norm. Their sum is $x$
by the separating evaluations, and convergence holds in every
smooth seminorm. Conversely any such rapidly decreasing family
of eigenvectors sums to a smooth vector, by closedness of the
powers, or by applying $(c-D)^{-k}$ to the differentiated series.
This is a topological direct sum in the sense of rapidly
decreasing sequences. It gives the second condition. The
series $\sum_\lambda e^{t\lambda}F(\lambda)P_\lambda$ converges
absolutely and uniformly in trace norm for each smooth test,
and equals $U_t U(f)$ on the dense algebraic sum. This proves
the third.

In fact the derivative form of Theorem~\ref{vtr:weilderivative}
itself gives the smooth polarization. By reflection in
Proposition~\ref{vco:cup} and oddness of $B'$ one has
\[
  W_0(x,y)=\omega(x,J_W y),\qquad J_W=-T_{B'}\iota .
\]
This follows first on primary sums and then by smooth
continuity. On each primary line $\iota$ is an antilinear
isometry onto the opposite line, since the width is symmetric.
The scalar $B'(i\gamma)$ is purely imaginary and
$J_W^2=-|B'(i\gamma)|^2$ there. Its modulus and reciprocal
have polynomial bounds by \eqref{v:project} and
$\|P_\lambda\|\ge1$. Thus $J_W$ is a continuous automorphism
of the smooth vectors, commuting with $U_t$. The form is
positive definite by Theorem~\ref{vtr:weilderivative}.
Dividing $J_W$ on each line by $|B'(i\gamma)|$ gives $J^2=-1$,
still with positive metric, since distinct lines are orthogonal
for $W_0$. This proves the first condition.
\end{proof}

The derivative condition here is a pointwise polynomial bound.
A bound by a power for the sum of the reciprocal squares
through height $T$ is equivalent, by Lemma~\ref{vco:counts}.
The expected linear order of this sum in Gonek's conjecture
is much more precise \cite{MilNg}. We do not assume such
a moment estimate.

\subsection{The threshold for uniform boundedness}

The exponent in \eqref{vtr:rate} measures exponential growth.
When this exponent vanishes the size of the spectral
projections still matters. For fixed $c>a$ and $1\le q\le\infty$
put
\[
 M_q^*=\inf\{M\ge0:\sup_{t\in\R}\|U_tY_M\|_q<\infty\},
 \qquad\inf\varnothing=\infty .
\]
As before, $q=\infty$ means the operator norm. For $q<\infty$ we assign norm
$+\infty$ to an operator outside $\mathfrak S_q$.

\begin{theorem}[Uniform boundedness after regularization]\label{e2:threshold}
If $X$ has a nonimaginary zero or a multiple zero, then
$M_q^*=\infty$ for every $q$. Otherwise put
\[
 J_q(T)=\left\|\left(|\zeta'(1/2+i\gamma)|^{-1}\right)_
                    {|\gamma|\le T}\right\|_{\ell^q},\qquad
 \rho_q=\limsup_{T\to\infty}\frac{\log J_q(T)}{\log T},
\]
where $i\gamma$ runs over the zeros of $X$. Then
\[
                   M_q^*=\frac a2+\rho_q,
\]
allowing infinity. For $q=2$, in the simple imaginary case one also has
\[
 \sum_\gamma |c-i\gamma|^{-2M}\|P_{i\gamma}\|^2
       \le \sup_{t\in\R}\|U_tY_M\|_2^2.
\]
\end{theorem}
\begin{proof}
On each primary space $Y_M$ is invertible since its
multiplier has nonzero value there. Uniform boundedness
for all real times therefore excludes every eigenvalue
off the imaginary axis and all nontrivial Jordan blocks.
Assume henceforth that the zeros are imaginary and simple.

\smallhead{Norms of finite families}
Let $u_\gamma$ be the normalized kernel of $H_a$ at
$i\gamma$. It lies in the model space since $B(i\gamma)=0$.
Under the disc identification it spans the one-factor
space $K_{b_{i\gamma}}$. The conjugation $C$ of
\eqref{vco:conj} takes this line onto
$(B/b_{i\gamma})K_{b_{i\gamma}}$, the primary line at
$i\gamma$. This follows at once on the boundary by factoring
$B$ in the definition of $C$. The spectral projection
preserves evaluation at $i\gamma$ and has this primary line
as its range. Choose $v_\gamma$ to be a unit scalar times
$Cu_\gamma$ so that
\[
 P_{i\gamma}x=\|P_{i\gamma}\|\,\langle x,u_\gamma\rangle v_\gamma .
\]
By \eqref{vco:kernel} and antiunitarity the two families have
the same absolute Gram entries
\[
 |\langle u_\gamma,u_{\gamma'}\rangle|
   =|\langle v_\gamma,v_{\gamma'}\rangle|
   =\frac{1}{\cosh(\kappa(\gamma-\gamma'))}.
\]
For a finite set of ordinates in $[-T,T]$ let $L$ and $R$
take the standard basis vectors of its coordinate space
to $u_\gamma$ and $v_\gamma$, respectively. Partitioning
into unit intervals about each ordinate, Lemma~\ref{vco:counts}
bounds the absolute row sums of both Gram matrices by
$O_a(\log(2+T))$. The same holds for the columns. Thus
\[
                 \|L\|+\|R\|\ll_a\sqrt{\log(2+T)}.
\]

\smallhead{A necessary estimate}
Suppose $K=\sup_t\|U_tY_M\|_q<\infty$. Theorem~\ref{vtr:reggrowth}
gives $M\ge a/2+1/q$. On all ordinates through height $T$
the vector of diagonal entries of $R^*U_tY_M L$ has $\ell^q$
norm at most $C_a K\log(2+T)$. Indeed the Schatten norm
of the matrix is bounded by the ideal inequality, and
taking the diagonal is contractive by averaging conjugations
by diagonal signs.

Multiply the entry at $\gamma$ by $e^{-it\gamma}$ and take
the mean on $[0,X_0]$ as $X_0\to\infty$. The corresponding
operator means of $e^{-it\gamma}U_tY_M$ converge strongly to
$(c-i\gamma)^{-M}P_{i\gamma}$. This holds on finite sums of
eigenvectors by integration and on the whole space by density
and the uniform norm bound. Pairing the limit on $u_\gamma$
with $v_\gamma$ gives
\[
 \left\|\left(|c-i\gamma|^{-M}\|P_{i\gamma}\|\right)_
                    {|\gamma|\le T}\right\|_{\ell^q}
        \ll_a K\log(2+T).
\]
Since $M\ge a/2$, \eqref{v:project} gives
$J_q(T)\ll_{a,c,M} K(2+T)^{M-a/2}\log(2+T)$ and hence
$\rho_q\le M-a/2$.

For $q=2$ the same operator means converge weakly in the
Hilbert--Schmidt space. Indeed testing against finite rank
operators suffices by the uniform Hilbert--Schmidt bound.
The map $t\mapsto U_tY_M$ is continuous in that norm by
finite rank approximation on compact time intervals.
For any finite set $E$ of ordinates subtract
\[
       \sum_{\gamma\in E}
              e^{it\gamma}(c-i\gamma)^{-M}P_{i\gamma}
\]
from $U_tY_M$ and take the mean of the squared Hilbert--Schmidt
norm. The cross terms with $U_tY_M$ converge by weak convergence
of the modulated means, and distinct exponentials have
mean product zero after conjugating one of them. Nonnegativity
therefore gives
$\sum_{\gamma\in E}|c-i\gamma|^{-2M}\|P_{i\gamma}\|_2^2\le K^2$.
Each projection has rank one, so its two norms agree.
Exhausting the ordinates proves the stated bound.

\smallhead{Sufficiency above the threshold}
Take $M>a/2+\rho_q$. On the block $T<|\gamma|\le2T$ one has
\[
 \sum_{T<|\gamma|\le2T} e^{it\gamma}(c-i\gamma)^{-M}P_{i\gamma}
   =R\diag\big(e^{it\gamma}(c-i\gamma)^{-M}\|P_{i\gamma}\|\big)L^* ,
\]
using the two maps for this block. By \eqref{v:project} its
$q$-norm is bounded uniformly in $t$ by
\[
             C_{a,c,M}\log(2+T)\,T^{a/2-M}J_q(2T)
                           \qquad(T\ge1).
\]
For any $0<\eta<M-a/2-\rho_q$ we have
$J_q(2T)\ll_\eta T^{\rho_q+\eta}$ for large $T$.
Thus the bounds sum over dyadic blocks. Including the
finitely many remaining ordinates, the series converges
uniformly in $t$ in the indicated norm. Its sum agrees with
$U_tY_M$ on the dense span of the eigenvectors, proving
sufficiency and the formula for the infimum.
\end{proof}

In particular the infimum is independent of $c$. The
formula leaves open its attainment when finite. When all
zeros are simple and imaginary, Theorems~\ref{vtr:reggrowth}
and~\ref{e2:threshold} give $\rho_q\ge1/q$. In particular
$\rho_2$ is half the growth exponent of the reciprocal
square sum discussed after Theorem~\ref{v:smoothpolar}.

\smallhead{Three different positivity statements}
In \eqref{vck:identity} the Sonin term is positive on squares
by orthogonal projection. The sign of the whole trace also
involves the complementary term and the pole characters.
On the global quotient a multiple imaginary zero contributes
the nonnegative term $m_\lambda|F(\lambda)|^2$ to the Weil
form, but the higher jet coordinates are invisible to it.
A smooth polarization has to give a definite metric on
those vectors as well. Theorem~\ref{v:smoothpolar} identifies
the additional analytic requirement even in the simple case,
namely uniform polynomial control of the inverse derivatives.
This distinction explains why the trace on the radical is
a useful separate invariant.

\secmark{The trace on the successive layers and the Weil radical}{Traces on the layers}\label{v:grade}

The last theorem concerns the full action on jets. It is
possible to remove its nilpotent part while preserving the
trace and every copy of a multiple point. We describe the
construction on the time line first. There are two changes
of space. The first takes an associated graded object. The
second uses the finite rank multiplier algebras on its layers.
Keeping track of both changes is essential.

\subsection{Successive relations}

For each $j\ge0$ form the closed translation invariant subspace
\begin{equation}\label{v:Ij}
 I_j=\overline{\sum_{r=0}^j X^{(r)} H_a}\ \subset H_a .
\end{equation}
Equivalently, on the time line impose the relations generated
by all translates of
$k_0(u),u k_0(u),\ldots,u^j k_0(u)$.
The argument for the last assertion of Theorem~\ref{v:relation}
applies to each summand. In particular these spaces are defined
before knowing the spectral parameters. Write $E_j=I_j/I_{j-1}$
for $j\ge1$ and denote by $T_F^{(j)}$ the multiplier on this
quotient. The two endpoints of a finite filtration are
$I_0=BH_a$ and $I_N$. No uniform bound on multiplicities is
assumed.

\begin{proposition}[The multiplicity filtration]\label{v:layers}
Write $m_\lambda$ for the order of $X$ at a distinct zero.
The union of the $I_j$ is dense in $H_a$. Each $E_j$ is
unitarily equivalent, as a multiplier module, to $H_a/C_jH_a$,
where $C_j$ is a Blaschke product with simple zeros exactly at
the points for which $m_\lambda\ge j$. Empty layers are zero.
For a compact smooth test with transform $F$,
\begin{align}
  \sum_{j\ge1}\|T_F^{(j)}\|_1&\le\|T_F\|_1, \notag\\
  \operatorname{Tr}T_F&=\sum_{j\ge1}\operatorname{Tr}T_F^{(j)} .
                           \label{v:pinch}
\end{align}
\end{proposition}
\begin{proof}
The spaces in \eqref{v:Ij} are closed under every bounded
holomorphic multiplier, in particular the disc coordinate.
By Beurling's theorem transferred by \eqref{vco:kernel},
$I_j=B_j H_a$ for an inner function $B_j$.
As $I_j$ contains $BH_a$, $B_j$ divides $B$ and therefore
has no singular factor. At $\lambda$ every element vanishes
to order at least $(m_\lambda-j)_+$ by continuity of derivative
evaluations. This order is attained by using the derivative of
index $\min(j,m_\lambda)$ times a kernel nonzero there. Thus
$B_j$ has exactly these multiplicities. Normalize it by
$B_j(0)>0$, which is possible since $X(0)\ne0$.
The inner factor of the closed union must divide every $B_j$,
hence is constant. The isometry of multiplication by $B_j$
identifies $E_j$ with the quotient by $C_j=B_{j-1}/B_j$.

Represent $Q_a$ by the orthogonal sum of $I_j\ominus I_{j-1}$.
The diagonal blocks of the multiplier are its operators on the
successive quotients. The trace norm of the sum of any finite
number of these blocks is at most that of $T_F$, by compressing
and averaging conjugations by independent signs on the blocks.
The trace is the sum of the diagonal entries in the union of
orthonormal bases. This gives both assertions. The same
average over signs is contractive in every Schatten norm
of exponent $1\le q<\infty$. Since the $q$th powers of
these norms add on orthogonal direct sums, one also has
\[
      \sum_{j\ge1}\|T_F^{(j)}\|_q^q\le\|T_F\|_q^q
\]
whenever $T_F$ belongs to that class.
\end{proof}

The Hilbert direct sum in this proof only removes the nilpotent
action inside an individual primary space. It does not assert
orthogonality of different spectral parameters on a layer.

\subsection{The algebra of finite rank multipliers}

Form the algebraic direct sum
\[
  \mathcal P=\bigoplus_{j\ge1}^{\rm alg}\mathcal P_j,\qquad
  \mathcal P_j=\{T_F^{(j)}:F\in H^\infty(S_a),\quad
                                  \rk T_F^{(j)}<\infty\}.
\]
It has the ordinary trace $\tau$ given by summing the traces
on the layers. Its operators are defined by the quotient
relations. The involutions $r,c$ are given by
\[
        rF(z)=F(-z),\qquad cF(z)=\overline{F(\bar z)} .
\]
They act on multiplier classes since $X$ is even and real.
Multiplication on the left by $T_{e^{tz}}^{(j)}$ defines a
centered flow $V_t$ on $\mathcal P$. We now equip $\mathcal P$
with a norm using its algebra structure alone.

\begin{lemma}\label{v:prim}
Each $\mathcal P_j$ is the algebra of finitely supported scalar
functions on the distinct zeros with $m_\lambda\ge j$, under
evaluation. Its primitive idempotents have rank and trace one.
The action of $\mathcal P_j$ on the class of $X^{(j)}$ in $E_j$
identifies it with the algebraic span of the one-dimensional
primary spaces, which is dense in $E_j$.
\end{lemma}
\begin{proof}
The class exists since $X^{(j)}\in H_a$ and
$e^{\epsilon z^2}X^{(j)}\to X^{(j)}$ there, with
$e^{\epsilon z^2}\in H_a$. On $E_j$ first divide the
representative in $I_j$ by $B_j$. The values of the resulting function
at the simple zeros of $C_j$ separate the classes by
Blaschke division. The primary
lines span densely as in Proposition~\ref{vco:roots}. A finite
rank multiplier acts by nonzero scalars on only finitely many
of them, by linear independence. Conversely, for a given zero
divide $C_j$ by its simple factor and normalize the result to
value one at that zero. This bounded multiplier acts as the
identity there and kills all other primary lines. It is a
rank-one idempotent by density. Finally $X^{(j)}/B_j$ has
nonzero value at each of the simple zeros of $C_j$, by the
exact order of the derivative. This proves the last assertion.
\end{proof}

Define $x^\natural$ by conjugating the coefficients in the basis
of primitive idempotents. This basis, as an unordered set, is
intrinsic to the algebra. Complete for the Hilbert norm
\[
     \|x\|_{\rm gr}^2=\tau(x x^\natural).
\]
Call the completion $\mathcal K$. In particular the norm requires
no choice of a zero list or of a normalization for eigenvectors.
It can also be calculated by summing the squares of the moduli
of the nonzero eigenvalues of the finite rank operators with
algebraic multiplicity. It is generally distinct from the norms
of these operators on the original layers.

\begin{theorem}[A graded middle space]\label{v:graded}
The group $V_t$ extends to a strongly continuous normal group
on $\mathcal K$. One has
\[
           \|V_t\|=e^{\beta|t|},\qquad
      \operatorname{Tr}V(f)=\operatorname{Tr}U(f)
                    \quad(f\in C_c^\infty(\R)).
\]
All these averages are trace class. The group carries an
invariant perfect alternating pairing $\Omega$ and a commuting
antilinear operator $J$ with $J^2=-1$ such that
\begin{equation}\label{v:herm}
              \Omega(x,Jy)=\tau(x\,r c y)
                       \qquad(x,y\in\mathcal P).
\end{equation}
This form extends nondegenerately to $\mathcal K$. The following
conditions are equivalent.
\begin{enumerate}
\item The form in \eqref{v:herm} is positive definite.
\item The involution $rc$ fixes every primitive idempotent of
$\mathcal P_1$.
\item The centered flow $V_t$ is unitary.
\item The Riemann hypothesis holds.
\end{enumerate}
No simplicity condition occurs. After the twist by $e^{t/2}$
the pairing scales by $e^t$ and \eqref{v:all} still holds.
\end{theorem}
\begin{proof}
Use Lemma~\ref{v:prim} to compute in the orthonormal basis of
primitive idempotents. Each $\lambda$ occurs on precisely
$m_\lambda$ layers, once on each. On the corresponding
basis vector the group acts by $e^{t\lambda}$. This proves
the norm identity by reflection, and strong continuity by
domination on compact time intervals. The diagonal entries of
$V(f)$ are $F(\lambda)$. They are absolutely summable by
Lemma~\ref{vco:counts}, and the trace agrees with
\eqref{vco:traceformula}.

The infinitesimal action on each primitive line is a nonreal
scalar. Let $S$ multiply by $i$ or $-i$ according as its
imaginary part is positive or negative. This prescription
uses the orientation of time. Set
\[
     \Omega(x,y)=\tau\big((Sx)\,r y\big),\qquad J=S c .
\]
In coordinates $S$ has entries $s_\lambda=i\,\operatorname{sgn}
(\Im\lambda)$. The relations $s_{-\lambda}=-s_\lambda$ and
$s_{\bar\lambda}=\overline{s_\lambda}$ give alternation and
$J^2=-1$. The pairing is perfect since it is a permutation
of the orthonormal basis times unit scalars. The exponents in
each paired product sum to zero. The definition of $c$ gives
$JV_t=V_tJ$, and $s_\lambda s_{-\lambda}=1$ proves
\eqref{v:herm}. All formulas extend continuously by
Cauchy--Schwarz.

On a layer $rc$ sends an idempotent at $\lambda$ to the one
at $-\bar\lambda$. A fixed point contributes the ordinary
positive square. A two-element orbit contributes the Hermitian
matrix with zero diagonal and both off-diagonal entries one.
All points already occur in the first layer, so its fixed-point
test suffices. That test, as well as unitarity, is precisely
$\Re\lambda=0$ at every point.
\end{proof}

\subsection{What the scalar test space sees}

The vector obtained by assigning a test multiplier to every
layer has finite $\mathcal K$ norm. Denote it by $j(f)$.
It can be obtained by applying the multipliers to finite
sums of distinct primitive idempotents and exhausting the set
of idempotents. Absolute square summability proves independence
of the exhaustion. Formula \eqref{v:herm} gives
\[
    \Omega(j(f),Jj(g))=
       \operatorname{Tr} U(f*\widetilde g)=
                      W_0([F],[G]).
\]
In particular the form on the scalar tests is the restriction
of a nondegenerate form on the graded space. The operators in
\eqref{v:herm} were defined on the separate layers. They need
not be the transports of the cup and Hodge operator on an
ungraded space. At a multiple zero the original action has a
nontrivial Jordan block, precluding a transport intertwining
the two flows on that primary space. More precisely, for order
$m$ the image of $I_j$ in the primary space is the ideal of
order $m-j$ for $1\le j\le m$. The residue cup pairs the
$j$th layer with layer $m+1-j$ at the opposite point. This
follows by adding the two vanishing orders in
\eqref{vco:residue}. In \eqref{v:herm} the alternating pairing
was instead defined between equal layers.

For completeness the closed span of $j(f)$ consists of the
vectors constant across the copies of each $\lambda$. To see
the converse inclusion, let a vector in this diagonal subspace
be orthogonal to all $j(f)$. Write $a_\lambda$ for its common
coefficient. The distribution
$\sum_\lambda m_\lambda\bar a_\lambda F(\lambda)$ on tests
vanishes. Smooth with a fixed compact test whose transform
$H$ is nonzero at every point, as in \eqref{v:onesample}.
Translation then gives the identically zero function
\[
       \sum_\lambda m_\lambda \bar a_\lambda
                    H(\lambda)e^{t\lambda}.
\]
The coefficients are absolutely summable by Cauchy--Schwarz.
Taking the Laplace transform for $t\ge0$ gives a meromorphic
function, by normal convergence off the locally finite
divisor, with residues $m_\lambda\bar a_\lambda H(\lambda)$.
It vanishes in a right half-plane. All residues vanish, proving
the assertion. This argument works even in the absence of a
positive invariant metric. It explains why one scalar test
space cannot account for the separate dimensions at a multiple
point. When the centered zeros are imaginary, this diagonal
subspace realizes the scalar completion of
\cite[Corollary~27.6]{IV}. The contribution of a common
value $a_\lambda$ on the $m_\lambda$ copies to the squared
norm is $m_\lambda|a_\lambda|^2$. This is the squared
Hilbert--Schmidt norm of $a_\lambda$ times the orthogonal
projection onto that frequency.

\subsection{The first layer and the radical}

We return to the original middle space $Q_a$. The first
layer $E_1=I_1/I_0$ is a closed subspace of $Q_a$, invariant
under translation. The quotient by this layer removes exactly
one copy of each zero. There is also a subspace on which
the trace counts precisely the remaining copies.

\begin{theorem}[Simplicity and the trace on the radical]\label{v:simplicity}
For $\epsilon>0$ put $\mathcal R=\operatorname{rad}W_\epsilon$
in $Q_a$. This space is independent of $\epsilon$ and satisfies
\begin{equation}\label{v:radid}
 \mathcal R=\ker T_{X'}=E_1^{\perp_\omega},\qquad
 \operatorname{rad}W_0=\mathcal R\cap Q_a^\infty .
\end{equation}
At each distinct centered zero $\lambda$ we have
$\dim(\mathcal R\cap V_\lambda)=m_\lambda-1$.
For $f\in C_c^\infty(\R)$ with transform $F$,
\begin{align}
 \operatorname{Tr}\bigl(U(f)|_{\mathcal R}\bigr)
     &=\operatorname{Tr}U(f)-\operatorname{Tr}T_F^{(1)}
       \notag\\
     &=\sum_{\lambda\ {\rm distinct}} (m_\lambda-1)F(\lambda).
                                      \label{v:radtrace}
\end{align}
The following are equivalent.
\begin{enumerate}
\item All nontrivial zeros of $\zeta$ are simple.
\item $W_0$ is nondegenerate on $Q_a^\infty$.
\item $\operatorname{Tr}(U(f)|_{\mathcal R})=0$ for every
      $f\in C_c^\infty(\R)$.
\item The translates of $k_0(u)$ and $u k_0(u)$ together
      have dense linear span in $\mathcal L_a$.
\end{enumerate}
\end{theorem}
\begin{proof}
Theorem~\ref{vtr:weilderivative} identifies both radicals
by vanishing of the values of a representative at the zeros.
On $V_\lambda$ this is the ideal $(z-\lambda)$ in the local
algebra of Proposition~\ref{vco:roots}. It has dimension
$m_\lambda-1$. Every vector of $V_\lambda$ is smooth.

The derivative $X'$ is bounded on $S_a$ by the integral of
$|u k_0(u)|e^{a|u|}$. Since $X'$ has order $m_\lambda-1$
at $\lambda$, Blaschke division shows that $X'F\in BH_a$
exactly when $F$ vanishes at every distinct zero. Hence
$\mathcal R=\ker T_{X'}$. By \eqref{v:Ij} the closure of the
range of $T_{X'}$ is $E_1$. Since $X'$ is odd, the adjoint
identity of Proposition~\ref{vco:cup} gives
\[
           \omega(T_{X'}x,y)=-\omega(x,T_{X'}y).
\]
Perfect duality proves \eqref{v:radid}.

To compute the trace, write $C_1$ for the Blaschke product
having one factor at each distinct zero, as in
Proposition~\ref{v:layers}. Then
$\mathcal R=C_1H_a/BH_a$ by the value criterion. The quotient
$Q_a/\mathcal R$ identifies with $H_a/C_1H_a$, which is also
the multiplier module of $E_1$. For a trace class operator
preserving a closed subspace, its trace is the sum of the
traces on the subspace and on the quotient, by taking an
orthonormal basis adapted to the subspace. Apply this to
$U(f)$ and compute the quotient trace in the basis used
in \eqref{vco:row}, with one factor at each zero. Subtracting
that trace from \eqref{vco:traceformula} gives
\eqref{v:radtrace}, with absolute convergence.

If all zeros are simple, the value criterion gives
$\mathcal R=0$. A multiple zero gives a nonzero smooth vector
in $\mathcal R$. This proves the equivalence of the first
two conditions. By perfect duality, $\mathcal R=0$ is also
equivalent to $E_1=Q_a$, or $I_1=H_a$. The time description
of \eqref{v:Ij} gives the fourth condition.

Finally suppose the third condition holds. Apply it to all
translates $f(\cdot-t)$ of one test for $t\ge0$. Taking the
Laplace transform in $t$ gives
\[
       \sum_{\lambda\ {\rm distinct}}
       \frac{(m_\lambda-1)F(\lambda)}{w-\lambda}=0
                                    \qquad(\Re w>1/2).
\]
The rapid decrease of $F$ and Lemma~\ref{vco:counts} justify
integration and give normal convergence on compact sets
away from the divisor. Every residue therefore vanishes.
For any chosen $\lambda$ a compact smooth approximate identity
has transform tending to one at $\lambda$, so $m_\lambda=1$.
The reverse implication follows immediately from \eqref{v:radtrace}.
\end{proof}

In particular the global trace formula also computes the trace
with one copy of each zero removed. With $f^+(t)=f(t)+f(-t)$
and the arithmetic functional of \eqref{v:realT}, one has
\begin{align}
 \operatorname{Tr}\bigl(U(f)|_{\mathcal R}\bigr)
 &= \int_\R f(t)(e^{t/2}+e^{-t/2})\,dt \notag\\
 &\quad-\mathcal T(e^{-t/2}f^+(t))
              -\operatorname{Tr}T_F^{(1)} .\label{v:arithexc}
\end{align}
Here the last trace is defined directly by the two time
moments in \eqref{v:Ij}. Equality of the first-layer trace
with the full middle trace for every test characterizes
simplicity.

\subsection{The Newton--Cramer distributions of the layers}
\label{pn:layers}

Use one representative in the upper half-plane for each pair
$\lambda,-\lambda$ of distinct zeros. Define
\begin{equation}\label{pn:products}
 X_{[j]}(z)=\prod_{\substack{\Im\lambda>0\\m_\lambda\ge j}}
            (1-z^2/\lambda^2),\qquad
 X_{\rm exc}(z)=\prod_{j\ge2}X_{[j]}(z).
\end{equation}
These are entire functions of order at most one, with the
empty product equal to one. Indeed
$\sum_{\lambda\ {\rm distinct}}m_\lambda/|\lambda|^2<\infty$.
For $|z|\le R$ the sum of the logarithmic majorants
$\log(1+R^2/|\lambda|^2)$, even with all orders included,
is $O(R\log(2+R))$ for $R\ge1$. This follows by integrating
the count in Lemma~\ref{vco:counts} against
$2R^2\,du/(u(u^2+R^2))$. By Hadamard factorization and
evenness, $\prod_{j\ge1}X_{[j]}=X/X(0)$.

For an even function $Y$ in \eqref{pn:products} write
$\mathcal S_Y(f)=\mathcal N_0[Y](f)+\mathcal N_0[Y](\check f)$.
Pairing opposite zeros as in \eqref{pn:symmetric} gives
\begin{equation}\label{pn:layertrace}
 \mathcal S_{X_{[j]}}(f)=\operatorname{Tr}T_F^{(j)},\qquad
 \mathcal S_{X_{\rm exc}}(f)=\operatorname{Tr}(U(f)|_{\mathcal R}).
\end{equation}
Proposition~\ref{v:layers} and Theorem~\ref{v:simplicity}
supply the multiplicities. Even the one-sided distributions
add absolutely on each test by \eqref{pn:def}. The product
over layers decomposes the divisor. It supplies no Euler
product for an individual layer.

\begin{proposition}[Determinants and a positive scalar trace]\label{pn:surplus}
Let $M$ be $E_j$ or $\mathcal R$ and let $Y$ be $X_{[j]}$
or $X_{\rm exc}$, respectively. Use $R_{c,M}$ for the action
of $R_c$ on the subquotient. For $c>a$,
\begin{equation}\label{pn:layerdet}
 \det\nolimits_2(1+(w-c)R_{c,M})
  =\frac{Y(w)}{Y(c)}
        \exp\left(-(w-c)\frac{Y'}Y(c)\right).
\end{equation}
For $c\ge1/2$ put $A_c=R_c-R_{-c}$. Then $A_c$ is trace
class and for every $T\ge0$ one has
\begin{align}
 \operatorname{Tr}(A_c|_{\mathcal R})
 &=2\frac{X_{\rm exc}'}{X_{\rm exc}}(c)
   =2\frac{X'}X(c)-\operatorname{Tr}(A_c|_{E_1}) \notag\\
 &=\sum_{\lambda\ {\rm distinct}}(m_\lambda-1)
                              \frac{2c}{c^2-\lambda^2}\notag\\
 &\ge\frac{2c}{(c+1/2)^2+T^2}
       \sum_{\substack{\lambda\ {\rm distinct}\\|\Im\lambda|\le T}}
                                  (m_\lambda-1).
                                                  \label{pn:positive}
\end{align}
Vanishing of the radical trace for any one $c\ge1/2$ is
equivalent to simplicity.
\end{proposition}
\begin{proof}
For $c>a$ the resolvent is a Hilbert--Schmidt multiplier.
Its powers of exponent $k\ge2$ are trace class. On a
layer the diagonal argument of \eqref{vco:row} gives their
traces as the sums of $(c-\lambda)^{-k}$ over the zeros of
$Y$, with orders. On the radical use the quotient by
$\mathcal R$ as in the proof of \eqref{v:radtrace}. The
logarithms of the two sides of \eqref{pn:layerdet} now
agree near $c$ by the series in Theorem~\ref{v:det} and
\eqref{pn:transform}. Both sides are entire in $w$.

The resolvent preserves the defining invariant spaces for
$\Re c>a$, hence throughout the resolvent set by analytic
continuation of its matrix entries. For $c>a$,
\[
 A_c=\int_\R e^{-c|t|}U_t\,dt=T_{2c/(c^2-z^2)} .
\]
Thus the same diagonal calculation gives, with zeros of $Y$
repeated and with $U_u$ acting on $M$,
\begin{equation}\label{pn:shifttrace}
 \operatorname{Tr}\big((U_u A_c)_M\big)
           =\sum_{Y(\lambda)=0}\frac{2c\,e^{\lambda u}}{c^2-\lambda^2}
              \qquad(u\in\R).
\end{equation}
This holds also for $M=Q_a$, $Y=X$. Since
$A_c=-2c R_cR_{-c}$, the left side continues in trace norm
along the positive real axis before taking the trace. The
series is locally normally convergent there. No real point
is a zero, so \eqref{pn:shifttrace} holds down to $c=1/2$.

At $u=0$ the sum is $2Y'(c)/Y(c)$ by pairing opposite
zeros. Conjugate zeros make the trace real. For $c\ge1/2$
and $\lambda=x+iy$ with $|y|\le T$, both numerators in
the following sum are nonnegative. Bounding the two denominators
by the same number gives
\[
 \Re\frac{2c}{c^2-\lambda^2}
 =\frac{c-x}{(c-x)^2+y^2}+\frac{c+x}{(c+x)^2+y^2}
 \ \ge\ \frac{2c}{(c+1/2)^2+T^2}.
\]
This proves \eqref{pn:positive} and the vanishing criterion,
including the endpoint. The argument gives positivity of a
scalar trace without requiring self-adjointness of $A_c$.
\end{proof}

For $s=c+1/2>1$ the full trace is explicitly
\[
  2\frac{X'}X(c)=2\left(\frac1s+\frac1{s-1}+\psi_\R(s)
                                 -\sum_{n\ge2}\frac{\Lambda(n)}{n^s}\right),
\]
where $\Lambda(p^k)=\log p$ and $\Lambda$ vanishes elsewhere.
At $s=1$ the polar parts cancel. Using
$\psi_\R(1)=-(\gamma_{\rm E}+\log(4\pi))/2$ and the Laurent
expansion of $\zeta$ gives
\begin{equation}\label{pn:endpoint}
 \operatorname{Tr}A_{1/2}=2+\gamma_{\rm E}-\log(4\pi).
\end{equation}

\subsection{Testing a bound on all multiplicities}

For $k\ge1$ put $\mathcal R_k=(I_k/I_0)^{\perp_\omega}$
inside $Q_a$. Thus $\mathcal R_1=\mathcal R$.
Write $(A_c)_{E_j}$ for the operator induced on the
subquotient $E_j$, and put
\[
 D_k(c)=\operatorname{Tr} A_c
                -\sum_{j=1}^k\operatorname{Tr}\big((A_c)_{E_j}\big).
\]
The following test uses just the first $k$ layers and a
single value of $c$.

\begin{theorem}[A scalar test for a multiplicity bound]\label{e2:higher}
For $c\ge1/2$ and $T\ge0$ one has
\begin{align*}
 D_k(c)&=\operatorname{Tr}(A_c|_{\mathcal R_k})
   =\sum_{\lambda\ {\rm distinct}} (m_\lambda-k)_+
                             \frac{2c}{c^2-\lambda^2}\\
 &\ge\frac{2c}{(c+1/2)^2+T^2}
       \sum_{\substack{\lambda\ {\rm distinct}\\|\Im\lambda|\le T}}
                                  (m_\lambda-k)_+ .
\end{align*}
The following are equivalent.
\begin{enumerate}
\item Every zero of $X$ has multiplicity at most $k$.
\item The translates of $u^r k_0(u)$ for $0\le r\le k$
      have dense linear span in $\mathcal L_a$.
\item $D_k(c)=0$ for some $c\ge1/2$.
\end{enumerate}
When these hold, $D_k(c)=0$ for every $c\ge1/2$.
\end{theorem}
\begin{proof}
Using the inner factors of Proposition~\ref{v:layers}, we have
\[
 \mathcal R_k
    =\bigcap_{r=1}^k\ker T_{X^{(r)}}
    =\ker T_{B_k}
    =\frac{(C_1\cdots C_k)H_a}{BH_a}.
\]
Indeed $I_k/I_0$ is the closed span of the images of the
$T_{X^{(r)}}$ by \eqref{v:Ij}. Each derivative is even or
odd, so Proposition~\ref{vco:cup} gives the first identity
by perfect duality. The image of $T_{B_k}$ is exactly
$I_k/I_0$, and $B_k$ is even by reflection of its divisor
and normalization at zero. This proves the second identity.
Finally $B=B_k C_1\cdots C_k$ by the choice of phases.
Cancelling $B_k$ gives the last identity.

At a zero of order $m$ the factor $B_k$ has order
$(m-k)_+$. The kernel of its multiplication on
$\C[z-\lambda]/((z-\lambda)^m)$ therefore consists of
multiples of $(z-\lambda)^{\min(k,m)}$. In particular
$\dim(\mathcal R_k\cap V_\lambda)=(m-k)_+$. At a multiple zero
the first layer and the radical both contain the line of
order $m-1$.

The spaces $Q_a/\mathcal R_k$ and $I_k/I_0$ are both
isometric as multiplier modules to $H_a/(C_1\cdots C_k)H_a$,
the latter by division by $B_k$. This identification respects
the resolvent for $c>a$ by multiplication and then throughout
the resolvent set by analytic continuation as in
Proposition~\ref{pn:surplus}. Taking the trace on the
successive quotients of $I_k/I_0$ now gives the first equality
of the theorem. Subtract the first $k$ layers in
\eqref{pn:shifttrace} at $u=0$. Each zero occurs in exactly
$\min(k,m_\lambda)$ of the subtracted layers. Absolute
convergence follows from Lemma~\ref{vco:counts}.

The estimate in the proof of \eqref{pn:positive} applies
term by term after taking real parts. Hence vanishing at
one $c$ forces every excess to vanish, and the converse
holds for all $c$. Finally $I_k=H_a$ exactly when the
Blaschke factor $B_k$ is constant, equivalently when
$(m_\lambda-k)_+=0$ for every $\lambda$. The time description
of \eqref{v:Ij} gives the density criterion.
\end{proof}

In particular the value at the endpoint in \eqref{pn:endpoint}
gives a finite height test. If
\[
 2+\gamma_{\rm E}-\log(4\pi)
         -\sum_{j=1}^k\operatorname{Tr}\big((A_{1/2})_{E_j}\big)
                      <\frac{2}{1+T^2},
\]
then $m_\lambda\le k$ for every $|\Im\lambda|\le T$.
Indeed a violation gives at least two units of excess
from the distinct points $\lambda$ and $-\lambda$.

\subsection{Comparison with the inverse Laplacians}\label{e2:grade}

There are two natural operators with eigenvalues
$-\lambda^{-2}$. The first acts on the primitive lines of
the graded algebra. The second comes from the resolvent on
$Q_a$. The distinction is important even when all the
$\lambda$ are imaginary.

We recall the normalization of the inverse Laplacians in
\cite[(7.11)--(7.15), Proposition~7.6 and Theorem~8.6]{WP}.
Arrange their singular values in decreasing order, padding
with zeros. The resulting diagonal operators converge in
trace norm to a positive operator $K$, which we restrict
to its support. The function used there is $2X$. There
are $m_\lambda$ copies of $|\lambda|^{-2}$ for each pair
$\{\lambda,-\lambda\}$. The limiting difference between
the trace norm and the trace of the inverse Laplacians is
\begin{equation}\label{e2:limitdef}
 \mathfrak e_\infty
   =\sum_{\lambda\ {\rm distinct}}
       m_\lambda\frac{(\Re\lambda)^2}{|\lambda|^4}.
\end{equation}
This sum uses both members of each pair. The two limit
statements precede any use of the arithmetic exclusion in
\cite[Proposition~8.1]{WP}.

\begin{proposition}[The defect on the graded space]\label{e2:defect}
Let $G$ generate $V_t$ in Theorem~\ref{v:graded}, and let
$\mathcal K_+$ be the closed span of the primitive lines with
$\Im\lambda>0$. Then $H=-G^{-2}|_{\mathcal K_+}$ is trace class,
$|H|$ is unitarily equivalent to $K$, and
\begin{equation}\label{e2:cost}
 \|H\|_1-\operatorname{Tr}H
     =\|\Re(G^{-1})\|_{\rm HS}^2
     =\mathfrak e_\infty .
\end{equation}
Here $\Re T=(T+T^*)/2$ and the Hilbert--Schmidt norm is
taken on all of $\mathcal K$.
Put $G^\circ=S|G|$, with $S$ as in the proof of
Theorem~\ref{v:graded}. Then
\[
 \mathfrak e_\infty
 \le \|G^{-1}-(G^\circ)^{-1}\|_{\rm HS}^2
 \le 2\mathfrak e_\infty .
\]
The centered unitary group generated by $G^\circ$ with the
pairing $\Omega$ realizes the polarized flow of
\cite[Proposition~27.7]{IV}.
\end{proposition}

\begin{proof}
Write $\lambda=x+iy$, $r=|\lambda|$. In the primitive
orthonormal basis the entries of $H$ are $-\lambda^{-2}$
for $y>0$, one for each layer through $m_\lambda$.
Summability follows from Lemma~\ref{vco:counts}.
The imaginary parts cancel by $\lambda\mapsto-\bar\lambda$.
The real contribution to the difference of the two traces per
entry is
\[
              r^{-2}+\Re(\lambda^{-2})=2x^2/r^4 .
\]
Using both signs of $y$ gives \eqref{e2:cost}. At either
sign the squared difference of the two inverse generators is
\[
 \left|\lambda^{-1}-(i\operatorname{sgn}(y)r)^{-1}\right|^2
       =\frac{2r}{r+|y|}\frac{x^2}{r^4}.
\]
This proves the inequalities.

The operation $\natural$ conjugates the primitive coordinates.
Thus $J^\circ=S r_{\rm op}\natural$, where $r_{\rm op}$ denotes
the reflection $r$ of the algebra, commutes with
$\exp(tG^\circ)$, has square $-1$ and gives
$\Omega(x,J^\circ y)=\langle x,y\rangle_{\rm gr}$.
For each $\Im\lambda>0$ and each layer choose the
corresponding basis vector $e$ of the diagonal of $K$.
Map the primitive vector at $\lambda$ to $(e,0)$ and the one
at $-\lambda$ on that layer to $(0,ie)$. This unitary map
carries $G^\circ$ to $i(K^{-1/2}\oplus(-K^{-1/2}))$, including
the spectral domains. It carries $J^\circ$ to
$(v,w)\mapsto(-\bar w,\bar v)$ and the cup to the alternating
form of \cite[Proposition~27.7]{IV}.
\end{proof}

In particular the identification of this last flow with the
graded action $V_t$ is equivalent, under the displayed
identification of the bases, to $\mathfrak e_\infty=0$.
This is the conclusion of \cite[Theorem~8.4]{WP} under
the exclusion in that paper. It recovers the comparison in
\cite[Corollary~27.17]{IV}. A double point on the imaginary
axis would give two entries of $|H|$ and zero contribution to
\eqref{e2:limitdef}. Its contribution to the dimension of
the radical in Theorem~\ref{v:simplicity} would be one.

\subsection{A determinant comparison on the strip}

We record an elementary bound on the central gap which
will be useful twice.
\begin{lemma}\label{e2:radius}
The function $X$ has no zero on $|z|\le9/2$.
\end{lemma}
\begin{proof}
For $u\ge0$ each term in the expression for $k_0$ in
Lemma~\ref{vcomp:theta} is positive, since
$2\pi n^2e^{2u}>3$. By evenness the power series of
$X(\sqrt t)$ has positive coefficients. Its convexity for
$t\ge0$, with $X(1/2)=1/2$ and $X(3/2)=\pi/6$, gives
\[
       X(0)\ge\tfrac12-\tfrac18(\pi/6-\tfrac12).
\]
Also $X(9/2)=15\zeta(5)/(2\pi^2)$ and
$\zeta(5)\le 1+2^{-5}+\int_2^\infty x^{-5}\,dx$. Hence
$|X(z)-X(0)|\le X(9/2)-X(0)<X(0)$ in the indicated disc.
\end{proof}

\begin{theorem}[One positive argument]\label{e2:dettest}
Put $C_{a,0}=-D^{-2}$ on $Q_a$ and write $C_{a,0}^\pm$ for its
restrictions to the two parity spaces of reflection. Then
\begin{align}
  \det(1+w^2 C_{a,0}^+)=\det(1+w^2 C_{a,0}^-)
             &=X(w)/X(0)\qquad(w\in\C),\label{e2:parity}\\
  \operatorname{Tr}K-X''(0)/(2X(0))&=\mathfrak e_\infty ,
       \qquad \|C_{a,0}\|_1>2\operatorname{Tr}K .\label{e2:strict}
\end{align}
For every real $w>0$ one has
\begin{equation}\label{e2:detcomparison}
 \frac{w^2}{(1+4w^2/81)^2}\mathfrak e_\infty
 \ \le\
 \log\frac{\det(1+w^2 K)}{X(w)/X(0)}
 \ \le\ w^2\mathfrak e_\infty .
\end{equation}
In particular equality of the two determinants in the
ratio at one positive argument suffices for the trace
comparison of \cite[Proposition~27.7]{IV}.
\end{theorem}

\begin{proof}
Proposition~\ref{vco:roots} gives $0$ in the resolvent set
of $D$ and $D^{-1}$ Hilbert--Schmidt. Thus $C_{a,0}$ is trace
class. Reflection conjugates $D$ to $-D$ and exchanges
the two primary spaces at $\lambda$ and $-\lambda$. On
their sum each parity has dimension $m_\lambda$ and
$C_{a,0}$ has the sole eigenvalue $-\lambda^{-2}$.
Exhaust the primary pairs by finite sets. Their spans are
invariant with dense union. Their orthogonal projections
commute with reflection and increase strongly to the identity.
The compressions converge in trace norm, first for finite
rank operators and hence for $C_{a,0}$. The determinants tend to
the paired Hadamard product of $X(w)/X(0)$. This proves
\eqref{e2:parity}. Comparing coefficients of $w^2$ gives
$\operatorname{Tr}C_{a,0}^\pm=X''(0)/(2X(0))=\operatorname{Tr}H$.
Now apply \eqref{e2:cost}.

For strictness, order the Jordan chains of the primary spaces
into an invariant flag with dense union. In the corresponding
orthonormal basis $C_{a,0}$ is triangular and the sum of the
absolute values of its diagonal entries is $2\operatorname{Tr}K$.
If this were its trace norm, a diagonal unitary $V$ rotating
these entries to positive values would give
$\operatorname{Tr}(VC_{a,0})=\|VC_{a,0}\|_1$. This forces $VC_{a,0}$
to be positive. Indeed the partial isometry in its polar
decomposition must fix every eigenvector of its absolute
value with nonzero eigenvalue, by equality in the sum of the
diagonal estimates. A positive triangular operator is
diagonal. This would make $C_{a,0}$ normal. Yet the evaluation
vectors at zeros $\lambda,\mu$ with $\lambda^2\ne\mu^2$
are eigenvectors of $C_{a,0}^*$ for distinct eigenvalues, by
evaluation of the resolvent and continuation. They have
nonzero inner product by \eqref{vco:kernel}, since the inner
factor vanishes at both points.

To compare determinants, write $r=|\lambda|$, $x=\Re\lambda$.
Both determinants in the ratio are positive on the real axis.
Using absolute values in the convergent paired product gives
the contribution per copy of each opposite pair as
\[
 \log\frac{1+w^2/r^2}{|1-w^2/\lambda^2|}
     =-\tfrac12\log(1-u),\qquad
       u=\frac{4w^2x^2}{(w^2+r^2)^2}.
\]
Use $u\le-\log(1-u)\le u/(1-u)$. For the lower bound,
$r>9/2$ by Lemma~\ref{e2:radius}. For the upper bound,
$(w^2+r^2)^2-4w^2x^2\ge r^4$ since $|x|\le1/2$ and $r>9/2$.
Sum over the pairs, each contributing $2m_\lambda x^2/r^4$
to \eqref{e2:limitdef}.
\end{proof}

The derivative of the logarithm in \eqref{e2:detcomparison}
with respect to $w^2$ is
\[
  \operatorname{Tr}\big(K(1+w^2K)^{-1}\big)-\frac{X'(w)}{2wX(w)} .
\]
At $w=1$ this gives the scalar in \cite[Proposition~27.8]{IV}.

\subsection{The two largest singular values}\label{e2:wide}

The strict inequality in \eqref{e2:strict} has a quantitative
form as the strip widens. The same estimate applies to the
operator used below for the recovery of the prime returns.
For $0\le c<a$ set
\[
  C_{a,c}=(c^2-D^2)^{-1},\qquad
  b=B(c),\qquad \kappa=\frac{\pi}{4a}.
\]
Here $B$ is the inner function of Section~\ref{v:metric}.
It is real and strictly positive on the real interval
$(-a,a)$ by evenness, the value at zero and the absence of
real zeros. Write
\[
 L_{a,c}=\frac{\kappa(1-b^2)}{2cb}\tan(2\kappa c)\quad(c>0),
 \qquad L_{a,0}=\frac{\kappa^2(1-b^2)}b .
\]

\begin{proposition}\label{e2:twolarge}
For the singular values in decreasing order,
\begin{align*}
 |s_j(C_{a,c})-L_{a,c}|&\le (a^2-c^2)^{-1}\quad(j=1,2),\\
 \sum_{j\ge3}s_j(C_{a,c})
    &\le\frac1\pi\int_\R\frac{d_a(y)}{a^2-c^2+y^2}\,dy .
\end{align*}
For fixed $c\ge0$, as $a\to\infty$ the last bound is
$O_c((\log a)/a)$ and
\[
 \log\|C_{a,c}\|_1=\tfrac a2\log a+O_c(a).
\]
The trace is independent of $a$. In particular $C_{a,0}=-D^{-2}$ and
$C_{a,1/2}=A_{1/2}$ in the notation of
Proposition~\ref{pn:surplus}.
\end{proposition}
\begin{proof}
The resolvent identity gives $C_{a,c}=-R_c R_{-c}$ and
$A_c=2cC_{a,c}$ for $c>0$. Since $B$ is even, the symbol
\[
                    \frac{1-B(z)/b}{c^2-z^2}
\]
is bounded and holomorphic on the strip, also at $c=0$.
Its multiplier agrees with $C_{a,c}$ on the primary spaces
by Taylor restriction, hence everywhere. As this symbol
is even, Proposition~\ref{vco:cup} gives
$C_{a,c}^* J_0=J_0 C_{a,c}$. The antiunitary $J_0$ exchanges
the parities. The restriction to one parity is thus
antiunitarily equivalent to the adjoint of the restriction
to the other. The two singular value lists coincide.

Split the boundary
compression into the term with numerator one and the term
with numerator $-B(z)/b$. The former has operator norm at
most $(a^2-c^2)^{-1}$, since
$|c^2-(\pm a+iy)^2|\ge a^2-c^2+y^2$. Its trace norm is
bounded by the integral in the statement, by the rank-one
integral in the proof of Theorem~\ref{v:boundary}. That
estimate only uses boundary values of the symbol.

For $c>0$ use disc coordinates $u=\tan(\kappa z)$ and put
$\alpha=\tan(\kappa c)$. Pair the second compression with
$g,h\in K_B$ by the alternating form of
Proposition~\ref{vco:cup}. The orthogonal projection drops
out of the scalar product against $J_0h\in K_B$.
In the contour integral the factor
$B$ cancels and the residues at $\pm\alpha$ give
\[
 \frac{\kappa(1+\alpha^2)}{2cb}
       \big(g(\alpha)h(-\alpha)-g(-\alpha)h(\alpha)\big).
\]
Indeed subtracting the two principal parts of the scalar
symbol $-1/(b(c^2-z(u)^2))$ leaves a bounded holomorphic
function on the disc, and the product $g(u)h(-u)$ belongs
to $H^1$. The pairing identifies the space isometrically
with the dual. The Gram matrix of the two evaluation vectors
has diagonal $(1-b^2)/(1-\alpha^2)$ and off-diagonal
$(1-b^2)/(1+\alpha^2)$. In an orthonormal basis of their
span the alternating matrix has off-diagonal entries of
modulus the displayed prefactor times the square root of the
Gram determinant. Its two singular values are therefore
$L_{a,c}$. At $c=0$ pass to the limit in trace norm by the
resolvent identity and dominated convergence for the first
compression. The first two bounds now follow from the
operator norm perturbation inequality. Removing an operator
of rank at most two gives the tail bound by the min--max
principle.

The primary pairs as in \eqref{e2:parity} give
\[
 \operatorname{Tr} C_{a,c}
 =\sum_{\lambda\ {\rm distinct}}\frac{m_\lambda}{c^2-\lambda^2}
 =\frac{X'(c)}{cX(c)}
\]
with value $X''(0)/X(0)$ at zero. For large $a$, differentiated
Stirling and the Euler product give $\|g_a''\|_\infty=O(1/a)$
and $\Re(X'/X)(a+iy)=\tfrac12\log(a+|y|)+O(1)$ uniformly in $y$.
By \eqref{v:dn} the normal derivative of the harmonic extension
is bounded, so the same estimate holds for $d_a(y)$. This
bounds the tail integral after scaling $y$ by $a$. In
\eqref{vco:poisson} at the point $c$ the combined density
in the new variable $v=y/a$ is bounded by $C e^{-\pi|v|/2}$
for all large $a$. Uniform sectorial Stirling gives
\[
 \log|X(a+iav)|=\tfrac a2\log a+O(a(1+|v|)).
\]
Integration yields $-\log b=\tfrac a2\log a+O_c(a)$.
Since $L_{a,c}\sim\kappa^2/b$, the assertion follows.
\end{proof}

\begin{corollary}[The remaining singular values]\label{e2:actualtail}
For each fixed $c\ge0$, as $a\to\infty$,
\[
 \sum_{j\ge3}s_j(C_{a,c})
      =\frac{1}{2a}\log\frac{2a}{\pi^2}+O_c(a^{-2}).
\]
\end{corollary}
\begin{proof}
On the two boundaries put $g(z)=(c^2-z^2)^{-1}$ and
$\psi=g/|g|$. Let $P$ project onto the model space and
write $S_h=PM_hP$ for compressed multiplication. We first
check that
\[
  \|[P,M_\psi]\|_{\rm HS}=O_c(1),\qquad
  \|[P,M_g]\|_{\rm HS}=O_c(a^{-2}).
\]
Indeed $P=P_H-M_BP_HM_B^*$ with $P_H$ the Hardy projection,
so it suffices to estimate the commutators with $P_H$.
Scale the strip to width parameter one by $z=a(\sigma+iv)$
on its sides, $\sigma=\pm1$. In Fourier coordinates dual
to $v$, $P_H$ has matrix
\[
 p_{\sigma\tau}(t)=\frac{e^{(\sigma+\tau)t}}{2\cosh(2t)},
\]
by projection onto the vector $(e^t,e^{-t})$ at $t$.
For a common scalar multiplier $h$ on the sides the Fourier
kernel of the commutator is proportional to
$(p(t)-p(s))\widehat h(t-s)$, using Fourier kernel $e^{-ivt}$.
Its Hilbert--Schmidt norm is $O(\|h'\|_2)$ by Plancherel
and $\|p(\cdot+r)-p\|_2\le |r|\|p'\|_2$. For different
multipliers use this calculation in each column. The
additional kernels are supported in the off-diagonal
entries and have norm $O(\|p_{+-}\|_2\|h_+-h_-\|_2)$.
These estimates extend from smooth compact functions to
$H^1(\R)$ by approximation. On the scaled lines $a^2g$
and $\psi-1$ have uniformly bounded $H^1$ norms for $a>2c$.
Indeed the functions are $O((1+|v|)^{-1})$ and their first
derivatives $O((1+|v|)^{-2})$ by the formulas above.

By Theorem~\ref{v:boundary} and trace duality,
\[
 \Re\operatorname{Tr}(S_{\bar\psi}S_g)
      \le \|S_g\|_1\le \operatorname{Tr}S_{|g|}.
\]
The outer terms differ by $O_c(a^{-2})$, since
$S_{|g|}-S_{\bar\psi}S_g=PM_{\bar\psi}(1-P)M_gP$
is a product of the two off-diagonal blocks estimated above.
The rank-two perturbation in Proposition~\ref{e2:twolarge}
gives
\[
 \sum_{j\ge5}s_j(S_g)\le\sum_{j\ge3}s_j(C_{a,c})\le\|S_g\|_1.
\]
As $\|S_g\|=O_c(a^{-2})$, it remains to evaluate
$\operatorname{Tr}S_{|g|}$. Put $\mu(v)=(1+v^2)^{-1}$.
Since $|g(a+iav)|=a^{-2}\mu(v)+O_c(a^{-4}\mu(v)^2)$, this
trace equals
\[
 \frac1{\pi a}\int_\R \mu(v)d_a(av)\,dv+O_c(a^{-3}\log a).
\]

Uniformly in $v$, Stirling's formula and the Euler product give
\[
 \Re\frac{X'}X(a+iav)=\tfrac12\log\frac{a}{2\pi}
          +\tfrac14\log(1+v^2)+O(a^{-1}),\qquad
 g_a''(av)=-\frac{\mu(v)}{2a}+O(a^{-2}).
\]
The average of the first expression against $\mu(v)\,dv/\pi$
is $\tfrac12\log(a/\pi)+O(a^{-1})$ by $v=\tan\theta$.
For the harmonic correction use \eqref{v:dn} to obtain
\[
 u_x(a,av)=\tfrac12\int_0^1 (P_x*\mu)(v)\,dx+O(a^{-1}),
\]
where $P_x$ is the sum of the two Poisson kernels
\eqref{vco:poisson} with $a=1$. Its Fourier transform is
$\cosh(x\xi)/\cosh\xi$ by harmonic extension of equal boundary
exponentials. Since $\widehat\mu(\xi)=\pi e^{-|\xi|}$,
Plancherel gives
\[
 \frac1\pi\int_\R\mu(v)u_x(a,av)\,dv
 =\frac12\int_0^\infty e^{-2\xi}\frac{\tanh\xi}{\xi}\,d\xi
       +O(a^{-1})
 =\tfrac12\log(\pi/2)+O(a^{-1}).
\]
Indeed with $t=2\xi$ expand
$e^{-t}(1-e^{-t})/(1+e^{-t})$ by the alternating geometric
series. The partial sums divided by $t$ are dominated by
$2e^{-t}(1-e^{-t})/t$. Integration gives
$\sum_{n\ge1}(-1)^{n-1}\log((n+1)/n)=\log(\pi/2)$
by Wallis' product. Subtracting the harmonic correction
gives the claimed expansion.
\end{proof}

\vgroup{Arithmetic recovery from the trace}

\secmark{Recovering the prime returns}{Recovering the prime returns}\label{pn:inverse}

The trace formula starts with the prime periods. We now
recover them from a continuous function of one real variable.
The required regularization is intrinsic to the middle
action. Indeed \eqref{pn:shifttrace} gives
\begin{equation}\label{pn:cov}
 C_*(t)=\operatorname{Tr}(U_t A_{1/2})
       =\sum_{\lambda\ {\rm distinct}}
               \frac{m_\lambda e^{\lambda t}}{1/4-\lambda^2}.
\end{equation}
The series converges locally uniformly and absolutely.
Here $A_{1/2}=R_{1/2}-R_{-1/2}$ as in
Proposition~\ref{pn:surplus}. In particular $C_*(0)$ is
given by \eqref{pn:endpoint}.

\begin{theorem}[Prime returns and the term at zero]\label{pn:jump}
On the positive half-line $C_*$ is smooth except at the
logarithms of prime powers. For every integer $n\ge2$,
\begin{equation}\label{pn:weight}
 C_*'(\log n+)-C_*'(\log n-)=\frac{\Lambda(n)}{\sqrt n}.
\end{equation}
At the origin,
\begin{equation}\label{pn:cusp}
 \begin{split}
 C_*(t)={}&C_*(0)+\frac{|t|}{2}
        \big(\log(2\pi|t|)+\gamma_{\rm E}-1\big)\\
    &+\frac{C_*(0)-7}{8}\,t^2
               +O\bigl(|t|^3\log(1/|t|)\bigr).
 \end{split}
\end{equation}
With $\psi(x)=\sum_{n\le x}\Lambda(n)$, for all $x>1$,
\begin{equation}\label{pn:cheb}
 \psi(x)=x-\log(2\pi)-\tfrac12\log(1-x^{-2})
      +\sqrt x\left(C_*'(\log x+)-\tfrac12 C_*(\log x)\right).
\end{equation}
\end{theorem}
\begin{proof}
Applying $\mathcal D=1/4-\partial_t^2$ in distributions to
\eqref{pn:cov} gives the symmetrized Newton--Cramer
distribution in \eqref{pn:symmetric}. Hence on $t>0$,
\begin{equation}\label{pn:ode}
 \mathcal D C_* =
  e^{t/2}+e^{-t/2}-\frac{e^{-t/2}}{1-e^{-2t}}
                         -e^{-t/2}\Pi .
\end{equation}
The smoothness and jumps follow by integrating across each
atom. The minus sign of the atom in \eqref{pn:ode} is the
sign of the second derivative in $\mathcal D$.

For the origin use the full distribution. With
$H(t)=e^{-|t|/2}/(1-e^{-2|t|})$, the real term entering
$C_*''$ with positive sign is
\[
 \lim_{\epsilon\downarrow0}\left(
   \int_{|t|>\epsilon}H(t) f(t)\,dt+
       \log(1-e^{-2\epsilon}) f(0)\right)+2c_\infty f(0)
\]
on a test $f$, by \eqref{v:realT}. Two integrations by parts
show that the second derivative of $|t|\log|t|/2$ has the
same cutoff formula with $H(t)$ replaced by $1/(2|t|)$
and the entire coefficient of $f(0)$ replaced by
$\log\epsilon+1$. The density difference is bounded near
zero. Thus $(C_*-|t|\log|t|/2)''$ is a bounded density there
plus $(\log2+2c_\infty-1)\delta_0$. Evenness gives the linear
term of \eqref{pn:cusp} with remainder $O(t^2)$.
For $0<t<\log 2$ use $H(t)=1/(2t)+1/4+O(t)$ in
\eqref{pn:ode}. The remaining density is
\[
  \frac14 C_*(t)-2\cosh(t/2)+H(t)-\frac1{2t}
       =\frac{C_*(0)-7}4+O(t\log(1/t)).
\]
Two integrations give \eqref{pn:cusp}, with error
$O(t^2\log(1/t))$ in its differentiated expansion for $t>0$.

Finally, \eqref{pn:ode} gives
\[
  \big[e^{t/2}(C_*'-C_*/2)\big]'
             =-e^t+\frac1{e^{2t}-1}+\Pi\qquad(t>0).
\]
Its right-continuous primitive is
$-e^t+\frac12\log(1-e^{-2t})+\psi(e^t)$ up to a constant.
The derivative just computed and $C_*(0)$ from
\eqref{pn:endpoint} give the constant $\log(2\pi)$.
This proves \eqref{pn:cheb}, with the right derivative
including the whole atom at an endpoint.
\end{proof}

\begin{proposition}[Three samples of the trace]\label{e2:sample}
Let $q=\log n$ for an integer $n\ge2$ and let
$0<h<\log(1+1/n)$. Write
\[
 \begin{split}
 W_h(u)&=2\sinh\bigl((h-|u|)_+/2\bigr),\qquad
 B(t)=\frac{e^{-t/2}}{1-e^{-2t}}-2\cosh(t/2)\quad(t>0),\\
 \mathcal D_h C(q)&=C(q+h)+C(q-h)-2\cosh(h/2)C(q).
 \end{split}
\]
Then
\[
  \frac{\Lambda(n)}{\sqrt n}=
  \frac{\mathcal D_h C_*(q)-\int_{-h}^h W_h(u)B(q+u)\,du}
       {2\sinh(h/2)} .
\]
An error of at most $\epsilon$ in each sample gives an error of
at most $\epsilon\coth(h/4)$ in this normalized weight.
\end{proposition}
\begin{proof}
The distribution $(\partial_u^2-1/4)W_h$ is
$\delta_h+\delta_{-h}-2\cosh(h/2)\delta_0$. Convolve it
with $C_*$ at $q$, transferring the derivatives to $C_*$
in \eqref{pn:ode}. Both convolutions are continuous near
$q$, since $W_h$ is continuous and its translates there
meet only the locally finite measure on the positive half-line.
The only logarithm of an integer in $[q-h,q+h]$ is $q$.
Its weight is multiplied by $W_h(0)=2\sinh(h/2)$. This
proves the formula. The error factor is
$(1+\cosh(h/2))/\sinh(h/2)$.
\end{proof}

For $h=\tfrac12\log(1+1/n)$ the three samples suffice to
decide whether $n$ is a prime power if each error is below
$(\log 2)\tanh(h/4)/(2\sqrt n)$. Indeed the estimate of
$\Lambda(n)$ is then within $(\log 2)/2$ of its true value.
Each nonzero weight $\Lambda(n)$ is at least $\log 2$.
The required absolute precision in the samples is thus of
order $n^{-3/2}$.

\smallhead{Two integrations of the trace}
There is a direct identity between the interval measurement
$Q$ of Section~\ref{pn:scale}, Suzuki's function $\Psi$
\cite[(1.1) and Theorem~1.1]{pn:Suz} and the translated
resolvent trace. For $t>0$,
\begin{equation}\label{pn:suz}
 \frac{Q(t)}2=\Psi(t)=C_*(0)-C_*(t)
                       +\tfrac14\int_0^t(t-v)C_*(v)\,dv .
\end{equation}
Indeed $Q(t)$ is the Weil form on $\ind_{(0,t)}$. Its
autocorrelation is $(t-|u|)_+$, whose transform at $\lambda$
is $(e^{\lambda t}+e^{-\lambda t}-2)/\lambda^2$.
To apply the trace formula, smooth the indicator by convolution
with a compactly supported smooth approximate identity.
The smoothed indicators converge in the form domain on
a slightly larger fixed interval by translation continuity
in the integral defining $\mathcal E_{\log}$ and dominated
convergence. The transformed autocorrelations are bounded by
$O_t((1+|\lambda|)^{-2})$ on the zero strip, since smoothing
multiplies them by uniformly bounded factors. Thus summing
the displayed transform and dividing by two gives exactly
\cite[(1.3)]{pn:Suz}, allowing complex ordinates. Inserting
\eqref{pn:cov} on the right of \eqref{pn:suz} and pairing
opposite zeros gives the same series. In particular the
two derivative jumps computed in Sections~\ref{pn:scale}
and~\ref{pn:inverse} have opposite signs and ratio two.

\subsection{From the jumps to effective divisors}

The weights can also be read without prescribing the jump
locations in advance. On the positive half-line put
\[
 M=\sum_{t>0}e^{t/2}\big(C_*'(t+)-C_*'(t-)\big)\delta_t ,
\]
where the sum is over jumps. Thus $M=\Pi$ by
Theorem~\ref{pn:jump}. Write $[j]_*M$ for the image of
$M$ by $t\mapsto jt$. The primitive measure and the
measure of all effective divisors are respectively
\begin{equation}\label{pn:back}
 \sum_{j\ge1}\mu(j)[j]_*M=\sum_p(\log p)\delta_{\log p},
 \qquad
 \exp_*(M/t)=\sum_{n\ge1}\delta_{\log n}.
\end{equation}
Both operations are locally finite since the support of $M$
begins at $\log 2$. At $m\log p$ the weight in the first
formula is $(\log p)\sum_{j\mid m}\mu(j)$, which vanishes
unless $m=1$. The second identity is \eqref{pn:exp}.
In particular the jumps recover the measure used to form
the theta kernel in \eqref{v:gauss}, with the same
multiplicity one for each effective divisor.

\subsection{Prime products and the successive layers}\label{v:primeproducts}

Write $s=1/2+z$. Let $\Lambda_h=\mu*_{\rm D}(\log)^h$,
where $*_{\rm D}$ is Dirichlet convolution and $\mu$ is the
M\"obius function. Thus $\Lambda_1=\Lambda$, and
\begin{equation}\label{v:selbergcoeff}
 \Lambda_2(n)=\Lambda(n)\log n+\sum_{uv=n}\Lambda(u)\Lambda(v).
\end{equation}
Writing $L_p=\log p$ as before, at $p^a$ this is $(2a-1)L_p^2$, at $p^a q^b$ for distinct
primes it is $2L_p L_q$, and it vanishes elsewhere.
In the time coordinate, the two terms are multiplication of
the finite trace by time and convolution of that trace with
itself. Put
\[
 D_h(s)=(-1)^h\frac{\zeta^{(h)}(s)}{\zeta(s)}
              =\sum_{n\ge1}\frac{\Lambda_h(n)}{n^s}
                 \qquad(\Re s>1).
\]
Write $m^{\underline h}=
m(m-1)\cdots(m-h+1)$ for the falling factorial. It counts
ordered selections of $h$ different layers over one point.

\smallhead{One convolution exponential for all orders}
With $\Pi$ as in \eqref{pn:exp}, put
$\Pi^{[h]}=\sum_{n\ge1}\Lambda_h(n)\delta_{\log n}$ for $h\ge1$
and $\Pi^{[0]}=\delta_0$. Then
\begin{align}
  \Pi^{[h+1]}&=t\Pi^{[h]}+\Pi*\Pi^{[h]},\notag\\
  \sum_{h\ge0}\frac{u^h}{h!}\Pi^{[h]}
       &=\exp_*\left(\frac{e^{ut}-1}{t}\,\Pi\right).
                                                   \label{pn:higher}
\end{align}
To see this, multiply $\nu$ by $e^{ut}$ and convolve with
its convolution inverse $\sum_{n\ge1}\mu(n)\delta_{\log n}$.
Taylor expansion gives the left side, while \eqref{pn:exp}
gives the right side. On each compact time interval
the coefficient functions are entire in $u$ and the
convolution exponential is a finite sum. Applying the
derivation $t$ or differentiating in $u$ gives the recursion.

The Laplace transform for $\Re s>\max(1,1+\Re u)$ is
$\zeta(s-u)/\zeta(s)$. At a zero $\rho$ of order $m$ this
ratio is locally $(1-u/(s-\rho))^m$ times a holomorphic
factor equal to one at $u=0$. Consequently the coefficient
of $(s-\rho)^{-h}$ in $D_h(s)$ is $(-1)^h m^{\underline h}$.
This obtains all ordered selections from a single
Poisson--Newton return measure.

\smallhead{The completed product}
For $G(s)=(s-1)\pi^{-s/2}\Gamma(1+s/2)$ and $J=G'/G$,
we have $X(z)=G(s)\zeta(s)$ at $s=1/2+z$. Put
\begin{align*}
 b(t)&= e^t-1-c_\infty-\tfrac12\log(1-e^{-2t}),\\
 a(t)&=(b*b)'(t)-t b(t)+\int_0^t b(u)\,du,\\
 R(t)&=e^{-t/2}\left(a(t)-2\sum_{\log n<t}\Lambda(n)b(t-\log n)
                         +\sum_{\log n<t}\Lambda_2(n)\right).
\end{align*}
Extend by zero on the negative half-line. The convolution
is additive and the derivative can be taken weakly.
These kernels are locally square integrable. Indeed, with
Laplace variable $s$, the digamma expansion gives
$\widehat b=J/s$ for $\Re s>1$.
The transform of $(b*b)'$ is $J^2/s$, square integrable
on each such line by Stirling's formula. Differentiating
$J/s$ now yields $\widehat a=(J^2+J')/s$. Consequently
\begin{equation}\label{v:completedsecond}
 \int_0^\infty e^{-zt}R(t)\,dt
       =\frac{X''(z)}{sX(z)}\qquad(\Re z>1/2).
\end{equation}

\smallhead{Removing self-pairs after completion}
There is a direct distributional form of the same calculation.
Use $\mathcal W_X$ from \eqref{pn:completed} and put
\begin{equation}\label{pn:quadratic}
 \mathcal K=\mathcal W_X*\mathcal W_X-t\mathcal W_X,\qquad
 R=(\ind_{t\ge0}e^{-t/2})*\mathcal K .
\end{equation}
All distributions are supported in $[0,\infty)$, so their
convolutions are defined on bounded intervals. Indeed
$\mathcal L\mathcal W_X=X'/X$ by evenness and
\eqref{pn:transform}. Multiplication by $-t$ differentiates
the Laplace transform. Hence $\mathcal L\mathcal K=X''/X$,
which proves the second equality by \eqref{v:completedsecond}.
The sign of the time term differs from \eqref{pn:higher}
because $\mathcal W_X$ transforms to $X'/X$ and $\Pi$ to
$-\zeta'/\zeta$.

For an explicit expansion let both indices run over distinct
points of height at most $H$, keeping the two orderings of
each pair of different points. On the full time line,
\begin{equation}\label{pn:divdif}
 \mathcal K=\lim_{H\to\infty}\ind_{t\ge0}\left(
  \sum_\lambda m_\lambda(m_\lambda-1)t e^{\lambda t}
   +\sum_{\lambda\ne\mu}m_\lambda m_\mu
                 \frac{e^{\lambda t}-e^{\mu t}}{\lambda-\mu}\right)
\end{equation}
in distributions. To prove this, truncate \eqref{pn:def}
symmetrically. The subtractions cancel exactly, leaving a sum
of half-line exponentials. Its convolution square converges
to $\mathcal W_X*\mathcal W_X$ since, on the positive quadrant,
a test of $t_1+t_2$ with compact support can be cut off in
both variables. Equivalently, the double series on this test
converges by applying the two integrations by parts in each
variable before cancelling paired subtractions.
Convolving two exponentials gives the displayed divided
difference, with value $t e^{\lambda t}$ on the diagonal.
Subtracting the linear term removes exactly one self-pair per
copy. The joint cutoff retains cancellation between close
distinct points.

\subsection{Cancellation at simple zeros}\label{e2:noncancel}

For the rest of this section sums over $\lambda$ run over
distinct zeros of $X$ and include both signs of their imaginary
parts. Put
\[
  x_\lambda=\Re\lambda,\quad \gamma_\lambda=\Im\lambda,\quad
  \beta=\sup_\lambda x_\lambda,\qquad
  P(z)=\frac{X''(z)}{(1/2+z)X(z)}.
\]
We ask what information about the divisor survives in the
single function $R$ of \eqref{v:completedsecond}. The diagonal
in \eqref{pn:divdif} vanishes at a simple point. Its
off-diagonal terms can combine with either sign, so one
cannot count a simple zero as a pole of $P$ without further
argument.

We use the following density bound from the proof of
\cite[Proposition~27.11, (27.8)]{IV}. For $b>0$ there is
$\eta_b>0$ such that
\begin{equation}\label{e2:zerodensity}
  N_b(Y):=\sum_{\substack{x_\lambda>b\\|\gamma_\lambda|\le Y}}
       m_\lambda\ll_b Y^{1-\eta_b}\qquad(Y\ge2).
\end{equation}
Only the estimate for a short Dirichlet polynomial and
the local zero count enter that proof. In particular it is
independent of the arithmetic exclusion of SHTUKA~III.

\begin{lemma}\label{e2:poles}
Let $c\ge0$. If $X''/X$ is holomorphic in $\Re z>c$,
then $X$ has no zero there. For this assertion it suffices
that $N_b(Y)=o(Y)$ for every $b>c$.
\end{lemma}
\begin{proof}
Suppose $\beta>c$ and choose $c<b<\beta$. At a multiple
point the coefficient of $(z-\lambda)^{-2}$ in $X''/X$ is
$m_\lambda(m_\lambda-1)$. Thus each point with
$x_\lambda>b$ is simple and $X''(\lambda)=0$. Taking the
finite part of $X'/X$ there gives
\begin{equation}\label{e2:balance}
 0=\Re\frac{X''(\lambda)}{2X'(\lambda)}
   =\sum_{\mu\ne\lambda}m_\mu
       \frac{x_\lambda-x_\mu}{|\lambda-\mu|^2}.
\end{equation}
Indeed use the paired expansion of Lemma~\ref{vco:counts},
removing just the singular term at $\lambda$. The series
of real parts is absolutely convergent since the real parts
of the zeros are bounded.

Take a Lipschitz function $\chi$ with $0\le\chi\le1$,
equal to one on $[-1,1]$ and zero outside $[-2,2]$. Write
$u_\lambda=(x_\lambda-b)_+$ and
$\chi_\lambda=\chi(\gamma_\lambda/T)$. Multiply
\eqref{e2:balance} by $m_\lambda u_\lambda\chi_\lambda^2$
and sum over $x_\lambda>b$. All interactions with $x_\mu\le b$
are nonnegative. Fix one $\lambda$ with $x_\lambda>b$.
For all sufficiently large $T$ its interaction with
$-\bar\lambda$ contributes $u_\lambda/(2x_\lambda)>0$.

For two points to the right of $b$ combine the two orders
using the identity
\[
 (u-v)(u\chi^2-v\psi^2)
      =(u\chi-v\psi)^2-uv(\chi-\psi)^2 .
\]
The possible loss per pair is bounded by
$m_\lambda m_\mu(\chi_\lambda-\chi_\mu)^2/|\lambda-\mu|^2$.
For heights of absolute value at most $4T$ the quotient
without the multiplicities is $O(T^{-2})$. If one absolute
height exceeds $4T$, the other must be at most $2T$ to
contribute, and the denominator is at least one quarter of
the larger squared height. The total loss is therefore
\[
 \ll \frac{N_b(2T)N_b(4T)}{T^2}
       +N_b(2T)\sum_{j\ge2}
           \frac{N_b(2^{j+1}T)}{(2^j T)^2}=o(1).
\]
For the last equality one may bound $N_b(Y)/Y$ by its
supremum for $Y\ge2T$. This contradicts the fixed positive
contribution. The supremum $\beta$ need not be attained.
\end{proof}

\subsection{The cubic mean square}\label{e2:meansquare}

\begin{theorem}[The completed quadratic sum]\label{e2:cubic}
With $R$ as in \eqref{v:completedsecond} put
$E(T)=\int_0^T |R(t)|^2\,dt$. Then
\begin{equation}\label{e2:exactcubic}
 \lim_{T\to\infty}\frac{3E(T)}{T^3}
 =
 \begin{cases}
 \displaystyle\sum_\lambda
     \frac{m_\lambda^2(m_\lambda-1)^2}{|1/2+\lambda|^2},
          &\beta=0,\\[6pt]
 +\infty, &\beta>0 .
 \end{cases}
\end{equation}
The series in the first case is finite. Thus $E(T)=O(T^3)$
is equivalent to the Riemann hypothesis, and $E(T)=o(T^3)$
is equivalent to the Riemann hypothesis together with
simplicity. Both tests give the same conclusions if the
respective bounds hold along a sequence tending to infinity.
\end{theorem}

We first prove the assertion when $\beta=0$ and the
implication from a global cubic bound. The divergence
statement and the assertion about sequences will follow
from the local estimate below.

\begin{proof}[Proof of the finite limit and the global criterion]
If $E(T)=O(T^3)$, Cauchy--Schwarz on unit intervals gives
a holomorphic Laplace transform of $R$ for $\Re z>0$.
Continue \eqref{v:completedsecond} from $\Re z>1/2$ and
apply Lemma~\ref{e2:poles} with $c=0$. Reflection gives
$\beta=0$.

We prepare a vertical bound valid also when $\beta>0$.
For $n\le\Im z<n+1$, $0\le\Re z\le2$, write
\[
 H_n=2+|n|,\qquad Z_n=\{\lambda:|\gamma_\lambda-n|\le3\},
 \qquad L_n(z)=\log H_n+
             \sum_{\lambda\in Z_n}\frac{m_\lambda}{|z-\lambda|}.
\]
Off the zeros,
\begin{align}
 \frac{X'}X(z)&=\sum_{\lambda\in Z_n}
        \frac{m_\lambda}{z-\lambda}+O(\log H_n),\notag\\
 \left(\frac{X'}X\right)'(z)&=-\sum_{\lambda\in Z_n}
        \frac{m_\lambda}{(z-\lambda)^2}+O(\log H_n),\notag\\
 |P(z)|&\ll H_n^{-1} L_n(z)^2 .\label{e2:block}
\end{align}
For the first line subtract the paired expansion at
$2+i\Im z$. The distant differences are bounded by a
constant times the sum of inverse squared vertical distances,
which is $O(\log H_n)$ by Lemma~\ref{vco:counts}.
The base value is bounded by Stirling and the Euler product.
The differentiated series is already absolutely convergent.
Use $X''/X=(X'/X)^2+(X'/X)'$ for the last bound.

For $\epsilon>\beta$ one has
\begin{equation}\label{e2:planch}
 \int_0^\infty e^{-2\epsilon t}|R(t)|^2\,dt
       =\int_\R |P(\epsilon+iy)|^2\,\frac{dy}{2\pi}.
\end{equation}
Indeed this holds first on the line $\Re z=2$ by
\eqref{v:completedsecond} and Fourier inversion. For
$\beta<\epsilon<2$ move the inverse contour against a smooth
compactly supported test. The uniform bound on the closed
strip from \eqref{e2:block} is
$O_\epsilon(H_n^{-1}\log^2 H_n)$, so there is no horizontal
term. The inverse on the new line belongs to $L^2$ and
represents $e^{-\epsilon t}R(t)$ in distributions. Lines
further right follow directly from the defining transform.

Suppose now that $\beta=0$ and $0<\epsilon\le1$. With
repetitions there are $O(\log H_n)$ points in $Z_n$.
Hölder's inequality and
$\int_\R(\epsilon^2+y^2)^{-2}\,dy=\pi/(2\epsilon^3)$ give
\begin{equation}\label{e2:energytail}
 \epsilon^3\int_n^{n+1}|P(\epsilon+iy)|^2\,dy
              \ll H_n^{-2}\log^4 H_n .
\end{equation}
The right side is summable. On a fixed bounded range with
endpoints off the ordinates, isolate each ordinate in a
separate interval. The double coefficient there is
\[
                d_\lambda=\frac{m_\lambda(m_\lambda-1)}{1/2+\lambda}.
\]
After subtracting $d_\lambda/(z-\lambda)^2$ the squared
integral of the remainder on the interval is
$O_\lambda(1/\epsilon)$. Its contribution and the cross term
therefore disappear after multiplication by $\epsilon^3$.
The double term contributes $|d_\lambda|^2/4$, including
the factor $1/(2\pi)$. By \eqref{e2:energytail} we can let the
range grow after this limit. We obtain
\[
 \lim_{\epsilon\downarrow0}\epsilon^3
       \int_0^\infty e^{-2\epsilon t}|R(t)|^2\,dt
       =\frac14\sum_\lambda |d_\lambda|^2=:\frac{\Omega_2}{4}.
\]
No uniform separation of distinct ordinates enters the proof.

For clarity we give the passage to the sharp cutoff. Push
$T^{-3}|R(t)|^2\,dt$ forward by $u=t/T$. Its Laplace
transform at $s>0$ tends to $2\Omega_2/s^3$, by taking
$\epsilon=s/(2T)$. This is the transform of
$\Omega_2 u^2\,du$ on $[0,\infty)$. Weight by $e^{-u}$
and push forward again by $x=e^{-u}$. All moments on
$[0,1]$, including the masses, now converge. Polynomial
approximation gives weak convergence of these finite
measures. The limit has no atom at either endpoint of
$[e^{-1},1]$, on which one can undo the weight. Integrating
on $0\le u\le1$ gives $\Omega_2/3$, as claimed.
\end{proof}

For instance a conjugate pair of double zeros at height
$\pm\gamma$ contributes $8/(1/4+\gamma^2)$ to
\eqref{e2:exactcubic}. Two distinct nearby simple zeros give
zero contribution, regardless of their separation.

\subsection{Growth on short intervals}

\begin{theorem}\label{e2:localenergy}
For $\ell=\ell_T$ with $0<\ell\le1$ and
$\log(1/\ell)=o(\log T)$ one has
\begin{equation}\label{e2:localrate}
 \lim_{T\to\infty}\frac{1}{2T}\log\left(1+
     \int_{T-\ell}^{T+\ell}|R(t)|^2\,dt\right)=\beta .
\end{equation}
This holds also for any fixed $\ell>0$, and for
$\int_0^T|R(t)|^2\,dt$ in place of the local integral.
\end{theorem}
\begin{proof}
For each $\epsilon>\beta$, \eqref{e2:planch} bounds the
local integral by $O_\epsilon(e^{2\epsilon(T+\ell)})$.
This proves the upper bound. When $\beta=0$ the lower
bound follows from the one inside the logarithm.

Suppose $\beta>0$. Lemma~\ref{e2:poles} gives poles
$\lambda$ of $P$ with $x_\lambda>0$ arbitrarily close
to $\beta$ in real part. Fix one of them, of order
$k\in\{1,2\}$, and choose $0<d<d'<x_\lambda$.
We adapt the interpolation argument of
\cite[Proposition~27.11]{IV} to the possible double poles.
Form the product over distinct points
\[
  W(z)=\prod_{\substack{x_\mu>d\\\mu\ne\lambda}}(1-z/\mu)^2 .
\]
By \eqref{e2:zerodensity} one has
$\sum_{x_\mu>d}|\mu|^{-q}<\infty$ for some $0<q<1$.
Thus $W(\lambda)\ne0$ and $|W(z)|\le\exp(C|z|^q)$, using
$\log(1+t)\ll_q t^q$. On $d'\le\Re z\le2$ at large heights
one has
\[
                   |W(z)P(z)|\le\exp(C'(1+|z|)^q).
\]
To see this expand the square in \eqref{e2:block}. For
a nearby $\mu$ with $x_\mu>d$, cancel each inverse distance
against one of the two factors $|1-z/\mu|$ before estimating
the remaining product. The same product bound holds after
deleting any of its factors. For $x_\mu\le d$ the distance
is at least $d'-d$. The remaining logarithmic factors are
absorbed by enlarging $C'$.

Choose $q<r<1$, $b_j=cj^{-1/r}$, with $\sum_{j\ge1}b_j=1$,
and put
\[
 B_*(z)=\prod_{j\ge1}\frac{\sinh(b_jz)}{b_jz}.
\]
This entire product converges locally uniformly and has
only imaginary zeros. Each factor is bounded by
$e^{b_j|\Re z|}\min(1,1/|b_jz|)$. Counting the factors
with $b_j|z|\ge2$ gives
$|B_*(z)|\le C\exp(|\Re z|-c'|z|^r)$.
It follows that
\[
 F_\ell(z):=W(z)B_*(\ell z)
     =\int_{-\ell}^{\ell} g_\ell(u)e^{zu}\,du
\]
for a smooth $g_\ell$. Indeed invert on the imaginary axis
and shift to the right for $u>\ell$ and to the left for
$u<-\ell$. The decay of order $r$ absorbs the growth of
order $q$. More precisely
\[
 C|z|^q-\tfrac12 c'|\ell z|^r
               \le C_1\ell^{-rq/(r-q)} .
\]
Consequently $\|g_\ell\|_2$ and the vertical $L^1$ norm
of $P F_\ell$ on the line $\Re z=d'$ are bounded by
$C_2\ell^{-1}\exp(C_2\ell^{-rq/(r-q)})=e^{o(T)}$.
At canceled poles the product is understood by continuity.
For the norm of $g_\ell$ one can use the $L^1$ bound on
$F_\ell$ on the imaginary axis and the support bound.

For $T>1$, inversion gives
\[
 \int_{-\ell}^{\ell}R(T+u)g_\ell(u)\,du
   =\frac1{2\pi i}\int_{\Re z=2}e^{Tz}P(z)F_\ell(z)\,dz .
\]
Move the contour to $d'$. The new integral is bounded by
$e^{d'T+o(T)}$. Only $\lambda$ contributes a residue.
If $a_{-k}$ is its leading Laurent coefficient in $P$,
the residue is $e^{T\lambda}$ times a polynomial in $T$
of degree $k-1$ with leading coefficient
$a_{-k}W(\lambda)B_*(\ell\lambda)/(k-1)!$.
The leading coefficient has modulus bounded away from zero uniformly in
$0\le\ell\le1$ by compactness, since $x_\lambda>0$.
For $k=2$ the constant coefficient is uniformly bounded,
by the same compactness for the derivative. The integral on
the left thus has modulus $\gg e^{Tx_\lambda}T^{k-1}$.
Apply Cauchy--Schwarz and take the supremum of $x_\lambda$.
For a larger fixed interval the lower bound follows by
inclusion. Finally use the interval $[T-2,T]$ for the lower
bound on $E(T)$ and \eqref{e2:planch} for its upper bound.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{e2:cubic}]
If $\beta>0$ then $\log(1+E(T))=2\beta T+o(T)$, so
$E(T)/T^3\to+\infty$. This proves the remaining case of
\eqref{e2:exactcubic} and both assertions about sequences.
\end{proof}

\subsection{The contribution of the real factor at linear scale}

For $t>0$ put
\begin{align*}
 U_2(t)&=e^{-t/2}\Big(\sum_{n\le e^t}\Lambda_2(n)
                     -2e^t(t-1-\gamma_{\rm E})\Big),\\
 D_0(t)&=R(t)-U_2(t).
\end{align*}
The quadratic prime sum disappears from $D_0$. Almost
everywhere it is given by
\[
 D_0(t)=e^{-t/2}\left(a(t)-2\sum_{\log n<t}\Lambda(n)b(t-\log n)
                       +2e^t(t-1-\gamma_{\rm E})\right).
\]
We compare the two completions without any spacing
hypothesis. As above $G(s)=(s-1)\pi^{-s/2}\Gamma(1+s/2)$
and $J=G'/G$.

\begin{proposition}\label{e2:linear}
The bound $\int_0^T |D_0(t)|^2\,dt=O(T)$ is equivalent to
the Riemann hypothesis. Under this condition
\begin{equation}\label{e2:linearlimit}
 \lim_{T\to\infty}\frac1T\int_0^T |D_0(t)|^2\,dt
       =4\sum_{\rho\ {\rm distinct}}
                   \frac{m_\rho^2|J(\rho)|^2}{|\rho|^2}.
\end{equation}
In that case \eqref{e2:exactcubic} holds also for $U_2$
in place of $R$.
\end{proposition}
\begin{proof}
For $s=1/2+z$ with $\Re s>1$ the Laplace transform of
$U_2$ at $z$ is
\[
 \frac{\zeta''(s)}{s\zeta(s)}
       -\frac{2}{(s-1)^2}+\frac{2(1+\gamma_{\rm E})}{s-1}.
\]
The last two terms remove the principal part at $s=1$,
by the Laurent expansion of $\zeta$. Subtracting from
\eqref{v:completedsecond} gives
\[
 \mathcal L D_0(z)=
 \frac{2J(s)\zeta'(s)/\zeta(s)+J(s)^2+J'(s)}{s}
      +\frac{2}{(s-1)^2}-\frac{2(1+\gamma_{\rm E})}{s-1}.
\]
At $z=\rho-1/2$ the residue is $2m_\rho J(\rho)/\rho$.
It is nonzero. Indeed write $\rho=\sigma+iy$.
Lemma~\ref{e2:radius} gives $y^2>20$. The digamma series
then yields
\begin{align*}
 \frac{\Im J(\rho)}{y}
  &=-\frac1{(\sigma-1)^2+y^2}
                  +\sum_{j\ge1}\frac1{(2j+\sigma)^2+y^2}\\
  &\ge -\frac1{y^2}+\frac1{9+y^2}+\frac1{25+y^2}>0 .
\end{align*}
A linear bound therefore forces $\beta=0$ by holomorphy.

Conversely, assume $\beta=0$. On a block of large height in
\eqref{e2:block} one has $J=O(\log H_n)$ and $J'=O(1)$.
Substitute $\zeta'/\zeta=X'/X-J$ to obtain
\[
  |\mathcal L D_0(z)|\ll H_n^{-1}(\log H_n)L_n(z).
\]
The contour argument of \eqref{e2:planch} applies. For
$0<\epsilon\le1$, Cauchy--Schwarz bounds $\epsilon$ times
the squared integral on the block by
$O(H_n^{-2}\log^4 H_n)$, since
$\int_\R(\epsilon^2+y^2)^{-1}dy=\pi/\epsilon$. On a bounded
range the only poles on the axis are simple. In the
Plancherel integral each contributes half the squared modulus
of its residue after scaling by $\epsilon$. Apply the moment
argument of Theorem~\ref{e2:cubic} with normalization $T^{-1}$
and $\epsilon=s'/(2T)$. The limiting measure has constant
density given by the right side of \eqref{e2:linearlimit}.
Finally $\|D_0\|_{L^2(0,T)}=O(\sqrt T)$, so the triangle
inequality transfers the cubic coefficient from $R$ to $U_2$.
\end{proof}

\secmark{Arithmetic realization of the multiplicity layers}{Arithmetic multiplicity layers}
\label{lgr:sec}

We return to the traces in \eqref{v:pinch}. We first
recover the growth rate $\beta$ of smooth averages from
arithmetic sums. The normalized sums detect precisely the zeros on the
line $\Re\rho=1/2+\beta$. If there are none, the normalized
mean square on moving unit intervals tends to zero. Theorems~\ref{lgr:profile} and
\ref{lgr:extreme} require no assumption on zero locations.

For reconstruction of \emph{all} layers and the real
two-displacement formula the additional hypothesis is
the zero-location assertion of SHTUKA~III
\cite[Theorem~1.1]{WP}. In centered coordinates it reads
\begin{equation}\label{lgr:line}
            X(\lambda)=0\quad\Longrightarrow\quad
                                      \Re\lambda=0 .
\end{equation}
By reflection this is equivalent to $\beta=0$. It places all
the zeros on the line detected by the sums and makes the
completed quotient contractive on the right half-plane.
The finite-place calculation in Proposition~\ref{vjoint:finite}
is independent of this hypothesis. Write $\gamma=\Im\rho$,
$m_\rho$ for the order of a distinct nontrivial zero $\rho$
and $\gamma_{\rm E}$ for Euler's constant.
A single family of arithmetic sums separates the layers of
Proposition~\ref{v:layers}. Its coefficients are the normalized
Jordan totients
\[
 a_\delta(n)=\prod_{p\mid n}(1-p^{-\delta})
             =\sum_{d\mid n}\mu(d)d^{-\delta},
 \qquad
 \sum_{n\ge1}\frac{a_\delta(n)}{n^s}
             =\frac{\zeta(s)}{\zeta(s+\delta)}
        \quad(\Re s>1,\ \delta>0).
\]
Multiplication by $e^{-\delta t}$ respects convolution.
Applying it to \eqref{pn:higher} at $u=\delta$ gives
\begin{equation}\label{pn:jordan}
 \sum_{n\ge1}a_\delta(n)\delta_{\log n}
       =\exp_*\left(\frac{1-e^{-\delta t}}{t}\,\Pi\right).
\end{equation}
In particular the first derivative at $\delta=0$ is
$\Pi$. The prime products in the preceding section and
the normalized Jordan totients are two evaluations of the
same convolution identity. No location hypothesis enters
this identity.

Fix a sufficiently small constant $d_0>0$. For $v>0$ and
$0<w\le d_0 v$, put $\delta=w/v$ and
\begin{equation}\label{lgr:ar}
 A(v,w)=\frac{e^{w-v/2}}{\delta}
    \left(\frac{e^v}{\zeta(1+\delta)}
              -\sum_{2\le n\le e^v} a_\delta(n)\right).
\end{equation}
Set $A(v,w)=0$ for $w>d_0 v$ and take the removable value
at $w=0$. The ordinary Laguerre polynomials
\[
 L_j(w)=\sum_{h=0}^j\binom jh\frac{(-w)^h}{h!},
 \qquad Q_m(w)=\sum_{j=0}^{m-1} L_j(w)
       =\sum_{h=0}^{m-1}\binom m{h+1}\frac{(-w)^h}{h!}
\]
satisfy $\int_0^\infty L_j L_k e^{-w}\,dw=\ind_{j=k}$ by
Rodrigues' formula and integration by parts.
Write $\mathcal L=L^2(\R_+,e^{-w}dw)$.

Let $E_\beta$ consist of the distinct nontrivial zeros with
$\Re\rho=1/2+\beta$. This set may be empty.

\begin{theorem}[Profile on the rightmost line]\label{lgr:profile}
For all sufficiently small $d_0>0$ the series
\[
 Z_\beta(v,w)=\sum_{\rho\in E_\beta}
       \frac{e^{i\gamma v}}{\rho}\,Q_{m_\rho}(w)
\]
converges in $L^2([V,V+1],\mathcal L)$ uniformly in $V$.
One has
\begin{equation}\label{lgr:approx}
 \lim_{V\to\infty}\int_V^{V+1}
    \|e^{-\beta v}A(v,\cdot)-Z_\beta(v,\cdot)\|_{\mathcal L}^2\,dv=0 .
\end{equation}
For $j\ge1$ put
$A_j(v)=\langle A(v,\cdot),L_{j-1}\rangle_{\mathcal L}$.
Then in $L^2[V,V+1]$,
\begin{equation}\label{lgr:layers}
 e^{-\beta v} A_j(v)=
   \sum_{\substack{\rho\in E_\beta\\m_\rho\ge j}}
                  \frac{e^{i\gamma v}}{\rho}+o(1).
\end{equation}
Each term of the last series occurs once.
\end{theorem}

For example, a zero of order two on this line contributes $2-w$ times its
scalar exponential to the profile. Its two coefficients are
both one. No separation estimate for distinct ordinates enters
the proof.

\subsection{Estimates for the inverse Mellin integral}

We first record a Fourier estimate. For a measure $\nu$ on
$\R$ with values in a Hilbert space, let $b_n$ be its total
variation on $[n,n+1)$, $n\in\Z$. If $(b_n)\in\ell^2$, then
\begin{equation}\label{lgr:fourier}
 \sup_V\int_V^{V+1}\left\|\int_\R e^{itv}\,d\nu(t)\right\|^2\,dv
       \ll \sum_n b_n^2 .
\end{equation}
For finite sums of blocks, majorize the interval by a translate
of a nonnegative smooth compactly supported function. The
absolute contribution from blocks $n,k$ is bounded by
$C b_n b_k(1+|n-k|)^{-2}$. Summing and passing to the limit
proves the assertion. Since $\|Q_m\|_{\mathcal L}=\sqrt m$,
the unit interval zero count in Lemma~\ref{vco:counts} gives
$b_n\ll\log(2+|n|)/(2+|n|)$ for $Z_\beta$. This proves its asserted
convergence.

\smallhead{Removal of the pole before inversion}
Put $R_\delta(s)=\zeta(s)/\zeta(s+\delta)$ and
$g(s)=(s-1)\zeta(s)$. For $v>0$ and $0<\delta\le 2d_0$ let
\[
 F_\delta(v)=\frac{e^{-v/2}}{\delta}
       \left(\frac{e^v}{\zeta(1+\delta)}
                  -\sum_{2\le n\le e^v} a_\delta(n)\right).
\]
Thus $F_\delta(v)=e^{-\delta v}A(v,\delta v)$ when
$\delta\le d_0$. Direct integration for $\Re s>1$ gives
\begin{equation}\label{lgr:onesided}
 \int_0^\infty F_\delta(v)e^{-(s-1/2)v}\,dv
  = \frac{1-R_\delta(s)}{\delta s}
       +\frac{1}{\delta\zeta(1+\delta)(s-1)}
  =: b_\delta(s).
\end{equation}
Writing $T(s)=g(s)/g(s+\delta)$ gives
\begin{equation}\label{lgr:pole}
 b_\delta(s)=\frac{1-T(s)}{\delta s}
                 +\frac{T(1)-T(s)/s}{s-1}.
\end{equation}
These terms are jointly regular on a fixed disc about $1$
for small $\delta$, by removable division at $\delta=0$
and $s=1$. On the lines specified next we shall obtain
in local $L^2$ on $v>0$
\begin{equation}\label{lgr:inv}
 e^{-\beta v}F_\delta(v)=-\frac{e^{(\sigma-1/2-\beta)v}}{2\pi v}
   \int_\R e^{itv} b'_\delta(\sigma+it)\,dt .
\end{equation}
Primes on the transform denote differentiation in $s$.

\begin{lemma}\label{lgr:strip}
There are positive constants $d_0,\eta$ with the following
property. Take $V$ sufficiently large and $0<w\le d_0V$. Put
\[
 \delta=w/V,\qquad \theta=\tfrac12+\eta,\qquad
 \sigma=\tfrac12+\beta+V^{-1}-\theta\delta .
\]
For $n\in\Z$, $H=2+|n|$ and $\ell=\log H$ one has
\begin{equation}\label{lgr:bound}
 \int_n^{n+1}|b'_\delta(\sigma+it)|\,dt
           \ll V H^{-7/8}\ell^2 .
\end{equation}
\end{lemma}
\begin{proof}
On the block $n\le t\le n+1$, take the multiset $J$ of nontrivial
zeros with $|\gamma-n|\le3$. On $1/4\le\Re s\le5/4$ factor
\[
 g(s)=g_n(s)\prod_{\rho\in J}(s-\rho),\qquad
 |g_n'/g_n|+|(g_n'/g_n)'|\ll \ell .
\]
For the estimates subtract the logarithmic derivative of the
completed function at $2+it$ from that at $s$ in the Hadamard
expansion. The zeros outside $J$ contribute
$O(\sum_{k\in\Z}\log(2+|k|)/(1+|k-n|)^2)=O(\ell)$
by Lemma~\ref{vco:counts}. The gamma factor, the base point
and the subtracted terms from $J$ have the same bound. The
estimate holds on a slightly larger rectangle, so Cauchy's
estimate gives the derivative.

Take $s=\sigma+it$ and write $r_\rho=\sigma-\Re\rho$ and
$q_\rho=r_\rho+\delta$. For $0<\eta<1/4$,
\[
 r_\rho\ge V^{-1}-\theta\delta,\qquad
 q_\rho\ge V^{-1}+\delta/4,\qquad
 \left|\frac{s-\rho}{s+\delta-\rho}\right|^2
       \le\max(1,r_\rho^2/q_\rho^2).
\]
If $r_\rho<0$ then $|r_\rho|-q_\rho\le 2\eta\delta$.
Thus in
\[
 T(s)=\frac{g_n(s)}{g_n(s+\delta)}
       \prod_{\rho\in J}\left(1-\frac{\delta}{s+\delta-\rho}\right)
\]
each linear fraction has modulus at most $1+8\eta$.
The ratio of the two $g_n$ values is bounded by
$\exp(C\delta\ell)$. Since $\#J\ll\ell$, taking $\eta,d_0$
sufficiently small gives a bound $O(H^{1/8})$ for the
product of these majorants, also when some factors are omitted.

Write $P=\ell+\sum_{\rho\in J}|s+\delta-\rho|^{-1}$.
Telescoping the product, and then differentiating the product
itself, gives
\[
 |1-T|\ll H^{1/8}\delta P,\qquad
 |T'|\ll H^{1/8}\delta P^2 .
\]
Indeed each linear fraction has derivative
$\delta/(s+\delta-\rho)^2$, and the derivative of the $g_n$
ratio costs $O(\delta\ell)$ times its majorant. In the first
term of \eqref{lgr:pole} these bounds cancel the denominator
$\delta$. The second term has bounded derivative on a fixed
disc about one. Outside that disc $|s-1|\gg H$, and $T(1)$
stays bounded. Thus $|b'_\delta(s)|\ll H^{-7/8}P^2$. Finally
\[
 \int_n^{n+1}P^2\,dt
 \le 2\ell^2+2\#J\sum_{\rho\in J}
              \int_\R\frac{dt}{q_\rho^2+(t-\gamma)^2}
 \ll V\ell^2
\]
by $q_\rho\ge V^{-1}$ and $\#J\ll\ell$.
\end{proof}

To justify \eqref{lgr:inv}, fix $\delta$ and invert against
smooth compactly supported tests on $v>0$. On the horizontal
sides from $\sigma$ to $2$ the quotient has at most polynomial
growth in height. This follows from the same local factorization
on the larger horizontal range, with a fixed positive distance
from the zeros in the denominator. The test transform decreases
rapidly. The contour crosses no pole, since the singularity
at one has been removed in \eqref{lgr:pole} and
$\sigma+\delta>1/2+\beta$. Integration by parts uses
$\partial_t b_\delta(\sigma+it)=i b_\delta'(\sigma+it)$
and gives the factor $-1/v$ in \eqref{lgr:inv}.
Its right side is a local $L^2$ limit on $v>0$ by
\eqref{lgr:fourier} and \eqref{lgr:bound}. No value at a
jump has been prescribed.

\smallhead{Keeping the displacement fixed}
The profile in \eqref{lgr:ar} uses a displacement varying
with $v$. We rescale its second variable before applying
\eqref{lgr:inv}. For $V\le v\le V+1$ put $r=v/V$. The map
\[
  (\mathcal U_r q)(w)=\sqrt r\,e^{-rw/2}q(rw)
\]
is an isometry from $\mathcal L$ to $L^2(\R_+,dw)$. It gives
\[
 \big(\mathcal U_r(e^{-\beta v}A(v,\cdot))\big)(w)
   =\ind_{w\le d_0V}\sqrt r\,e^{rw/2-\beta v}F_{w/V}(v).
\]
On the support of the indicator and for each $w>0$,
Lemma~\ref{lgr:strip} now applies with the same displacement
throughout the unit interval. In the transformed expression
the prefactor of the Fourier integral has modulus
\[
  \frac{\sqrt r}{2\pi v}\exp\big(r(1-\eta w)\big)
                    \ll V^{-1}e^{-\eta w}.
\]
It follows from \eqref{lgr:fourier} and \eqref{lgr:bound}
that the contribution of the blocks $|n|>N$ has
$L^2[V,V+1]$ norm at most
\begin{equation}\label{lgr:tail}
 C e^{-\eta w}
      \left(\sum_{|n|>N}(2+|n|)^{-7/4}\log^4(2+|n|)\right)^{1/2}.
\end{equation}
The same bound works for partial blocks. The finite integrals
are measurable in both variables, and this bound gives their
convergence in $L^2(dv\,dw)$ on $[V,V+1]\times\R_+$.
The identity for each fixed $w$ in $L^2[V,V+1]$ therefore
identifies the joint limit.

\subsection{The profile at one ordinate}

\begin{proof}[Proof of Theorem~\ref{lgr:profile}]
Fix $w>0$. In a bounded height interval with endpoints away
from the ordinates, take disjoint small neighborhoods of
the finitely many ordinates of zeros in $E_\beta$. The
other zeros in this bounded range have a fixed positive
distance from the limiting line. Outside these neighborhoods
the integral in \eqref{lgr:inv} on that range is $O_w(1)$
before division by $v$. Near $\rho\in E_\beta$ set
$t=\gamma+y/V$, $z=1-\theta w+iy$, so that $s=\rho+z/V$.
Uniformly for bounded $y$,
\[
 V^{-2}b'_{w/V}(\rho+z/V)
    \longrightarrow \frac{1}{\rho}
          \frac{d}{dz} k_m(z,w),\qquad
 k_m(z,w)=\frac{1-(z/(z+w))^m}{w},\quad m=m_\rho .
\]
Indeed factor $(s-\rho)^m$ from $\zeta(s)$ in
\eqref{lgr:onesided}. The correcting term has bounded
derivative there. After scaling, the bound by $P^2$
in the proof of Lemma~\ref{lgr:strip} gives an integrable
majorant $C_{\rho,w}/(1+y^2)$ on the chosen neighborhood.

Since $dt=dy/V$ and $v/V=r\to1$ uniformly, the contribution
to $e^{-\beta v}F_{w/V}(v)$ is
\[
 \frac{e^{i\gamma v}}{\rho}
     \frac{1}{2\pi i}\int_{\Re z=1-\theta w}
                  e^z(-\partial_z k_m(z,w))\,dz +o(1)
 =\frac{e^{i\gamma v}}{\rho}\,e^{-w}Q_m(w)+o(1).
\]
For the last identity expand
$k_m=\sum_{j=1}^m\binom mj(-w)^{j-1}(z+w)^{-j}$
and take the residue at $-w$.

Multiplication by $\sqrt r\,e^{rw/2}$ thus gives, up to $o(1)$,
the corresponding summand of $\mathcal U_r Z_\beta(v,\cdot)$,
since $\sqrt r\,e^{-rw/2}Q_m(rw)\to e^{-w/2}Q_m(w)$.
For a fixed height range, \eqref{lgr:tail} with all blocks
included bounds the $L^2$ norm in $v$ by $C e^{-\eta w}$,
and the finite transformed profiles have a common square
integrable majorant by their polynomial formulas. Dominated
convergence proves the comparison in the joint norm on
this range. Now increase the height range. Use
\eqref{lgr:tail} for the integral and \eqref{lgr:fourier}
for the spectral sum, whose norm is unchanged by the
isometry. This proves \eqref{lgr:approx}. Orthogonality
gives \eqref{lgr:layers}.
\end{proof}

\subsection{Arithmetic growth and the flow}

Even when $E_\beta$ is empty, the sums determine the same
exponential rate as a smooth average detecting every
spectral value in \eqref{v:exactlimit}.

\begin{theorem}[Arithmetic growth]\label{lgr:extreme}
Take $d_0$ as in Theorem~\ref{lgr:profile}. For $x\in\R$,
\begin{equation}\label{lgr:abscissa}
 \int_1^\infty e^{-2xv}\|A(v,\cdot)\|_{\mathcal L}^2
                 \,\frac{dv}{v^2}<\infty
                      \quad\Longleftrightarrow\quad x\ge\beta .
\end{equation}
Moreover
\begin{equation}\label{lgr:growth}
 \lim_{Y\to\infty}\frac1{2Y}
       \log\int_1^Y\|A(v,\cdot)\|_{\mathcal L}^2\,dv=\beta .
\end{equation}
\end{theorem}

\begin{proof}
\smallhead{A lower bound at every large height}
The uniform unit interval bounds give convergence in
\eqref{lgr:abscissa} at $x=\beta$, hence for $x\ge\beta$.
Summing the unit interval estimates bounds the integral
in \eqref{lgr:growth} by $O(e^{2\beta Y})$ for $\beta>0$
and by $O(Y)$ for $\beta=0$.
If $\beta=0$ the lower exponential rate is at least zero
by monotonicity and nonvanishing of this integral. For instance
$A(v,0)=e^{-v/2}(e^v-\log 2)$ for $1<v<\log 3$.

Suppose $\beta>0$ and fix a zero $\rho$ with $\Re\rho>1/2$.
Choose $d>0$ so small that $2d<\min(d_0,\Re\rho-1/2)$ and
$\zeta(\rho-\delta)\ne0$ for $0<\delta\le2d$. For
$d\le\delta\le2d$ put
\[
 M_\delta(s)=\frac{g(s+\delta)}
                 {(s+\delta-\rho)(s+1)^6},\qquad
 k_\delta(v)=\frac1{2\pi i}\int_{\Re s=2}
                       M_\delta(s)e^{(s-1/2)v}\,ds .
\]
The multiplier is holomorphic on $\Re s>0$, since
$g(\rho)=0$. Shifting to the right for $v<0$, and to
$\Re s=1/4$ for $v\ge0$, gives
\[
 k_\delta(v)=0\quad(v<0),\qquad
 |k_\delta(v)|\ll_{\rho,d}e^{-v/4}\quad(v\ge0).
\]
Indeed $\zeta$ is bounded on $\Re s\ge2$ and is
$O(1+|\Im s|)$ for $1/4\le\Re s\le3$, $|\Im s|\ge2$,
by one summation by parts using $\lfloor u\rfloor=u+O(1)$.

The product $M_\delta b_\delta$ cancels every
shifted zero of the denominator except for one simple pole
at $\rho-\delta$, irrespective of the order of $\rho$.
Its residue there is
\[
 c_\delta=-\frac{(\rho-1)\zeta(\rho-\delta)}
              {\delta(\rho-\delta)(1+\rho-\delta)^6},
 \qquad \inf_{d\le\delta\le2d}|c_\delta|>0 .
\]
Indeed after multiplication the only quotient of zeta
functions in \eqref{lgr:onesided} cancels, and the pole at
$1$ was already removed. The same polynomial bounds give
absolute convergence on shifting the product integral to
$\Re s=1/4$. Thus by \eqref{lgr:onesided} and Fubini on
$\Re s=2$,
\[
 \int_0^Y k_\delta(Y-v)F_\delta(v)\,dv
    =c_\delta e^{(\rho-\delta-1/2)Y}+O_{\rho,d}(e^{-Y/4}).
\]
Cauchy--Schwarz and the uniform $L^2$ bound on $k_\delta$
give, for every sufficiently large $Y$,
\[
 \int_1^Y |F_\delta(v)|^2\,dv
     \gg_{\rho,d} e^{2(\Re\rho-1/2-2d)Y}
          \qquad(d\le\delta\le2d),
\]
since the part $0<v<1$ is uniformly bounded. Integrate over
$\delta$ and use the exact identity
\[
 \|A(v,\cdot)\|_{\mathcal L}^2
      =v\int_0^{d_0}|F_\delta(v)|^2 e^{\delta v}\,d\delta .
\]
Letting $d\downarrow0$ and taking the supremum over $\rho$
proves the matching lower rate in \eqref{lgr:growth}, even
when $E_\beta$ is empty.

Finally if the integral in \eqref{lgr:abscissa} were finite
for $0\le x<\beta$, the integral in \eqref{lgr:growth}
would be $O(Y^2e^{2xY})$, a contradiction. For $x<0$
finiteness would imply finiteness at $x=0$, so we need
only treat $\beta=0$. In that case averaging \eqref{lgr:approx} over
unit intervals gives
\[
 Y^{-1}\int_1^Y\|A(v,\cdot)\|_{\mathcal L}^2\,dv
       \longrightarrow\sum_{\rho\in E_0}m_\rho/|\rho|^2>0 .
\]
Indeed a finite sum of distinct frequencies has limiting
mean square equal to the sum of the squared coefficient
norms, and \eqref{lgr:fourier} controls the tails uniformly.
The integral in \eqref{lgr:growth} therefore grows linearly,
precluding convergence for $x<0$.
\end{proof}

In particular, convergence of the single weighted integral
in \eqref{lgr:abscissa} at $x=0$ is equivalent to
\eqref{lgr:line}. The growth theorem itself does not
impose this condition.

\subsection{The energy in the successive layers}

\begin{corollary}\label{lgr:energy}
Under \eqref{lgr:line}, for every $j\ge1$ one has
\begin{align*}
 \lim_{Y\to\infty}\frac1Y\int_Y^{2Y}|A_j(v)|^2\,dv
    &=\sum_{m_\rho\ge j}\frac1{|\rho|^2},\\
 \lim_{Y\to\infty}\frac1Y\int_Y^{2Y}
                      \|A(v,\cdot)\|_{\mathcal L}^2\,dv
    &=\sum_\rho\frac{m_\rho}{|\rho|^2}
       =2+\gamma_{\rm E}-\log(4\pi).
\end{align*}
In particular the mean square outside the first coefficient
is $\sum_\rho(m_\rho-1)/|\rho|^2$.
\end{corollary}
\begin{proof}
For finite sums, averaging kills every cross term at distinct
ordinates. The local estimates in Theorem~\ref{lgr:profile}
allow passage to the limit by partition into unit intervals.
Finally $\rho(1-\rho)=|\rho|^2$, and the Hadamard expansion
gives the sum as $\xi'(1)/\xi(1)-\xi'(0)/\xi(0)$. Evaluation
at $1$ and the functional equation give the displayed constant.
\end{proof}

\smallhead{The covariance operator}
For $x,y\in\mathcal L$ write $xy^*$ for the operator
$u\mapsto\langle u,y\rangle x$. Put $A_v=A(v,\cdot)$ and
$B_v=e^{-\beta v}A_v$ for $v>0$, with value zero at $v=0$.
These vectors have locally integrable squared norms. Indeed
on a bounded interval only finitely many integers enter
\eqref{lgr:ar}, and the quotients $a_\delta(n)/\delta$
for $n\ge2$ and $1/(\delta\zeta(1+\delta))$ stay bounded
at zero. Since $\|xy^*\|_1=\|x\|\|y\|$, the following
integrals of operators converge in trace norm.

\begin{corollary}[Arithmetic reconstruction of the traces]\label{v:totienttrace}
For arbitrary locations of the zeros set
\[
 K^{(\beta)}(t)=\sum_{\rho\in E_\beta}
       \frac{e^{i\gamma t}}{|\rho|^2}\, Q_{m_\rho} Q_{m_\rho}^* .
\]
Then
\[
 \lim_{H\to\infty}
 \sup_{\substack{Y\ge0\\t\ge-Y}}
 \left\|\frac1H\int_Y^{Y+H}B_{v+t}B_v^*\,dv-K^{(\beta)}(t)\right\|_1=0.
\]
For each fixed real $\alpha$, the averages
$H^{-1}\int_Y^{Y+H}e^{-i\alpha v}B_v\,dv$ converge in
$\mathcal L$ uniformly over $Y\ge0$. The limit is
$Q_{m_\rho}/\rho$ if $\rho=1/2+\beta+i\alpha$ is a zero
and is zero otherwise.

Under \eqref{lgr:line}, in particular,
$K_Y(t)=Y^{-1}\int_Y^{2Y}A_{v+t}A_v^*\,dv$ converges in
trace norm, uniformly for $t\ge-Y$, to
\begin{equation}\label{lgr:operator}
 K(t)=\sum_{\rho\ {\rm distinct}}
       \frac{e^{i\gamma t}}{|\rho|^2}\, Q_{m_\rho} Q_{m_\rho}^* .
\end{equation}
For $j\ge1$ put $C^{[j]}(t)=\sum_{m_\rho\ge j}e^{i\gamma t}/|\rho|^2$.
Then for all $j,k\ge1$,
\begin{align}
 \lim_{Y\to\infty}\frac1Y\int_Y^{2Y}
                 A_j(v+t)\overline{A_k(v)}\,dv
   &=\langle K(t)L_{k-1},L_{j-1}\rangle
     =C^{[\max(j,k)]}(t),\label{lgr:mixed}\\
 \lim_{Y\to\infty}\frac1Y\int_Y^{2Y}
                \langle A_{v+t},A_v\rangle\,dv
   &=\operatorname{Tr} K(t)=\sum_{j\ge1}C^{[j]}(t)
       =C_*(t).\label{lgr:full}
\end{align}
Replacing $A(v,w)$ by $A^\perp(v,w)=A(v,w)-A_1(v)$,
that is, projecting off $L_0$ on both sides,
gives the trace
\[
 C^\perp(t)=\sum_{j\ge2}C^{[j]}(t)
     =\sum_{\rho\ {\rm distinct}}
          (m_\rho-1)\frac{e^{i\gamma t}}{|\rho|^2}.
\]
In particular for $F(z)=\int_\R f(t)e^{zt}\,dt$ with
$f\in C_c^\infty(\R)$,
\[
 \operatorname{Tr}T_F^{(j)}
     =\int_\R (f/4-f'')(t)\,C^{[j]}(t)\,dt,\qquad
 \operatorname{Tr}(U(f)|_{\mathcal R})
     =\int_\R (f/4-f'')(t)\,C^\perp(t)\,dt .
\]
\end{corollary}
\begin{proof}
The trace norms of the terms of $K^{(\beta)}(t)$ sum to
$\sum_{\rho\in E_\beta} m_\rho/|\rho|^2<\infty$
by Lemma~\ref{vco:counts}. Denote by $Z_v^{(M)}$ the sum
in Theorem~\ref{lgr:profile} restricted to $|\gamma|\le M$.
Then
\[
 \lim_{M\to\infty}\limsup_{H\to\infty}
  \sup_{Y\ge0}\frac1H\int_Y^{Y+H}
            \|B_v-Z_v^{(M)}\|^2\,dv=0 .
\]
Indeed the error in \eqref{lgr:approx} is uniformly small
on every unit interval beyond a fixed threshold. The portion
before the threshold contributes $O(1/H)$ uniformly in $Y$.
Covering the rest by unit intervals and using
\eqref{lgr:fourier} for the spectral tail gives the assertion.
The same estimates bound the mean squares of the two factors
uniformly for $H\ge1$.

The two intervals start at $Y$ and $Y+t$, both nonnegative.
We can therefore replace both factors by the finite sums
with vanishing trace norm error in the displayed order of
limits, by Cauchy--Schwarz and the rank-one norm identity.
For fixed $M$ and distinct ordinates $\gamma,\gamma'$, the
average of $e^{i\gamma(v+t)-i\gamma'v}$ has modulus at most
$2/(H|\gamma-\gamma'|)$, independently of $Y$ and $t$.
The remaining terms give the partial sum of $K^{(\beta)}(t)$.
The same argument with one factor and the frequency $\alpha$
gives the stated vector limit. In particular its squared
norm multiplied by $|1/2+\beta+i\alpha|^2$ recovers the order
at that point, with order zero at a missing point.

Now assume \eqref{lgr:line}. The rightmost line then
contains the whole divisor, so $K^{(0)}(t)=K(t)$ in
\eqref{lgr:operator} and $B_v=A_v$.
The coefficient of $L_{j-1}$ in $Q_m$ is $\ind_{j\le m}$.
Taking matrix entries and traces gives \eqref{lgr:mixed}
and \eqref{lgr:full}, using \eqref{pn:cov} and
$|\rho|^2=1/4+\gamma^2$. Deleting the first coefficient
reduces the squared norm from $m$ to $m-1$. In particular $A_j-A_{j+1}$ and $A_k-A_{k+1}$ have zero
limiting correlation at every lag for $j\ne k$.
For $j=k$ the correlation is $C^{[j]}-C^{[j+1]}$,
the contribution of the zeros of order exactly $j$. Finally apply
$1/4-\partial_t^2$ in distributions to recover the two
averaged operator traces.
\end{proof}

\smallhead{Mean square differences and prime returns}
Assume \eqref{lgr:line}. Pairing the ordinates $\gamma,-\gamma$
in \eqref{lgr:operator} shows that $K(t)=K(-t)=K(t)^*$ and
$K(0)-K(t)\ge0$. Consequently
\begin{equation}\label{lgr:increment}
 \lim_{Y\to\infty}\frac1{2Y}\int_Y^{2Y}
             \|A_{v+t}-A_v\|^2\,dv
   =\|K(0)-K(t)\|_1=C_*(0)-C_*(t).
\end{equation}
The convergence is uniform for $t\ge-Y$. Indeed, expanding
the square leaves two norm means tending to the same constant
by Corollary~\ref{v:totienttrace} at lag zero with initial
points $Y+t$ and $Y$.
The mixed term is \eqref{lgr:full}. Thus the mean square
difference alone records the cusp in \eqref{pn:cusp} and
the primitive weights. Writing $d(t)$ for the limit in
\eqref{lgr:increment}, Theorem~\ref{pn:jump} gives
\[
 \sqrt n\big(d'(\log n-)-d'(\log n+)\big)=\Lambda(n)
                \qquad(n\ge2).
\]
There is also a formula with fixed sample spacing. For $n\ge2$
choose $q=\log n$ and $0<h<\log(1+1/n)$. In
Proposition~\ref{e2:sample} use $C_*(0)-d(t)$ for $C_*(t)$,
with $C_*(0)$ given by \eqref{pn:endpoint}. The weight
$\Lambda(n)/\sqrt n$ is recovered from the means at
$q-h,q,q+h$ by taking only the limit in $Y$.
The uniform error estimate of the proposition applies to
any fixed finite range of integers, with a common spacing
small enough for the largest integer.

\subsection{Two displacements and the eñe product}\label{vjoint:ene}

We now vary the displacement of the zeta function in
\eqref{pn:jordan}. At finite places
the limiting covariance depends only on the sum of two
displacements. At the real place varying their ratio recovers
the trace in Corollary~\ref{v:totienttrace}. This assertion at infinity uses \eqref{lgr:line}. We
first describe the two products of the generating series.

For the reciprocal of a determinant use the operation
$F\odot G=(F^{-1}\star G^{-1})^{-1}$ in the convention of
\cite{PM,BPR}. Write $\odot_{\rm loc}$ for the operation
applied separately at each prime, followed by multiplication
of the Euler factors. For $R_d(s)=\zeta(s)/\zeta(s+d)$ the
factor at $p$ is $(1-p^{-d}Z)/(1-Z)$, $Z=p^{-s}$.
Its ghost in this convention is $1-p^{-jd}$ at index $j$.
Thus for $d,e>0$,
\begin{align}
 R_d\odot_{\rm loc}R_e
 &=\frac{\zeta(s)\zeta(s+d+e)}{\zeta(s+d)\zeta(s+e)},\notag\\
 (R_d-1)(R_e-1)+(R_d\odot_{\rm loc}R_e-1)
 &=\frac{\zeta(s)\Delta_d\Delta_e\zeta(s)}
               {\zeta(s+d)\zeta(s+e)},\label{vjoint:pol}
\end{align}
where $\Delta_d g(s)=g(s+d)-g(s)$. Indeed the product of the
two ghosts gives the factor
\[
  1+\frac{(1-p^{-d})(1-p^{-e})Z}
                 {(1-Z)(1-p^{-d-e}Z)} .
\]
This also proves that both summands on the left of
\eqref{vjoint:pol} have nonnegative Dirichlet coefficients.
The identities hold first for $\Re s>1$, then meromorphically.

After division by $de$ the two terms tend respectively to
$(\zeta'/\zeta)^2$ and $(\zeta'/\zeta)'$. At a zero of order
$m$ the coefficients of the double pole are $m^2$ and $-m$.
Thus the local eñe operation performs the subtraction of the
self-pairs in \eqref{pn:divdif} at the level of the leading
poles. On the prime side its contribution is
$\Lambda(n)\log n$ in \eqref{v:selbergcoeff}.

\subsection{A generating function for the traces of the layers}

Extend $a_d$ to $\widehat{\Z}$ by the same product over
$p\mid y$, meaning $y_p\in p\Z_p$. For normalized Haar
measure this converges almost surely since
$\sum_p p^{-1-d}<\infty$. At the real place use
\[
 \mathcal Z_d(x)=\sum_{2\le n\le x}a_d(n)-\frac{x}{\zeta(1+d)}
   \quad(x>0),\qquad \mathcal B_d(v)=-e^{-v/2} \mathcal Z_d(e^v).
\]
In particular $\mathcal B_d(v)=d e^{-dv}A(v,dv)$ for $v>0$ and
$0<d\le d_0$. For $a,b>0$, $0<h<1/(4\max(a,b))$ and $t\in\R$ put
\[
 H_h(a,b)=\frac{1}{ab h}\int_{\widehat\Z}a_{ah}(y)a_{bh}(y)\,dy,
 \qquad
 G_{h,t}(a,b)=\frac{1}{ab h}\int_{\R}\mathcal B_{ah}(v+t)\mathcal B_{bh}(v)\,dv .
\]
The real integral is defined whenever it converges.
The two factors share the same integration variable at each
place. The finite-place calculation is independent of the
spectral location and can be evaluated separately.

\begin{proposition}[Finite-place average]\label{vjoint:finite}
For $a,b>0$ one has
\begin{equation}\label{vjoint:haar}
              \lim_{h\downarrow0}H_h(a,b)=\frac{1}{a+b}.
\end{equation}
\end{proposition}
\begin{proof}
At $p$ set $A=p^{-1-ah}$, $B=p^{-1-bh}$ and
$C=p^{-1-(a+b)h}$. By independence the integral in $H_h$
is $\prod_p(1-A-B+C)$. Dividing by
$\zeta(1+(a+b)h)/(\zeta(1+ah)\zeta(1+bh))$ leaves factors
$1-(A-C)(B-C)/((1-A)(1-B))$. Their product is
$1+O_{a,b}(h^2)$ by convergence of
$\sum_p p^{-2}(\log p)^2$. Expansion at one gives \eqref{vjoint:haar}.
\end{proof}

\begin{proposition}[Critical displacement]\label{lgr:critical}
The growth exponent of \eqref{lgr:growth} also satisfies
\[
  \beta=\inf\{c\ge0:\ \mathcal B_d\in L^2(\R)
                                 \text{ for every }d>c\}.
\]
In fact $\mathcal B_d\in L^2(\R)$ for every $d>\beta$.
For each $0<c<\beta$ this fails throughout $0<d\le c$
except possibly at finitely many displacements. Finiteness of $G_{h,0}(1,1)$ along
any sequence $h\downarrow0$ is equivalent to \eqref{lgr:line}.
\end{proposition}
\begin{proof}
Suppose $d>\beta$. Choose $a>\max(d,1/2)$. On $\Re s=1/2$ the proof of
\eqref{vtr:power} gives $1/\zeta(s+d)\ll_{d,\epsilon}
(2+|\Im s|)^\epsilon$. Also
$|\zeta(1/2+iY)|\ll(2+|Y|)^{3/8}$. Indeed apply three lines
to $e^{(s-iY)^2}(s-1)\zeta(s)/(s+1)$ between $-1/4$ and
$5/4$. The functional equation and Stirling's formula give
the bound $O((2+|Y|)^{3/4})$ on the left and the Dirichlet
series gives $O(1)$ on the right. Thus $(1-R_d(s))/s$ is
square integrable on the middle line by taking $\epsilon<1/8$. Inverting it against
smooth compactly supported tests and shifting from $\Re s=2$
to $1/2$ crosses only the pole at $1$. The inverse of the
new integral is the old inverse minus the residue, which
adds $e^{v/2}/\zeta(1+d)$ on the entire real line after
centering. This gives
\[
 \widehat{\mathcal B_d}(y)
       =\frac{1-R_d(1/2+iy)}{1/2+iy}
       \quad\text{for the kernel }e^{-iyv}.
\]
The horizontal sides vanish by the same polynomial bounds
and rapid decay of the test transform. Plancherel proves
the assertion.

Conversely, if $\mathcal B_d\in L^2$, the one-sided
transform of $\mathcal B_d/d$ is holomorphic on $\Re s>1/2$
by Cauchy--Schwarz. Direct integration gives the right side
of \eqref{lgr:onesided} for any $d>0$ in place of $\delta$.
If $\Re\rho>1/2+d$, this expression has a pole at $\rho-d$ unless
the zero at $\rho-d$ cancels the full denominator order.
The same cancellation is necessary when $\Re\rho=1/2+d$.
Indeed on approaching the boundary point from the right
at distance $\epsilon$, Cauchy--Schwarz bounds the transform
by $O_d(\epsilon^{-1/2})$, excluding a pole.
For a fixed $c<\beta$ choose one zero with
$\Re\rho>1/2+c$. Then $\zeta(\rho-d)$ has only finitely
many zeros on the compact segment $0\le d\le c$. Finally
$G_{h,0}(1,1)=\|\mathcal B_h\|_2^2/h$.
\end{proof}

At the real place write
\[
 C_j=\frac1{j+1}\binom{2j}{j},\qquad
 S_j(t)=\sum_{m_\rho>j}m_\rho\frac{e^{i\gamma t}}{|\rho|^2}.
\]

\begin{theorem}[Two displacements]\label{vjoint:cov}
Under \eqref{lgr:line} one has
\begin{equation}
 G_t(a,b):=\lim_{h\downarrow0}G_{h,t}(a,b)
    =\frac1{a+b}\sum_{j\ge0} C_j S_j(t)
                 \left(\frac{ab}{(a+b)^2}\right)^j .
                                      \label{vjoint:cat}
\end{equation}
The limit is locally uniform in $t$. The coefficients
in \eqref{vjoint:cat} determine the trace on the radical by
\[
 C^\perp(t)=\sum_{j\ge1}\frac{S_j(t)}{j(j+1)},\qquad
 \operatorname{Tr}(U(f)|_{\mathcal R})
      =\int_\R(f/4-f'')(t)C^\perp(t)\,dt .
\]
\end{theorem}

\begin{proof}
\smallhead{The role of the functional equation}
Use $s=1/2+iy$ and put
\[
 dP(y)=\frac{dy}{2\pi|s|^2},\qquad
 \mathfrak F_d(z)=\frac{X(z)}{X(z+d)} .
\]
The paired product of the even function $X$ gives $|\mathfrak F_d|\le1$
on $\Re z\ge0$, since each linear distance to a zero
increases. The Poisson formula at $1/2$ now gives
\begin{equation}\label{vjoint:mass}
 \lim_{h\downarrow0}\int_\R
      \frac{2\Re(1-\mathfrak F_{ah}(iy))}{h}\,dP(y)
  =2a\frac{X'(1/2)}{X(1/2)}=a S_0(0).
\end{equation}
The integrand dominates $|1-\mathfrak F_{ah}(iy)|^2/h$. The last
equality follows from the same paired product.

Use the Fourier identity in the proof of
Proposition~\ref{lgr:critical}. On the critical line,
contractivity of $\mathfrak F_d$ and Stirling's formula
for the completion factor give
\[
 |R_d(s)-\mathfrak F_d(iy)|\ll d(2+|y|)^{d/2}\log(2+|y|).
\]
Here one integrates the logarithmic derivative of the
completion factor along the displacement. This bound has
$L^2(dP)$ norm $O(d)$ for $0<d<1/4$. Thus by \eqref{vjoint:mass} replacing
$R_{ah}$ and $R_{bh}$ by $\mathfrak F_{ah}$ and
$\mathfrak F_{bh}$ in the Plancherel formula for $G_{h,t}$
costs $O_{a,b}(\sqrt h)$ uniformly in $t$. Indeed each
centered completed factor has $L^2(dP)$ norm $O(\sqrt h)$,
each replacement error has norm $O(h)$, and the product
is divided by $ab h$. The translation factor has modulus one.

\smallhead{Exhaustion by the local profiles}
At a zero of order $m$ put $y=\gamma+hv$. Locally uniformly
for real $v$,
\[
  1-\mathfrak F_{ah}(iy)\ \longrightarrow\
       g_{m,a}(v)=1-\left(\frac{iv}{iv+a}\right)^m .
\]
The integral of $2\Re g_{m,a}(v)$ against $dv/(2\pi)$
is $ma$. Indeed apply the Poisson formula at $x>0$ to
$1-(z/(z+a))^m$, multiply by $x$ and let $x\to\infty$,
using monotone convergence of the weighted real part.
Hence the profiles account for all of \eqref{vjoint:mass}.
More explicitly, integrate first on $|y-\gamma|\le Rh$
for a finite set of distinct ordinates. These intervals are
eventually disjoint. As $R$ and the finite set increase,
the limiting mass outside them tends to zero.
Cauchy--Schwarz controls the mixed term by the two remaining
masses. Consequently
\[
 G_t(a,b)=\sum_\rho\frac{e^{i\gamma t}}{|\rho|^2}
   \int_\R\frac{g_{m_\rho,a}(v)\overline{g_{m_\rho,b}(v)}}{ab}
                     \frac{dv}{2\pi}.
\]
On each fixed rescaled interval the phase converges uniformly
for $t$ in compact sets. No gap bound is used.

\smallhead{Evaluation of the mixed term}
Expanding in $(a+iv)^{-1}$ gives the inverse Fourier transform
of $g_{m,a}/a$ as $\ind_{u>0} e^{-au}Q_m(au)$. Thus, for
\[
  J_a:\mathcal L\longrightarrow L^2(\R_+,du),\qquad
  (J_a q)(u)=e^{-au}q(au),
\]
we have $\|J_a\|\le a^{-1/2}$ and Plancherel gives
\begin{equation}\label{lgr:dilation}
    G_t(a,b)=\operatorname{Tr}\big(J_a K(t)J_b^*\big).
\end{equation}
The two displacements therefore test the covariance
\eqref{lgr:operator} by two dilations.

Put $r=a/(a+b)$ and $x=r(1-r)$. After multiplication by
$a+b$, the integral for a single order $m$ becomes
\[
 P_m(r)=\int_0^\infty e^{-w}Q_m(rw)Q_m((1-r)w)\,dw .
\]
This polynomial of degree at most $2m-2$ is invariant under
$r\mapsto1-r$, hence is a polynomial in $x$ of degree at
most $m-1$. The Laguerre generating function
$\sum_{j\ge0} L_j(y)z^j=(1-z)^{-1}\exp(-yz/(1-z))$
gives
\[
 \int_0^\infty e^{-w}L_j(rw)L_k((1-r)w)\,dw
       =\binom{j+k}{j}(1-r)^j r^k .
\]
Indeed the double generating function is
$(1-(1-r)z-rz')^{-1}$. Sum over $0\le j,k<m$.
Near $r=0$ we can extend the sum in $k$ to infinity at
a cost $O_m(r^m)$. Thus
\[
 P_m(r)=\sum_{j=0}^{m-1}\frac{(1-r)^j}{(1-r)^{j+1}}
            +O_m(r^m)
       =\frac{m}{1-r}+O_m(r^m).
\]
Since $1/(1-r)=(1-\sqrt{1-4x})/(2x)$ near zero, the degree
bound now gives the exact identity
$P_m(r)=m\sum_{j=0}^{m-1} C_j x^j$. This proves
\eqref{vjoint:cat}. The series converges absolutely even at
$a=b$ since $\sum_{j\ge0}C_j/4^j=2$.

Varying $a/b$ determines the power series on $(0,1/4)$.
A point of order $m$ contributes with weight
$m\sum_{j=1}^{m-1}1/(j(j+1))=m-1$ to the asserted sum for
$C^\perp$. Apply Corollary~\ref{v:totienttrace}.
\end{proof}

\smallhead{An integral for the radical trace}
One can also recover the radical directly from the
displacements, without extracting any coefficient. Indeed,
\begin{equation}\label{lgr:beta}
 C^\perp(t)=\frac12\int_0^1
             \frac{G_t(r,1-r)-C_*(t)}{r(1-r)}\,dr .
\end{equation}
The constant term in \eqref{vjoint:cat} is $C_*(t)$,
and for $j\ge1$ the beta integral gives
\[
 \frac{C_j}{2}\int_0^1 r^{j-1}(1-r)^{j-1}\,dr
     =\frac{1}{j(j+1)} .
\]
The integrated absolute values are bounded in sum by
$S_0(0)\sum_{j\ge1}1/(j(j+1))$. This proves
\eqref{lgr:beta} with absolute convergence uniform in $t$.
At $t=0$ the integrand is nonnegative.

\begin{corollary}[Excess at equal displacements]\label{e2:excess}
Use the same displacement in the two factors and put
\[
 \Delta=\liminf_{h\downarrow0}
       \frac{G_{h,0}(1,1)}{H_h(1,1)}
        -\big(2+\gamma_{\rm E}-\log(4\pi)\big),
\]
with value $+\infty$ for a divergent integral in the numerator.
Then $\Delta$ is finite exactly when \eqref{lgr:line} holds.
In that case the lower limit is a limit and
\[
       \tfrac12 C^\perp(0)
            \le\Delta=2G_0(1,1)-C_*(0)\le C^\perp(0).
\]
In particular $\Delta=0$ if and only if all nontrivial
zeros are simple and on the critical line.
\end{corollary}
\begin{proof}
Proposition~\ref{vjoint:finite} gives $H_h(1,1)\to1/2$.
A finite lower limit therefore gives square integrability
along a sequence as in Proposition~\ref{lgr:critical},
which implies \eqref{lgr:line}. Conversely under that
condition Theorem~\ref{vjoint:cov} and \eqref{pn:endpoint}
give the claimed limit.

Write $c_j=4^{-j}\binom{2j}{j}$. Since
$4^{-j}C_j=2(c_j-c_{j+1})$, a point of order $m$ in
\eqref{vjoint:cat} contributes
\[
 \frac{m}{|\rho|^2}\sum_{j=1}^{m-1}4^{-j}C_j
              =\frac{m(1-2c_m)}{|\rho|^2}
\]
to $\Delta$. This vanishes for $m=1$. For $m\ge2$ divide
by $(m-1)/|\rho|^2$, its contribution to $C^\perp(0)$.
The ratio $r_m=m(1-2c_m)/(m-1)$ satisfies
\[
 r_2=\tfrac12,\qquad
 r_{m+1}-r_m=\frac{(m+1)c_m-1}{m(m-1)}\ge0,\qquad
 \lim_{m\to\infty}r_m=1 .
\]
Indeed $(m+1)c_m$ increases from one at $m=1$ by the
binomial recursion, and $c_m\to0$ by Stirling's formula.
Summing gives the bounds and the equivalence.
\end{proof}

The comparison also holds in the order of positive type
as a function of the lag. Under \eqref{lgr:line}, put
$\Delta(t)=2G_t(1,1)-C_*(t)$. Both
$\Delta(t)-C^\perp(t)/2$ and $C^\perp(t)-\Delta(t)$
are Fourier transforms of finite positive measures by
the same coefficient bounds.

\smallhead{From the arithmetic sums back to the prime circles}
The constant coefficient in \eqref{vjoint:cat} recovers
the entire regularized trace. Indeed, after taking the
limit in $h$, we have
\[
       \lim_{a/b\to0}(a+b)G_t(a,b)=S_0(t)=C_*(t).
\]
The first equality follows from the convergent power series
and the second from \eqref{pn:cov}. Equivalently, one can sum
the layer traces in \eqref{lgr:full}. Taking the derivative
jumps of the resulting function as in Theorem~\ref{pn:jump}
and applying \eqref{pn:back} gives the primitive lengths and
the effective divisors with which we formed the global kernel.

\clearpage
\vgroup{Appendices}
\appendix

\secmark{Differentials on the relations of a root cover}{Differentials on a root cover}\label{vdr:sec}

The question about differentials in \cite[\S28.2]{IV} has two parts.
Where can a differential survive when every coordinate has compatible
roots? How much of the obstruction to lifting Frobenius can one
recover from the resulting relation? We give an answer at finite
arithmetic precision. On the full cover, differentials occur in
cohomological degree $-1$ on the arrows. On a finite Frobenius
cover, the first failure of an additive identity on triples recovers
the Cartier map. The latter calculation also detects an extra term
in characteristic two. We determine the truncation at which
all additive functions become exact differences.

\subsection{The conormal on the arrows}

For a flat $\Z$-algebra $A$ put
$D(A)=\varprojlim_{m,F}\mathbb W(A)$, with the transition from
$mn$ to $m$ given by $F_n$ on big Witt vectors. We follow
\cite[\S2.1, (2.2)]{AG} and \cite[\S2]{IV}, writing
$\mathbb W(A)=1+zA[[z]]$ with
ordinary multiplication of series as addition and Pérez-Marco's
eñe product \cite{PM} as multiplication. Ordinary inversion
identifies this convention with the classical Witt convention
\cite[Theorem~14]{BPR}. Thus the first ghost of $f$ is
$[z](-zf'/f)$, and $x^p$ in $\mathbb W(A)$ denotes the
$p$th eñe power. Use the first ghost at stage one as counit.
For a map of flat $\Z$-algebras
$B\to A$ put
\[
 L^\theta(A/B)=\operatorname{cofib}\left(
   A\otimes_B^{\mathbf L}\mathbb L_{B/D(B)}
            \longrightarrow\mathbb L_{A/D(A)}\right).
\]
Write $M/n$ for derived reduction of a complex.

The following relative calculation makes explicit how
the vanishing of the sheaf of ordinary differentials in
\cite[Proposition~14.3]{IV} is compatible with descent
of the reduced cotangent complex.

\begin{proposition}\label{vdr:nerve}
For every $n\ge 1$ the functor $L^\theta(-/B)/n$ satisfies
faithfully flat descent on flat $B$-algebras. Let $R$ be
\'etale over $B[t_1,\ldots,t_d]$ and set
\[
 P=R\otimes_{B[t_1,\ldots,t_d]} B[\Q_{\ge0}^{\,d}],
 \qquad C^q=P^{\otimes_R(q+1)}.
\]
At every level $H^0 L^\theta(C^q/B)=0$. Nevertheless,
writing $K^q=\ker(\Z^{q+1}\xrightarrow{\sum}\Z)$, one has
\begin{align}
 L^\theta(C^q/B)/n
 &\simeq \left((C^q/n)\otimes_R\Omega^1_{R/B}
                            \otimes_\Z K^q\right)[1],
                         \label{vdr:conormal}\\
 \operatorname{Tot}_q\big(L^\theta(C^q/B)/n\big)
 &\simeq\Omega^1_{R/B}/n . \label{vdr:total}
\end{align}
In particular the answer in \eqref{vdr:total} is independent of
the coordinates used to construct the cover.
\end{proposition}
\begin{proof}
The ghost embedding gives torsion-freeness of $D(A)$. The shift
$F_p$ is invertible there and reduces to Frobenius. Indeed
$F_px-x^p$ is divisible by $p$ on each Witt ring and the
quotients are compatible by torsion-freeness. Thus $D(A)/p$
is perfect. Its cotangent complex over $\F_p$ vanishes since
Frobenius acts by zero on differentials of a polynomial
resolution and is invertible on the algebra. Flat base change
and transitivity, first modulo $p$ and then by successive
prime factors of $n$, give natural equivalences
\[
 \mathbb L_{A/\Z}/n\simeq \mathbb L_{A/D(A)}/n,\qquad
 \mathbb L_{A/B}/n\simeq L^\theta(A/B)/n .
\]
For the first equivalence the omitted term in transitivity
is $A\otimes_{D(A)}^{\mathbf L}\mathbb L_{D(A)/\Z}$,
zero after reduction by every prime and hence by $n$ by
the triangles for successive factors. Apply this also to
$B$ and take the cofiber to get the second equivalence.
Flat descent follows from \cite[Theorem~3.1]{vdr:BMS} for
$i=1$. Indeed reduction by $n$ is the cofiber of multiplication
by $n$, hence is a shifted fibre and commutes with limits
of complexes.

The ring $P$ is faithfully flat over $R$, with free basis the
monomials of rational exponents in $[0,1)^d$. The roots in
every factor of $C^q$ lie in the image of its counit. For a
monomial $t^a$ take the Teichm\"uller vector of $t^{a/m}$ at
stage $m$. The differentials of these roots generate the ordinary
relative differentials over $B$ by \'etaleness.
Indeed, before reduction, the degree-zero cohomology of
the cofiber is
\[
  \operatorname{coker}\bigl(C^q\otimes_B\Omega^1_{B/D(B)}
                       \longrightarrow\Omega^1_{C^q/D(C^q)}\bigr),
\]
since the two cotangent complexes have no positive cohomology.
In this quotient both the images of $B$ and the images of
$D(C^q)$ have zero differential. This proves the claimed
vanishing at degree zero integrally.

Put $V^q=P^{\otimes_B(q+1)}$. Its cotangent complex over $B$
vanishes modulo $n$. Indeed the charts at denominator $m$ are
\'etale over polynomial rings in the indicated roots, and
passing to denominator $mn$ kills all their differentials
modulo $n$. Cotangent complexes commute with this filtered
colimit after extension of scalars. The closed immersion from
$C^q$ into $V^q$ on spectra is the flat pullback of the small
diagonal of $\Sp R$ over $\Sp B$. This diagonal is regular.
Its conormal is the kernel of addition on $q+1$ copies of
$\Omega^1_{R/B}$. More explicitly, on the polynomial chart
the regular sequence consists of $t_i^{(j)}-t_i^{(0)}$
for $1\le j\le q$ and $1\le i\le d$. Its classes correspond
to $dt_i\otimes(e_j-e_0)$. The same description holds
along the diagonal by \'etaleness, and the flat pullback
preserves the regular sequence locally. Transitivity gives \eqref{vdr:conormal}
compatibly with all maps of the nerve, with a map of finite
ordinals acting on basis vectors by its map of indices.

For the totalization, write $M^q=(C^q/n)\otimes_R\Omega^1_{R/B}$.
In the exact sequence with terms $M^q\otimes K^q$,
$M^q\otimes\Z^{q+1}$ and $M^q$, the middle cosimplicial complex
is acyclic. In fact, mark position $i$ by $e_i$, numbering from
zero. A contracting homotopy sends $me_0$ to zero and
$me_i$ to $(-1)^{i-1}s^{i-1}(m)e_{i-1}$ for $i>0$, where $s$
multiplies adjacent factors. If $d^j$ inserts a unit at position $j$, the terms
$j<i$ in the composite of the differential followed by the
homotopy use $s^i d^j=d^j s^{i-1}$, and those with $j>i$
use $s^{i-1}d^j=d^{j-1}s^{i-1}$ when $i>0$.
They cancel against the opposite composite. The term $j=i$
gives $s^i d^i=1$ with positive sign. For $i=0$ only
this term survives, so the contraction also holds at the
first position. Ordinary faithfully flat descent for
$M^\bullet$ proves \eqref{vdr:total}. With the connecting map
in this sequence, $dt_i$ is represented on arrows by the
conormal class of $t_i^{(1)}-t_i^{(0)}$, the difference between
the two copies in $V^1$.
\end{proof}

\smallhead{Completion}
These identifications are compatible with reduction along
divisibility. Write $\widehat L^\theta=\mathbf R\!\varprojlim_n
(L^\theta/n)$. Taking the limit gives
\[
 \widehat L^\theta(C^q/B)\simeq
   \big(C^q\otimes_R\Omega^1_{R/B}\otimes_\Z K^q\big)^\wedge[1],
 \qquad
 \operatorname{Tot}_q\widehat L^\theta(C^q/B)
       \simeq\widehat{\Omega^1_{R/B}} .
\]
Indeed totalization commutes with limits and the transition
maps of the modules in \eqref{vdr:conormal} and
\eqref{vdr:total} are surjective on the cofinal tower $n=k!$.
The completions on the right are therefore ordinary ones.

\subsection{Additive functions on finite Frobenius relations}

Let $X\to S$ be smooth in characteristic $p$, with arbitrary
base. Write $X_j=X\times_{S,F_S^j} S$, let
$G_j:X\to X_j$ be relative Frobenius of order $j$, and put
$G_0=1$. Fix $r\ge1$, $h=p^r$ and $l=p^{r-1}$. Write
$G_r=H G_{r-1}$ with $H:X_{r-1}\to X_r$.
On $X_r$ consider the functions on the nerve
\[
 C_r^q=\underbrace{X\times_{X_r}\cdots\times_{X_r}X}_{q+1},
 \qquad J_q=\ker(\OO_{C_r^q}\longrightarrow\OO_X)
\]
of $G_r$, with all modules pushed to $X_r$. Here $J_q$ is the
ideal of the small diagonal. Locally this is the finite stage of
the preceding construction with coordinates $t_i=x_i^h$ on the
target, taking only the $h$th roots $x_i$. The Cartesian property
of relative Frobenius for \'etale maps gives exactly this
description. No lift of $S$ is needed for the finite construction.

For $f$ on $X$ and an arrow function $c$ write
\[
 \Delta f=f(x_1)-f(x_0),\qquad
 \delta c=c(x_1,x_2)-c(x_0,x_2)+c(x_0,x_1),
\]
where $x_j$ here denotes the $j$th vertex. Define
\[
 \mathcal Z_r=\ker\left(J_1/J_1^h
                  \xrightarrow{\delta}J_2/J_2^h\right).
\]
For $p$ odd put $\mathcal E_r=\mathcal Z_r$. For $p=2$
impose one further condition. If $\tilde c$ is any local
representative, require
\begin{equation}\label{vdr:flip}
    \delta\tilde c=\sigma^*\delta\tilde c
                         \pmod {J_2^{h+1}},
 \qquad \sigma(x_0,x_1,x_2)=(x_2,x_1,x_0).
\end{equation}
This defines $\mathcal E_r\subset\mathcal Z_r$. Indeed, in
successive coordinate increments $u,v$, a change of representative
contributes in degree $h$ a polynomial
$P(v)-P(u+v)+P(u)$ with $P$ homogeneous of degree $h$.
Reversal interchanges $u,v$ in characteristic two.

Set $B_r=G_{r*}\OO_X/\OO_{X_r}$,
$B(H)=H_*\OO_{X_{r-1}}/\OO_{X_r}$ and write $Z^1$ for closed
relative one-forms on $X_{r-1}/S$. The relative Cartier sequence is
\begin{equation}\label{vdr:cartier}
 0\longrightarrow B(H)\xrightarrow{-d}H_*Z^1
   \xrightarrow{\mathrm{Car}}\Omega^1_{X_r/S}\longrightarrow0 .
\end{equation}
The pushout along $B(H)\subset B_r$ is the extension $K_r$
of \cite[(16.9), Theorem~16.3]{IV}, which records the
obstruction with variable target.

\begin{theorem}[Reconstruction from triples]\label{vdr:main}
There is a canonical exact sequence
\begin{equation}\label{vdr:extension}
 0\longrightarrow B_r\xrightarrow{-\Delta}\mathcal E_r
       \xrightarrow{\kappa_r}\Omega^1_{X_r/S}\longrightarrow0
\end{equation}
isomorphic to $K_r$ as an extension. In characteristic two
the omitted quotient is precisely
\begin{equation}\label{vdr:extra}
 \mathcal Z_r/\mathcal E_r
 \simeq H_*\operatorname{im}
    \left(d:\Omega^1_{X_{r-1}/S}\to\Omega^2_{X_{r-1}/S}\right).
\end{equation}
All these identifications commute with arbitrary change of base.
\end{theorem}

\begin{proof}
Work in relative \'etale coordinates $x=(x_1,\ldots,x_d)$
on $X$. On arrows put $u=x^{(1)}-x^{(0)}$, and on triples
also put $v=x^{(2)}-x^{(1)}$. The rings are the polynomial
algebras over the first vertex in these increments with the
$h$th power of each increment set to zero.
Write $D_\alpha f$ for the coefficient of $u^\alpha$ in
$f(x+u)$. The ring of functions at the first vertex is free
over $\OO_{X_r}$ with basis $x^\nu$, $0\le \nu_i<h$.
On this basis $D_\alpha x^\nu=\binom{\nu}{\alpha}x^{\nu-\alpha}$
with the usual zero convention. The formula follows by flat
base change from affine space along the \'etale chart on the
target.

\smallhead{Eliminating the lower digits}
Write $c=\sum_{0<|\alpha|<h}c_\alpha u^\alpha$.
Its cocycle condition is exactly
\begin{equation}\label{vdr:bin}
 D_\alpha c_\beta=\binom{\alpha+\beta}{\beta}c_{\alpha+\beta}
 \quad (|\alpha|,|\beta|>0,\quad |\alpha|+|\beta|<h).
\end{equation}
Call $a=p^j e_i$ a digit, where $0\le j<r$ and $e_i$ is a
coordinate vector. Let $\nu[a]$ denote digit $j$ of $\nu_i$
in base $p$. Then $D_a$ lowers that digit by one with
coefficient $\nu[a]$, giving zero when the digit is zero.
This rule refers to the monomial basis over $\OO_{X_r}$,
so $D_a$ for different digits commute, even for two
digits in the same coordinate.
Indeed the binomial formula in characteristic $p$ follows by
expanding $(1+z)^{\nu_i}$ one digit at a time.
In particular $\Delta f=0\bmod J_1^h$ precisely for functions
from $X_r$.

For a lower digit $a$, meaning $j<r-1$, we have
\[
 D_a c_b=D_b c_a\quad\text{for every digit }b,\qquad
 D_a^{p-1}c_a=0.
\]
The first assertion uses $|a|+|b|<h$. For the second,
iterate \eqref{vdr:bin} up to the coefficient at $pa$.
Here $p|a|<h$ and the final factor $\binom{pa}{a}$ is zero
modulo $p$. Consequently there is a function $f$ with
$D_a f=c_a$ for all lower digits. In detail, write $[x^\mu]g$
for a basis coefficient. For any $\nu$ with a nonzero lower
digit prescribe
\[
           [x^\nu]f=\frac{[x^{\nu-a}]c_a}{\nu[a]}
                  \quad\text{if }\nu[a]\ne0 .
\]
For two distinct choices equality follows by comparing
$x^{\nu-a-b}$ in $D_bc_a=D_ac_b$. The only coefficients
of $c_a$ outside the range of $D_a$ have digit $p-1$ at $a$,
and these vanish by $D_a^{p-1}c_a=0$. The ambiguity in $f$
is exactly the functions from $X_{r-1}$.

Subtract $\Delta f$ from $c$. If $\nu$ has any nonzero lower
digit, \eqref{vdr:bin} with $\beta=a$ gives $c_\nu=0$,
the case $\nu=a$ already being arranged. For a top digit $b$,
$c_b$ is killed by all lower $D_a$ and hence is a function from
$X_{r-1}$. Every remaining coefficient $c_{l\mu}$ is also
such a function. Indeed one can take $\beta=l e_i$ with
$\mu_i\ne0$ in \eqref{vdr:bin}, and on these functions
$D_{l\gamma}$ acts by the corresponding Hasse operator in
$y_i=x_i^l$. It follows that the remainder is a cochain in
$u^l$ pulled back from the single step $H$. Its cocycle condition
is precisely the one for $H$ modulo degree $p$, by substitution
of $u^l,v^l$. The same substitution is injective on the
degree-$p$ terms modulo the individual $p$th powers and
intertwines reversal. Thus \eqref{vdr:flip} also reduces to the
single step.

This proves canonically that $\mathcal Z_r$ is the pushout
of the single-step module $\mathcal Z(H)$ along $B(H)\to B_r$,
where functions enter by $-\Delta$. Indeed the two summands
map by pullback and $-\Delta$, and the ambiguity just computed
gives exactly the indicated relations. The same holds for
$\mathcal E_r$. Explicitly the kernel of
$(c_0,b)\mapsto G_{r-1}^*c_0-\Delta b$ is formed by
$(\Delta d,d)$ for $d\in B(H)$, with the second coordinate
viewed in $B_r$. Here $G_{r-1}^*$ on cochains means pullback
at each vertex. The lower digits force $b$ to come from
$X_{r-1}$ and the injection on top-digit cochains then
determines $c_0$. This description proves compatibility
of the local eliminations on overlapping charts.

\smallhead{The last step}
In the single step take the linear part of a cochain, a relative
one-form in the coordinates $y_i$. The map is injective by
\eqref{vdr:bin} with $\beta=e_i$, since all degrees are less
than $p$. For odd $p$ the mixed degree-two equations give
closedness. For $p=2$ every one-form occurs in $\mathcal Z(H)$.
For $\sum_i a_i\,dy_i$ the difference in \eqref{vdr:flip} in
degree two has coefficients
$\partial_i a_j-\partial_j a_i$ at $u_i v_j$ in the single-step
increments. Thus precisely the closed forms survive, and
\eqref{vdr:extra} follows.

For completeness every closed form comes from a cochain. In
the relative de Rham complex under $H_*$ the monomial basis
gives a tensor product of one-variable complexes. Each has
surviving generators $1$ and $y_i^{p-1}dy_i$, with all other
pairs joined by units. Hence the closed forms are locally
generated over $\OO_{X_r}$ by exact forms and the
$y_i^{p-1}dy_i$. Exact forms come from differences. For
the other generators use the integral polynomial
\[
      W_m(a,b)=\frac{b^m-a^m-(b-a)^m}{p},\qquad m=p^s,\ s\ge1 ,
\]
with division before reduction. For $m=p$ its linear term is
$a^{p-1}(b-a)$ and its coboundary starts in degree $p$.
The linear part identifies $-\Delta$ with $-d$, and the
Cartier map takes $y_i^{p-1}dy_i$ to the differential of the
twisted coordinate. This gives \eqref{vdr:cartier} and proves
\eqref{vdr:extension} by pushout. The linear part, differences
and pullback are intrinsic. The local free bases and the
unit pairs in the de Rham calculation show that the
identifications persist under arbitrary base change.
\end{proof}

\begin{example}
In characteristic two with two relative coordinates, the
cochain $x_1^l u_2^l$ satisfies the additive identity modulo
degree $h$. Its first omitted term is $u_1^l v_2^l$, which
fails \eqref{vdr:flip}. Its image in \eqref{vdr:extra} is
$dy_1\wedge dy_2$. In relative dimension one the extra
quotient always vanishes.
\end{example}

\subsection{Reading the quotient from the Witt carry}

There is a direct formula for $\kappa_r$. Take the degree-$h$
part of $\delta\tilde c$ modulo the coboundaries of degree-$h$
arrow functions, that is, in
\[
 \frac{J_2^h/J_2^{h+1}}{\delta(J_1^h/J_1^{h+1})}.
\]
It kills exact differences. If $x_{i,r}$ is the twisted
coordinate on $X_r$, a lift of $dx_{i,r}$ in $\mathcal E_r$
is $W_h(x_i^{(0)},x_i^{(1)})$.
Indeed $W_h(a,b)=W_p(a^l,b^l)$ modulo $p$, by raising
$b^l-a^l\equiv(b-a)^l\bmod p$ to the $p$th power modulo $p^2$.
The degree-$h$ defect of this lift is
\[
                  \frac{(u_i+v_i)^h-u_i^h-v_i^h}{p}.
\]
Its coefficient at $u_i^l v_i^{h-l}$ is one modulo $p$, since
$\binom{h}{l}/p=\binom{h-1}{l-1}\equiv1\bmod p$.
No degree-$h$ coboundary contributes to this monomial, as it
could only come from the zero monomial $u_i^h$ on arrows.
Consequently these coefficients of the defect belong to
$\OO_{X_r}$ and give exactly the components of $\kappa_r(c)$
in the basis $dx_{i,r}$. This realizes the Cartier quotient as
the first omitted term in the additive identity.

In \eqref{vdr:conormal} at the prime $p$, the relation representing
$dt_i$ on the cover of the target becomes
$(x_i^{(1)}-x_i^{(0)})^h$ in the ambient root algebra.
The calculation of the carry uses the finite stage before
adjoining further roots. Taking ordinary diagonal powers only
after adjoining all $p$-power roots would lose these orders,
since every coordinate difference would itself be a $p$th power.
Thus one retains both the derived conormal on the full cover
and its finite presentations. The class of
\eqref{vdr:extension} on the family is then the class of
\cite[Theorem~16.3, (16.10)]{IV} even over an imperfect base. This comparison
does not reconstruct a rational cotangent complex from the
finite reductions.

\subsection{Reconstructing the moving target}

The three-vertex calculation gives the lifting interpretation
without choosing even a local lift of Frobenius on the base.
This permits a base with singularities.

\begin{corollary}\label{vdr:lifts}
Suppose $\widetilde S$ is a flat lift of $S$ over $\Z/p^2$
and $\widetilde X$ is a smooth lift of $X$ over $\widetilde S$.
Retractions of $-\Delta$ in \eqref{vdr:extension} correspond
naturally to isomorphism classes of pairs
\[
  \widetilde X_r\ \text{smooth over }\widetilde S,\qquad
  \widetilde G_r:\widetilde X\longrightarrow\widetilde X_r
                       \ \text{over }\widetilde S
\]
with marked reduction $(X_r,G_r)$. An isomorphism must respect
the reduction and the map, and is unique if it exists. In
particular, the obstruction belongs to
$H^1(X_r,T_{X_r/S}\otimes B_r)$ even when $S$ is singular.
\end{corollary}
\begin{proof}
Identify the spaces along the universal homeomorphism $G_r$
and write $A=G_r^*\OO_{X_r}\subset\OO_X$, here meaning
the image of functions. Flatness identifies
$p\OO_{\widetilde X}$ with $\OO_X$ via multiplication by $p$.
Write $w(x)=W_h(x^{(0)},x^{(1)})$ in $\mathcal E_r$ for any
local function $x$, and put $a(x)=\lambda(w(x))$ for a
retraction $\lambda$. Direct expansion gives
\begin{align*}
 a(x+y)&=a(x)+a(y)+
          \frac{x^h+y^h-(x+y)^h}{p}\pmod A,\\
 a(xy)&=x^h a(y)+y^h a(x),\qquad a(s)=0\quad(s\text{ from }S).
\end{align*}
In the first formula the integral polynomial on the right
enters $w(x+y)$ by $-\Delta$, since the term in the increments
has degree $h$. For the product the cross term
$((x^{(1)})^h-(x^{(0)})^h)((y^{(1)})^h-(y^{(0)})^h)$
has every coefficient of degree less than $h$ divisible by $p^2$.

Conversely, these laws determine a retraction. In relative
\'etale coordinates prescribe the values on the $w(x_i)$,
which lift a basis of the quotient, and use the identity
on $B_r$. The difference between the resulting rule and the
given rule is an $S$-derivation with module action through
$x\mapsto x^h$. It vanishes on the coordinates and therefore
vanishes identically. This also proves agreement on overlaps.

For a lifted pair, pullback on rings is injective, since it is
injective on reduction and on the ideals generated by $p$.
Its image $L$ reduces to $A$ and has intersection $pA$ with
$p\OO_{\widetilde X}$. For any lift $\tilde x$ of $x$ there
is a unique value $a(x)\bmod A$ such that
\[
           \tilde x^h+p\,\widetilde{a(x)}\ \in L .
\]
This is independent of the lift of $x$ since $p\mid h$.
The ring laws in $L$ imply exactly the displayed laws for $a$.

Given the rule, work locally in relative \'etale coordinates.
Lift the \'etale chart of $X_r$ over affine space to
$\widetilde S$ by lifting a standard \'etale presentation.
On $\widetilde X$ prescribe the pullbacks of the affine
coordinates by the preceding formula for the $x_i$, choosing
representatives. Formal \'etaleness lifts $G_r$ uniquely to
this target with those coordinate values. Its rule agrees
everywhere with $a$ by the derivation argument. The image
rings from any two such choices agree. Indeed $A$ is locally
generated over base functions by all $x^h$, and their lifts
agree modulo the common ideal $pA$. Thus the local targets
glue by their image rings, and any intertwining isomorphism
is forced by injectivity. Finally local retractions form a
torsor under $\mathcal Hom(\Omega^1_{X_r/S},B_r)$, giving the
assertion about the obstruction.
\end{proof}

The comparison also respects iteration. Let $\rho:X_{r+1}\to X_r$
be base change by Frobenius of $S$, and let $G'_r:X_1\to X_{r+1}$
be the base change of $G_r$. Applying $G_1$ to the vertices
takes the nerve of $G_{r+1}$ to that of $G'_r$. Pullback of
functions multiplies the degree bound by $p$, since an increment
pulls back to its $p$th power. It preserves \eqref{vdr:flip}
and takes the lifts $W_h$ to $W_{ph}$ modulo $p$.
Consequently the quotient map in \eqref{vdr:extension}
becomes the identity after base change. On functions the map
is the inclusion induced by $G_1$, giving
\[
 0\longrightarrow \rho^*\mathcal E_r\longrightarrow
     \mathcal E_{r+1}\longrightarrow G'_{r*} B_1
                 \longrightarrow0 .
\]
Here the last quotient follows by dividing the functions on $X$
by those from $X_1$. This gives the transition of
\cite[Corollary~16.4, (16.11)]{IV} directly on truncated
cochains. For $X$ and $S$ quasi-compact and separated over
$\F_p$ the resulting obstruction classes have a common
image after perfection of the base by \cite[Theorem~18.1]{IV}.

In particular, suppose $f:X\to S$ is an abelian scheme
over an affine base. Write $M_i$ for the image of the
$i$th Hasse--Witt map on $R^1 f_*\OO_X$, starting with
the whole bundle at $i=0$. By Theorem~\ref{vdr:main} and
\cite[Theorem~18.4]{IV},
\[
  -\Delta:B_r\longrightarrow\mathcal E_r
       \text{ admits a retraction}
       \quad\Longleftrightarrow\quad M_{r-1}=M_r .
\]
This happens at some finite step exactly when the stable
rank on geometric fibres is locally constant
\cite[Corollary~18.5]{IV}. For an elliptic curve over $S$
this says that the ordinary locus is open and closed
\cite[Theorem~18.3]{IV}. Only the interpretation as a lifted
pair requires the lifts in Corollary~\ref{vdr:lifts}.

\subsection{The order needed for the additive identity}

Keep the fixed relation of $G_r$, including the equations
$u_i^h=v_i^h=0$ in local coordinates. Vary only the power
of the diagonal ideal. For an integer $m\ge1$ put
\[
  \mathcal Z_r(m)=
       \ker\bigl(J_1/J_1^m\xrightarrow{\delta}J_2/J_2^m\bigr).
\]
Thus $\mathcal Z_r(h)=\mathcal Z_r$. In relative dimension
$d$ one has $\rk\mathcal E_r=h^d-1+d$ by
\eqref{vdr:extension}. For $p=2$,
\[
 \rk(\mathcal Z_r/\mathcal E_r)=(d-1)(2^d-1).
\]
Indeed the source of the differential in \eqref{vdr:extra}
after applying $H_*$ has rank $d\,2^d$, and its kernel
has rank $2^d-1+d$ by \eqref{vdr:cartier}. The local
decompositions in Theorem~\ref{vdr:main} give local
freeness throughout.

\begin{theorem}\label{vdr:precision}
Suppose $X$ is nonempty of constant relative dimension
$d\ge1$. With $h=p^r$ and $l=p^{r-1}$ the map
\[
                  -\Delta:B_r\longrightarrow\mathcal Z_r(m)
\]
is an isomorphism if and only if $m\ge h+1$.

For odd $p$ restriction induces an isomorphism
$\mathcal E_r\to\mathcal Z_r(m)$ for $2l<m\le h$.
If $d\ge2$ it fails to be surjective at $m=2l$.
\end{theorem}
\begin{proof}
Suppose $m\ge h+1$. The reduction of a cocycle modulo
$J_1^h$ automatically satisfies \eqref{vdr:flip} when $p=2$, and
its Cartier quotient vanishes by the degree-$h$ carry
calculation. By \eqref{vdr:extension} we may therefore
subtract an exact difference locally and assume the cochain
has no terms of degree less than $h$.

If there is a first nonzero homogeneous part $P$ of degree
$k\ge h$, then $k<m$ and the degree-$k$ condition is
\[
       P(v)-P(u+v)+P(u)=0\pmod{(u_i^h,v_i^h)_i}.
\]
Indeed translating the coefficients only affects higher
degrees. Each surviving monomial $u^\alpha$ in $P$ has
$\alpha_i<h$ for every $i$, hence uses at least two variables.
For $\alpha_i>0$ the coefficient of
$u_i^{\alpha_i}v^{\alpha-\alpha_i e_i}$ in the display is
exactly $-[u^\alpha]P$. This contradicts the choice of $P$.
Injectivity follows already at $m=h$.

Conversely, work on a nonempty coordinate chart.
For $m\le l$ the nonzero class of $x_i^l$ in $B_r$ maps to
zero. For $l<m\le h$ the cocycle $W_h(x_i^{(0)},x_i^{(1)})$
has coefficient $x_i^{(p-1)l}$ at $u_i^l$ by the reduction
to $W_p$. Such a coefficient cannot occur in an exact
difference. Indeed $D_{l e_i}$ lowers the top digit and
its image has zero coefficient at every basis monomial
with that digit equal to $p-1$.

It remains to identify the cocycles for odd $p$ in the
indicated range. The lower-digit elimination in the proof
of Theorem~\ref{vdr:main} works modulo degree $m$. For a
lower digit $a$ and any digit $b$ the required comparisons
use $|a|+|b|\le l/p+l$ and $p|a|\le l$. After subtraction
of an exact difference, \eqref{vdr:bin} eliminates all
remaining terms of degree less than $m$ whose multi-index
has a nonzero lower digit, just as before. The coefficients
at $u_i^l$ come from $X_{r-1}$. They determine all the
remaining coefficients by \eqref{vdr:bin} with $\beta=l e_i$,
since the corresponding nonzero digits are units.
The equations of degree $2l$ say exactly that the associated
one-form is closed, using the mixed terms for distinct
indices. By the single-step construction it lifts to a
cocycle at order $h$. Adding back the exact difference gives
surjectivity. For a cocycle in the kernel of restriction
all digit coefficients vanish. One can take zero for the
primitive in the elimination, and the same recursion gives
zero in every degree below $h$.

Finally $x_1^l u_2^l$ is a cocycle modulo degree $2l$ with
degree-$2l$ defect $u_1^l v_2^l$. A correction of degree
$2l$ has symmetric defect in that degree and hence cannot
cancel this term. This proves sharpness.
\end{proof}
\clearpage

\secmark{Prolate spectra and the Sonin trace}{Prolate spectra and the Sonin trace}\label{ram:ap}
\subsection{The concentration deficit from analytic matching}
\label{ram:match}

The Fourier blocks of Section~\ref{ram:son} are determined by
the classical finite Fourier eigenvalues $\chi_n(R)$. Write
$\delta_n(R)=1-|\chi_n(R)|$. For each parity we express this
deficit by two spectral determinants at the same radius.
One comes from the negative spectrum and the other from the
classical spectrum of opposite parity. We then give a second
formula using only classical eigenvalue gaps, with varying radius.

\smallhead{Regularity at the cut and decay at infinity}
Use $W_R$ and $\mathcal D_\tau$ of Section~\ref{ram:son}, with
$R=L$, $\tau=2\pi R^2$ and $\kappa=2\pi R$. Let $y(t,\mu)$
solve $\mathcal D_\tau y=\mu y$, regular at $1$ with $y(1,\mu)=1$.
Write $u(x,\mu)=y(x/R,\mu)$ on $x\ge0$. Use subscripts for
differentiation in the space variable and a dot for
$\partial_\mu$. Put
\begin{equation}\label{ram:stokes}
 W(\mu)=y(0,\mu)y_t(0,\mu),\qquad s(\mu)=-2\pi i W(\mu).
\end{equation}
This is the Stokes normalization of
\cite[\S4.1.1]{ram:rrt}. Fauvet, Ramis, Richard-Jung and
Thomann \cite{ram:frrt} characterize the classical spectrum
by the disappearance of the Stokes phenomenon at infinity.
Richard-Jung, Ramis, Thomann and Fauvet \cite{ram:rrtf}
also recover the spectral values as limits of zeros of
polynomial coefficients of local series.
Here we keep the normalization of the analytic functions.

Let $\mu_0<\mu_1<\cdots$ be the classical eigenvalues,
starting with an even eigenfunction. For either parity, extend
$u(\cdot,\mu_n)$ by parity and define $\chi_n$ by
\[
 \int_{-R}^R e^{-2\pi i x t}u(t,\mu_n)\,dt
                  =\chi_n u(x,\mu_n),\qquad |x|\le R.
\]
Commutation with the differential operator and simplicity give
this relation. Analyticity and Fourier inversion imply
$\chi_n\ne0$. The zeros of $y_t(0,\mu)$
are the $\mu_{2j}$, those of $y(0,\mu)$ the $\mu_{2j+1}$.
For the exterior solution take the Laplace integral
\begin{equation}\label{ram:lap}
 H(t,\mu)=\int_R^\infty e^{-2\pi tx}u(x,\mu)\,dx,\qquad
 A(\mu)=u(0,\mu),\qquad D(\mu)=H(0,\mu).
\end{equation}
Here $t>0$ initially, and the last value is the limit from
the right. This is the decaying solution on the rotated axis
in the method of Ramis, Richard-Jung and Thomann
\cite[Propositions~6 and~16]{ram:rrt}, in physical coordinates.

\noindent
For the simplicity and interlacing problem in the negative
spectrum see also \cite{ram:parities}. We include the argument
to fix the scale of the two functions at the regular endpoint.

\begin{lemma}[Interior and exterior determinants]\label{ram:det}
Put $A_1(\mu)=u_x(0,\mu)$ and $D_1(\mu)=H_t(0,\mu)$.
The four functions $A,A_1,D,D_1$ are entire of order at most
$1/2$ with simple zeros. The zeros of $A,A_1$ are the odd
and even classical levels, respectively. Those of $D,D_1$
are the even and odd negative Connes--Moscovici levels,
respectively. Write $\nu_j$ for the even negative levels.
\end{lemma}
\begin{proof}
For $t>0$ integration by parts in \eqref{ram:lap} gives
\begin{equation}\label{ram:rot}
 -\big((R^2+t^2)H_t\big)_t+\kappa^2t^2H=-\mu H,\qquad
 H(t,\mu)\sim\frac{e^{-2\pi Rt}}{2\pi t}\quad(t\to+\infty).
\end{equation}
Indeed the flux at $R$ vanishes, and the leading term of the
integral uses $u(R,\mu)=1$. This equation is regular at zero.
The Dirichlet condition $H(0,\mu)=0$ allows odd reflection
on the rotated axis. By the jump construction of
\cite[Proposition~13, Theorem~14(i)(c) and Proposition~16]{ram:rrt}
it corresponds to even exterior parity. The half-line
operator is positive, so these spectral parameters are negative.
The decaying solution is unique up to scale, since the
weighted Wronskian of two decaying solutions is constant
and vanishes at infinity. Here the leading coefficient of
the Laplace asymptotic fixes that scale for all $\mu$.

We justify parameter differentiation below. Write
$L_R=-\partial_t((R^2+t^2)\partial_t)+\kappa^2t^2$.
Differentiating $(L_R+\mu)H=0$ gives
$(L_R+\mu)\dot H=-H$. Multiplication by $H$ and subtraction
of the homogeneous equation multiplied by $\dot H$ give
\[
 R^2\bigl(\dot H(0,\mu)H_t(0,\mu)
          -H(0,\mu)\dot H_t(0,\mu)\bigr)
             =\int_0^\infty H(t,\mu)^2\,dt .
\]
The term at infinity vanishes by the Laplace integral,
also after parameter differentiation. At a zero of $D$
the right side is strictly positive, since $\mu$ is real
and $H$ is real and nonzero. Hence $\dot D(\mu)\ne0$.
For the Neumann condition the same identity gives
$-R^2H(0,\mu)\dot H_t(0,\mu)>0$ at a zero of $H_t(0,\mu)$.
This proves simplicity for both parities in the Laplace
normalization. Similarly on the interior
\begin{equation}\label{ram:innorm}
 \int_0^1 y(t,\mu)^2\,dt
   =y(0,\mu)\dot y_t(0,\mu)-y_t(0,\mu)\dot y(0,\mu).
\end{equation}
At a classical level the right side is $(-1)^n\dot W(\mu_n)$.
This proves simplicity for both interior factors. Reality of
all zeros follows from the respective self-adjoint problems.

For clarity we give bounds justifying the entire functions
and the products below. On either side of $R$, up to distance
$R$, integrate the equation for $u$ twice from $R$. With
$r=2+|\mu|$ the integral operator in absolute value sends
$|x-R|^j$ to at most
$C_R r |x-R|^{j+1}/(j+1)^2$, since
$|R^2-x^2|\ge R|x-R|$ on $[0,2R]$.
Iteration from the constant one gives a locally normally
convergent series bounded by $\exp(C_R'\sqrt r)$.
The integrated equation bounds the first derivatives
at $0$ and $2R$ with the same type of estimate.

On $x\ge2R$ set $h=\sqrt{x^2-R^2}\,u$. Then
\[
 h''+(\kappa^2+V)h=0,\qquad
 V=\frac{\kappa^2 R^2-\mu}{x^2-R^2}
                   +\frac{R^2}{(x^2-R^2)^2}.
\]
Put $X=\max(2R,\sqrt r)$. On $[2R,X]$ the system for
$(h,xh'/\sqrt r)$ has matrix norm at most $C_R\sqrt r/x$.
Beyond $X$, variation of constants in the free sine and
cosine basis costs a factor at most
$\exp(C_R\int_X^\infty|V|)=\exp(O_R(\sqrt r))$.
Thus $h,h'$ are bounded by $\exp(O_R(\sqrt r\log(2+r)))$.
The integral of $u$ from $2R$ to infinity has the same
bound and converges locally uniformly in $\mu$. Indeed
substitute $\kappa^2 h=-h''-Vh$ and integrate the second
derivative once against $(x^2-R^2)^{-1/2}$. Consequently
$D$ is the ordinary improper integral at zero by Abel's
theorem and has the asserted order.

For $t$ bounded away from zero the exponential in
\eqref{ram:lap} gives locally uniform convergence in $\mu$
also after $t$-differentiation. The same bounds on compact
parameter discs and Cauchy's formula give exponential decay
of $\dot H$ and $\dot H_t$ as $t\to\infty$.
To continue from $t=1$ to $t=0$ use the regular system for
$(H,H_t/\sqrt r)$. Its coefficient matrix has norm at most
$C_R\sqrt r$ on this interval. Iterating the integral equation
with the parameter unscaled first gives holomorphic dependence
by locally uniform convergence. The scaled bound then gives
at most an extra factor $\exp(C_R\sqrt r)$ in the growth
estimate. This justifies the differentiations at the regular
endpoint and gives the same order bound for the Neumann
determinant.
\end{proof}

\smallhead{The two matching determinants}
One can see the reversal of parity directly in the
Wronskians. With the Fourier convention above put
\[
 w(x)=\mathcal F\big(\ind_{[R,\infty)}u\big)(x),\qquad
 \psi_\pm(x)=w(x)\pm w(-x),\qquad
 \beta_\pm=(x^2-R^2)(\psi_\pm u'-\psi_\pm' u).
\]
Here $u$ denotes the continuation through $R$ to $(-R,\infty)$.
One has on this interval
\[
             \beta_+=-2R^2 D A_1,\qquad
             \beta_-= 2iR^2 D_1 A .
\]
Indeed $\ind_{[R,\infty)}u$ solves the eigenvalue equation in
distributions. The factor $R^2-x^2$ kills the atom in the
first derivative, and the flux at $R$ vanishes. Writing
$E=x\partial_x$ gives
$W_R=-R^2\partial_x^2+E(E+1)+(2\pi R)^2x^2$.
Fourier transformation interchanges the first and last terms
and sends $E$ to $-1-E$. Thus both $\psi_\pm$ solve the same
equation. Since $u$ is analytic across $R$, differentiating
the Wronskians in distributions gives $\beta_\pm'=0$ even
at the cut. Near zero the Abel limit of $H(t+ix,\mu)$
as $t\downarrow0$ gives $w(x)=H(ix,\mu)$, by regularity
of \eqref{ram:rot} at zero and Fourier convergence in $L^2$.
Evaluation at zero proves the identities. Each product has
one factor with positive zeros and one with negative zeros.
Their zero sets are disjoint, so the two matching
determinants have only simple zeros.

\begin{theorem}[A connection formula for the deficit]\label{ram:der}
At each even classical level $n$,
\begin{equation}\label{ram:rat}
 \frac{2D(\mu_n)}{A(\mu_n)}=\chi_n^{-1}-\chi_n,\qquad
 \delta_n(R)=\frac{2z_n}{1+z_n+\sqrt{1+z_n^2}},\qquad
 z_n=\left|\frac{D(\mu_n)}{A(\mu_n)}\right|.
\end{equation}
At each odd classical level the deficit is given by the same
function of $z_n$, with
\[
 \frac{2iD_1(\mu_n)}{A_1(\mu_n)}=-\chi_n^{-1}-\chi_n,\qquad
 z_n=\left|\frac{D_1(\mu_n)}{A_1(\mu_n)}\right|.
\]
\end{theorem}
\begin{proof}
Extend $u=u(\cdot,\mu_n)$ evenly, and let
$v=\ind_{[-R,R]}u$. The finite Fourier relation extends to
$\mathcal Fv=\chi_n u$ on the whole line by analytic
continuation. Thus $\mathcal Fu=\chi_n^{-1}v$.
At frequency zero the Fourier transform of $u-v$ is
$(\chi_n^{-1}-\chi_n)u(0)$. To justify the evaluation,
multiply $u-v$ first by $e^{-2\pi t|x|}$. On the Fourier
side the Poisson kernel tends to the identity at this
point of continuity. On the original side the value is
$2H(t,\mu_n)$. Let $t\downarrow0$. This gives the signed
identity. Now $|\chi_n|=\sqrt{1+z_n^2}-z_n$, giving the
stated expression for $1-|\chi_n|$.

At an odd level extend by oddness. The identity
$\mathcal F^2u=-u$ now gives $\mathcal Fu=-\chi_n^{-1}v$.
Differentiate the Abel-regularized transform of $u-v$ at
frequency zero. Its derivative is $2iH_t(t,\mu_n)$. On the
Fourier side the Poisson convolutions converge in first
derivative at zero. Indeed localize to a smooth part near
zero and use that the differentiated Poisson kernel has
$L^2$ norm $O(t)$ outside any fixed neighborhood of zero.
The limit is $(-\chi_n^{-1}-\chi_n)u_x(0,\mu_n)$.
Since $\chi_n$ is purely imaginary, taking absolute values
again gives $2z_n=|\chi_n|^{-1}-|\chi_n|$.
\end{proof}

\begin{corollary}[Reconstruction at one radius]\label{ram:recon}
The classical spectrum and the even negative spectrum at
radius $R$ determine all the even concentration factors.
Explicitly, put
\[
 P_R^-(z)=\prod_j(1-z/\nu_j),\qquad
 P_R^{\rm odd}(z)=\prod_{j\ge0}(1-z/\mu_{2j+1}),\qquad
 p_n=\left|\frac{P_R^-(\mu_n)}{P_R^{\rm odd}(\mu_n)}\right|
                           \quad(n\ {\rm even}).
\]
There is a unique $C>0$ for which
\begin{equation}\label{ram:scalar}
 \sum_{n\ {\rm even}}\frac{1}{(\sqrt{1+C^2p_n^2}+C p_n)^2}
     =\frac{\tau}{\pi}+\frac{\operatorname{Si}(2\tau)}{2\pi},
 \qquad \operatorname{Si}(v)=\int_0^v\frac{\sin t}{t}\,dt .
\end{equation}
Then $z_n=C p_n$ in \eqref{ram:rat}.
For odd $n$ use the odd negative spectrum in the numerator
product and the even classical spectrum in the denominator
product. Sum over odd indices in \eqref{ram:scalar} and
replace the plus sign on its right by a minus sign. This
determines the odd factors with their own normalization
constant.
\end{corollary}
\begin{proof}
The zeros in the two products are simple and nonzero.
By Lemma~\ref{ram:det}, Hadamard factorization gives
\[
     \frac{D(z)}{A(z)}=\frac{D(0)}{A(0)}
                         \frac{P_R^-(z)}{P_R^{\rm odd}(z)} .
\]
Hence $C=|D(0)/A(0)|$ works provided the trace in
\eqref{ram:scalar} is as stated. On $[-1,1]$ put
\[
 B_\tau v(t)=\sqrt{\tau/(2\pi)}
                  \int_{-1}^1 e^{-i\tau tu}v(u)\,du .
\]
The kernel of $B_\tau^*B_\tau$ is
$\sin(\tau(t-u))/(\pi(t-u))$. The even trace is half the
sum of its diagonal integral and its integral on the
antidiagonal. This is the right side of \eqref{ram:scalar}.
On the left each term is $|\chi_n|^2$ for the indicated $C$.
Existence follows, and strict decrease of each positive
summand gives uniqueness. For the odd sequence apply the
same factorization to $D_1/A_1$. The odd trace is half
the difference of the diagonal and antidiagonal integrals.
\end{proof}

\smallhead{The positive trace on the rotated axis}
The same Laplace integral removes the oscillatory exterior
functions from \eqref{ram:positive}. For each even negative
level take any nonzero Dirichlet solution $h_j$ of
\eqref{ram:rot} decaying at infinity, and set
\[
 q_j(y)=\int_0^\infty h_j(t)t^{-1/2-iy}\,dt,\qquad
 w_j(y)=\cosh(\pi y)|q_j(y)|^2 .
\]
Then at the real place
\begin{equation}\label{ram:imagtrace}
 \operatorname{Tr}\big(\vartheta(f)S_R\vartheta(f)^*\big)
     =\sum_j\frac{\int_\R |F(iy)|^2 w_j(y)\,dy}
                      {\int_\R w_j(y)\,dy}.
\end{equation}
Indeed, for the normalization $h_j=H(\cdot,\nu_j)$,
Fubini's theorem in \eqref{ram:lap} gives
\[
 \int_R^\infty u(x,\nu_j)x^{s-1}\,dx
   =\frac{(2\pi)^{1-s}}{\Gamma(1-s)}
                       \int_0^\infty h_j(t)t^{-s}\,dt
                       \qquad(\Re s<1).
\]
Absolute convergence follows from $u(x,\nu_j)=O(1/x)$.
Since $|\Gamma(1/2-iy)|^2=\pi/\cosh(\pi y)$, the squared
Mellin transform of the exterior mode is proportional to $w_j$.
Plancherel makes its integral finite and nonzero, and gives
\eqref{ram:imagtrace} after normalization. In particular
the positive trace can be evaluated with decaying solutions
and no choice of their scale.

\smallhead{A formula using only the classical spectrum}
One can dispense with the exterior determinant by allowing
the parameter to vary. Write $\mu_j(v)$ for the eigenvalues
of $\mathcal D_{\sqrt v}$, $v\ge0$, and put
\begin{equation}\label{ram:gaps}
 Q_n(v)=\prod_{j\ne n}
 \frac{\mu_j(v)-\mu_n(v)}{j(j+1)-n(n+1)} .
\end{equation}
The factors are positive and the tail converges locally
uniformly, since $0\le\mu_j(v)-j(j+1)\le v$ by min--max.

\begin{proposition}[Variation of the bandwidth]\label{ram:variation}
With $\tau=2\pi R^2$, for every classical index $n$,
\begin{equation}\label{ram:band}
 -\log|\chi_n(R)|=\pi\int_\tau^\infty
            \frac{du}{u|\dot s_{u^2}(\mu_n(u^2))|}
     =\frac{2n+1}{2}\int_\tau^\infty\frac{du}{u Q_n(u^2)} .
\end{equation}
Here the subscript of the Stokes multiplier is the squared
bandwidth and the dot denotes the spectral derivative.
\end{proposition}
\begin{proof}
Restore the parameter in \eqref{ram:stokes} by writing $W_v$.
Its normalization is
\[
 W_v(z)=(z-\mu_0(v))
       \prod_{j\ge1}\frac{\mu_j(v)-z}{j(j+1)} .
\]
Indeed factorization gives this up to a constant by the
interior estimate in Lemma~\ref{ram:det}. At $v=0$
the Legendre spectrum and $\dot W_0(0)=1$ fix the constant.
For $z=-X<0$ the integral equation
\[
 y(t)=1+\int_t^1\frac{1}{1-x^2}
                 \int_x^1 (v r^2+X)y(r)\,dr\,dx
\]
bounds $|W_v(-X)|$ between $|W_0(-X)|$ and $|W_0(-X-v)|$
by positive iteration, also for $-y_t(0)$. Their ratio tends
to one, since its logarithm is bounded in absolute value by
$v\sum_{j\ge0}(X+j(j+1))^{-1}$. The proposed products satisfy
the same bounds by min--max. Both functions are negative
there, which fixes the constant. Taking a derivative at a
zero and using $\int_0^1 P_n(t)^2\,dt=1/(2n+1)$ for the
Legendre polynomial with $P_n(1)=1$ gives
\[
 |\dot W_v(\mu_n(v))|=Q_n(v)/(2n+1).
\]

The classical eigenvalue is simple, so the normalized vector
can be differentiated locally in $\tau$. Differentiate
$B_\tau^*B_\tau$ in its Rayleigh quotient on this vector.
The terms differentiating the vector cancel by normalization.
The derivative kernel is $\cos(\tau(t-u))/\pi$. For
$\lambda_n=|\chi_n|^2$ we obtain
\[
 \frac{d\lambda_n}{d\tau}
   =\frac{|\int_{-1}^1 e^{-i\tau t}y(t)\,dt|^2}
            {\pi\int_{-1}^1 y(t)^2\,dt}
   =\frac{\lambda_n}{\tau|\dot W_{\tau^2}(\mu_n(\tau^2))|}.
\]
Here $B_\tau y=\chi_n y$, $y(1)=1$, and the interior
norm follows from \eqref{ram:innorm}. Integration to
infinity, where $\lambda_n\to1$ at fixed index by
\cite{vcomp:Fuchs}, proves \eqref{ram:band}.
\end{proof}

There is an exact check on both parity normalizations.
Expanding $\cos(\tau t)$ and $\sin(\tau t)$ in the
orthonormal classical basis gives, for $e=0,1$,
\[
 \sum_{n\equiv e\ (2)}
       \frac{\lambda_n}{|\dot W_{\tau^2}(\mu_n(\tau^2))|}
   =\frac{\tau}{\pi}\left(1+(-1)^e
                              \frac{\sin(2\tau)}{2\tau}\right).
\]
Indeed the squared coefficient of the matching parity is
$\pi\lambda_n/(\tau|\dot W_{\tau^2}|)$ by evaluation at $1$.

\subsection{The negative spectrum and the ordered zeta ordinates}
\label{ram:fluct}

The same rotation gives useful information on what is matched
by the prolate counting law. Connes and Moscovici
\cite{vcomp:CM} compare the ultraviolet counts. For a
Bohr--Sommerfeld analysis on the real axis see Taira, Willems
and Wrochna \cite{ram:tww}. On the imaginary axis we compare with the
exponential potential of \cite[Theorem~3.2]{ram:lag}.
We compute the phase offset for each parity and quantify
the effect of allowing the matching index to vary. Throughout, the zeta ordinates include all nontrivial
zeros in the upper half-plane, with multiplicity.

\begin{proposition}[Phase offsets and ordered discrepancy]\label{ram:clt}
Fix the exterior parity. List the negative levels $\nu_j$
in order of increasing absolute value, starting at $j=1$.
Set $p_j=2\sqrt{-\nu_j}$ and
$M_\tau(T)=T(\log(2T/\tau)-1)/(2\pi)$. Then
\begin{equation}\label{ram:offset}
 M_\tau(p_j)=j-\alpha_{\rm par}+O_\tau((\log p_j)/p_j),
 \qquad
 \alpha_{\rm par}=\begin{cases}1/4&\text{even},\\ 3/4&\text{odd}.\end{cases}
\end{equation}
In particular
\begin{equation}\label{ram:count}
 \#\{j:p_j\le T\}=M_\tau(T)+O_\tau(1).
\end{equation}
At $R=\sqrt2$, so $\tau=4\pi$, write $\gamma_j$ for the
ordered zeta ordinates. Put $\Delta_N=2\pi/\log N$ and
$s_N=\sqrt{\log\log N/(2\pi^2)}$. For any fixed integer
$a$, with $j$ uniform on $N<j\le2N$,
\begin{equation}\label{ram:stat}
 \frac{\gamma_j-p_{j+a}}{\Delta_N s_N}
         \longrightarrow \mathcal N(0,1)
                  \qquad\text{in distribution}.
\end{equation}
In particular the fraction of these indices with
$|\gamma_j-p_{j+a}|\le C\Delta_N$ tends to zero for
every fixed $C$.
\end{proposition}

\begin{proof}
Use \eqref{ram:rot} with Dirichlet condition for even
exterior parity and Neumann condition for odd exterior parity
\cite[Proposition~16]{ram:rrt}. Set $t=R\sinh v$ and multiply
the function by $\sqrt{R\cosh v}$. This unitary change gives
the half-line Schrödinger operator
\[
  -\partial_v^2+\tau^2\sinh^2v+\frac14+\frac{1}{4\cosh^2 v},
                  \qquad v\ge0 .
\]
The condition at zero is unchanged. The potential differs
by a bounded function from $r^2e^{2v}$
with $r=\tau/2$. Min--max changes the ordered energies
$p_j^2/4$ by $O_\tau(1)$ and therefore the arguments $p_j$
by $O_\tau(1/p_j)$. It suffices to prove \eqref{ram:offset}
for the exponential potential.

At energy $k^2$ put $U=K_{ik}(re^v)$, $J=I_{ik}(re^v)$.
The decaying solution is $U$ and for $k>0$
\[
 U=-\frac{\pi\Im J}{\sinh\pi k},\qquad
 U J_v-U_v J=1
\]
by \cite[(10.25.1)--(10.25.3), (10.27.2), (10.28.2)]{DLMF}.
Thus $\Im(\overline J J_v)>0$. At $v=0$ take continuous
arguments $\delta(k)=\arg J$ and $\epsilon(k)=\arg J_v$,
both zero at $k=0$. For small positive $k$,
$\delta<0<\epsilon$, since $K_0(r)>0>K_0'(r)$ by
\cite[(10.32.9)]{DLMF}. At a Dirichlet or Neumann level
the differentiated equation gives
\[
  2k\int_0^\infty U^2\,dv
  =(U U_{vk}-U_v U_k)|_{v=0}
  =-\frac{\pi}{\sinh\pi k}
     \begin{cases}\delta'(k)&\text{Dirichlet},\\
                   \epsilon'(k)&\text{Neumann}.\end{cases}
\]
The same integral representation gives decay of the
differentiated solution at infinity. Every crossing of
$\pi\Z$ is therefore downwards. At the $j$th level the
corresponding argument is $-j\pi$ for Dirichlet and
$-(j-1)\pi$ for Neumann.

The series for $I_{ik}$ gives
\[
 S(k,x)=\Gamma(1+ik)(x/2)^{-ik}I_{ik}(x)
 =1+\sum_{m\ge1}\frac{(x^2/4)^m}{m!\prod_{\ell=1}^m(\ell+ik)}
 =1+O_r(k^{-1})
\]
uniformly on $[0,r]$ as $k\to\infty$, also after applying
$x\partial_x$ to the remainder. The function never vanishes
for $k,x\ge0$ by the Wronskian and positivity at $k=0$.
Its continuous logarithm fixed by $\log S(k,0)=0$ is therefore
$O_r(k^{-1})$ there, with no ambiguity of winding. Stirling's
formula and $J_v/J=ik+O_r(k^{-1})$ at $v=0$ give
\[
 \delta(k)=-\pi M_\tau(2k)-\pi/4+O_r(k^{-1}),\qquad
 \epsilon(k)=\delta(k)+\pi/2+O_r(k^{-1}),
\]
since $0<\epsilon-\delta<\pi$. This proves \eqref{ram:offset}
and \eqref{ram:count}.

When $\tau=4\pi$, let $t_j$ be the Gram point with
$\vartheta_\zeta(t_j)=\pi(j-1)$, where $\vartheta_\zeta$
is the continuous argument of $\Gamma_\R(1/2+it)$ from zero.
By Stirling's formula $M_\tau(t_j)=j-7/8+O(1/t_j)$.
Both $t_j,p_j$ are asymptotic to $2\pi j/\log j$.
Hence $M_\tau'$ is asymptotic to $1/\Delta_N$ between
these arguments uniformly on the block. For fixed $a$,
\[
   p_{j+a}-t_j=(a+7/8-\alpha_{\rm par}+o(1))\Delta_N.
\]

Use Korolev's unconditional form of Selberg's distribution
law \cite[Theorem~10]{ram:kor}. On a block $K<j\le K+M$,
$M=\lfloor K^{27/82+\epsilon}\rfloor$, $0<\epsilon<0.001$ fixed,
the variable
\[
      (\gamma_j-t_j)\vartheta_\zeta'(t_K)
                            \sqrt{2/\log\log K}
\]
has limiting standard normal law. Partition $(N,2N]$ into
successive such blocks, discarding a last piece of $o(N)$
indices. Korolev's error for the normalized distribution is
$O_\epsilon((\log\log\log K)^{-1/2})$, uniformly in the
threshold. Averaging the block errors with weights $M/N$
therefore still gives $o(1)$ for $N\le K\le2N$. Moreover
$\vartheta_\zeta'(t_K)\sim\tfrac12\log N$ uniformly there.
The replacement of $t_j$ by $p_{j+a}$ now costs
$O_a(1/\sqrt{\log\log N})$ in the normalized variable.
This proves \eqref{ram:stat}. The last assertion follows
by enclosing the shrinking interval in any fixed neighbourhood
of zero and then using continuity of the Gaussian law.
\end{proof}

\smallhead{The least mean square error}
At $R=\sqrt2$, even an arbitrary permutation of the levels
within one block cannot lower the leading mean square error.
For either parity, with $\sigma$ ranging over permutations
of the integers in $(N,2N]$,
\[
 \min_\sigma \frac1N\sum_{j=N+1}^{2N}|\gamma_j-p_{\sigma(j)}|^2
       \sim(\Delta_N s_N)^2=\frac{2\log\log N}{(\log N)^2}.
\]
In fact interchanging two reversed matches weakly lowers the
sum, since the decrease is twice the product of the two
nonnegative gaps. Thus the ordered matching is optimal.
For this matching the fourth moments of the normalized
discrepancies in \eqref{ram:stat} with $a=0$ are bounded.
Apply \cite[Theorem~7, $k=2$]{ram:kor} on the same short
blocks to $\gamma_j-t_j$. Bound the final partial block
by a full block starting at the same index. Its contribution
to the normalized fourth moment is $O(M/N)$.
Replacing $t_j$ by $p_j$ costs $O(1/s_N)$ in the normalized
variable. Uniform integrability of the squares now gives
the stated limit from \eqref{ram:stat}.

\begin{corollary}[Allowing the index to vary]\label{ram:variable}
Keep $R=\sqrt2$ and let $b\ge0$, $C>1/2$ be fixed.
The proportion of $N<j\le2N$ for which some integer
$a$, $|a|\le b s_N$, satisfies $|\gamma_j-p_{j+a}|\le C\Delta_N$
tends to $2\Phi(b)-1$, where $\Phi$ is the standard normal
distribution function. For any fixed $C>0$ the proportion
tends to zero if the permitted shifts are $o(s_N)$ uniformly.
\end{corollary}
\begin{proof}
By \eqref{ram:offset} consecutive spacings are
$(1+o(1))\Delta_N$ uniformly on the block enlarged by
$\lfloor b s_N\rfloor$ at either end. Thus for $C>1/2$
the intervals of radius $C\Delta_N$ about the allowed
levels overlap consecutively. After subtracting $p_j$
and dividing by $\Delta_N s_N$, their union has endpoints
$-b+o(1)$ and $b+o(1)$. Apply \eqref{ram:stat} with $a=0$.
For the last assertion enlarge $C$ if necessary and let
$b\downarrow0$.
\end{proof}

The same conclusions hold with $\sqrt{-4\nu_j-1}$ in
place of $p_j$, since this changes high levels by $O(1/p_j)$.
The prime returns in the trace formula carry information
that the real spectrum alone misses in these comparisons.

\clearpage

\secmark{An application of the trace of a square}{An application of the trace}\label{den:begin}

The second moment of a smoothed trace illustrates two
features of the construction. On the arithmetic side only
matching returns survive in the limit. On the spectral side
the radical and the negative index account for the difference
between the total count and the simple points on the line.
The calculation works with the entire strip and does not
use the location of the zeros.

This application recovers the known two-thirds bound and
the Montgomery--Taylor constant. For the history and proofs
see Arias de Reyna \cite{den:Ar} and Lamzouri \cite{den:La}.
We derive the second moment directly from the global trace
formula by separating returns with a cutoff in height.
A projection argument gives a bound in terms of the radical
and the negative index. Retaining the individual orders on
the axis gives a stronger bound when higher orders occur.

Let $I=(0,T]$, or more generally $I=(Y,Y+H]$ with $Y\ge0$,
$Y+H=T$ and
\[
             \frac{\log H}{\log T}\longrightarrow\theta
                         \qquad(0<\theta\le1).
\]
In the first case $H=T$ and $\theta=1$. Count centered zeros
$\lambda=\rho-1/2$ with $\gamma=\Im\lambda\in I$. Write $N$
for their number with multiplicity and $S$ for the number
of simple zeros on the axis $\Re\lambda=0$. On this part of
the divisor put
\[
 E=\sum_{\lambda\ {\rm distinct}}(m_\lambda-1),\qquad
 J=\#\{\lambda\ {\rm distinct}:\Re\lambda>0\}.
\]
Thus $E$ is the trace of the identity on the radical of the
finite primary sum. By \eqref{vtr:cupvalues} for $W_0$, $J$ is the
negative index on the quotient by the radical. In fact each
off-axis pair $\lambda,-\bar\lambda$ contributes a block
with eigenvalues $m_\lambda,-m_\lambda$ on the values.
Each imaginary point contributes one positive direction.
There are $N-E-J$ positive directions. After removing the
$S$ simple imaginary points there remain
\[
 r=N-S-E-J,\qquad
 D=N-S-2r=2(E+J)-(N-S)\ge0 .
\]
An imaginary point of order $m\ge2$ contributes $m-2$ to
$D$. A pair off the axis of common order $m$ contributes
$2(m-1)$. In particular $D$ is the sum of the excess above
order two on the axis and the radical dimension off it.

For an even bounded probability density $w$ supported on
$[-1/2,1/2]$, piecewise $C^1$ with bounded derivative on
each piece, define
\[
 C_\theta(w)=\frac1\theta\int w^2+
                 \theta\iint |u-v|w(u)w(v)\,du\,dv .
\]

Let $m_j$ denote the orders of the distinct points on the
axis in $I$, including the simple points. Put
\[
 R=N-\sum_j m_j,\qquad
 f_a(s)=s^2-(s-a)_+^2\qquad(s,a\ge0).
\]
Thus $R$ counts all off-axis points with multiplicities.

\begin{theorem}[Radical, inertia and simple points]\label{den:main}
For every such fixed density,
\begin{equation}\label{den:basic}
 S+4(E+J)+\frac{D^2}{r}
      =2N-S+2D+\frac{D^2}{r}\ \le\ C_\theta(w)N+o(N),
\end{equation}
where $D^2/r=0$ if $r=0$. More precisely,
\[
 \sup_{a\ge0}\left(2aR-a^2J+\sum_j f_a(m_j)\right)
                   \le C_\theta(w)N+o(N).
\]
For $I=(0,T]$ the constant window gives
\[
  S\ge \tfrac23 N+2D+D^2/r-o(N),\qquad
  E+J\le\tfrac16 N+o(N).
\]
\end{theorem}

\subsection{The trace of the square and matching prime returns}
\label{den:arithmetic}

First suppose $\operatorname{supp}w\subset[-b/2,b/2]$ for
some $0<b<1$. Put $L=\log H$ and choose
$b<\delta<\delta'<1$. Let $\kappa$ be a nonnegative even
Schwartz function of integral one with Fourier transform
supported in $[-1,1]$, using the kernel $e^{-iyt}$.
One can normalize the square of a real Schwartz function
of half the bandwidth. Set
\[
 M=H^\delta,\quad \kappa_M(y)=M^{-1}\kappa(y/M),\quad
 h=\ind_I*\kappa_M,\quad \phi=\widehat h/(2\pi).
\]
The entire extension of $h$ is understood. We have
$0\le h\le1$ on $\R$ and $\operatorname{supp}\phi\subset[-1/M,1/M]$.
Moreover
\begin{equation}\label{den:packet}
 \|\phi\|_2^2=\frac{H+O(M)}{2\pi},\qquad
 |h(y+iv)-\ind_I(y)|\ll_A
       (1+\operatorname{dist}(y,\partial I)/M)^{-A}
              \quad (|v|\le1).
\end{equation}
Indeed $\kappa$ decreases rapidly on horizontal strips by
Fourier inversion and integration by parts. Its integral on
each horizontal line is one, by contour translation. Integrate
its two tails for the second estimate, and apply Plancherel
for the first.

Use the finite set of distinct zeros with
$\operatorname{dist}(\gamma,I)\le H^{\delta'}$. On
$L^2(w(u)\,du)$ form the Hermitian operator
\[
 A=\sum_\lambda m_\lambda h(-i\lambda)
             v_\lambda v_{-\bar\lambda}^*,\qquad
                v_\lambda(u)=e^{uL\lambda},
\]
where $v z^*$ sends $f$ to $\langle f,z\rangle v$.
Reflection in the axis conjugates the coefficient of each
summand. The two traces are
\begin{equation}\label{den:traces}
        \operatorname{Tr}A=N+o(N),\qquad
        \operatorname{Tr}A^2=C_\theta(w)N+o(N).
\end{equation}

\begin{proof}[Proof of \eqref{den:traces}]
First,
\[
 N=\frac{H\log T}{2\pi}+O(H+\log^2 T).
\]
To see this, integrate \eqref{vco:countproof} at $c=1$ over
$I$. Each kernel has mass $\pi$. The total endpoint error is
$O(\log^2 T)$ by Lemma~\ref{vco:counts}, since at distance $d$
from an endpoint the tail is $O((1+d)^{-1})$ up to distance
$2T$, and the integral over $I$ is $O(H/d^2)$ further away.
Also $\int_I\log(2+|y|)\,dy=H\log T+O(H)$.
Each rank-one term without its scalar has trace one.
The first assertion follows from \eqref{den:packet} and the
unit interval count, with total error $O(M\log T)$.

The kernel of $A$ at $(u,v)$ depends only on $a=u-v$.
For $|a|\le b$ it agrees, up to $O_B(H^{-B})$ for each fixed
$B$, with
\[
             Z_T(a)=\sum_\lambda m_\lambda h(-i\lambda)
                                         e^{aL\lambda}
\]
over the full distinct divisor. Indeed $|e^{aL\lambda}|
\le H^{b/2}$ and the discarded tails in \eqref{den:packet}
start at $H^{\delta'}/M\to\infty$ in units of $M$.
Thus we need the squared norm of $Z_T$ in $L^2(g(a)\,da)$,
where $g=w*w$ is even, Lipschitz and supported in $[-b,b]$.

Apply \eqref{v:trace} and \eqref{vco:traceformula} to $f_a(t)=\phi(t-aL)$. Its transform
is $e^{aLz}h(-iz)$. Moving the two gamma integrals to the
central line in the boundary calculation of Theorem~\ref{v:lefs}, we obtain
\begin{equation}\label{den:decomp}
 Z_T(a)=(\log T)\phi(-aL)
  -\sum_{n\ge2}\sum_{\pm}\frac{\Lambda(n)}{\sqrt n}\,
               \phi(\pm\log n-aL)+R_T(a),
 \qquad \|R_T\|_{L^2(g\,da)}=o(\sqrt N).
\end{equation}
The shift crosses no gamma pole. Indeed the gamma
arguments have positive real part throughout the shift.

The two pole terms are $O(H^{b/2})$ by
\eqref{den:packet}. The real-place contribution is
\[
 \frac1{2\pi}\int_\R h(y)e^{iaLy}
      2\Re\frac{\Gamma_\R'}{\Gamma_\R}(1/2+iy)\,dy .
\]
Replacing the multiplier by $\log T$ costs $O(H/L)$ in
squared norm by Plancherel and Stirling's formula. Indeed
\[
 \int_\R |h(y)|^2
       \big(1+|\log((2+|y|)/T)|^2\big)\,dy\ll H .
\]
On $I$ use $Y\ge T/2$ or integrate from $0$ to $T$ if
$H>T/2$. Off $I$ the tails cost $O(M\log^2 T)$ by
\eqref{den:packet}, using rapid decay also beyond $2T$.

The translates of $\phi$ in \eqref{den:decomp}, including
the one at zero, have disjoint supports on $[-b,b]$ for
large $T$. Indeed $n\le H^b e^{1/M}$ for a contributing
term and consecutive logarithms are separated by
$\gg H^{-b}$, whereas $1/M=o(H^{-b})$.
This is the reason for choosing the transition width
larger than $H^b$.

\smallhead{The tensor at a return}
For a family of local determinants $P=(P_p)$ denote by $D_P$
the sum in \eqref{den:decomp} with the term at $p^j$ multiplied
by $\g{j}(P_p)$. Pair two such sums before taking the scalar
trace. Exactly,
\begin{equation}\label{den:ene}
 \begin{split}
 \langle D_P,D_Q\rangle_{L^2(g\,da)}
  &=\sum_{p,j,\pm}\frac{(\log p)^2}{p^j}
              \g{j}(P_p\star\overline{Q_p})\,I_{\pm j\log p},\\
 I_y&=\int g(a)|\phi(y-aL)|^2\,da .
 \end{split}
\end{equation}
In fact disjointness forces the same sign, prime and iterate.
The two ghosts multiply by \eqref{pn:cycles}. The two
primitive lengths give the external factor $(\log p)^2$.
For the unit coefficient $P_p=Q_p=1-X$ the ghost is one.
In particular the diagonal uses $\Lambda(n)^2$, a pointwise
square, distinct from the Selberg coefficients of
\eqref{v:selbergcoeff}.

\smallhead{Evaluation of the two terms}
The Lipschitz estimate gives
\[
 I_y=\frac{\|\phi\|_2^2}{L}
             \big(g(y/L)+O(1/(ML))\big).
\]
We use the elementary estimate
\[
        \sum_{n\le x}\frac{\Lambda(n)^2}{n}
                    =\tfrac12\log^2 x+O(\log(2x)).
\]
Indeed $\sum_{n\le x}\Lambda(n)\lfloor x/n\rfloor
=\log(\lfloor x\rfloor!)$ and Chebyshev's bound give
$\sum_{n\le x}\Lambda(n)/n=\log x+O(1)$.
Apply partial summation with $\log n$. Equivalently, the local
eñe square in \eqref{vjoint:pol} yields the coefficient
$\Lambda(n)\log n$ after division by the displacements and
passage to zero. The difference from the diagonal square on
higher prime powers is bounded by
$\sum_{p,j\ge2}(j-1)(\log p)^2p^{-j}<\infty$.
Consequently
\[
 \begin{split}
 \frac{(\log T)^2 I_0}{N}&\longrightarrow g(0)/\theta,\\
 \frac1N\sum_{n,\pm}\frac{\Lambda(n)^2}{n}I_{\pm\log n}
         &\longrightarrow 2\theta\int_0^b a g(a)\,da .
 \end{split}
\]
The last step is partial summation against $g(\log n/L)$,
restricting the sum to $n\le H^b e^{1/M}$. These limits
add by disjointness. Cauchy--Schwarz absorbs the error in
\eqref{den:decomp}. Since $g(0)=\int w^2$, the result is
\eqref{den:traces}.
\end{proof}

\subsection{A projection on the positive subspace}

\begin{proof}[Proof of Theorem~\ref{den:main}]
Use the finite $A$ of \eqref{den:traces}. For every distinct
imaginary point $i\gamma_j$ in $I$ take a column
$u_j=\sqrt{m_j}v_{i\gamma_j}$ of $U$. Put $B=A-UU^*$.
The remaining coefficient of such a point is
$m_j(h(\gamma_j)-1)\le0$. Each off-axis pair contributes
at most one positive direction, since the two coefficients
are conjugate and the matrix on the two values has zero
diagonal. The enlarged interval adds
$O((1+H^{\delta'})\log T)$ points by Lemma~\ref{vco:counts}.
Thus for $P$ the positive spectral projection of $B$,
\[
 \rk P\le J+O((1+H^{\delta'})\log T),\qquad
 \operatorname{Tr}B=R+O((1+M)\log T),
\]
by subadditivity of positive index and the first trace
estimate in the proof of \eqref{den:traces}.

Let $Q=1-P$ and $W=QUU^*Q$. For $a\ge0$ use spectral
calculus to form the finite rank operator
\[
       X=aP+\min(aI_{\rm op},W),
\]
where $I_{\rm op}$ is the identity operator. On the positive
space of $B$ the operator $X$ equals $a$, and elsewhere
$0\le X\le aI_{\rm op}$. Hence
$\operatorname{Tr}(BX)\ge a\operatorname{Tr}B$. Expanding
$\operatorname{Tr}(A-X)^2\ge0$ gives
\[
 \operatorname{Tr} A^2
  \ge 2a\operatorname{Tr}B-a^2\rk P
      +2a\operatorname{Tr}(U^*PU)+\operatorname{Tr} f_a(W).
\]
Indeed $2s\min(a,s)-\min(a,s)^2=f_a(s)$ on the spectrum of
$W$, and $PW=0$.

The nonzero eigenvalues of $W$ and $U^*QU$ agree with
multiplicities. The latter matrix has diagonal
$m_j-p_j$, where $p_j=\|Pu_j\|^2$. Apply Jensen's
inequality to the spectral measure of each coordinate
vector for the convex function $f_a$. Since $f_a(0)=0$
and $0\le f_a'\le2a$, we obtain
\[
  \operatorname{Tr} f_a(W)\ge\sum_j f_a(m_j-p_j)
                    \ge\sum_j f_a(m_j)-2a\sum_j p_j .
\]
The last sum cancels the term from $U^*PU$.

Let $m_*$ be the largest order in $I$. It suffices to take
$0\le a\le2m_*$, since $R\le2m_*J$ and each $f_a(m_j)$ is
constant in $a$ for $a\ge m_*$. We have $m_*\ll\log T$ by
Lemma~\ref{vco:counts}. Thus the two error terms in the
estimates for $B$ and $P$ together cost
$O((1+H^{\delta'})\log^3 T)=o(N)$ uniformly on this range.
Taking the supremum proves the stronger bound by
\eqref{den:traces} for the smaller support. Replace $w$
by $w_b(u)=w(u/b)/b$ and let $b\uparrow1$ after taking
the height limit. Then $C_\theta(w_b)$ tends to $C_\theta(w)$.

To express the bound using $r$ and $D$, take $a\ge1$. The
simple points contribute $S$, and each $m_j\ge2$ gives
$f_a(m_j)=2am_j-a^2+(a-m_j)_+^2$. There are $r-J$
such points. Thus the quantity being maximized is
\[
    S+2a(N-S)-a^2r+\sum_{j:\,m_j\ge2}(a-m_j)_+^2 .
\]
At $a=2$ this gives $S+4(E+J)$. If $r>0$ take
$a=(N-S)/r=2+D/r$ and drop the last nonnegative sum.
This gives \eqref{den:basic}. When $r=0$ all points are
simple and on the axis, so $D=0$ and $a=2$ suffices.
If $J=0$ the supremum retains $\sum_j m_j^2$.

For $\theta=1$ the constant density on $[-1/2,1/2]$
gives $C_1=1+1/3$. Substitution gives the stated lower
bound for $S$. Use this bound in \eqref{den:basic} and
$D\ge0$ for the estimate on $E+J$.
\end{proof}

\smallhead{The cosine window}
For $0<\theta\le1$ put
\[
 a=\theta/\sqrt2,\qquad
 w_*(u)=\frac{a\cos(2au)}{\sin a}\ind_{[-1/2,1/2]}(u).
\]
At $\theta=1$ this is the Montgomery--Taylor density
as in \cite{den:La}. On the interval the function
\[
 \theta^{-1}w_*(u)+\theta\int |u-v|w_*(v)\,dv
\]
has second derivative zero and is even. Evaluation at $1/2$
gives the constant $\theta/2+2^{-1/2}\cot a$, hence the same
value of $C_\theta(w_*)$ by integration against $w_*$.
For any other admissible density let
$W(u)=\int_{-1/2}^u(w-w_*)$ on the interval. The mixed
term vanishes by the mass condition. Integration by parts
and the Dirichlet Poincaré inequality give
\[
 C_\theta(w)-C_\theta(w_*)=
  \theta^{-1}\int |W'|^2-2\theta\int |W|^2
  \ge(\pi^2/\theta-2\theta)\int|W|^2 .
\]
Thus the optimal scalar estimate from \eqref{den:basic} is
\[
 \liminf_{T\to\infty}\frac{S-2D-D^2/r}{N}
 \ge 2-\frac{\theta}{2}-\frac1{\sqrt2}\cot(\theta/\sqrt2).
\]

\begin{corollary}[Higher orders]\label{e2:orders}
Let $M_k$ count the distinct points of order $k$ on the axis
in $I$, and put
\[
  A_\theta=C_\theta(w_*)-1
          =\frac{\theta}{2}+\frac1{\sqrt2}\cot(\theta/\sqrt2)-1 .
\]
Then
\[
 (3+2\sqrt2)D+2M_2+(3-2\sqrt2)M_3\le A_\theta N+o(N).
\]
In particular $D\le (3-2\sqrt2)A_\theta N+o(N)$. The number
of zeros of order at least three on the axis together with
those of order at least two off the axis, counted with
multiplicity, is at most $\tfrac12 A_\theta N+o(N)$.
\end{corollary}
\begin{proof}
In the supremum of Theorem~\ref{den:main} take $w=w_*$ and
use $N-S=2r+D$. For $a\ge1$ the expression being maximized
becomes
\[
 N+(4a-2-a^2)r+(2a-1)D+\sum_{k\ge2}(a-k)_+^2 M_k .
\]
The larger root $a=2+\sqrt2$ of $4a-2-a^2=0$ removes $r$
and retains precisely the terms with $k=2,3$ in the sum.
This gives the first assertion.

An axial triple point contributes
$(3+2\sqrt2)+(3-2\sqrt2)=6$ to the left side of the
inequality. An axial point of order $m\ge4$ contributes
$(3+2\sqrt2)(m-2)\ge2m$. A pair off the axis of common
order $m\ge2$ contributes $2(3+2\sqrt2)(m-1)\ge4m$.
Summing gives the last bound.
\end{proof}

\clearpage
\phantomsection

\end{document}